\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array}
\usepackage{graphicx,xcolor}
\usepackage{tikz,multirow,needspace}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{claim}[theorem]{Claim}

\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\DeclareRobustCommand{\tref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\hypersetup{pdftitle={Directed Shortest Paths and Minimum-Cost Arborescences with Integer Weights in O(m log log log n) Time},
  pdfauthor={MohammadTaghi Hajiaghayi and Danny Mittal}}
\title{\vspace{-1.0em}Directed Shortest Paths and Minimum-Cost Arborescences\\ with Integer Weights in $O(m\log\log\log n)$ Time}
\author{MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park. Email: \texttt{hajiaghayi@gmail.com}.}
\and Danny Mittal\thanks{University of Maryland, College Park. Email: \texttt{dannymittal@gmail.com}.}}
\date{}
\newcommand{\bodypart}[2]{\needspace{10\baselineskip}\bigskip\phantomsection\addcontentsline{toc}{part}{#1: #2}%
  \begin{center}{\Large\bfseries #1: #2}\end{center}\vspace{1ex}}
\begin{document}
\hypersetup{pageanchor=false}
\maketitle
\begin{abstract}
We give a Las Vegas algorithm for single-source shortest paths in directed graphs with nonnegative integer arc lengths on a word RAM. For a graph with $n$ vertices and $m$ arcs whose lengths fit in a word of $w\ge\lceil\log n\rceil$ bits, it computes the exact distances from the source to all vertices reachable from it in expected time $O(m\log\log\log n)$. The bound holds uniformly in the word width and at every density.

For minimum-cost spanning arborescences in directed graphs with integer arc costs, which may be negative, the previous bounds were $O(m+n\log n)$, due to Gabow, Galil, Spencer and Tarjan, which holds also for real costs, and $O(m\log\log n)$ deterministic and $O(m\sqrt{\log\log n})$ expected time, due to Mendelson, Tarjan, Thorup and Zwick. Mendelson et al.\ asked for a running time of the form $O(m+nf(n))$ with $f(n)=o(\log n)$. We resolve this problem with a deterministic algorithm with running time $O(m+n\log\log n)$, and we give a Las Vegas algorithm with expected time $O(m\log\log\log n)$ in the same model.

The shortest-path algorithm does not visit the vertices in order of distance. It settles them in a recursion over aligned intervals of distances, and it groups tentative distances along auxiliary links that certify short walks, so that one queue entry stands for many tentative distances. The main difficulty is to show that the links change only a linear expected number of times. We do so with a rule that makes some links permanent and a charging argument for the cycles that the links form, and we keep the trees learned by earlier searches in a store that persists through the whole recursion. Both arborescence algorithms implement Edmonds' algorithm in rounds in which every tree of chosen arcs that does not contain the root contracts a ball found by a truncated shortest-path search. The deterministic algorithm runs these searches with an integer priority queue over clusters of sorted runs of entering arcs, and the randomized algorithm runs an adaptation of the shortest-path algorithm on an implicit digraph of unbounded in-degree.

\end{abstract}

\thispagestyle{empty}
\newpage
\setcounter{tocdepth}{1}\hypersetup{bookmarksdepth=3}
\begingroup\setlength{\parskip}{0pt}
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{0.9em \@plus\p@}}{}{}
\patchcmd{\l@part}{\addvspace{2.25em \@plus\p@}}{\addvspace{2.0em \@plus\p@}}{}{}
\makeatother
\tableofcontents
\thispagestyle{empty}
\endgroup
\newpage
\setcounter{page}{1}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}

The single-source shortest paths problem asks for the distance from a source vertex $s$ to every vertex of a graph with nonnegative arc lengths. Dijkstra's algorithm~\cite{Dijkstra59} settles the vertices in nondecreasing order of distance, and its running time is governed by the priority queue that supplies this order. With integer lengths that fit in a machine word, a priority queue may use the lengths as addresses, and a long line of work has made Dijkstra's algorithm faster on the word RAM~\cite{FredmanW94,AhujaMOT90,Raman96,Raman97,CherkasskyGS99,Thorup00,Thorup04}. Thorup's priority queue with constant-time decrease-key gives a deterministic bound of $O(m+n\log\log n)$ for a directed graph with $n$ vertices and $m$ arcs~\cite[Corollary~2]{Thorup04}. Thorup's reduction from priority queues to sorting~\cite{Thorup07}, applied to the randomized integer sorting algorithm of Han and Thorup~\cite{HanT02}, gives priority queue updates in $O(\sqrt{\log\log n})$ expected time and hence shortest paths in $O(m\sqrt{\log\log n})$ expected time. Thorup posed $O(m+n\sqrt{\log\log n})$ expected time as a natural challenge~\cite[Section~1.2.2]{Thorup04}.

Every implementation of Dijkstra's algorithm sorts the vertices by distance. On a star whose arcs leave the source, the distances are the arc lengths, so such an implementation sorts an arbitrary list of $n-1$ word integers, yet the distances themselves are obtained by reading the input. Linear-time integer sorting is open, and the best bounds are $O(n\sqrt{\log\log n})$ expected~\cite{HanT02} and $O(n\log\log n)$ deterministic~\cite{Han04}. As Thorup observed~\cite[Section~1.2.2]{Thorup04}, a deterministic improvement of $O(m+n\log\log n)$ by an implementation of Dijkstra's algorithm would require faster deterministic sorting. For undirected graphs, Thorup avoided the distance order altogether and obtained linear time~\cite{Thorup99}. To our knowledge, for directed graphs no algorithm had been known whose time exceeds $m$ by a factor of $o(\sqrt{\log\log n})$ at every density.

Shortest paths are closely related to minimum-cost arborescences. Let $G$ be a directed graph with a root $r$ and an integer cost on every arc. A \emph{spanning arborescence} rooted at $r$ is a set of $n-1$ arcs that contains exactly one arc entering each vertex other than $r$ and a path from $r$ to every vertex, and its cost is the sum of the costs of its arcs. Minimum-cost arborescences, also called optimum branchings or directed minimum spanning trees, were characterized by Chu and Liu~\cite{ChuL65}, Edmonds~\cite{Edmonds67} and Bock~\cite{Bock71}. An algorithm for minimum-cost arborescences computes directed $s$--$t$ distances. Given nonnegative lengths, remove the vertices that are not reachable from $s$ (if $t$ is among them, $d(s,t)=\infty$), root the graph at $s$ and add an arc of cost zero from $t$ to every other vertex. A shortest $s$--$t$ path together with the added arcs from $t$ to the vertices off the path is an arborescence of cost $d(s,t)$, and every arborescence contains a path from $s$ to $t$ that uses no added arc, since every added arc leaves $t$ and the path from $s$ to $t$ in an arborescence is simple and ends at $t$. Every remaining vertex other than $s$ is the head of the arc by which a graph search from $s$ discovers it, and different vertices have different such arcs, so at most $m$ arcs are added. Hence an arborescence algorithm whose running time $T(n,m)$ is nondecreasing in $n$ and $m$ gives directed $s$--$t$ distances in time $T(n,2m)+O(m)$, with the search from $s$ implemented as in \tref{Section}{sec:sp-total-proof}.

In the other direction, techniques for shortest paths have repeatedly carried over to arborescences, although not as black boxes. Fibonacci heaps give Dijkstra's algorithm a running time of $O(m+n\log n)$~\cite{FredmanT87}, and Gabow, Galil, Spencer and Tarjan extended them with a move operation to obtain the same bound for arborescences with real costs, which is still the fastest~\cite{GabowGST86}. For integer costs on the word RAM, Mendelson, Tarjan, Thorup and Zwick~\cite{MendelsonTTZ06} used meldable integer priority queues in Tarjan's implementation~\cite{Tarjan77} and obtained $O(m\log\log n)$ time deterministically and $O(m\sqrt{\log\log n})$ expected time. They were not able to add to their queues the fast move operation required by the approach of Gabow et al., and they posed obtaining a running time of the form $O(m+nf(n))$ with $f(n)=o(\log n)$ as a challenging open problem~\cite[Section~1.4]{MendelsonTTZ06}.\footnote{The condition is printed as $f(n)=o(n\log n)$ in~\cite{MendelsonTTZ06}; since the bound $O(m+n\log n)$ of Gabow et al.\ was known, $f(n)=o(\log n)$ is meant.}

\subsection{Results}\label{sec:results}

We give an algorithm for directed shortest paths with integer lengths whose time exceeds $m$ by a factor of $O(\log\log\log n)$ at every density.

\begin{theorem}\label{thm:main}
Let $G$ be a directed graph with $n\ge1$ vertices, $m$ arcs of integer lengths in $[0,2^w)$ and a specified source $s$. The graph is given by adjacency lists and may have loops, parallel arcs and arcs of length zero. There is a Las Vegas algorithm that computes the distances from $s$ to all vertices reachable from $s$ in expected time
\[
 O(m\log\log\log n).
\]
The constant in the bound does not depend on $w$. It runs on a word RAM with words of $w\ge\lceil\log n\rceil$ bits, addressable input and workspace, and unit-cost indirect addressing, comparison, addition, subtraction, multiplication, integer division with remainder, Boolean operations, shifts, highest set bit and independent uniform random words.
\end{theorem}

Throughout the paper, logarithms are binary, and $\log\log n$ and $\log\log\log n$ stand for $\max\{1,\log\log n\}$ and $\max\{1,\log\log\log n\}$, so that the bounds are meaningful for every $n\ge1$. Expected time means that for every input the expected running time, over the random words drawn by the algorithm, is within the bound. The algorithm is Las Vegas: its output is correct on every run, and only its running time depends on the random words. These are used for one random translation of all distances, for random names of vertices in a cache, for hashing and for the rotations of a randomized search tree; none of them can cause a wrong distance. The input arcs are read through the adjacency lists, and $m$ may be arbitrarily large compared with $n$ and with $2^w$; addressability of the input and of the workspace is part of the model. The time bound counts every operation, including the reduction of parallel arcs and the construction of all tables, and no table has a size that depends on $w$. We have made no attempt to optimize the constants.

For minimum-cost arborescences with integer costs, we give a deterministic algorithm with a running time of the form $O(m+nf(n))$ with $f(n)=\log\log n$, which resolves the open problem of Mendelson et al. Its running time is linear when $m=\Omega(n\log\log n)$.

\begin{theorem}\label{thm:arb-det}
Let $G$ be a directed graph with $n\ge1$ vertices, $m$ arcs with integer costs in $(-2^{w-1},2^{w-1})$ and a specified root $r$. The graph is given by adjacency lists and may have loops and parallel arcs. There is a deterministic algorithm that computes a minimum-cost spanning arborescence rooted at $r$, if one exists, in time
\[
 O(m+n\log\log n).
\]
The constant in the bound does not depend on $w$. It runs on the word RAM of \tref{Theorem}{thm:main} and uses no random words.
\end{theorem}

We also give a randomized algorithm for arborescences whose expected time matches \tref{Theorem}{thm:main}.

\begin{theorem}\label{thm:arb}
For the inputs of \tref{Theorem}{thm:arb-det}, there is a Las Vegas algorithm that computes a minimum-cost spanning arborescence rooted at $r$, if one exists, in expected time
\[
 O(m\log\log\log n).
\]
The constant in the bound does not depend on $w$. It runs on the word RAM of \tref{Theorem}{thm:main}.
\end{theorem}

\paragraph{Comparison with previous bounds.}
For every density, \tref{Theorem}{thm:main} is at least as fast as the expected bound $O(m\sqrt{\log\log n})$, and it improves on it by a factor of order $\sqrt{\log\log n}/\log\log\log n$. It is faster than Thorup's deterministic bound $O(m+n\log\log n)$ when $m=o(n\log\log n/\log\log\log n)$; for denser graphs Thorup's bound is at least as good, and it is linear for $m=\Omega(n\log\log n)$. Measured by the factor $\sup_m T(n,m)/m$ over linear time, where $T(n,m)$ is the worst-case running time, or for a randomized algorithm the largest expected running time, over inputs with $n$ vertices and $m$ arcs, the two earlier bounds together give $O(\sqrt{\log\log n})$, attained when $m$ is of order $n\sqrt{\log\log n}$, and \tref{Theorem}{thm:main} gives $O(\log\log\log n)$. For sparse graphs, with $m=O(n)$, the expected time falls from $O(n\sqrt{\log\log n})$ to $O(n\log\log\log n)$. Recent algorithms in the comparison--addition model~\cite{DuanMMSY25,DuanMSY26,GrishinZ26a} apply to integer lengths as well, but their bounds have a factor of $\sqrt{\log n}$ or more.

\tref{Theorem}{thm:arb-det} is never slower than the deterministic bounds $O(m\log\log n)$ and $O(m+n\log n)$. It equals $O(m\log\log n)$ when $m=O(n)$, it is faster than both when $m=\omega(n)$ and $m=o(n\log n)$, by a factor of order $\min\{m/n,\log\log n\}$ over $O(m\log\log n)$, and it is linear for $m=\Omega(n\log\log n)$. It is faster than the expected bound $O(m\sqrt{\log\log n})$ when $m=\omega(n\sqrt{\log\log n})$. \tref{Theorem}{thm:arb} improves on the expected bound $O(m\sqrt{\log\log n})$ by a factor of order $\sqrt{\log\log n}/\log\log\log n$ for every $m\ge n-1$, which holds whenever an arborescence exists, and for sparse graphs, with $m=O(n)$, the time falls from $O(n\sqrt{\log\log n})$ expected to $O(n\log\log\log n)$. Together the two theorems give the expected bound $O(\min\{m\log\log\log n,\ m+n\log\log n\})$. Measured by the factor $\sup_m T(n,m)/m$ over linear time, the previous bounds give $\Theta(\sqrt{\log\log n})$ and the new ones give $O(\log\log\log n)$. \tref{Theorems}{thm:arb-det} and~\ref{thm:arb} match, for arborescences with integer costs, the bounds known for shortest paths with integer lengths, Thorup's deterministic bound~\cite[Corollary~2]{Thorup04} and \tref{Theorem}{thm:main}. Whether directed single-source shortest paths with integer lengths and minimum-cost arborescences with integer costs can be computed in linear time remains open.

\subsection{Approach}\label{sec:approach}

Our shortest-path algorithm settles vertices in a recursion over aligned intervals of distance values, in the manner of the bounded multi-source recursion of Duan, Mao, Mao, Shu and Yin~\cite{DuanMMSY25}. A call on an interval may return early with a partial result after settling many vertices, and a rule for setting small groups of vertices aside makes every settled distance exact, independent of the random choices and of how tentative distances are grouped. Tentative distances are grouped into small trees along auxiliary links, in the spirit of the grouping of Duan, Mao, Shu and Yin~\cite{DuanMSY26}; each link certifies a short walk at one scale of lengths, and a queue entry stands for the least tentative distance of a whole tree. The integer queues cost $O(\log\log\log n)$ expected amortized time per entry. The running time is then governed by the number of times the links change, and the main part of the proof shows that a random translation of all distances and a careful set of rules for cycles among the links make this number linear in expectation. Two ideas are new. First, some links become permanent, each with a physical return walk at its own scale, and when a cycle offers no other repair, the algorithm raises a search threshold and charges the raise to the last maximum on the permanent part of the cycle. Second, the trees learned from earlier cycles are kept throughout the recursion; short random names make many comparisons in one word, while exact addresses pass through directories of decreasing index width. \tref{Section}{sec:overview} explains the algorithm and these ideas.

For arborescences, both of our algorithms implement Edmonds' algorithm in rounds in the manner of Bor\r{u}vka~\cite{Boruvka26}. In a round, every tree of chosen arcs that does not contain $r$ contracts a \emph{ball} around its root, found by a shortest-path search over reduced costs that stops at the arc entering the tree that minimizes the distance of its head from the root plus its reduced cost. The number of these trees at least halves in every round, and the balls have total size $O(n)$. The deterministic algorithm runs these searches with Thorup's integer priority queue~\cite{Thorup04} and keeps the arcs entering a supernode in clusters of about $\log n\log\log n$ arcs, each a set of sorted runs, that release up to $\lceil\log\log(n+16)\rceil$ arcs per deletion from the queue, so that the queue costs $O(\log\log n)$ per vertex and $O(1)$ per arc. The randomized algorithm runs the machinery of \tref{Theorem}{thm:main} inside the searches rather than calling it as a black box. The digraph that a search explores is implicit, and its size can be of order $m+n$ while the ball has constant size, so a search must take time proportional to the part it explores, whereas the algorithm of \tref{Theorem}{thm:main} begins with a reduction to bounded degree that processes the whole graph. Moreover, this digraph has bounded out-degree but unbounded in-degree, while parts of the analysis of \tref{Theorem}{thm:main} rely on undirected neighborhoods. We therefore run the recursive search on the implicit digraph inside trials whose quota of settled vertices doubles until the first entering arc is found, and we adapt the analysis to unbounded in-degree. \tref{Section}{sec:arb} describes both algorithms.

\subsection{Related Work}\label{sec:related}

\paragraph{Integer priority queues and Dijkstra's algorithm.}
With Fibonacci heaps, Dijkstra's algorithm runs in $O(m+n\log n)$ time for real lengths~\cite{FredmanT87}. For integer lengths on the word RAM, Fredman and Willard obtained $O(m+n\log n/\log\log n)$~\cite{FredmanW94}. Ahuja, Mehlhorn, Orlin and Tarjan obtained $O(m+n\sqrt{\log C})$ for lengths less than $C$ with radix heaps~\cite{AhujaMOT90}, and Cherkassky, Goldberg and Silverstein improved the dependence on $C$ to $(\log C)^{1/3+\varepsilon}$ per vertex in expectation~\cite{CherkasskyGS99}. Raman gave $O(m+n\sqrt{\log n\log\log n})$ deterministically~\cite{Raman96} and later expected bounds with $(\log n)^{1/3+\varepsilon}$ per vertex~\cite{Raman97}. Thorup's RAM priority queues support find-min in constant time and insertion and deletion of the minimum in $O(\log\log n)$ time, in $O(n2^{\varepsilon w})$ space for any constant $\varepsilon>0$, or in linear space with randomized hashing~\cite{Thorup00}. Hagerup extended Thorup's undirected hierarchy to directed graphs and obtained $O(n+m\log w)$ deterministically in linear space~\cite{Hagerup00}. Thorup's priority queue with constant-time decrease-key gives $O(m+n\log\log n)$ deterministically~\cite[Corollary~2]{Thorup04}. Thorup also showed that priority queues are as fast as sorting: if $n$ keys can be sorted in $S(n)$ time per key, there is a priority queue with insertion and deletion in $O(S(n))$ time and find-min in constant time~\cite{Thorup07}. With the sorting algorithm of Han and Thorup this gives $O(m\sqrt{\log\log n})$ expected time for shortest paths. \tref{Table}{tab:bounds} lists the bounds that matter for comparison with ours.

\begin{table}[ht]
\centering
\begin{tabular}{@{}p{5.2cm}p{5.4cm}p{3.6cm}@{}}
\toprule
Algorithm & Time & Guarantee \\
\midrule
Fredman and Tarjan \cite{FredmanT87}
 & $O(m+n\log n)$ & deterministic \\
Fredman and Willard \cite{FredmanW94}
 & $O(m+n\log n/\log\log n)$ & deterministic \\
Raman \cite{Raman96}
 & $O(m+n\sqrt{\log n\log\log n})$ & deterministic \\
Thorup \cite{Thorup04}
 & $O(m+n\log\log n)$ & deterministic \\
Han and Thorup \cite{HanT02} with Thorup \cite{Thorup07}
 & $O(m\sqrt{\log\log n})$ & expected \\
This paper (\tref{Theorem}{thm:main})
 & $O(m\log\log\log n)$ & expected, Las Vegas \\
\midrule
Duan et al.\ \cite{DuanMMSY25}
 & $O(m\log^{2/3}n)$ & deterministic \\
Duan et al.\ \cite{DuanMSY26}
 & $O(m\sqrt{\log n}+\sqrt{mn\log n\log\log n})$ & deterministic \\
Grishin and Zabokritskiy \cite{GrishinZ26a}, $m=O(n)$
 & $O(n\sqrt{\log n}(\log\log n)^{1/4})$ & deterministic \\
\bottomrule
\end{tabular}
\caption{Selected bounds for single-source shortest paths in directed graphs with nonnegative integer lengths on a word RAM. The rows above the line hold for all word widths. The rows below the line are comparison--addition algorithms for real lengths, which apply to integer lengths as well; their bounds count the reachable part of the graph.}
\label{tab:bounds}
\end{table}

\paragraph{Integer sorting.}
Fredman and Willard sorted $n$ word integers in $O(n\log n/\log\log n)$ time deterministically with fusion trees~\cite{FredmanW93}. Andersson, Hagerup, Nilsson and Raman sorted in $O(n\log\log n)$ expected time~\cite{AnderssonHNR98}, Han made this deterministic~\cite{Han04}, and Han and Thorup sorted in $O(n\sqrt{\log\log n})$ expected time and linear space~\cite{HanT02}. Van Emde Boas' data structure~\cite{vEB75,vEBKZ77} supports updates in $O(\log\log U)$ time on a universe of size $U$. At the heart of the algorithm of Han and Thorup is a deterministic splitting of $n$ word integers, in linear time and space, into ordered sets in which every set with two distinct values has at most $\sqrt n$ elements~\cite[Definition~6 and Theorem~7]{HanT02}. Our integer queues use this splitting to route records among $O(\sqrt q)$ sorted boundaries in $O(q)$ time, and they use van Emde Boas recursion on digits of $(\log\log n)^{O(1)}$ bits.

\paragraph{Undirected graphs.}
For undirected graphs with positive integer lengths, Thorup gave a deterministic linear-time algorithm~\cite{Thorup99}. It visits a hierarchy of components in buckets whose widths are powers of two and does not settle vertices in distance order. The cells of our recursion play a similar role. In a directed graph, however, a vertex can reach a neighborhood by short arcs without being reachable from it, so groups of vertices that are close at a given scale cannot be read off from components, and much of our machinery serves to find and maintain such groups.

\paragraph{Comparison--addition algorithms for directed graphs.}
For real lengths in the comparison--addition model, Duan, Mao, Mao, Shu and Yin gave the first algorithm for directed graphs that beats the $O(m+n\log n)$ bound of Dijkstra's algorithm on sparse graphs, with running time $O(m\log^{2/3}n)$~\cite{DuanMMSY25}. Duan, Mao, Shu and Yin improved this to $O(m\sqrt{\log n}+\sqrt{mn\log n\log\log n})$~\cite{DuanMSY26}, and Grishin and Zabokritskiy reported $O(n\sqrt{\log n}(\log\log n)^{1/4})$ when $m=O(n)$~\cite{GrishinZ26a}, as well as faster bounds on restricted families of inputs~\cite{GrishinZ26b}. Hu and Song independently obtained the same bound for $m=O(n)$~\cite{HuS26}. These algorithms are deterministic. Our recursion adapts the bounded multi-source recursion of~\cite{DuanMMSY25}, with a selected prefix of tentative distances processed per call and partial returns with a quota guarantee, and the grouping of tentative distances under a minimum representative of~\cite{DuanMSY26}. Our handling of residual work at partial returns draws on~\cite{GrishinZ26a}, and the separation of a preparation step from the recursive search, together with the retention of information about short cycles, draws on~\cite{GrishinZ26b}. We use no result of these papers as a premise and give complete proofs of the adapted arguments.

\paragraph{Negative lengths.}
When lengths may be negative, let $W\ge2$ bound the magnitude of the most negative integer length. Goldberg's scaling algorithm runs in $O(\sqrt n\,m\log W)$ time~\cite{Goldberg95}. The minimum-cost flow algorithm of Chen, Kyng, Liu, Peng, Probst Gutenberg and Sachdeva solves the problem in $m^{1+o(1)}$ time when the lengths are polynomially bounded~\cite{ChenKLPGS22}, and van den Brand et al.\ gave a deterministic algorithm with the same bound~\cite{BrandCKLPGSS23}. Bernstein, Nanongkai and Wulff-Nilsen gave a randomized algorithm running in $O(m\log^8 n\log W)$ time~\cite{BernsteinNW22}. Bringmann, Cassis and Fischer improved this to $O(m\log^2 n\log(nW)\log\log n)$~\cite{BringmannCF23}, and Li, Mowry and Rao to $O((m+n\log\log n)\log(nW)\log n\log\log n)$~\cite{LiMR26}. Li gave the first deterministic algorithm with near-linear running time~\cite{Li26}. For real lengths, Fineman gave the first improvement over the classical $O(mn)$ bound, a randomized algorithm running in $\tilde O(mn^{8/9})$ time~\cite{Fineman24}. Huang, Jin and Quanrud improved this to $\tilde O(mn^{4/5})$~\cite{HuangJQ25} and then to $\tilde O(mn^{3/4}+m^{4/5}n)$~\cite{HuangJQ26}. Further improvements are due to Quanrud and Tajkhorshid~\cite{QuanrudT26} and, for dense graphs, to Li, Li, Rao and Zhang, who obtained $\tilde O(n^{2.5})$~\cite{LiLRZ26}.

\paragraph{Random lengths.}
For random lengths, linear average-case time is possible: Meyer gave label-setting and label-correcting algorithms running in $O(n+m)$ average time on arbitrary directed graphs with independent lengths uniform in $[0,1]$~\cite{Meyer03}, and Goldberg gave a multilevel bucket algorithm with linear average time for a natural class of length distributions~\cite{Goldberg08}.

\paragraph{Minimum-cost arborescences.}
The algorithm of Chu and Liu~\cite{ChuL65}, Edmonds~\cite{Edmonds67} and Bock~\cite{Bock71} runs in $O(mn)$ time when implemented directly. Tarjan gave implementations with $O(m\log n)$ time and, for dense graphs, $O(n^2)$ time~\cite{Tarjan77}; Camerini, Fratta and Maffioli corrected two inaccuracies in this implementation without changing its bounds~\cite{CameriniFM79}. Gabow, Galil, Spencer and Tarjan obtained $O(m+n\log n)$ by growing a single path of contracted vertices and using Fibonacci heaps with an additional move operation~\cite{GabowGST86}. On the word RAM, Mendelson, Tarjan, Thorup and Zwick obtained $O(m\log\log n)$ deterministically and $O(m\sqrt{\log\log n})$ in expectation with meldable priority queues~\cite{MendelsonTTZ06}, built from Thorup's reduction of priority queues to sorting~\cite{Thorup07} and the sorting algorithms of Han~\cite{Han04} and of Han and Thorup~\cite{HanT02}. \tref{Table}{tab:arb} lists these bounds. For comparison, minimum spanning trees of undirected graphs with integer weights can be found in linear time on the word RAM~\cite{FredmanW94}, and Chechik, Kaplan, Thorup, Zamir and Zwick computed bottleneck arborescences, which minimize the largest cost instead of the sum, in deterministic linear time on the word RAM~\cite{ChechikKTZZ16}. B\"other, Ki\ss ig and Weyand compared implementations of the classical algorithms experimentally~\cite{BotherKW23}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}p{5.2cm}p{5.4cm}p{3.6cm}@{}}
\toprule
Algorithm & Time & Guarantee \\
\midrule
Tarjan \cite{Tarjan77,CameriniFM79}
 & $O(m\log n)$, $O(n^2)$ & deterministic \\
Gabow et al.\ \cite{GabowGST86}
 & $O(m+n\log n)$ & deterministic \\
Mendelson et al.\ \cite{MendelsonTTZ06} with Han \cite{Han04}
 & $O(m\log\log n)$ & deterministic \\
Mendelson et al.\ \cite{MendelsonTTZ06} with Han and Thorup \cite{HanT02}
 & $O(m\sqrt{\log\log n})$ & expected \\
This paper (\tref{Theorem}{thm:arb-det})
 & $O(m+n\log\log n)$ & deterministic \\
This paper (\tref{Theorem}{thm:arb})
 & $O(m\log\log\log n)$ & expected, Las Vegas \\
\bottomrule
\end{tabular}
\caption{Bounds for minimum-cost spanning arborescences. The first two rows hold for real costs in the comparison--addition model, the others for integer costs on a word RAM.}
\label{tab:arb}
\end{table}

\paragraph{Data structures used.}
Besides the splitting of Han and Thorup and van Emde Boas recursion, the algorithm uses the dynamic integer sets of P\v{a}tra\c{s}cu and Thorup~\cite{PatrascuT14}, which support insertion, deletion, predecessor and rank in $O(1+\log q/\log w)$ time on sets of size $q$ and hence in constant time on sets of size $w^{O(1)}$. It uses top trees~\cite{AlstrupHLT05} on trees of size polynomial in $\log\log n$; we need the bound for a tree of size $s$, in which an update makes $O(\log s)$ changes to a top tree of height $O(\log s)$~\cite[Theorem~5.1]{AlstrupHLT05}. Its sequences of grouped nodes are stored in search trees with a randomized variant of splaying, whose analysis adapts the weighted potential of Sleator and Tarjan's self-adjusting search trees~\cite{SleatorT85} and the path decomposition of their dynamic trees~\cite{SleatorT83}. We prove the inequalities we need for these search trees and use none of their time bounds as a premise.

\section{Overview of the Shortest-Path Algorithm}\label{sec:overview}

This section describes the algorithm of \tref{Theorem}{thm:main} and the main ideas of its analysis. We first fix the reductions and the length scales (\tref{Section}{sec:ov-scales}), then describe the recursive search and its exactness argument (\tref{Section}{sec:ov-search}) and the integer queues (\tref{Section}{sec:ov-queues}). The remaining subsections concern the auxiliary links that group tentative distances: how they are used (\tref{Section}{sec:ov-links}), how they are found (\tref{Section}{sec:ov-roots}), how cycles among them are resolved and why they change only a linear expected number of times (\tref{Sections}{sec:ov-cycles} and~\ref{sec:ov-hidden}), how learned information is stored (\tref{Section}{sec:ov-cache}), and how the traversals are implemented (\tref{Section}{sec:ov-impl}). \tref{Section}{sec:ov-z} summarizes where the factor $z$ arises.

Throughout the overview we write
\[
 J=\lceil\log\log(n+16)\rceil\qquad\text{and}\qquad z=\lceil\log J\rceil ,
\]
so that $J=\Theta(\log\log n)$ and $z=\Theta(\log\log\log n)$ with the convention of \tref{Section}{sec:intro}; the shift by $16$ only ensures $J\ge3$ and $z\ge2$ for small $n$. In these terms the algorithm takes $O((m+n)z)$ expected time on every input. It is applied to the part of the graph reachable from $s$, which has at most $m+1$ vertices, and this gives the bound $O(mz)$ of \tref{Theorem}{thm:main} (\tref{Section}{sec:sp-total-proof}). The other parameters of the algorithm are fixed polynomials in $J$ or exponentials of such polynomials, and we describe them by their orders of growth rather than by exact values.

\subsection{Reductions and Length Scales}\label{sec:ov-scales}

\paragraph{Bounded degree.}
For every vertex the algorithm keeps a lightest arc to each head, ignoring loops, by a scan of the adjacency lists with touched arrays. It then replaces every vertex with at least two remaining incident arcs by a directed cycle of arcs of length zero with one \emph{port} for each of them, and keeps every other vertex as a single physical vertex. The result is a simple graph on $N=O(m+n)$ \emph{physical} vertices, with $N=O(n^2)$, in which every vertex has at most two incoming and two outgoing arcs, and the distances between ports of different input vertices are those of the input. At the end the algorithm projects the distances back.

\paragraph{Ranks.}
Number the physical vertices $0,\dots,N-1$ and replace the length $\ell$ of an arc $uv$ by
\[
 c(uv)=N\bigl((N+1)\ell+1\bigr)+v-u\ \ge1 .
\]
The source starts at its own number plus a random \emph{shift} $Z$. A walk of $p$ arcs to $v$ then has key $Z+v+Np+N(N+1)\sum\ell$, so the least key at $v$, its \emph{rank} $\delta(v)$, is attained by a simple path, minimizes the input length first and the number of arcs second, and decodes to the input distance by an integer division. Keys at different vertices differ modulo $N$, so tentative distances at different vertices never tie. An \emph{offer} is the initial key of the source or a finite rank plus the length $c$ of one outgoing arc.

\paragraph{Cells.}
Fix a base $F$, a power of two whose logarithm is a fixed polynomial in $J$, and a power $U$ of $F$ that exceeds all finite ranks and offers by a wide margin, and draw $Z$ uniformly from the integers in $[0,U/2)$. All finite ranks and offers lie in $[0,U)$. A \emph{cell} is an interval $[L,B)\subseteq[0,U)$ of width $W=B-L=F^j$ with $L$ a multiple of $W$. Its \emph{cap} is $T=W/F$, and a physical arc is \emph{light} at the cell if $c\le T$. The search will process cells recursively, and all its local work at a cell concerns walks of at most $J^{O(1)}$ light arcs, whose total length is a tiny fraction of $W$. The shift makes it unlikely that such a walk crosses a cell boundary: for a fixed key and a fixed arc of length $c$, the probability that the key lies within $J^{O(1)}c$ below a boundary of some width $W$ with $Fc\le W<U$ is $O(J^{O(1)}/F)$, by uniformity of $Z$ modulo each such width and a geometric sum over the widths; the ceiling $U$ of the root cell lies far above all finite ranks. The analysis marks all such keys before the algorithm runs, together with their neighborhoods of polynomial radius in $J$, and treats the work near them as \emph{exceptional}; the expected number of marked vertices is smaller than $N$ by a factor exponential in a fixed polynomial in $J$. Away from the marks, short light walks stay inside cells, and this is what makes the local work of the algorithm predictable. The shift affects only the running time.

\subsection{Recursive Search with Reservations}\label{sec:ov-search}

\paragraph{Calls and cuts.}
A vertex is \emph{settled}, \emph{live}, or \emph{reserved} by an open call. Every unsettled vertex keeps its least current offer, and a settlement scans the outgoing arcs once. The levels have settlement quotas $H_0<H_1<\dots<H_h$. The logarithm of $H_0$ is a fixed polynomial in $J$, larger than $\log F$, each further quota is a power of the previous one with an exponent that is a fixed polynomial in $J$, except that the last quota is capped at $H_h=4N$. Because of this doubly exponential growth of the quotas, the levels are $0,\dots,h$ with $h=O(J/z)$. The seed bound $A_i$ of level $i$ is smaller than $H_i$ by a factor exponential in a fixed polynomial in $J$. A call at level $i$ handles a cell $[L,B)$ in which at most $A_i$ live offers below $B$ are finite, its \emph{seeds}; all live ranks are at least $L$. It returns a \emph{cut} $\theta\in[L,B]$: no live rank is below $\theta$ afterwards, only ranks below $\theta$ have been settled, and the call has released its reservations. A \emph{partial} return, with $\theta<B$, settles at least $H_i$ vertices. The root call handles $[0,U)$ at level $h$. At level zero a call runs Dijkstra's algorithm on its live offers and stops after $H_0$ settlements or when no live offer below its ceiling remains. A call at a positive level first performs one \emph{preparation}, described in \tref{Section}{sec:ov-links}, and then repeatedly visits a proper subcell that contains the least live offer and has at most $A_{i-1}$ seeds, calling level $i-1$ on it and advancing to the returned cut, or settling its single vertex directly if the subcell has width one, until it has made $H_i$ settlements or no live offer below $B$ remains. This bounded recursion with partial returns follows the framework of Duan, Mao, Mao, Shu and Yin~\cite{DuanMMSY25}; here the subdivision is given by the radix structure of the cells and the recursion is on integer keys. Since settlement sets at one level are disjoint and a partial call settles at least $H_i$ vertices, the seeds of all partial calls at all levels number at most $N/2^{J^{\Omega(1)}}$.

\paragraph{Reservations and exactness.}
At its preparation a positive call may set aside, in order, disjoint sets of $J^{O(1)}$ live vertices each, provided that every arc from a set to a live vertex outside it has length at least the width $W$ of the cell. The reserved vertices still receive offers but take no part in the queues. This is the only permission that the grouping machinery needs from the search. It preserves the following invariant: while a cell is processed, no shortest path to a live vertex of rank below its ceiling consists of an unsettled reserved vertex followed by a live suffix, because the last reserved vertex has rank at least the floor of its reserving call and its next arc leaves the reservation with length at least the width of that call. Consequently the least live offer is a lower bound on every live rank below the ceiling, which justifies both the Dijkstra steps at level zero and the skipping of empty subcells. When a call has fixed its cut, it resolves its reserved sets in reverse order of reservation by Dijkstra's algorithm within each set, settling only ranks below the cut, and releases the remaining members. Every settled value is therefore the exact rank, for every shift and every outcome of the other random choices. The reservation test itself compares the least length of an arc leaving a set with $W$ on the actual graph, so a poor grouping can waste time but cannot cause a wrong distance.

\subsection{Integer Queues}\label{sec:ov-queues}

The queue of a call at a positive level does not hold individual offers. The live offers are leaves of a forest of auxiliary trees with $J^{O(1)}$ nodes each, and a queue \emph{record} is the least offer of one tree. When the offer set of a tree changes, its record is canceled and a new one is issued. On descent to a subcell the records inside it are transferred to the child; a call at level zero suspends these records and uses the individual offers of its seeds.

A call at a positive level $i$ pulls records in batches of size $M_i$, smaller than the seed bound $A_{i-1}$ of its children by a factor polynomial in $J$. Its ordinary records are held in a pool of $O(1+\log(\log H_i/\log M_i))=O(z)$ levels with capacities $c_{j+1}\approx c_j^{3/2}$. A level of capacity $c_{j+1}$ keeps an unsorted buffer and ordered buckets of size about $c_j$, and a full buffer is routed among the $O(\sqrt{c_j})$ bucket maxima in linear time. The routing uses the deterministic splitting of Han and Thorup~\cite[Theorem~7]{HanT02}: split the union of the records and the boundaries into ordered parts in which every part with two distinct values has at most $\sqrt q$ elements, resolve parts with $w^{O(1)}$ boundaries by the small integer sets of P\v{a}tra\c{s}cu and Thorup~\cite{PatrascuT14}, and sort the few remaining parts by comparisons. A potential argument bounds the volume moved between levels by $O(z)$ per insertion. At a partial return the remaining ordinary and buffered records of the child are split once into ordered blocks and handed to the parent as a new sequence of the child's level, the sequences that the child inherited are passed on unchanged, and the parent keeps one sequence per level of origin, which it splices without touching individual records; the idea of keeping residual work below the input ceiling and of avoiding work per record at every return draws on Grishin and Zabokritskiy~\cite{GrishinZ26a}. A pulled batch is divided by a partition of the interval between two keys into proper aligned cells of the radix structure, whose digits have $\log F$ bits; the occupied digits are kept in a van Emde Boas structure~\cite{vEB75} of height $O(\log J)$ with hashed bucket pointers. Altogether every issue, transfer or reinsertion of a record costs $O(z)$ expected amortized time, and the hashing randomness never influences a decision of the algorithm. It remains to bound the number of records, and this is the purpose of the grouping.

\subsection{Grouping Offers along Links}\label{sec:ov-links}

\paragraph{The successor system.}
Every ordinary live vertex $x$ has at most one outgoing \emph{link} $x\to b$ to another live vertex. A link carries a \emph{test} $t$, a power of $F$, and in regular operation it is justified by a physical walk from $x$ to $b$ of at most $k$ arcs, each of length at most $t$ after rounding up to a power of $F$; here $k$ is a fixed polynomial in $J$ that grows faster than $Jz$. The link \emph{passes} at a cell if $t\le T$. Links never transmit offers; they only decide which offers are grouped together. Links, offer leaves and binary junctions that combine the inputs of a vertex form a system of auxiliary nodes with fan-in at most two, in which every node has at most one successor. The edge from a node to its successor is an \emph{arrow}; it \emph{passes} at a cell if its requirement, such as the test of a link, is at most the cap, and the arrows of the fixed wiring always pass.

\paragraph{Preparations.}
A preparation freezes the system. From the trees that contain seeds it activates the paths toward their roots along passing arrows, and it extends each resulting \emph{trace} along passing arrows until it reaches an active node (a \emph{join}), stops at a node without a passing successor, or has gathered at least $k$ nodes at the end of a stored piece, so that it activates fewer than $3k$ new nodes. A \emph{stop} of the second kind requests an action: a search for a new link, described in \tref{Section}{sec:ov-roots}, or a final assignment. If joins close a cycle among the traces, one join of the cycle is omitted; if the component containing the cycle has fewer than $k$ nodes, the cycle is reported for the cycle rules of \tref{Section}{sec:ov-cycles}, and otherwise the omission is charged to the volume. The active forest is then cut into trees of size $\Theta(k)$ and small remainders, and one record is issued for every tree with offers. After all actions of the batch are executed against the frozen state, the call proceeds to its subcells.

\paragraph{Why grouping helps.}
A trace starting at a seed reaches its nodes by $O(k)$ passing links, each justified by a light walk of at most $k$ arcs. Away from the marks of the shift, the ranks of the vertices it reaches therefore lie in the cell of the call, and all of them are settled by the time the call returns in full. Hence, apart from exceptional occurrences and partial calls, a node activated in a call is removed by the time the call returns, and any later activation of the node happens in a strict descendant of that call. The successive nonexceptional activations of a node therefore occur at strictly increasing depths along one chain of nested calls. The traversals store the arrows used at the last activation of their heads. A tree that is activated again at the next depth along the same stored arrows costs nothing beyond its record, and the work of a traversal is charged to changes: births of nodes, edits of arrows, stops, exceptional occurrences and the activated volume divided by $k$. Writing $R$ for the total of these counts and $\mathcal A$ for the activated volume, the traversals cost $O(Rz+(\mathcal A/k)z^3)$ expected time, where the second term pays for packing, and cause $O(R)$ record issues and transfers (\tref{Section}{sec:ov-impl}). The theorem follows once the expected value of $R$ is shown to be $O(N)$. Since there are $O(N)$ offers in total, the crucial quantity is the number of link changes.

\subsection{Searching for Links and Final Regions}\label{sec:ov-roots}

\paragraph{Root searches.}
Each vertex $x$ keeps a \emph{running test} $Q_x$, initially zero, which is the largest test ever installed at $x$ or explicitly raised by the cycle rules; it never decreases, even when the link is removed. A \emph{vacant root} is an ordinary live vertex without a link that a trace reaches. At a vacant root $x$ with $Q_x>T$, or one that is a promoted tail (\tref{Section}{sec:ov-cycles}), the algorithm requests a final assignment directly. At every other vacant root $x$ it consults a cache of \emph{flagged} links, which form a forest of trees learned from earlier cycles. For every grid test $t$ with $\max(1,Q_x)\le t\le T$ let $S(t)$ consist of $x$ and the vertices that lead to $x$ by flagged links with tests at most $t$. The search explores $S(t)$ from $x$ along physical ports of rounded length at most $t$. An \emph{event} at $t$ is either reaching $k$ vertices within $k$ hops (\emph{volume}) or finding, within fewer than $k$ hops, an arc to a vertex outside $S(t)$ (an \emph{exit}). The algorithm takes the least test with an event, preferring volume at equality. On an exit through the physical port $(y,b)$, its \emph{ticket}, it first checks the actual port: if $b$ is dead, that is, no longer live, the port is disabled, and if the port carries a mark (\tref{Section}{sec:ov-cycles}) above $t$, the cache learns the raised length; either correction ends the action. Otherwise it installs the link $x\to b$ with test $t$. Since $b\notin S(t)$, the new link does not close a cycle that is already known in the cache at test $t$. On a volume event it stops without change; such a stop is paid by the $k$ vertices seen, which in a regular full call are settled by its return. If no test has an event, the vertex requests a final assignment. All tests are carried out for all thresholds at once by word operations on a packed representation of the learned tree, in $O(z)$ time (\tref{Section}{sec:ov-cache}).

\paragraph{Final regions.}
A final assignment grows the forward closure of its start along light arcs among the ordinary live vertices, abandoning it if a vertex at minimum hop distance $K$ from the start is discovered or if a strongly connected component has more than $k$ members; the hop limit $K$ is a fixed polynomial in $J$ much larger than $hk$. Otherwise the closure becomes a \emph{final region}, and its vertices leave ordinary service permanently; all retained arcs between regions point backward in the order of creation, so regions never lie on cycles. Within a region the algorithm precomputes, in $O(sz)$ time for $s$ vertices, the hierarchy of strongly connected components obtained by deleting the retained arcs in decreasing order of length, and routes the offers of a component through this hierarchy. When a trace reaches a sink component, one without a retained exit, and the light internal arcs of the component connect it strongly, the component is reserved if all its physical arcs to other live vertices have length at least $W$. The size checks of a final assignment must succeed in all regular situations; \tref{Section}{sec:ov-hidden} explains why this is not obvious once tests have been raised.

\subsection{Cycles, Permanent Links and a Linear Count}\label{sec:ov-cycles}

Since every vertex has at most one link, the links form a functional graph, and an installation can close a cycle. A small reported cycle has been unchanged since its newest link $x\to b$ was installed, with test $t$; let $q$ be the largest test on the rest of the cycle, the path from $b$ back to $x$. Every link starts \emph{flexible}. A cycle rule may \emph{promote} a link to \emph{permanent} without changing its test; a promoted tail never installs a link again. Every permanent link of test $p$ has, in regular operation, a short physical walk back from its head to its tail with every arc of length at most $p$. In addition, every physical port $(y,b)$ can be \emph{marked} once with a test $p$, certifying a short physical walk from $b$ back to $y$ at $p$; the mark raises the rounded length of the port to at least $p$ for root searches only, and has no effect on relaxation, on final regions or on links already installed. A link is \emph{certified} if its ticket was already marked when it was installed; it then has a physical return at its own test, by the mark followed by the flagged path from $y$ to $x$. The cycle rules are the following.
\begin{enumerate}
\item If $q\le t$, \emph{cancel} the newest link and admit a flag on an older link of the cycle, as described below.
\item If $q>t$ and some flexible link attains $q$, promote the last such link in the order from $b$ to $x$, and cut the preceding flexible link in cyclic order. The rest of the cycle is a return for the promoted link at $q$.
\item Otherwise all maxima are permanent. Take the last maximum in the same order, and let $v\to b'$ be the flexible link preceding it, so that the run from $b'$ through the maximum consists of permanent links.
\begin{itemize}
\item If $v\to b'$ is uncertified, cut it and mark its ticket at $q$ if the ticket is unmarked. The rest of the cycle from $b'$ to $v$, followed by the walk of the original proposal from $v$ to $y$, the tail of the ticket, certifies the mark.
\item If $v\to b'$ is certified and the cycle has another flexible link, promote $v\to b'$ and cut the preceding flexible link.
\item If $v\to b'$ is certified and is the only flexible link, then $v=x$; cut it and raise $Q_x$ to $q$. We call this a \emph{transfer}.
\end{itemize}
\end{enumerate}

\paragraph{Cancellations teach the cache.}
When the newest link is canceled, the root search at $x$ had found $b$ outside $S(t)$, yet the cycle returns from $b$ to $x$ with all tests at most $t$. Some step $u\to v$ of the return was therefore not flagged at the time of the search, and the algorithm flags the first such step on the way from $b$. Flags form a forest, and a flag persists until its link is removed or one of its endpoints leaves ordinary service. A flagged occurrence cannot itself be canceled later, since any later cycle through it would need a new link in place of the one just removed. Hence the number of cancellations is at most the number of installations that are not canceled.

\paragraph{Promotions and marks.}
Every promotion pays for the cut that accompanies it, and there are at most $N$ promotions, since a promoted tail never installs again. A port is marked at most once, and after an uncertified cut all later installations through the same ticket are certified, because the actual mark is checked even when the cached length has not yet been raised. Removals of links by the death of their heads or by uncertified cuts, other than the last installation at each tail, are charged to tickets through a protection argument. In regular operation, while such an installation $v\to b$ survives, the flagged path from its ticket back to $v$ stays intact: its vertices stay live and ordinary, and no cycle rule can cut it. A second use of the same ticket during this lifetime, at a test $t'$, would therefore find a flagged route from the ticket tail through $v$ and $b$ to its own vacant root, so that $b\in S(t')$, which the exit rule excludes. This gives a constant number of such removals per physical port.

\paragraph{Transfers and the last maximum.}
The difficult case is a cycle whose only flexible link is certified, with a permanent maximum above its test. Here neither a promotion nor a mark is available, and the algorithm raises the running test of the flexible tail instead. A transfer is charged to the \emph{last} maximum permanent link on the return to $x$, and the point of the choice is that no link occurrence is charged twice. Consider, for example, a return from $b$ to $x$ whose permanent links have tests
\[
 F^3,\quad F^6,\quad F^2,\quad F^6,\quad F^4
\]
in this order, and a flexible link $x\to b$ of test $F^5$. The transfer raises $Q_x$ to $F^6$ and is charged to the fourth link. After the charge, the suffix from the head of that link to $x$ consists of permanent links with tests below $F^6$. Any later cycle through the charged link still contains this suffix and follows it to $x$, since the vertices of a cycle are live and ordinary, a permanent link disappears only with its head or its tail, and a promoted tail never installs again. If $x$ is again the only flexible tail, its new test is at least $F^6$, so the charged test $F^6$ does not strictly exceed it and no transfer is charged to this link. If instead the link at $x$ has become permanent, its test is at least $F^6$ and it lies later on the return, so the charged link is no longer the last maximum. Charging the first maximum would lose this second inference. The argument uses only the order of the links along the successor system, not the order of the distances. Every charged link is permanent, and there are at most $N$ promotions, so there are at most $N$ transfers.

\paragraph{The count.}
Promotions, transfers and the ticket bound together pay for all link removals other than cancellations, and links that are still present at the end or retired with their tails cost one last occurrence per tail. Cancellations are bounded by the other installations. The local arguments above hold outside the exceptional neighborhoods of the shift and of name collisions (\tref{Section}{sec:ov-cache}), whose contributions are negligible in expectation. Hence the expected numbers of link births, promotions, cuts and flag edits are $O(N)$.

\subsection{Hidden Exits and the Size of Final Regions}\label{sec:ov-hidden}

\paragraph{The obstruction.}
Raising a running test and marking a port both hide light arcs from root searches. A vertex may therefore request a final assignment although a light arc that its search did not see leads out of the small closure it explored, and the final assignment, which uses all light arcs, might then fail its size checks. The proof shows that the size checks of final assignments nevertheless succeed in regular situations, by tracing every obstruction to a strictly earlier search. Consider a request at cap $T$. A search with no event at $T$ shows that the light closure of the root, excluding ports raised above $T$, has fewer than $k$ vertices.

\paragraph{Tracing to an earlier search.}
Suppose that a desired continuation uses a light port into $b'$ that was raised above $T$ by a mark of test $q$. At the time of the mark there was a permanent run from $b'$ through a link of test $q$; stop at the tail $u$ of its first link of test greater than $T$. The prefix consists of permanent links of tests at most $T$, so $b'$ and $u$ are joined by short light walks in both directions, and the running test at $u$ exceeded $T$ already when the high link was installed, strictly before the mark. If instead the obstruction is a transfer at $x$ that raised $Q_x$ above $T$, the certified flexible link had test at most $T$, so $x$ and its head are joined by light walks in both directions, and following the permanent run leads again to an earlier vertex $u$ with the same properties. In either case the argument restarts at the first event that raised the running test of $u$ above $T$, prepending the light return from $u$. That event is either an installation, whose search had no event at $T$ because it chose a larger test although its running test admitted $T$, or a transfer, which leads in the same way to a still earlier vertex.

\paragraph{Why it terminates.}
All these events witness their vertices in calls on one chain of nested calls, and each restart goes to a strictly smaller depth, so at most $h+O(1)$ restarts occur. Each small closure consumes at most $k$ vertices of a simple path, and $(h+O(1))(k+1)<K$, so no simple light path reaches the hop limit; the same procedure, applied to the task of covering a strongly connected component, shows that the components have fewer than $k$ vertices. The argument thus bounds both the depth of a final exploration and the sizes of the strongly connected components it meets. It also uses that the vertices on these walks are still live and ordinary, which follows from the floors of the calls and from the closure of final regions.

\subsection{Learned Trees across All Depths}\label{sec:ov-cache}

\paragraph{Packed views.}
The count of cancellations relies on flags persisting until their links are removed, so learned information must survive through the entire recursion. At each vertex $a$ the algorithm stores a \emph{view} of the flagged tree into $a$: local indices of its vertices, their physical ports with head indices and rounded lengths, the tests of the flagged links and the ancestor relation. A view is packed into a constant number of words, and it is read only at a witnessed vertex and filtered to the paths whose tests pass at the current cap. With fields in a $P\times\dots\times P$ array of a constant number of axes, word operations compute in parallel, for all thresholds at once, the sets $S(t)$, the physical adjacency by equality of head indices, and reachability within $k$ hops by Boolean matrix powering in $O(\log k)=O(z)$ products. A cancellation that flags $u\to v$ combines the view at $u$ with the view at the root $a$ of the flagged path from $v$, and assigns the result to the path from $v$ to $a$, which consists exactly of the vertices that gain descendants; an \emph{exchange cut}, that is, a cut by any other cycle rule, or a port found dead or with a raised mark assigns a corrected view along a flagged path. These assignments are lazy tags on the same kind of search trees that implement the traversals. A view written after $j$ preparations along one chain of calls has at most $2^j$ vertices, so arrays of capacity $P=2^{h+O(1)}$ suffice; size and height bounds are checked explicitly.

\paragraph{Short random names.}
The parallel comparisons need small fields: a fixed power of $P$ fields must fit in a constant number of words. Since $h=O(J/z)$, this leaves room for fields of $O(\beta+\log w+J+P)$ bits, of which $P^{16}$ fit in a constant number of words, where $\beta=2^{\lfloor J/8\rfloor}$ is far smaller than the $\log N$ bits of a vertex number. Each physical vertex therefore receives an independent random \emph{name} of $\beta$ bits, and names replace vertex numbers in all equality tests. Separately, each packed record holds an exact reference from which the actual vertex and its ports are recovered once the search has selected an exit.

\paragraph{Directories of decreasing index width.}
The exact references use the same positions as the packed names but a different field width. Group the depths into bands $\{0\},\{1\},[2,4),[4,8),\dots$. A call at the first depth of a band creates a \emph{directory}, used throughout its subtree at depths in the band. Written views are immutable, directories only grow by appending, and all of them are kept until the end. A directory at depth $d$ needs only $H_{h-d}J^{O(1)}$ slots. By the doubly exponential growth of the quotas, its slot numbers have $O(z)$ bits plus a share of the $\log n$ bits of a vertex number that shrinks by a factor polynomial in $J$ with every further depth after the first; the deeper the band, the shorter the references, and $P_d=2^{O(d)}$ references per axis fit in a constant number of words at depth $d$. When a view from an earlier band is imported, the algorithm allocates a single slot pointing to the old view, and every entry refers to that slot together with its original position. Every indirection goes back at least one band, so recovering the address of an exit costs $O(\log h)=O(z)$, and no step ever iterates over the entries of a view. In this way the learned trees are kept across all depths and never need to be rebuilt at regular intervals.

\paragraph{Collisions.}
Two vertices may receive equal names. The proof first bounds the reach of even an incorrect match and only then uses probability. Every record of a view written at depth $j$ lies within undirected distance $J^{O(j+1)}$ of the vertex holding the view, and every link installed at that depth lies within this distance of its tail; this holds deterministically, because a view is formed only by copying records, joining at an actual link, or restricting, and every walk that supports a change is checked against the actual flagged structure. Since $j\le h=O(J/z)$, all these locality bounds are at most $D'=2^{\lfloor J/32\rfloor}$. The expected number of vertices that have two distinct vertices of equal name within distance $O(D')$ is $N2^{O(D')-\beta}$, a negligible fraction of $N$, so all work affected by collisions can be charged directly. Collisions never affect correctness: settlements use actual offers, reservations are tested on the actual graph, and every exit is recovered through its exact reference, so a collision can waste time but cannot authorize a wrong distance.

\subsection{Implementing the Traversals}\label{sec:ov-impl}

Between preparations the nodes form \emph{skeleton} trees, whose leaves are offers and which are represented in the queues by their minima, and \emph{dormant} paths without offers. Chains of unary nodes are kept as sequences in search trees with associative summaries, and the compressed skeleton trees, of size polynomial in $J$, are kept in top trees of logarithmic height~\cite[Theorem~5.1]{AlstrupHLT05}, so that every path query, link and cut costs $O(z)$ expected amortized time. A preparation activates whole stored pieces at once and splits off only the parts it actually uses. To bound the number of splits, every node keeps the depth of its last activation, and the depths at which the inputs of a binary junction are used are compared through the potential $\Phi=\sum_j\log(d_{j+1}-d_j)$ of their sorted lists of depths. In a union of two lists, the number of times an input returns after missing a position is at most $O(\log(2+h))$ plus twice the decrease of $\Phi$. Since the successive nonexceptional activations of a node occur at increasing depths between $0$ and $h$, the potential telescopes, and the number of changes of used inputs is $O(z)$ per birth, edit, stop or exceptional occurrence. The search trees use a randomized variant of splaying in which, during a series of splits on shrinking prefixes, in each group of a constant number of consecutive ancestors, one of several disjoint pairs is rotated using fresh random bits; its analysis adapts the weighted potential of Sleator and Tarjan~\cite{SleatorT85} and their path decomposition for dynamic trees~\cite{SleatorT83}, with analysis weights that measure the time until a displaced input returns. All decisions of the algorithm are independent of these rotation bits, so the bounds hold in expectation over them for every fixed logical execution. The second system, the flagged paths of the cache, is implemented by a second instance of the same paths, at $O(z)$ expected amortized cost per walk, edit, birth, exceptional occurrence or independent point read of a view.

\subsection{The Factor \texorpdfstring{$z$}{z}}\label{sec:ov-z}

Combining the counts, the expected number $R$ of births, edits, stops and exceptional occurrences is $O(N)$, and the activated volume $\mathcal A$ is $O(NJ/z)$ in expectation, so that its contribution to $R$, the volume divided by $k$, is $o(N)$ because $k=J^3$ grows faster than $J$. Each counted event costs $O(z)$ expected amortized time, and the packing term $(\mathcal A/k)z^3$ of \tref{Section}{sec:ov-links} is $o(N)$ in expectation. This factor arises at several places: in the $O(z)$ levels of the integer pools and the van Emde Boas recursion on digits; in the depth-gap potential, whose logarithms are $O(\log h)$; in the top trees and search trees on trees of size polynomial in $J$; in the recovery of exact addresses through $O(\log h)$ bands of directories; and in the $O(\log k)$ Boolean products of the packed root searches. Final regions cost $O(z)$ per member over their lifetime. A linear-time algorithm along these lines would have to remove each of these sources of the factor $z$, or avoid the events that incur them.

\section{Overview of the Arborescence Algorithms}\label{sec:arb}

This section describes the algorithms of \tref{Theorems}{thm:arb-det} and~\ref{thm:arb}. Both implement Edmonds' algorithm in rounds of ball contractions (\tref{Section}{sec:arb-rounds}); they differ in how the search that precedes a contraction is carried out (\tref{Sections}{sec:arb-det} and~\ref{sec:arb-rand}). We use $J$ and $z$ as defined in \tref{Section}{sec:overview}.

\subsection{Edmonds' Algorithm in Rounds of Ball Contractions}\label{sec:arb-rounds}

\paragraph{Preprocessing.}
A graph search from $r$ decides whether every vertex is reachable from $r$, that is, whether a spanning arborescence exists. If it does, the algorithm deletes loops and the arcs entering $r$, keeps a cheapest arc among parallel arcs, and subtracts from the cost of every arc the least cost of an arc with the same head. Since every arborescence has exactly one arc entering each vertex other than $r$, this changes the costs of all arborescences by the same amount. The \emph{reduced costs} are nonnegative integers below $2^w$.

\paragraph{Supernodes and duals.}
The algorithm maintains a partition of the vertices into \emph{supernodes} and, for the analysis only, dual values $y_A\ge0$ on sets $A\not\ni r$, each inside one supernode. The \emph{slack} of an arc is its reduced cost minus the sum of $y_A$ over the sets $A$ that it enters, and it stays nonnegative. Every supernode other than $\{r\}$ and the \emph{active roots} has a chosen entering arc of slack zero, and the chosen arcs form a forest of supernodes. Every supernode $x$ has, for each vertex $v\in x$, a spanning arborescence of $x$ rooted at $v$ whose arcs have slack zero and which enters every set $A\subseteq x$ with $y_A>0$ exactly once if $v\notin A$ and not at all if $v\in A$. When $\{r\}$ is the only root, the chosen arcs expand into an arborescence of reduced cost $\sum_Ay_A$, which is optimal by Edmonds' primal--dual argument~\cite{Edmonds67}.

\paragraph{Balls.}
Fix an active root $S$, and let $\mathcal T_S$ be its tree of supernodes. The phase digraph $\Gamma_S$ has the supernodes of $\mathcal T_S$ as vertices and, for every arc from a supernode $x$ of $\mathcal T_S$ to a supernode $u\ne x$ of $\mathcal T_S$, a \emph{reversed} arc from $u$ to $x$ whose length is the slack. Let $d_S(x)$ be the distance from $S$ in $\Gamma_S$. An arc that enters $\mathcal T_S$ from outside is \emph{terminal}, its value is $d_S$ of its head supernode plus its slack, and $t^*$ is the least value, which is finite since every vertex is reachable from $r$. A \emph{ball} consists of $S$, all supernodes $x$ with $d_S(x)<t^*$ and some with $d_S(x)=t^*$, closed under parents, such that a terminal arc of value $t^*$ enters a member and every member is reached from $S$ by a shortest path of $\Gamma_S$ inside the ball. Contracting it into one supernode, whose chosen arc is a terminal arc of value $t^*$, and raising the duals of the nested prefixes $\{x:d_S(x)\le\tau\}$ of the ball by the gaps between consecutive distances $\tau$, preserves all invariants and lowers the slack of every arc entering a ball member $x$ from outside by $t^*-d_S(x)$. If the ball is $\{S\}$, this is Edmonds' step in which $S$ chooses a cheapest entering arc.

\paragraph{Rounds.}
A round contracts a ball for every active root. The trees are disjoint, so the phases of a round do not interfere. Afterwards every new supernode points to another tree, and the cycles among the trees are contracted into new active roots without changing slacks. Every new active root absorbs at least two old ones, so there are at most $\lfloor\log n\rfloor+1$ rounds, at most $3n$ contractions, and the contraction records have fewer than $4n$ children in total. The optimal arborescence is recovered from the contraction records in $O(n)$ time. The work lies in the searches that find the balls, which must not scan every arc entering a settled supernode.

\subsection{The Deterministic Algorithm}\label{sec:arb-det}

\paragraph{Clusters of entering arcs.}
The arcs entering a supernode are kept in \emph{clusters} of at most $\ell_{\rm cl}=\Theta(\log n\log\log n)$ arcs. A cluster is a set of runs, each sorted by the reduced cost of its arcs, with a lazy offset for every run and for the cluster, so that the cost minus the two offsets, the \emph{nominal value}, equals the slack of every arc that enters the supernode from outside. The first arcs of the runs are kept in a dynamic integer set of P\v{a}tra\c{s}cu and Thorup~\cite{PatrascuT14}, which supports insertion, deletion and minimum in constant time since $\ell_{\rm cl}$ is polynomial in $w$. A cluster becomes \emph{full} when it has at least $\ell_{\rm cl}/2$ arcs and stays full even if it shrinks, and every supernode has a list of full clusters and at most one \emph{small} cluster. At a contraction the lists are concatenated and the small clusters are merged by moving whole runs from the cluster with fewer runs; there are $O(n\log\log n)$ run moves, and at most $2m/\ell_{\rm cl}$ clusters are ever full.

\paragraph{The search.}
A single priority queue of Thorup~\cite{Thorup04}, with insertion, find-min and decrease-key in constant amortized time and deletion in $O(\log\log n)$ amortized time, serves all phases. Its items are supernodes and clusters. Phase number $p$ adds the base $(2n-p)R_0$ to its keys, where $R_0$ exceeds every value of a phase, so the keys of a phase are smaller than all keys of earlier phases, and entries left over from earlier phases are never deleted while they are stale, since a later put of their item decreases its key; this needs a queue that allows non-monotone use. Settling a supernode opens its clusters and puts each nonempty one at the label of the supernode plus the least nominal value of its arcs, clipped below at zero, since arcs from inside the supernode can have negative nominal values. Deleting a cluster extracts up to $J$ of its arcs, its \emph{chunk}, in order of nominal value: an arc from inside the supernode is ignored, a terminal arc updates the candidate value, and any other arc lowers the label of the supernode of its tail if this supernode is unsettled and the label improves. The search stops when the least key reaches the candidate. The ball consists of the settled supernodes and the reached ones with label at most $t^*$, closed under parents. Extracted arcs whose tails lie outside the ball are put back in reverse order of extraction, which keeps the runs sorted, and the offset of every cluster of a settled supernode $x$ increases by $t^*-d_S(x)$, which realizes the change of the duals without touching any arc.

\paragraph{Accounting.}
If a cluster is deleted twice in one phase, every arc of its first chunk has its tail in the ball, so it becomes internal and is never extracted again; hence at most $m/J$ deletions are not the last deletion of their cluster in a phase, and they cost $O(m)$ in total. A last deletion corresponds to a pair of a phase and an opened cluster. Small clusters give fewer than $4n$ such pairs, since the balls have fewer than $4n$ members in total, and every full cluster is opened at most once per round, which gives $O((m/\ell_{\rm cl})\log n)=O(m/\log\log n)$ pairs. Together with the deletions of supernodes, the queue costs $O(m+n\log\log n)$. The finds in the union--find structures of Tarjan~\cite{Tarjan75} cost $O(m+n\log\log n)$ as well. All integers have $O(w)$ bits and are handled by a simulation of a word RAM with a constant factor wider words. This gives the bound of \tref{Theorem}{thm:arb-det}.

\subsection{The Randomized Algorithm}\label{sec:arb-rand}

\paragraph{Dense inputs.}
After simplification the graph has $m_0\le m$ arcs. If $m\ge nJ$, the algorithm runs the deterministic algorithm, whose time $O(m+nJ)$ is then $O(m)$. Otherwise the remaining work must be $O((m_0+n)z)$ in expectation. The arcs entering a supernode are kept in three tiers: sorted \emph{blocks} of $\Theta(\log n)$ arcs in a binary heap ordered by their least nominal values, a medium cluster of $O(\log n)$ arcs in runs of $\Omega(\log\log n)$ arcs, and a tiny cluster of $O(\log\log n)$ arcs. With a potential argument similar to the one above, all maintenance outside the searches costs $O(m_0+nz)$ deterministic time.

\paragraph{The implicit phase digraph.}
The search of a phase runs on a digraph $G_S$ whose vertices are the supernodes of $\mathcal T_S$, the headers of their nonempty clusters, and the undeleted records of the arcs entering them. A supernode has arcs to its parent and to its headers, with length zero, and to the first record of its heap of blocks; a header has an arc to the first record of its least run; a record has arcs to the next record of its run or block and, if it is first, to the first records of the next run or of its child blocks. An arc into a record has as length the nominal value of that record, minus that of its tail if the tail is a record. A record also has an arc of length zero to the supernode of its tail if this tail lies in $\mathcal T_S$. A record whose tail lies outside $\mathcal T_S$ is terminal. The distance in $G_S$ is $d_S$ on supernodes and headers and, on a record, $d_S$ of the supernode that it enters plus its nominal value, which is the value of the arc if the arc enters from outside; so the nearest terminal record has distance $t^*$. The digraph $G_S$ is static during the phase, its out-degree is at most four, and the arcs leaving a vertex are computed on demand in constant time and a constant number of union--find queries. Its in-degree is unbounded, since the records of all arcs leaving a supernode point to it, and its size can be of order $m+n$ even when the ball has constant size.

\paragraph{Doubling trials.}
Lengths are encoded into ranks as in \tref{Section}{sec:ov-scales}, with identifiers of the vertices of $G_S$ in place of physical vertices, so that all ranks are distinct and decode to distances. A \emph{trial} with quota $H$ either explores all of $G_S$ reachable from $S$ or returns early, after settling at least $H$ and fewer than $4H$ vertices; in both cases it returns exactly the vertices whose ranks are below a cut, with exact ranks and predecessors, for every outcome of its random choices. The algorithm runs trials with $H=1,2,4,\dots$, capped at the size $m_0+12n$ of the identifier range of $G_S$, until the settled vertices contain a terminal record, takes the terminal record $f$ of least rank, and derives the ball from the vertices with rank at most that of $f$: the supernodes among them, the supernodes of the tails of the records among them other than $f$, and the parents needed for closure. Let $n_p$ be the number of vertices with rank at most that of $f$ in phase $p$, headers included. All records among them except $f$ become internal to the contracted supernode and are deleted, so $\sum_pn_p=O(m_0+n)$. A trial with quota $H$ costs $O(Hz)$ expected time, and the last trial has $H<2n_p$, so all searches together cost $O((m_0+n)z)$ in expectation. A trial with small quota runs Dijkstra's algorithm with the integer pools of \tref{Section}{sec:ov-queues}. A larger trial runs the recursive search of \tref{Section}{sec:overview}, with a fresh random shift, fresh names and fresh hashing, at the least level $i^*$ whose settlement quota is at least $H$, and with the root call stopping after $H$ settlements.

\paragraph{Adapting the search.}
The recursion, the reservations, the integer queues, the cycle rules with permanent links and the last-maximum charging, the hidden-exit argument, the learned trees and the traversals carry over to $G_S$. Five changes are needed.
\begin{itemize}
\item \emph{Forward-only locality.} \tref{Section}{sec:ov-cache} bounds the reach of name collisions and of the exceptional keys of the shift by undirected neighborhoods, which are not small when in-degrees are unbounded. Instead, the proof shows deterministically, even under name collisions, that every view written at depth $j$ relates its holder to the vertices that its records actually refer to within directed hop distance $J^{O(j+1)}$ from it and to it, and that every link born at depth $j$ relates its tail in the same way to the tail of its ticket and reaches its head within this forward distance. All exceptional sets are then taken to be forward neighborhoods of colliding or marked vertices, and all exceptional work is charged to the first bad vertex on the path that supplies it. Forward neighborhoods have size exponential only in their radius because the out-degree is at most four, so the expected exceptional work remains a negligible fraction of $H$. The same forward version replaces the undirected one in the validity of views, in the hidden-exit argument of \tref{Section}{sec:ov-hidden} and in the protection of tickets.
\item \emph{Incoming combining spines.} The auxiliary system of \tref{Section}{sec:ov-links} needs fan-in at most two. Every vertex therefore combines its incoming links, its incoming flagged links and its incoming chosen arcs from final regions on private binary chains to which new inputs are appended online. A vertex that enters a final region loses its outgoing link and its incident flags but keeps its incoming links until it is reserved or settled, so entering a final region deletes no incoming link.
\item \emph{Restoration at release.} A reserved vertex that is released becomes a released vertex: it stays live, receives fresh incoming wiring, and has no outgoing step. Arcs from final regions into it that were suppressed during the reservation are restored when it is released, so that whenever a sink component of a final region has no eligible exit but has a short arc to a live vertex, released or not, this arc was discarded by a length test. Such missing exits are charged to the exceptional sets or to the arcs leaving touched vertices, once per arc. Small integer sets on the at most $4k$ arcs leaving a component give its least exit in constant time.
\item \emph{No root preparation.} The root call of a trial stops after $H$ settlements and can therefore return partially. It has a single seed and performs no preparation, so no reservations, links or views arise at depth zero, and the bound on the seeds of partial calls holds without an extra term for the root.
\item \emph{Directories across root levels.} The level $i^*$ of the root differs between trials. Directories are indexed by the depth $i^*-i$ rather than by the level, so the widths of the references decrease with depth as in \tref{Section}{sec:ov-cache} for every $i^*$, and all masks and multipliers are computed once at the start. The pool of the root call is dimensioned for level $i^*$ even when $H$ is much smaller than $H_{i^*}$, and like every pool at a positive level it has $O(z)$ levels.
\end{itemize}
The expected number of link changes, stops and other counted events in a trial with quota $H$ is $O(H)$, by the arguments of \tref{Sections}{sec:ov-cycles} and~\ref{sec:ov-hidden} in their forward form, and, as in \tref{Section}{sec:ov-z}, each costs $O(z)$ expected amortized time and the packing term is of lower order; this gives the bound $O(Hz)$ per trial. Correctness does not depend on the random choices: every trial returns an exact prefix of the ranks, so every contracted set is a ball, and the algorithm is Las Vegas. This gives the bound of \tref{Theorem}{thm:arb}.

% Macros for the body (Sections 4--24). See plan/notation.md.
\providecommand{\poly}{\operatorname{poly}}
\providecommand{\hsb}{\operatorname{hsb}}
\providecommand{\hop}{\operatorname{hop}}
\providecommand{\mut}{\operatorname{mut}}
\providecommand{\sn}{\operatorname{sn}}
\providecommand{\dist}{\operatorname{dist}}
\providecommand{\Desc}{\operatorname{Desc}}
\providecommand{\Nvis}{N_{\mathrm{vis}}}

\bodypart{Part I}{Shortest Paths}
\section{Preliminaries}\label{sec:pre}

This section fixes the conventions on which the proof of \tref{Theorem}{thm:main} rests. It states the model and the operations on words (\tref{Sections}{sec:pre-model} and~\ref{sec:pre-words}), the external results that we use as premises (\tref{Section}{sec:pre-external}), the reduction to a graph of bounded degree (\tref{Lemma}{lem:pre-ports}), the encoding of distances by ranks together with cells and the random shift (\tref{Lemma}{lem:pre-ranks}), and all parameters of the algorithm with the inequalities among them that later sections use (\tref{Lemma}{lem:pre-params} and \tref{Table}{tab:pre-params}). \tref{Section}{sec:pre-organization} explains how the remaining sections combine into the proof. The overview (\tref{Section}{sec:ov-scales}) describes the purpose of ranks and cells; here we give the precise definitions.

\subsection{Model and Conventions}\label{sec:pre-model}

The input is a directed graph $G$ with $n$ vertices and $m$ arcs, given by adjacency lists, with a source $s$ and an integer length $\ell(e)\in[0,2^w)$ on every arc $e$; loops and parallel arcs are allowed. We call these vertices and arcs \emph{input} vertices and arcs. The machine is that of \tref{Theorem}{thm:main}, with physical words of $w\ge\max\{1,\lceil\log n\rceil\}$ bits. Expected time is meant in the sense stated after \tref{Theorem}{thm:main}. Throughout, $J=\lceil\log\log(n+16)\rceil$ and $z=\lceil\log J\rceil$ as in \tref{Section}{sec:overview}, always with the input $n$. \tref{Sections}{sec:pre-ports}--\ref{sec:sp-entries} apply to every input. The proof of \tref{Theorem}{thm:main} (\tref{Section}{sec:sp-total-proof}) first restricts the given graph to the vertices reachable from $s$ and then applies these sections to the restriction, so that there $n$ and $m$ denote its numbers of vertices and arcs.

\paragraph{Input access.}
The number $n$ is given, and the input vertices are identified by $0,\dots,n-1$. The adjacency lists are outgoing lists, indexed by the vertices: from the identifier of a vertex the start of its outgoing list is found in constant time, every entry of the list gives the head of its arc and its length (its cost, for the arborescence algorithms of \tref{Sections}{sec:ar-rounds}--\ref{sec:ar-cost}), and the end of the list is recognized in constant time. Counts such as $n$ are held in logical words (\tref{Section}{sec:pre-words}), so that $n=2^w$ is allowed.

\paragraph{Addressing.}
Addressability of the input and the workspace is a separate hypothesis of the model: pointers into the input and into the workspace used by the algorithm can be held and dereferenced in constant time, with a fixed tuple of words if necessary. On a machine that requires single-word addresses, this means that the input and the workspace fit into the address space; since pointers are fixed tuples of words, it implies $\log m=O(w)$. Apart from this convention, $m$ is not bounded in terms of $n$, so a lower bound on $w$ in terms of $n$ alone would not suffice. Every pointer used by the algorithm points into the input or the workspace. Once the input has been reduced (\tref{Lemma}{lem:pre-ports}), indices, identifiers, birth numbers, serials and counters have $O(\log n)$ bits, since on every execution the algorithm creates at most $N\poly(J)$ objects (\tref{Section}{sec:sp-total-proof}) and $N\le2n^2$. No array indexed by the universe of lengths or keys is ever allocated.

\paragraph{Trivial inputs.}
If $n=1$, the answer is the distance zero at $s$, and the algorithm stops.

\paragraph{Space.}
None of our statements contains a space bound. Every word allocated by the algorithm is allocated within an operation that is charged at least one step per word, so the number of allocated words is at most the running time. The only exception is one array of $n$ words for the graph search from the source in \tref{Section}{sec:sp-total-proof}, and its counterpart for the search from the root in the existence test of \tref{Section}{sec:ar-rounds-pre}. This array is allocated without initialization, and a word that the algorithm has not written is never trusted, since every read of this array is validated by a second array before it is used (\tref{Section}{sec:sp-total-proof}). We assume, as usual for this technique, that the machine allows an array to be allocated in constant time without initialization and that reading a word that has not been written returns an arbitrary value.

\paragraph{Randomness.}
The algorithm draws the following independent random quantities: the shift $Z$ (\tref{Section}{sec:pre-ranks}), the random names of the physical vertices (\tref{Section}{sec:sp-cache}), the hash multipliers of the digit dictionaries (\tref{Section}{sec:sp-queues}) and the rotation coins of the search trees on sequences (\tref{Section}{sec:sp-streams}). For a fixed input, the shift and the names determine every decision of the algorithm; we call the resulting sequence of decisions the \emph{logical execution}. No decision depends on a hash multiplier or a rotation coin. Counts of logical events are expectations over $Z$ and the names, and the costs of data structures are bounded conditionally on the logical execution, in expectation over their private coins. Correctness holds for every outcome of all random choices (\tref{Section}{sec:sp-search}).

\paragraph{Large inputs.}
A statement that holds \emph{for sufficiently large $n$} holds for all $n\ge n_0$, where $n_0$ is one absolute constant, chosen last (\tref{Section}{sec:pre-params}). All such inequalities depend on $n$ only, never on $w$. For $n<n_0$ the algorithm is Dijkstra's algorithm with direct scans for the minimum, in $O(n^2+m)=O(m+n)$ time; its correctness is the special case of \tref{Section}{sec:sp-search} without reservations. Inequalities for large $n$ follow from
\begin{equation}\label{eq:pre-J}
 2^{J-1}<\log(n+16)\le2^J ,
\end{equation}
by which every fixed power of $J$ is $o(\log n)$. Since $2^J$ is an integer, $\log y\le J$ is equivalent to $\lceil y\rceil\le 2^J$, so $J=\lceil\log\lceil\log(n+16)\rceil\rceil$, and $J$ and $z$ are obtained by successive integer ceiling logarithms, each computed with one highest-bit operation.

\subsection{Logical Words and Arithmetic}\label{sec:pre-words}

We compute with \emph{logical words} of $\bar w$ bits, where $\bar w$ is a power of two with $128w\le\bar w\le256w$. A logical word is a fixed tuple of physical words. Keys with appended fields fit into one logical word, and the width suffices for all indexing. If necessary, $\bar w$ is enlarged by a constant factor after all field layouts are fixed (\tref{Section}{sec:pre-params}).

The following operations on logical words take constant time: addition and subtraction with carries, Boolean operations, comparisons, variable shifts including shifts by whole physical words, the highest set bit $\hsb(x)$, and multiplication by schoolbook multiplication on half-word digits. For division we use long division with radix $\chi=2^{\lfloor w/4\rfloor}$; widths $w$ below a fixed bound are handled directly. Shift dividend and divisor so that the leading digit of the divisor is at least $\chi/2$. Suppose the divisor $y$ has $\tau$ digits and the current partial dividend $x$ satisfies $x<\chi y$, so that the next quotient digit $\lfloor x/y\rfloor$ is less than $\chi$. Put $x'=\lfloor x/\chi^{\tau-1}\rfloor$ and $y'=\lfloor y/\chi^{\tau-1}\rfloor\ge\chi/2$; then $x'<\chi(y'+1)\le\chi^2$, so $\hat q=\lfloor x'/y'\rfloor$ is one division of physical words. Since $y\ge y'\chi^{\tau-1}$ and rounding down the numerator does not change a quotient rounded down by an integral denominator,
\[
 \Bigl\lfloor\frac xy\Bigr\rfloor\le\Bigl\lfloor\frac{x/\chi^{\tau-1}}{y'}\Bigr\rfloor=\hat q .
\]
Since $y<(y'+1)\chi^{\tau-1}$, also $\lfloor x/y\rfloor\ge\lfloor x'/(y'+1)\rfloor$, and
\[
 \frac{x'}{y'}-\frac{x'}{y'+1}=\frac{x'}{y'(y'+1)}<\frac{\chi}{y'}\le2 .
\]
Hence $\lfloor x/y\rfloor\le\hat q\le\lfloor x/y\rfloor+2$, and at most two decrements, each checked by one product, followed by a verification, give the digit. A logical word has a constant number of digits, so a division takes constant time.

Random bits are obtained by concatenating independent random words and masking; this gives any requested $O(w)$ random bits. The width $w$ itself is $1+\hsb$ of the all-ones word. For $x\ne0$, the index of the lowest set bit of $x$ is $\hsb(x\wedge(-x))$, with negation modulo the word size. A field replicated $g$ times at stride $\zeta$ is obtained by multiplication with $(2^{g\zeta}-1)/(2^\zeta-1)$, which is computed by one division, with a spare physical word for the power $2^{g\zeta}$; the same identity with a larger stride gives diagonal masks.

\subsection{External Results}\label{sec:pre-external}

We use four results from the literature as premises. The three stated below are used throughout. The fourth, the priority queue of Thorup~\cite{Thorup04}, is used only in the proof of \tref{Theorem}{thm:arb-det} and is stated there (\tref{Theorem}{lem:ar-decrease}), with its directory implemented by \tref{Theorem}{thm:pre-sets} and its splitting derived from \tref{Theorem}{thm:pre-split}. Each is applied on logical words of width $\bar w$. Let $X$ denote a multiset of word integers and $\lvert X\rvert$ its size.

\begin{theorem}[Han and Thorup~{\cite[Definition~6 and Theorem~7]{HanT02}}]\label{thm:pre-split}
On the word RAM of~\cite[Section~1.2]{HanT02}, a multiset $X$ of word integers can be partitioned deterministically, in $O(\lvert X\rvert)$ time and space, into a sequence of nonempty parts $X_0,X_1,\dots$ such that every element of an earlier part is strictly smaller than every element of a later part and every part that contains two distinct values has at most $\sqrt{\lvert X\rvert}$ elements.
\end{theorem}

The machine of~\cite[Sections~1.2--1.3]{HanT02} is a unit-cost RAM with arithmetic including multiplication, Boolean operations, shifts and indexing, on which every input integer fits into one word; the theorem has no upper bound on the word width. We use it with addressable input and linear scratch space. All our keys are made pairwise distinct by a record index or serial number in the low bits, which also recovers the satellite data; hence every part has at most $\sqrt{\lvert X\rvert}$ elements.

\paragraph{Uniformity of splitting.}
Section~3 of~\cite{HanT02}, which proves the theorem, charges its own auxiliary storage and work, and it needs no table indexed by the word width. In particular, the arrays in the proof of its Lemma~17 are indexed by segment values of at most half the logarithm of the population, so they have at most $\sqrt{\lvert X\rvert}$ entries. Its Lemma~20 does spend work that depends on the width: the hash construction for at most $\lvert X\rvert^{1/3}$ targets costs $O(\lvert X\rvert^{2/3}\bar w)$, but this branch is used only when $\lvert X\rvert\ge\bar w^6$, after reduction to polylogarithmic width, so the cost is $O(\lvert X\rvert/\bar w)$; the packed copies of the targets are bounded in the same way. The branch for large width (Lemmas~14 and~15 and Appendix~A.2 of~\cite{HanT02}) uses field hashing and packed sorting; there the hash construction costs the field length times the square of the number of splitters, and Lemma~15 chooses fields of length $O((\log\lvert X\rvert)^3)$. Thus Section~3 uses no preloaded table indexed by the word width and no table whose size grows with the width independently of the population. For definiteness, at every splitting call with $\lvert X\rvert\le\bar w^{12}$ we instead insert the tagged keys into the structure of \tref{Theorem}{thm:pre-sets} and select them in order, which gives ordered singletons in $O(\lvert X\rvert)$ time; the comparison of $\lvert X\rvert$ with $\bar w^{12}$ uses a fixed tuple.

\begin{theorem}[P\u{a}tra\c{s}cu and Thorup~\cite{PatrascuT14}]\label{thm:pre-sets}
On a word RAM with words of $\bar w\ge\log\lvert X\rvert$ bits, a dynamic set $X$ of integers that fit into one word can be maintained deterministically in linear space under insertion and deletion, and with the queries strict predecessor $\max\{y\in X:y<x\}$, weak successor $\min\{y\in X:y\ge x\}$, rank $\lvert\{y\in X:y<x\}\rvert$ and selection of the element of a given zero-based rank, each in $O(1+\log(\lvert X\rvert+1)/\log\bar w)$ time; absent answers are reported.
\end{theorem}

This is the main result of~\cite{PatrascuT14}, stated in its Section~1 and constructed in its Sections~3 and~4. We use it only for sets of size $\lvert X\rvert\le\bar w^{O(1)}$, where every operation takes constant time: sets of at most $w^2$ boundaries, $O(w)$ digit positions, at most $h+1$ open ceilings, the level boundaries of a pool, reserved sets of at most $J^{10}$ members, physical exit lists of size $O(k)$ (\tref{Sections}{sec:sp-search}, \ref{sec:sp-queues} and~\ref{sec:sp-regions}), and the $O(J)$ level splitters in the directory of Thorup's queue (\tref{Section}{sec:ar-det-queue}). The minimum is selection of rank zero. Equal primary values are distinguished by suffix fields, and a search with the least or the greatest suffix gives the required weak or strict comparison. An empty set is a null pointer with one header. The structure uses multiplication and the highest set bit, which our model provides, and the lowest set bit~\cite[Section~3]{PatrascuT14} and the replicated fields and regularly spaced masks of its fusion nodes, which are obtained as in \tref{Section}{sec:pre-words}. The constants of~\cite[Section~2]{PatrascuT14} that depend on the capacity are generated when the capacity doubles, in work logarithmic in the new capacity, which is charged to the growth from the previous capacity or shared by sets of equal capacity. No initialization linear in the universe or in $w$ is charged to a new set.

\begin{theorem}[Alstrup, Holm, de Lichtenberg and Thorup~{\cite[Theorem~5.1]{AlstrupHLT05}}]\label{thm:pre-toptrees}
A fully dynamic undirected forest can be maintained so that every tree with $n_{\rm t}$ edges is represented by a binary hierarchy of clusters of height $O(\log(2+n_{\rm t}))$, whose leaves are single edges and whose clusters have at most two boundary vertices each, in space linear in the forest including isolated vertices. A link of two different trees, a cut of an edge, or an exposure of at most two vertices of one tree makes $O(1)$ creations and destructions of clusters and $O(1)$ joins and splits on each level of the hierarchy, and all these changes are identified in $O(1+\log(2+n_{\rm t}))$ time, where $n_{\rm t}$ is the total number of edges of the trees involved.
\end{theorem}

This is~\cite[Theorem~5.1]{AlstrupHLT05} specialized to $Q=1$ and no labels, with unary top nodes suppressed as explained immediately after that theorem: before the suppression, level $i$ of the hierarchy of a tree with $n_{\rm t}$ edges has $O(n_{\rm t}/(1+\epsilon)^i)$ clusters for an absolute $\epsilon>0$. Exposures are undone before structural updates~\cite[Section~6.1]{AlstrupHLT05}. \tref{Section}{sec:sp-trees} specifies the information we maintain on this interface.

Apart from these four principal interfaces, we use standard algorithms with a citation where they are used, such as linear-time selection~\cite{BlumFPRT73} and the linear-time strong-component algorithm of Kosaraju and Sharir~\cite{Sharir81}. All other tools are proved where they are used: the recursion on sparse digits with hashing, ancestor queries and the operations on sequences. The analysis of the search trees on sequences adapts the weighted potential and the path decomposition of Sleator and Tarjan~\cite{SleatorT85,SleatorT83} (\tref{Section}{sec:sp-streams}); we prove the inequalities that we need and use none of their time bounds.

\subsection{The Physical Graph}\label{sec:pre-ports}

\begin{lemma}[Port reduction]\label{lem:pre-ports}
In $O(m+n)$ time one can compute a digraph, the \emph{physical graph}, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item It is obtained from $G$ by keeping, for every ordered pair of distinct input vertices joined by an arc, one lightest such arc with a pointer to an input arc that attains the minimum, and then replacing every input vertex with at least two incidences of kept arcs by a directed cycle of arcs of length zero with one vertex, a \emph{port}, for each incidence, at which that incidence is attached. An input vertex with at most one incidence becomes a single physical vertex.
\item It has no loops, $N$ vertices with $n\le N\le n+2n(n-1)$ and $N=O(m+n)$, in-degree and out-degree at most two at every vertex, and at most $2N$ arcs.
\item Fix any physical copy of $s$ as the source. For every input vertex $v$, the distance in the physical graph from the source to every copy of $v$ equals $\dist(v)$, the distance from $s$ to $v$ in $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
The replacement of a vertex by a cycle of arcs of length zero is the classical reduction to bounded degree of Frederickson~\cite{Frederickson85}, also used by Duan, Mao, Mao, Shu and Yin~\cite{DuanMMSY25}.

For (a), scan the outgoing lists one tail at a time. An array indexed by heads holds the lightest arc to each head seen so far for the current tail, and it is reset at the touched indices only; loops are skipped. This takes $O(m+n)$ time, and the splitting into cycles takes time linear in the number of incidences.

For (b), loops of $G$ are dropped, a cycle replacing a vertex has at least two ports, and between two different input vertices there is at most one kept arc in each direction, attached at distinct ports; hence there are no loops. A port has one arc of its cycle in each direction and one attached incidence, and a vertex that is not split has at most one incidence; so in-degree and out-degree are at most two, and there are at most $2N$ arcs. A vertex has at most $2(n-1)$ incidences of kept arcs, so it contributes at most $1+2(n-1)$ physical vertices, whence $n\le N\le n+2n(n-1)$. The total number of incidences is at most $2m$, so $N\le n+2m=O(m+n)$.

For (c), every physical walk projects to an input walk of the same length, by deleting the arcs of length zero on the cycles; hence no physical distance is smaller than $\dist(v)$. Conversely, an input path from $s$ to $v$ lifts to a physical walk from the source to any desired copy of $v$: replace each arc by the kept lightest arc between the same vertices, which is no longer, and travel freely along the cycles between the port of arrival and the port of departure, and finally to the desired copy.

\end{proof}

From now on all graph notions refer to the physical graph unless stated otherwise. The length of a physical arc is the length of its input arc, or zero on a cycle; at the end, the distances of the input vertices are read off at any copy by \tref{Lemma}{lem:pre-ports}(c) and \tref{Lemma}{lem:pre-ranks}.

\subsection{Ranks, Cells and the Shift}\label{sec:pre-ranks}

Number the physical vertices $0,\dots,N-1$ and identify each vertex with its number. The \emph{perturbed length} of a physical arc $uv$ of length $\ell(uv)$ is
\[
 c(uv)=N\bigl((N+1)\ell(uv)+1\bigr)+v-u .
\]
The \emph{key} of a walk that starts at the source copy $s_0$ is $Z+s_0$ plus the sum of the perturbed lengths of its arcs, where $Z$ is the shift defined below. The \emph{rank} $\delta(v)$ of a physical vertex $v$ is the least key of a walk from $s_0$ to $v$, and $\delta(v)=\infty$ if there is none. An \emph{offer} is either the initial key $Z+s_0$ of the source or $\delta(u)+c(uv)$ for a physical arc $uv$ with $\delta(u)<\infty$.

\begin{lemma}[Ranks]\label{lem:pre-ranks}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $c(e)\ge1$ for every physical arc $e$.
\item A walk from $s_0$ to $v$ with $p$ arcs and total length $\sum\ell$ has key $Z+v+Np+N(N+1)\sum\ell$.
\item The rank $\delta(v)$, if finite, is attained by a simple path; among simple paths from $s_0$ to $v$ it minimizes the length first and the number of arcs second. In particular $\dist$ of the input vertex of $v$ equals $\lfloor(\delta(v)-Z-v)/(N(N+1))\rfloor$.
\item Keys of walks to different vertices are different modulo $N$.
\item At most $2N+1$ offers exist, and each is $Z$ plus a quantity that does not depend on $Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $N((N+1)\ell+1)\ge N$ and $v-u\ge-(N-1)$. (b) The terms $v-u$ telescope along the walk to $v-s_0$, and the other terms sum to $Np+N(N+1)\sum\ell$. (c) Removing a cycle from a walk lowers its key by (a), so a least key is attained by a simple path. For a simple path, $p\le N-1$ and $v\le N-1$, so $0\le Np+v\le N^2-1<N(N+1)$. If two simple paths to $v$ have lengths $\Delta_1<\Delta_2$ and arc counts $p_1,p_2$, their keys differ by $N(N+1)(\Delta_2-\Delta_1)+N(p_2-p_1)\ge N(N+1)-N(N-1)>0$; for equal lengths the keys are ordered by the arc counts. Hence the quotient in (c) is the least length of a physical path to $v$, which is $\dist$ by \tref{Lemma}{lem:pre-ports}(c). (d) By (b) every key at $v$ is congruent to $Z+v$ modulo $N$. (e) There are at most $2N$ physical arcs, and $\delta(u)-Z$ does not depend on $Z$.
\end{proof}

Fix
\[
 F=2^{J^{1000}},\qquad U=F^{\lceil16w/J^{1000}\rceil},\qquad Z\ \text{uniform on}\ \{0,\dots,U/2-1\}.
\]
An unshifted offer is at most $N+N^2+N^2(N+1)2^w$: it is the key of a simple path extended by one arc, minus $Z$, with $v<N$, at most $N$ arcs and length at most $N(2^w-1)$. We have
\begin{equation}\label{eq:pre-universe}
 N+N^2+N^2(N+1)2^w<U/2\qquad\text{and}\qquad \log U\le16w+J^{1000}\le17w ,
\end{equation}
the first inequality for every $n$ and the second for sufficiently large $n$. Indeed $N\le2n^2\le2^{2w+1}$, so the left side of the first inequality is at most $4N^32^w\le2^{7w+5}<2^{16w-1}\le U/2$; and the exponent of $U$ is at most $16w+J^{1000}$, where $J^{1000}\le w$ for large $n$ by~\eqref{eq:pre-J}. Hence all finite ranks and offers lie in $[0,U)$. Moreover, $U/2$ is a power of two and a multiple of $F^j$ for every $F^j<U$.

A \emph{cell} is a half-open interval $[L,B)\subseteq[0,U)$ of \emph{width} $W=B-L=F^j$ for an integer $j\ge0$, whose \emph{floor} $L$ is a multiple of $W$; $B$ is its \emph{ceiling}. Its \emph{cap} is $T=W/F$. A physical arc $e$ is \emph{light} at the cell if $c(e)\le T$, \emph{intermediate} if $T<c(e)<W$, and \emph{long} if $c(e)\ge W$. A cell of width one needs no preparation, and in all preparations $T\ge1$. A descent in the search always passes to a strictly nested cell. Even when $w$ is very large, only cells that contain a key are visited.

\subsection{Parameters}\label{sec:pre-params}

Put $k=J^3$, $K=J^{15}$, $\psi=2^{100000z}$, and
\[
 H_0=2^{J^{1200}},\qquad H_i=\min\bigl(4N,H_{i-1}^{\psi}\bigr)\ (i>0),\qquad h=\min\{i:H_i=4N\}.
\]
For $0\le i\le h$ let $A_i=\lfloor H_i/2^{J^{1100}}\rfloor$, and for $1\le i\le h$ let $M_i=\lfloor A_{i-1}/J^{100}\rfloor$. The index $i$ is the \emph{level} of a call, from the root at level $h$ down to the base at level $0$, and $d=h-i$ is its \emph{depth}. The quota $H_i$ is the threshold at which a call at level $i$ stops settling vertices; such a call settles at most $H_0$ vertices at the base and at most $2H_i$ in general (\tref{Lemma}{lem:sp-bounded}), and the large trial root of \tref{Section}{sec:ar-trials-trunc} has its own bound below $3H$. Further, $A_i$ bounds its seeds and $M_i$ is the size of the batches pulled from its queue (\tref{Sections}{sec:sp-search} and~\ref{sec:sp-queues}).

\begin{lemma}[Parameters]\label{lem:pre-params}
For sufficiently large $n$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item $h\ge1$, $H_i=H_{i-1}^{\psi}$ for $1\le i<h$, $H_{h-1}<4N\le H_{h-1}^\psi$, and $H_{h-1}<4N\le8n^2$.
\item $h\le2+J/(100000z)$; in particular the depth of every call is $O(J/z)$.
\item $\log H_{h-d}\le\psi^{-(d-1)}\log(4N)$ for $1\le d\le h$, so $\log H_{h-d}=O(\psi^{-\max(0,d-1)}\log n)$ for $0\le d\le h$.
\item $A_h\ge1$, and $M_i\ge M_1\ge2^{J^{1100}}h^2$ for $1\le i\le h$; in particular $M_1\gg h^2$.
\item $\log M_i\ge\frac12\log H_{i-1}$ and $\log(1000H_i)/\log M_i\le2\psi+1$ for $1\le i\le h$.
\item $2M_iJ^{30}\le A_{i-1}$ for $1\le i\le h$.
\item $16(h+4)+\lfloor J/8\rfloor<J-1$.
\end{enumerate}
The parameters $H_i,A_i,M_i$, the capacities of the queues and the masks used later are computed in $\poly(\log n)$ operations, which use $w$ only as an arithmetic operand; this takes $O(n)$ time.
\end{lemma}

\begin{proof}
By~\eqref{eq:pre-J} and $n+16\le17n$, $\log n>2^{J-1}-5$, so $\log(4N)\ge2+\log n>J^{1200}$ for large $n$; hence $H_0<4N$ and $h\ge1$. If $H_{i-1}^\psi\ge4N$ for some $i$, then $H_i=4N$ and $i\ge h$; so for $1\le i<h$ the minimum is $H_{i-1}^\psi$, and $H_{h-1}<4N\le H_{h-1}^\psi$ by the choice of $h$. Also $4N\le8n^2$ by \tref{Lemma}{lem:pre-ports}. This proves (a).

(b) By (a), $\log H_{h-1}=J^{1200}\psi^{h-1}<\log(4N)\le3+2\log n\le3+2^{J+1}\le2^{J+2}$. Since $J^{1200}\ge4$, $\psi^{h-1}<2^J$, that is $100000z(h-1)<J$, and $h<1+J/(100000z)$. The depth $h-i$ of a call is at most $h=O(J/z)$, since $J\ge z$.

(c) For $1\le d\le h$, (a) gives $H_{h-1}=H_{h-d}^{\psi^{d-1}}$, so $\log H_{h-d}=\psi^{-(d-1)}\log H_{h-1}<\psi^{-(d-1)}\log(4N)$, and $\log(4N)\le3+2\log n$. For $d=0$, $\log H_h=\log(4N)=O(\log n)$. The exponent $\max(0,d-1)$ instead of $d$ accounts for the truncation at the root.

(d) $A_h=\lfloor4N/2^{J^{1100}}\rfloor\ge1$ since $\log(4N)>J^{1200}$. The quotas are nondecreasing in $i$, hence so are $A_i$ and $M_i$. Since $H_0/2^{J^{1100}}\ge1$, $A_0\ge H_02^{-J^{1100}}/2$, and similarly $M_1\ge A_0/(2J^{100})\ge2^{J^{1200}-J^{1100}-2}J^{-100}\ge2^{J^{1100}}J^2\ge2^{J^{1100}}h^2$ for large $n$, as $h\le J$ by (b).

(e) As in (d), $A_{i-1}\ge H_{i-1}2^{-J^{1100}}/2$ and $M_i\ge A_{i-1}/(2J^{100})$, so
\[
 \log M_i\ge\log H_{i-1}-J^{1100}-100\log J-2\ge\tfrac12\log H_{i-1},
\]
since $\log H_{i-1}\ge J^{1200}$. By (a), $\log H_i\le\psi\log H_{i-1}$ for every $1\le i\le h$, including $i=h$. Hence $\log H_i/\log M_i\le2\psi$, and since $\log M_i\ge\frac12J^{1200}>\log1000$,
\[
 \frac{\log(1000H_i)}{\log M_i}=\frac{\log H_i}{\log M_i}+\frac{\log1000}{\log M_i}\le2\psi+1 .
\]

(f) $2M_iJ^{30}\le2A_{i-1}J^{-70}\le A_{i-1}$, since $J\ge3$.

(g) By (b) and $z\ge2$, $16(h+4)+\lfloor J/8\rfloor\le96+16J/(200000)+J/8<J-1$ for large $n$.

For the computation, the exponent $J^{1200}\psi^i$ of $H_i$ is computed with saturation at $\lceil\log(4N)\rceil+1$ before it is used as a shift; $J^{1200}\le\log n\le w$ for large $n$. The $O(h)$ levels, the $O(z)$ pool capacities per level and the masks of \tref{Section}{sec:sp-cache} take $\poly(\log n)$ operations, which is $O(n)$.
\end{proof}

\paragraph{Order of choices.}
This list is for reference; each constant is defined where it is first used (last column of \tref{Table}{tab:pre-params}). The constants of the shortest-path algorithm are chosen in the following order, and each choice depends only on the earlier ones.
\begin{enumerate}
\item In-degree and out-degree at most two (\tref{Lemma}{lem:pre-ports}), and the trace quota $k=J^3$.
\item The size bound $J^{10}\ge k$ of reserved sets, the size bound $J^{30}\ge2k$ of transferred trees, and the factor $J^{100}$ in the seed and reservation allowances, so that $2M_iJ^{30}\le A_{i-1}$ (\tref{Lemma}{lem:pre-params}(f)).
\item The pool constants of \tref{Section}{sec:sp-queues}: the cutoff $w^2$ on the number of boundaries in \tref{Lemma}{lem:sp-few}, the base capacity $2^{20}$ (so that ratios of consecutive capacities exceed $100$), the bottom multiplier $16$, and the population multiplier $1000$. The last is used only through the fact that half of the population budget $1000H_i$ exceeds the bound on the live population by a factor of at least $3$; this also holds with the live bound $A_i+8H_i\le9H_i$ of the arborescence trials.
\item The rope constants of \tref{Section}{sec:sp-streams}: groups of sixteen in rotations and the minimum analysis weight $J^{-100}$; and the limit of $J^{12}$ nodes on a walk of the flag forest (\tref{Section}{sec:sp-cache-assign}).
\item The hop limit $K=J^{15}$ of a final exploration, $J^{40}$ light steps for witnesses, the induction margin $\rho=J^{60}$, and $J^{100}$ as a common local polynomial allowance; at most sixteen array dimensions, including padding, in packed views.
\item The name length $\beta=2^{\lfloor J/8\rfloor}$ and the collision radius $D'=2^{\lfloor J/32\rfloor}$, and then the factor $100000$ in $\log\psi$, so that both the packing inequality \tref{Lemma}{lem:pre-params}(g) and the worst-case propagation bound $J^{30(h+1)}$ hold with a margin.
\item For the shift: the radius $r_{\rm sh}=J^{200}$, the threshold $N2^{-J^{500}}$ of negligible expectations, then the radix exponent $1000$ of $F$, the exponent $1100$ that suppresses partial calls, and the base exponent $1200$ of $H_0$, in this order.
\item The minimum bit length $16w$ of the universe, after the degree and key bounds~\eqref{eq:pre-universe}; then the width $\bar w$ of logical words, enlarged by a constant factor if necessary after all field layouts are fixed.
\item The multiplier of the potential in \tref{Section}{sec:sp-streams}, large enough to pay the constant work per position, including stack credits and tag pushes; the negative coefficients there are at least $1/16$ on the smaller side and $1$ on the larger side, up to additive constants.
\item The precomputation of \tref{Lemma}{lem:pre-params}.
\item Finally, the absolute cutoff $n_0$, which satisfies all the finitely many inequalities required for sufficiently large $n$. Below $n_0$ the algorithm is the fallback of \tref{Section}{sec:pre-model}.
\end{enumerate}

\tref{Table}{tab:pre-params} lists the parameters of the whole paper, including those of the arborescence algorithms.

\begin{table}[!htbp]
\centering\small
\caption{Parameters of the paper. The last column gives the section that defines the parameter. The rows of the second part are bounds without a symbol.}\label{tab:pre-params}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.355\linewidth}>{\raggedright\arraybackslash}p{0.39\linewidth}l@{}}
\toprule
Symbol & Value & Role & Section\\
\midrule
$J$, $z$ & $\lceil\log\log(n+16)\rceil$, $\lceil\log J\rceil$ & scales $\Theta(\log\log n)$, $\Theta(\log\log\log n)$ & \ref{sec:overview}\\
$\bar w$ & power of two in $[128w,256w]$ & width of logical words & \ref{sec:pre-words}\\
$N$ & $n\le N\le n+2n(n-1)$ & number of physical vertices & \ref{sec:pre-ports}\\
$F$, $U$ & $2^{J^{1000}}$, $F^{\lceil16w/J^{1000}\rceil}$ & radix of cells; universe of keys & \ref{sec:pre-ranks}\\
$Z$ & uniform on $\{0,\dots,U/2-1\}$ & random shift & \ref{sec:pre-ranks}\\
$W$, $T$ & $F^j$, $W/F$ & width and cap of a cell & \ref{sec:pre-ranks}\\
$k$ & $J^3$ & trace quota, piece unit, hop bound of searches, size limit of strong components & \ref{sec:pre-params}\\
$K$ & $J^{15}$ & hop limit of final explorations & \ref{sec:pre-params}\\
$\psi$ & $2^{100000z}$ & exponent of the quotas & \ref{sec:pre-params}\\
$H_i$ & $H_0=2^{J^{1200}}$, $H_i=\min(4N,H_{i-1}^\psi)$ & settlement quota of level $i$ & \ref{sec:pre-params}\\
$h$ & $\min\{i:H_i=4N\}\le2+J/(100000z)$ & level of the root; the levels are $0,\dots,h$ & \ref{sec:pre-params}\\
$A_i$, $M_i$ & $\lfloor H_i/2^{J^{1100}}\rfloor$, $\lfloor A_{i-1}/J^{100}\rfloor$ & seed bound; pull size & \ref{sec:pre-params}\\
$n_0$ & absolute & below it, the fallback of \tref{Section}{sec:pre-model} & \ref{sec:pre-params}\\
$c_j$, $j^*$ & $c_0=16M_i$ ($2^{20}$ at level $0$); $c_{j+1}$ the largest multiple of $8$ at most $c_j^{3/2}$; $j^*=O(z)$ & capacities and top level of a pool & \ref{sec:sp-queues}\\
$P$, $P_d$ & $2^{h+4}$, $2^{2d+5}$ & positions per axis; capacity of an exact-reference vector & \ref{sec:sp-cache}\\
$\beta$ & $2^{\lfloor J/8\rfloor}$ & length of names in bits & \ref{sec:sp-cache}\\
$D_j$, $D'$ & $J^{30(j+1)}$, $2^{\lfloor J/32\rfloor}$ & deterministic range at depth $j$; collision radius & \ref{sec:sp-locality}\\
$r_{\rm sh}$ & $J^{200}$ & shift radius & \ref{sec:sp-locality}\\
$\rho$ & $J^{60}$ & induction margin & \ref{sec:sp-validity}\\
\midrule
 & $J^{10}$ & size bound of reserved sets & \ref{sec:sp-search}\\
 & $J^{30}$ & size bound of transferred trees & \ref{sec:sp-search}\\
 & $J^{100}$ & seed and reservation allowance & \ref{sec:sp-search}\\
 & $1000H_i$ & population budget of a pool & \ref{sec:sp-queues}\\
 & $w^2$ & boundary cutoff of a pool & \ref{sec:sp-queues}\\
 & $J^{40}$ & light steps of a witness & \ref{sec:sp-locality}\\
 & $N2^{-J^{500}}$ & negligible expectation & \ref{sec:sp-locality}\\
 & $16$ & group size of rotations & \ref{sec:sp-streams}\\
 & $J^{12}$ & nodes on a walk of the flag forest & \ref{sec:sp-cache}\\
 & $J^{-100}$ & minimum analysis weight & \ref{sec:sp-streams}\\
\midrule
$m_0$ & $\le n(n-1)$ & arcs after preprocessing & \ref{sec:ar-rounds}\\
$R_0$, $\Omega$ & $n2^w$, $(\lfloor\log n\rfloor+2)R_0$ & bound on the values of a phase; offset bound & \ref{sec:ar-rounds}\\
$\ell_{\rm cl}$ & $2J\lceil\log n\rceil$ & capacity of a cluster; chunks of up to $J$ arcs & \ref{sec:ar-det}\\
$\Pi_p$ & $(2n-p)R_0$ & base of phase $p$ & \ref{sec:ar-det}\\
$n_{\rm pop}$ & $6n^2$ & population bound of the deterministic queue & \ref{sec:ar-det}\\
$\Lambda$, $\mu$ & $2\lceil\log(n+4)\rceil$, $2\lceil\log(\Lambda+4)\rceil$ & medium threshold; tiny threshold, medium runs have size $\ge\mu/2$ & \ref{sec:ar-implicit}\\
$N$ & $m_0+12n$ & identifier range of the phase digraph, used as $N$ in \tref{Sections}{sec:ar-trials}--\ref{sec:ar-cost} & \ref{sec:ar-implicit}\\
$H$, $i^*$ & $1,2,4,\dots$ capped at $N$; $\min\{i:H_i\ge H\}$ & quota of a trial; root level of a large trial & \ref{sec:ar-trials}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{\texorpdfstring{Organization of the Proof of Theorem~\ref*{thm:main}}{Organization of the Proof of Theorem 1.1}}\label{sec:pre-organization}

\tref{Sections}{sec:sp-search} and~\ref{sec:sp-queues} specify a recursive search, given a grouping of the live offers, and implement its queues. The search needs only the minima of small trees and a rule for temporarily setting vertices aside. \tref{Section}{sec:sp-links} specifies how trees are traversed to regroup offers, including what is reported when a cycle closes; this logical traversal can first be understood as explicit walks. \tref{Sections}{sec:sp-links}, \ref{sec:sp-regions} and~\ref{sec:sp-cache} give the successor arrows and the actions taken at stops. \tref{Sections}{sec:sp-locality}--\ref{sec:sp-count} bound the number of these actions. \tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries} implement the traversals without visiting every node separately, and \tref{Section}{sec:sp-total} substitutes all counts and proves \tref{Theorem}{thm:main}. The bounds on logical events use no estimate of the time needed to find them.

The main results combine as follows.
\begin{itemize}
\item Exactness: \tref{Lemma}{lem:sp-bounded} proves that every settled value is the exact rank, for every outcome of the random words, provided the seed bounds hold; the queues of \tref{Section}{sec:sp-queues} guarantee them and cost $O((N+N_{\rm iss})z)$ by \tref{Lemma}{lem:sp-queue}.
\item Traversal cost: \tref{Proposition}{prop:sp-trav} bounds the traversals by $O(Rz+(\mathcal A/k)z^3)$ expected time, where $R=1+N_{\rm birth}+N_{\rm edit}+N_{\rm stop}+N_{\rm exc}+\mathcal A/k$ counts births, edits, stops, exceptional occurrences and activated volume~\eqref{eq:sp-links-R}; it is proved in \tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}.
\item Locality: \tref{Lemmas}{lem:sp-collision}, \ref{lem:sp-shift} and~\ref{lem:sp-wit} show that, away from a random exceptional set of negligible expected size, all actions are local and every activation is retired by the return of its call.
\item Validity: \tref{Lemmas}{lem:sp-clean} and~\ref{lem:sp-closure} show that regular actions read exact learned trees and that final assignment requests whose start is at distance greater than $6r_{\rm sh}$ from $\mathcal E$ and still ordinary at execution pass their size checks; \tref{Lemma}{lem:sp-loss} bounds the failures of the exit test.
\item Link changes: \tref{Proposition}{prop:sp-events}, which uses the locality and validity lemmas, shows that the links change $O(N)$ times in expectation.
\item \tref{Section}{sec:sp-total} combines these into $\E R=O(N)$ and $\E\mathcal A=O(NJ)$, and hence into the expected time $O(Nz)$.
\end{itemize}
The proof of \tref{Theorem}{thm:arb-det} in \tref{Sections}{sec:ar-rounds} and~\ref{sec:ar-det} uses only \tref{Sections}{sec:pre-model}--\ref{sec:pre-external}. The proof of \tref{Theorem}{thm:arb} reuses the shortest-path proof as listed in \tref{Table}{tab:ar-reuse}.

\section{The Recursive Search and Its Exactness}\label{sec:sp-search}

This section specifies the recursive search: the states of the vertices, the contract of a call, the rule by which a call may set vertices aside, and the schedule of a call. It proves that every settled value is the exact rank, for every outcome of the random choices (\tref{Lemmas}{lem:sp-frontier} and~\ref{lem:sp-bounded}), and it bounds the settlements of a call and the seeds of all calls~\eqref{eq:sp-partial}. Every later section relies on this contract: the queues of \tref{Section}{sec:sp-queues} implement the choice of subcells, and \tref{Sections}{sec:sp-links}--\ref{sec:sp-entries} implement the grouping of offers and the reservations, which may be arbitrarily poor without affecting correctness. We use the ranks and cells of \tref{Section}{sec:pre-ranks} and the parameters of \tref{Lemma}{lem:pre-params}. The recursion over cells with partial returns adapts the bounded multi-source recursion of Duan, Mao, Mao, Shu and Yin~\cite{DuanMMSY25}.

\subsection{The Call Contract}\label{sec:sp-search-contract}

\paragraph{Offers and states.}
Every unsettled physical vertex $v$ keeps its current \emph{offer}, the least among the initial source key (if $v=s_0$) and the values $\delta'(u)+c(uv)$ over its settled in-neighbors $u$, where $\delta'(u)$ is the value fixed at the settlement of $u$; the offer is $\infty$ if there is none. To \emph{settle} $v$ is to fix its current offer as its value $\delta'(v)$, to remove $v$ from further service, and to scan every outgoing physical arc $vu$ whose head is unsettled, offering $\delta'(v)+c(vu)$ to $u$; offers are updated immediately at scans. The initial offer of the source copy is $Z+s_0$. We show below that $\delta'(v)=\delta(v)$ for every settled $v$; then every finite offer is the key of a walk, hence an upper bound on the rank of its vertex.

At every time a physical vertex is \emph{settled}, \emph{reserved} by an open call, or \emph{live}, that is, neither settled nor reserved. Live vertices include those without a finite offer. Reserved vertices still receive offers but take no part in the queues. A vertex \emph{dies} when it stops being live. Every live finite offer is a separate leaf in the forest of \tref{Section}{sec:sp-search-routing}. When the offer of a live vertex decreases, a fresh leaf replaces the old one; a tie at one head needs no change. A reservation removes the offer leaf of the vertex, and a release restores the current offer with a fresh leaf if it is finite.

\paragraph{Calls.}
A call at level $i$ handles a cell $[L,B)$. Its \emph{seeds} are the live finite offers below $B$; offers of reserved vertices are not seeds. A call may be entered only under the following conditions:
\begin{enumerate}[label=(E\arabic*)]
\item\label{it:sp-e1} it has at most $A_i$ seeds;
\item\label{it:sp-e2} every live rank is at least $L$.
\end{enumerate}
A call may change offers anywhere, by scanning settled vertices, and it never settles a vertex reserved by an ancestor. It returns a \emph{cut} $\theta\in[L,B]$ with the following properties:
\begin{enumerate}[label=(R\arabic*)]
\item\label{it:sp-r1} after the return, no live rank is below $\theta$;
\item\label{it:sp-r2} the call has settled only vertices of rank below $\theta$, each with its exact rank;
\item\label{it:sp-r3} the call has released all vertices that it reserved and did not settle;
\item\label{it:sp-r4} if $\theta<B$, the call has settled at least $H_i$ vertices.
\end{enumerate}
The call is \emph{full} if $\theta=B$ and \emph{partial} otherwise. Settlements made by nested calls count toward the settlements of a call. The root call handles $[0,U)$ at level $h$; when it is entered, the only finite offer is that of the source, so it has one seed, and $A_h\ge1$ by \tref{Lemma}{lem:pre-params}(d).

\paragraph{Reservations.}
The following rule is the only permission that the grouping machinery of later sections needs from the search. At its entry, a call at a positive level $i$ on a cell of width $W$ may set aside, one after another, disjoint sets of live vertices, provided that
\begin{equation}\label{eq:sp-reserve}
 c(e)\ge W\quad\text{for every arc $e$ from the set to a vertex that is still live and outside the set.}
\end{equation}
Arcs into sets reserved earlier are not restricted. Every set has at most $J^{10}$ vertices, and the total number of vertices reserved at one entry is at most $J^{100}$ times the number of seeds of the call. \tref{Section}{sec:sp-regions} shows how the algorithm checks~\eqref{eq:sp-reserve} on the actual graph, so a reservation never depends on a cached or random quantity.

\begin{lemma}[Frontier]\label{lem:sp-frontier}
Suppose that every settlement so far was exact, and that every open reservation was made by the rule~\eqref{eq:sp-reserve} at a time when all live ranks were at least the floor of the reserving call. Let $[L,B)$ be a cell contained in the cell of every call that holds an open reservation. Then for every $\xi\le B$, some live vertex has rank below $\xi$ if and only if some live vertex has offer below $\xi$, and then the least such rank equals the least such offer.
\end{lemma}

\begin{proof}
Let $v$ be live with $\delta(v)<B$, and let $\Upsilon$ be a simple path from $s_0$ to $v$ of key $\delta(v)$ (\tref{Lemma}{lem:pre-ranks}(c)). Every prefix of $\Upsilon$ attains the rank of its last vertex, since otherwise replacing it would lower the key at $v$. The \emph{last unsettled suffix} of $\Upsilon$ consists of the vertices after the last settled vertex of $\Upsilon$, or of all of $\Upsilon$ if $\Upsilon$ has no settled vertex.

\begin{claim}\label{cl:sp-suffix-live}
Every vertex of the last unsettled suffix of $\Upsilon$ is live.
\end{claim}

\begin{proof}
Suppose not, and let $y$ be the last reserved vertex of the suffix. Since $v$ is live, $y\ne v$; let $x$ be the vertex after $y$ on $\Upsilon$. Then $x$ is unsettled and not reserved, so it is live. Let $y$ belong to a set reserved by a call on a cell $[L_y,B_y)$ of width $W_y$, at time $\tau_y$. We show that $x$ was live and outside the set of $y$ at time $\tau_y$.
\begin{itemize}
\item $x$ was not settled at $\tau_y$, since settlement is permanent and $x$ is unsettled now.
\item $x$ is not in the set of $y$. That set is still open, since $y$ is still reserved, and members of an open set are only settled during the closure of their call or released at its end; so a member would now be reserved or settled.
\item $x$ was not reserved at $\tau_y$ in another set. Every set that was open at $\tau_y$ belongs to the call of $y$ or to one of its ancestors. The call of $y$ is open, since $y$ is reserved, so all its ancestors are open, and a set is released only at the closure of its own call. Hence every such set is still open, and $x$ would now be reserved or settled.
\end{itemize}
Thus the arc $yx$ was tested by~\eqref{eq:sp-reserve}, and $c(yx)\ge W_y$. At time $\tau_y$ the vertex $y$ was live, so $\delta(y)\ge L_y$ by hypothesis. Since $\Upsilon$ is a shortest path, $\delta(x)=\delta(y)+c(yx)\ge L_y+W_y=B_y\ge B$, because $[L,B)$ is contained in $[L_y,B_y)$. By positivity of $c$, $\delta(v)\ge\delta(x)\ge B$, a contradiction.
\end{proof}

Let $x_1$ be the first vertex of the last unsettled suffix. By the claim, $x_1$ is live. If $x_1=s_0$, its offer is $Z+s_0=\delta(s_0)$. Otherwise $x_1$ follows a settled vertex $u$ on $\Upsilon$, whose value is $\delta(u)$; when $u$ was settled, $x_1$ was unsettled and received the offer $\delta(u)+c(ux_1)=\delta(x_1)$. Since every finite offer is the key of a walk, the offer of $x_1$ equals $\delta(x_1)\le\delta(v)$. We call such an offer \emph{exact}.

Now let $\xi\le B$. If some live $v$ has $\delta(v)<\xi$, then $x_1$ is live with offer $\delta(x_1)\le\delta(v)<\xi$; hence the least live offer below $\xi$ is at most the least live rank below $\xi$. Conversely, a live vertex with a finite offer below $\xi$ has rank at most that offer, since the offer is the key of a walk; hence the least live rank below $\xi$ is at most the least live offer below $\xi$. Both directions and the equality of the minima follow. In particular, if all live offers are infinite, no live rank is below $B$. The argument also covers a reserved source copy.
\end{proof}

Under the hypotheses of the lemma, a live vertex whose offer is least among the live offers below $B$ has offer equal to its rank, since its rank is at most its offer and at least the least live rank below $B$. This justifies the Dijkstra steps of the search and the skipping of subcells without live offers. It also shows why the reservations of an ancestor need not be resolved before a descendant proceeds.

\subsection{The Algorithm and Its Induction}\label{sec:sp-search-induction}

A call at level $i$ on the cell $[L,B)$ proceeds as in \tref{Algorithm}{alg:sp-call}. It maintains a \emph{position} $\hat L$, initially $L$.

\begin{algorithm}[htbp]
\caption{A call at level $i$ on the cell $[L,B)$}\label{alg:sp-call}
\begin{algorithmic}[1]
\State $\hat L\gets L$
\If{$i=0$}\Comment{level zero: Dijkstra's algorithm}
  \While{a live offer below $B$ remains and fewer than $H_0$ settlements have been made}\label{alg:sp-call-dijkstra}
    \State settle a live vertex of least offer below $B$
  \EndWhile
  \State $\theta\gets$ the least live offer capped at $B$ ($B$ if no live offer is below $B$)
\Else\Comment{positive level}
  \State perform the preparation of \tref{Section}{sec:sp-search-schedule}, which may reserve sets by~\eqref{eq:sp-reserve}
  \While{fewer than $H_i$ settlements have been made and a live offer below $B$ remains}\label{alg:sp-call-loop}
    \State $[L',B')\gets$ a proper subcell of $[L,B)$ within $[\hat L,B)$ that contains the least live offer and has at most $A_{i-1}$ seeds
    \State skip the gap $[\hat L,L')$
    \If{$B'=L'+1$}
      \State settle the unique live vertex whose offer is $L'$; $\hat L\gets B'$\Comment{unit step}
    \Else
      \State $\hat L\gets$ the cut returned by a call at level $i-1$ on $[L',B')$
    \EndIf
  \EndWhile
  \If{no live offer below $B$ remains}
    \State $\theta\gets B$
  \Else
    \State $\theta\gets\hat L$
  \EndIf
  \State let $X_1,\dots,X_g$ be the sets reserved by this call, in the order of reservation\Comment{closure}\label{alg:sp-call-closure}
  \For{$j=g,g-1,\dots,1$}
    \While{some unsettled member of $X_j$ has offer below $\theta$}
      \State settle an unsettled member of $X_j$ of least current offer
    \EndWhile
  \EndFor
  \State release all members of $X_1,\dots,X_g$ that remain unsettled\label{alg:sp-call-release}
\EndIf
\State \Return $\theta$
\end{algorithmic}
\end{algorithm}

At level zero the call runs Dijkstra's algorithm on the live offers below $B$ (\tref{line}{alg:sp-call-dijkstra}): it repeatedly settles a live vertex of least offer below $B$, and it stops when no live offer below $B$ remains, with $\theta=B$, or after $H_0$ settlements, with $\theta$ the least live offer capped at $B$. At a positive level the call performs the preparation of \tref{Section}{sec:sp-search-schedule} and then the loop of \tref{line}{alg:sp-call-loop}, whose subcells are chosen by the queues of \tref{Section}{sec:sp-queues}; a subcell with $B'=L'+1$ is handled by a \emph{unit step}. The seed bound $A_{i-1}$ of the chosen subcells is guaranteed by the resets of the front buffer (\tref{Section}{sec:sp-queues-front}), and the lemma below assumes only this bound. When the loop ends, the call performs the \emph{closure} (\tref{lines}{alg:sp-call-closure}--\ref{alg:sp-call-release}): for $j=g,g-1,\dots,1$ it repeatedly takes an unsettled member of $X_j$ of least current offer and settles it if its offer is below $\theta$, and it stops processing $X_j$ when no unsettled member has offer below $\theta$. Settlements during the closure scan as usual, updating every unsettled head, including members of other sets. Members that remain unsettled stay reserved until all sets are processed; then they are all released.

\begin{lemma}[Bounded search]\label{lem:sp-bounded}
For every choice of reservations permitted by~\eqref{eq:sp-reserve} and of subcells obeying the seed bounds, every call satisfies the contract~\ref{it:sp-r1}--\ref{it:sp-r4}. It settles precisely the vertices that were live at its entry and have ranks in $[L,\theta)$, including those it reserved. A call at level $i$ settles at most $2H_i$ vertices.
\end{lemma}

\begin{proof}
We prove the following statement by induction on the level $i$. Consider a call $C$ at level $i$ on $[L,B)$ that is entered under~\ref{it:sp-e1} and~\ref{it:sp-e2}, at a time when
\begin{enumerate}[label=(H\arabic*)]
\item\label{it:sp-h1} every settlement so far was exact, and
\item\label{it:sp-h2} every open reservation belongs to a strict ancestor of $C$ and was made by the rule~\eqref{eq:sp-reserve} at a time when all live ranks were at least the floor of the reserving call.
\end{enumerate}
Then $C$ satisfies the assertions of the lemma, and at its return~\ref{it:sp-h1} holds and every open reservation belongs to a strict ancestor of $C$; these reservations are those that were open at the entry of $C$, since ancestors reserve only at their own entries and release only at their own ends.

During $C$ we maintain the following \emph{running invariant}: \ref{it:sp-h1} holds, and every open reservation belongs to $C$ or to a strict ancestor of $C$ and was made by the rule~\eqref{eq:sp-reserve} at a time when all live ranks were at least the floor of the reserving call. We claim that it holds at every time of $C$ outside of child calls. It holds after the preparation: the reservations of $C$ are made at its entry, one after another, and at each of them all live ranks are at least $L$ by~\ref{it:sp-e2}, since the vertices that are live then were live at the entry. Outside of child calls the running invariant gives the hypotheses of \tref{Lemma}{lem:sp-frontier} for the cell $[L,B)$, since the cells of $C$ and of its ancestors contain $[L,B)$. Consider a child $C'$ of $C$ at level $i-1$. It is entered under~\ref{it:sp-e1} and~\ref{it:sp-e2} (\tref{Claim}{cl:sp-loop}). At its entry every open reservation belongs to $C$ or to a strict ancestor of $C$, that is, to a strict ancestor of $C'$, so $C'$ is entered with~\ref{it:sp-h1} and~\ref{it:sp-h2}, and the induction hypothesis applies to it. While $C'$ runs, $C'$ and its descendants hold transient reservations; the running invariant is not claimed then. At the return of $C'$, \ref{it:sp-h1} holds and every open reservation belongs to a strict ancestor of $C'$, that is, to $C$ or to a strict ancestor of $C$; these are the reservations that were open at the entry of $C'$, so the running invariant holds again. Settlements made by $C$ outside of its children are exact by \tref{Claims}{cl:sp-loop} and~\ref{cl:sp-closure} below, and $C$ reserves only at its entry and releases only at its end, after which only the reservations of strict ancestors of $C$ remain open. This gives the assertion at the return of $C$. The base case $i=0$ is the same argument without children and without reservations.

\begin{claim}\label{cl:sp-loop}
During the loop, outside of child calls, every live rank is at least $\hat L$, and every settlement is exact.
\end{claim}

\begin{proof}
Initially $\hat L=L$ and the claim is~\ref{it:sp-e2}; at level zero, $\hat L$ stays $L$ and the Dijkstra steps are exact by the remark after \tref{Lemma}{lem:sp-frontier}. At a positive level, suppose the claim holds before a step, and let $[L',B')$ be the next subcell. Since the least live offer lies in $[L',B')$, no live offer is below $L'$, and \tref{Lemma}{lem:sp-frontier} with $\xi=L'$ shows that no live rank is below $L'$. Thus the child satisfies~\ref{it:sp-e2}, and~\ref{it:sp-e1} holds by the choice of the subcell; its cell is nested in $[L,B)$. By induction the child returns a cut $\theta'$ with no live rank below $\theta'$, and its settlements are exact; we set $\hat L=\theta'$. In a unit cell $[L',L'+1)$, the least live offer is $L'$, and by \tref{Lemma}{lem:pre-ranks}(d) it belongs to a unique vertex. By the remark after \tref{Lemma}{lem:sp-frontier}, the offer equals the rank, so the settlement is exact. No other live vertex has rank $L'$, since ranks at different vertices differ, and offers created by the scan exceed $L'$ by positivity; so every live rank is at least $L'+1=\hat L$ afterwards.
\end{proof}

\emph{Progress.} Every child is called on a subcell that contains a live offer, so it has a seed. If it returns in full, every head of an entry seed has rank at most its offer, hence below its ceiling $B'$; by~\ref{it:sp-r1} and~\ref{it:sp-r3} of the child, and since no ancestor reserves during the child, that head is settled at the return. If the child returns partially, it settles at least $H_{i-1}\ge1$ vertices. A unit step settles one vertex. Hence every step settles a vertex, and the loop terminates. At the end of the loop no live rank is below $\theta$: if $\theta=\hat L$ this is \tref{Claim}{cl:sp-loop}, and if no live offer below $B$ remains, \tref{Lemma}{lem:sp-frontier} with $\xi=B$ shows that no live rank is below $B=\theta$. At level zero, \tref{Lemma}{lem:sp-frontier} with $\xi=\theta$ shows that no live rank is below $\theta$, also when no live offer exists.

\begin{claim}\label{cl:sp-closure}
During the closure, when $X_j$ is processed, every settlement is exact, and processing of $X_j$ stops exactly when no unsettled member of $X_j$ has rank below $\theta$.
\end{claim}

\begin{proof}
No vertex becomes live during the closure, since releases happen only at its end, and ranks do not change; so every live rank remains at least $\theta$. By reverse induction on $j$, every unsettled member of a set $X_{j'}$ with $j'>j$ has rank at least $\theta$.

Let $v$ be an unsettled member of $X_j$ with $\delta(v)<\theta$, of least rank among them, and let $\Upsilon$ be a simple path from $s_0$ of key $\delta(v)$. Every vertex of $\Upsilon$ has rank at most $\delta(v)<\theta$. We show that the last unsettled suffix of $\Upsilon$ lies in $X_j$. A vertex of the suffix is unsettled and not live, since its rank is below $\theta$; reservations of descendants have been released; so it is reserved by this call or by an ancestor.

\emph{No vertex of the suffix is reserved by an ancestor.} Otherwise let $y$ be the last such vertex, reserved by an ancestor on a cell $[L_a,B_a)$ of width $W_a$ at time $\tau_a$, and let $x$ be the next vertex; $x$ exists, since $v$ is reserved by this call, and $x$ is in a set of this call. Hence $x$ was live at the entry of this call. As in the proof of \tref{Claim}{cl:sp-suffix-live}, $x$ was live and outside the set of $y$ at time $\tau_a$: it was not settled then; it is not in the set of $y$, since by the reservation rule a call reserves only at its own entry, so that set was reserved at the entry of the ancestor, before the entry of this call, and has stayed open since, whereas $x$ was live at the entry of this call; and every other set open at $\tau_a$ belongs to an ancestor of this call and is still open, so $x$ would have been reserved at the entry of this call. Thus $c(yx)\ge W_a$ by~\eqref{eq:sp-reserve}, and $\delta(x)\ge\delta(y)+W_a\ge L_a+W_a=B_a\ge B\ge\theta$, a contradiction.

\emph{Steps go only to earlier sets.} Let $yx$ be an arc of the suffix with $y\in X_{j_1}$ and $x\in X_{j_2}$ for sets of this call with $j_1<j_2$. The vertex $x$ was live at the entry of this call, the sets were chosen in order among vertices live at that entry and are disjoint, and $X_{j_2}$ was reserved after $X_{j_1}$; so $x$ was live and outside $X_{j_1}$ when $X_{j_1}$ was reserved. Thus $c(yx)\ge W$ and $\delta(x)\ge\delta(y)+W\ge L+W=B\ge\theta$, since $\delta(y)\ge L$ by~\ref{it:sp-e2}. This contradicts $\delta(x)<\theta$.

Hence along the suffix the indices of the sets do not increase, and since the suffix ends at $v\in X_j$, all its vertices lie in sets $X_{j'}$ with $j'\ge j$. A vertex in $X_{j'}$ with $j'>j$ would be an unsettled member of a processed set with rank below $\theta$, which is impossible. So the suffix lies in $X_j$. Its first vertex $x_1$ has an exact offer $\delta(x_1)\le\delta(v)$, by the argument in the proof of \tref{Lemma}{lem:sp-frontier}; if $x_1$ follows a vertex settled during the closure, that settlement scanned the arc into $x_1$.

Now let the least offer among the unsettled members of $X_j$ be attained at $v'$. If it is below $\theta$, then $\delta(v')$ is below $\theta$, so $\delta(v')\ge\delta(v)\ge\delta(x_1)$, which is the offer of $x_1$ and therefore at least the offer of $v'$; since the offer of $v'$ is at least $\delta(v')$, all these are equal and the settlement of $v'$ is exact. If no unsettled member of $X_j$ has rank below $\theta$, no offer in $X_j$ is below $\theta$, since offers bound ranks from above; and if some member has rank below $\theta$, the member $x_1$ above has offer below $\theta$. So processing stops exactly as claimed.
\end{proof}

\emph{The contract.} After the closure, the unsettled members of all sets have rank at least $\theta$, and they are released; together with the end of the loop this gives~\ref{it:sp-r1}, and the release gives~\ref{it:sp-r3}. Every settlement is exact by \tref{Claims}{cl:sp-loop} and~\ref{cl:sp-closure}. At a positive level, descendants settle only below their own cuts, which do not exceed the position and hence $\theta$; unit steps settle below the position; the closure settles only below $\theta$. At level zero the position stays $L$, and we argue directly. The values settled by the Dijkstra steps increase: when a vertex is settled with value $x$, its offer is least among the live offers below $B$, every other live offer differs from $x$ since keys at different vertices are different (\tref{Lemma}{lem:pre-ranks}(d)), and every offer created later by a scan is a settled value plus a positive perturbed length. Hence after the last Dijkstra step every live offer is strictly larger than every settled value, and so is $B$; thus every settled value is below the capped next key $\theta$. This gives~\ref{it:sp-r2}, and~\ref{it:sp-r1} at level zero was shown above by \tref{Lemma}{lem:sp-frontier}. The call never settles a vertex reserved by an ancestor, since its Dijkstra steps and unit steps settle live vertices and its closure settles only its own sets. If $\theta<B$, the loop ended after at least $H_i$ settlements, which is~\ref{it:sp-r4}. This holds also when some reservations were speculative, that is, when the grouping that suggested them was poor.

\emph{Settled vertices.} Let $Q$ be the set of vertices that are live or reserved by $C$. At the entry of $C$, before its reservations, $Q$ is the set of live vertices, and the reservations of $C$ do not change $Q$. Outside of child calls, $Q$ changes only by the settlements made by $C$ itself, since ancestors neither reserve nor release during $C$ and $C$ releases only at its end. Compare $Q$ just before and just after a child $C'$. By induction, $C'$ settles only vertices that were live at its entry, which lie in $Q$. Every vertex reserved by $C'$ or by one of its descendants was live, hence in $Q$, when it was reserved, and at the return of $C'$ it is settled or live again, since then only reservations of $C$ and of its strict ancestors are open. Hence $Q$ after the return of $C'$ is $Q$ before it minus the vertices settled during $C'$. Thus every vertex settled during $C$ was in $Q$ at the entry of $C$, that is, live at the entry. Conversely, a vertex live at the entry with rank in $[L,\theta)$ is not live at the return by~\ref{it:sp-r1}, not reserved by this call or a descendant by~\ref{it:sp-r3}, and not reserved by an ancestor, since ancestors reserve only at their entries; so it is settled. Every settled vertex has rank at least $L$ by~\ref{it:sp-e2} and below $\theta$ by~\ref{it:sp-r2}. At the closure the live ranks outside the sets of the call are fixed and at least $\theta$.

\begin{claim}[Order of floors]\label{cl:sp-search-floors}
The floors of successive preparations never decrease in chronological order, and the intervals $[L,\theta)$ handled by calls are nested or disjoint, with siblings disjoint. Every preparation that starts after the settlement of a vertex has its floor above the rank of that vertex.
\end{claim}

\begin{proof}
We use the contract for all calls, which is proved above. Positions never decrease: a unit step increases the position, and after a child returns the position becomes its cut $\theta'\ge L'\ge\hat L$. A child is opened on a subcell within $[\hat L,B)$ of its parent, its cut is at most its ceiling, and its cut becomes the position of the parent, which is at most the cut of the parent, since that cut is the final position or $B$. Hence every call has its interval $[L',\theta')$ inside the interval $[\hat L,\theta)$ of its parent, a later sibling has its floor at least the cut of an earlier one, and the floor of every call is at least the floor of each of its ancestors and at most its own cut. By induction over the depth, the floor of every call in the subtree of a call $C_1$ is at most the cut of $C_1$. These facts give the second assertion.

For the first assertion, let the preparation of a call $D_1$ precede that of a call $D_2\ne D_1$. A preparation is made at the entry of its call, so $D_2$ is not an ancestor of $D_1$. If $D_2$ is a descendant of $D_1$, its floor is at least that of $D_1$. Otherwise let $A$ be the least common ancestor of $D_1$ and $D_2$, and let $A_1\ne A_2$ be the children of $A$ that contain $D_1$ and $D_2$ in their subtrees. Children of one call are executed one after another, and the preparation of $D_1$, made while $A_1$ is open, precedes that of $D_2$, made while $A_2$ is open; so $A_1$ returns before $A_2$ is opened. Hence the floor of $D_1$ is at most the cut of $A_1$, which is at most the position of $A$ when $A_2$ is opened, which is at most the floor of $A_2$ and hence of $D_2$.

For the last assertion, let $v$ be settled by a call $C$, that is, in a unit step, a Dijkstra step or the closure of $C$ itself, and let $D$ be a call whose preparation starts later. Then $D$ is neither $C$ nor an ancestor of $C$, since the preparation of such a call is made at its entry, before the settlement. Let $A$ be the least common ancestor of $C$ and $D$.
\begin{itemize}
\item If $A=C$, then $D$ is a strict descendant of $C$ that is opened after the settlement of $v$ by $C$ itself. A Dijkstra step or a closure opens no later call of $C$, so the settlement is a unit step, after which the position of $C$ is $\delta(v)+1$. The child of $C$ that contains $D$ in its subtree is opened later at a position at least $\delta(v)+1$, and the floor of $D$ is at least the floor of that child.
\item Otherwise $A$ is a strict ancestor of $C$. Let $A_C\ne A_D$ be the children of $A$ that contain $C$ and $D$ in their subtrees; $A_D$ is a call, since $D$ lies in its subtree. The settlement of $v$ occurs while $A_C$ is open, and the preparation of $D$ while $A_D$ is open, so as above $A_C$ returns before $A_D$ is opened. The vertex $v$ is counted among the settlements of $A_C$, so $\delta(v)$ is below the cut of $A_C$ by~\ref{it:sp-r2}. When $A_D$ is opened, the position of $A$ is at least this cut, so the floor of $A_D$, and hence that of $D$, exceeds $\delta(v)$.
\end{itemize}
In both cases the floor of $D$ exceeds $\delta(v)$.
\end{proof}

\emph{Size.} At level zero the call stops after at most $H_0$ settlements. Let $0<i<h$. Just before the last child or unit step of the loop, if there is one, fewer than $H_i$ vertices have been settled, since otherwise the loop would have stopped. The last child settles at most $2H_{i-1}$ vertices by induction, and a unit step settles one. After the loop only the closure of this call settles further vertices, at most the number of reserved vertices, which is at most $J^{100}A_i$ by the reservation rule and~\ref{it:sp-e1}. Hence the call settles at most
\[
 H_i-1+2H_{i-1}+J^{100}A_i\le2H_i ,
\]
since $H_{i-1}=H_i^{1/\psi}\le H_i/4$ by \tref{Lemma}{lem:pre-params}(a) and $J^{100}A_i\le J^{100}H_i2^{-J^{1100}}\le H_i/2$. The root settles at most $N<2H_h$ vertices, even with the truncation $H_h=4N$. Since its quota $4N$ exceeds $N$, its loop ends only when no live offer remains below $U$; so the root returns in full and settles every vertex of finite rank, which by \tref{Lemma}{lem:pre-ranks} is every vertex reachable from $s_0$.
\end{proof}

\paragraph{Seeds.}
If a vertex belongs to the settlement sets of two calls, the two calls are comparable by ancestry, since a vertex is settled once and is counted in the call that settles it and in all its ancestors. Later sections use this to turn chronological order into depth order. In particular, the settlement sets of the calls at one level are disjoint. A partial call at level $i$ settles at least $H_i$ vertices, so there are at most $N/H_i$ partial calls at level $i$, each with at most $A_i\le H_i2^{-J^{1100}}$ seeds; the root is never partial. Summing over the levels,
\begin{equation}\label{eq:sp-partial}
 \sum_{\text{partial calls}}\#\text{seeds}\ \le\ (h+1)N2^{-J^{1100}}\ =\ O\bigl((NJ/z)\,2^{-J^{1100}}\bigr).
\end{equation}
The heads of the seeds of a full call are settled by its return, as shown in the proof of \tref{Lemma}{lem:sp-bounded}, and distinct seeds have distinct heads; so the seeds of full calls at one level number at most $N$. With $h+1=O(J/z)$ levels (\tref{Lemma}{lem:pre-params}(b)), all calls together have $O(NJ/z)$ seeds, for every outcome of the random choices. The number of unit steps is at most $N$.

\subsection{The Schedule of a Call}\label{sec:sp-search-schedule}

This listing is a map of \tref{Sections}{sec:sp-queues}--\ref{sec:sp-entries}; its terms are defined there, and it may be skipped on first reading. It summarizes the interfaces between the search and the later sections and refines \tref{Algorithm}{alg:sp-call} without changing its decisions. Throughout, whenever an offer changes, the stored forest and the queue handles are updated, except that a reserved vertex keeps only its scalar offer. A global settlement counter measures the work returned by a child in constant time. Initially there are only the ports of the ordinary vertices with their fixed wiring (\tref{Section}{sec:sp-links}), no links, no flags, and one finite offer, at the source.

\tref{Algorithm}{alg:sp-schedule} lists the schedule. Its steps are grouped into five stages, (S1) to (S5).

\begin{algorithm}[htbp]
\caption{The schedule of a call}\label{alg:sp-schedule}
\begin{algorithmic}[1]
\Statex \emph{(S1) Opening.}
\State open a frame on the transferred tree minima
\If{the depth of the call begins a band}
  \State start a new directory (\tref{Section}{sec:sp-cache})
\EndIf
\If{the call is at level zero}
  \State run the Dijkstra steps of \tref{Algorithm}{alg:sp-call} on individual offers (\tref{Section}{sec:sp-queues-local})
  \State $\theta\gets$ the least live offer capped at $B$; go to the export in (S5)
\EndIf
\Statex \emph{(S2) Preparation against a frozen state.}
\State freeze the current successor system\label{alg:sp-schedule-freeze}
\State mark the paths of the seeds, extend the traces and pack the resulting forest (\tref{Section}{sec:sp-links}),
\Statex \hspace{\algorithmicindent}saving the cycle reports and stop reports
\State read the required cache data, perform the flag walks and validate the proposed changes
\Statex \hspace{\algorithmicindent}(\tref{Sections}{sec:sp-cache}--\ref{sec:sp-validity}), all against the frozen state
\Statex \emph{(S3) Commitment.}
\State commit the successful cycle operations and the corrections of ports
\State install the proposed links
\State perform the maintenance of final regions and the final assignments (\tref{Section}{sec:sp-regions})
\State make the checked reservations
\State issue the remaining tree minima to the appropriate frames\label{alg:sp-schedule-issue}
\Statex \emph{(S4) Visits.}
\While{fewer than $H_i$ settlements have been made and a live offer below $B$ remains}
  \State take the next nonempty proper subcell (\tref{Section}{sec:sp-queues-front})
  \State settle its unit key or open a recursive frame on it
  \State process any residuals returned by a child before continuing (\tref{Section}{sec:sp-queues})
\EndWhile
\Statex \emph{(S5) Return.}
\State fix the cut: $\theta\gets B$ if no live offer below $B$ remains, and $\theta\gets\hat L$ otherwise
\State process the reserved sets in reverse order
\State release the unresolved members
\State export the residual minima
\end{algorithmic}
\end{algorithm}

The loop condition of (S4) and the choice of the cut in (S5) are those of \tref{Algorithm}{alg:sp-call}; in particular the cut is $B$ when no live offer below $B$ remains, also if the quota is reached at the same time. Stale records do not show that a live offer remains: \tref{Section}{sec:sp-queues-front} decides the condition by continuing to load and discard stale records until a valid record below $B$ is found or the structures of the frame are exhausted. When the quota has been reached, this test advances only a separate cursor and leaves the position unchanged, so that a cut $\theta=\hat L$ is the position after the last child or unit step, as in \tref{Algorithm}{alg:sp-call}; at level zero the cut is the capped next key in both listings. All tests of (S2) use the cap $T$ of the current cell. No vertex is settled in steps (S2) and (S3), that is, in \tref{lines}{alg:sp-schedule-freeze}--\ref{alg:sp-schedule-issue}. In (S4), every settlement removes the corresponding auxiliary nodes and scans the physical arcs immediately, and new offers at a reserved vertex can still improve its scalar offer. In (S5), the learned forest and its views are kept across returns, and reservations and scalar offers owned by earlier frames remain with their owners.

Empty cells and untouched vertices need no initialization per call. A reserved set stores a list of its members for the closure, and every member keeps a pointer to its set.

\subsection{Queue Interface and Routing by Ceiling}\label{sec:sp-search-routing}

\paragraph{Records.}
The live finite offers are leaves of a forest on auxiliary nodes, with one separate leaf for each live finite offer (\tref{Section}{sec:sp-links}). Between preparations, and hence at every transfer, each tree has at most $2k\le J^{30}$ nodes by the packing rule of \tref{Section}{sec:sp-links}. A queue \emph{record} is the least offer of one tree that contains offers. When the set of offers of a tree changes, its old record is canceled and a new one is issued. A cancellation changes a validity bit through a handle, and every new record has a new identity even when its key is unchanged; export and relocation may preserve identity and validity. A record belongs to the innermost open interval that contains its key. On descent, the records inside the subcell are transferred to the child. All seeds of the child lie in the transferred trees, although some offers of these trees may be larger than its ceiling.

\paragraph{Why trees move on their minima.}
Consider a frame about to be opened on a cell $[L',B')$. All live offers are at least $L'$, by \tref{Lemma}{lem:sp-frontier} and the choice of the cell. Hence a tree contains an offer in $[L',B')$ exactly when its minimum lies there. All these minima were available in the parent, which was then the innermost open interval containing them. At any later split of a tree, the resulting minima are routed afresh. During a visit, a new valid record sent past the innermost frame is at least its ceiling. After the closure of the frame, the remaining minima in it, including those of vertices released below its ceiling, are at least its cut $\theta'$ and are exported together; after a full return this export is empty. A unit step consumes its record, whose head is the unique possible one by \tref{Lemma}{lem:pre-ranks}(d), and its deletion reissues the minimum of any surviving part of the tree in the usual way.

\paragraph{Routing by ceiling.}
New records are routed by a small ordered set of the ceilings of the open frames, at most $h+1$ of them, kept in a set of \tref{Theorem}{thm:pre-sets}. At every routing time no live offer is below the position of the innermost frame, and the ceilings of the open frames do not decrease from the innermost frame outward. Hence the innermost open interval that contains a key is that of the first frame whose ceiling is strictly greater than the key, where frames with equal ceilings are ordered with deeper frames first. Inside a Dijkstra search or a closure, a closing frame is ignored temporarily for keys beyond it, and its local outputs are collected before export. In particular, an offer below the advancing position that belongs to a reserved vertex is kept off all queues. During an atomic change, routing uses the final state. No separate frame is opened for a unit step. At a closure, releases happen after all scans, and the residual records are routed upward; the same rule applies when a record outside the current call is replaced. By this procedure, no record of an enclosing interval below the current ceiling is left behind.

\paragraph{Preparations and base calls.}
A preparation receives exactly the trees that contain a seed. It changes the forest and issues fresh records for the trees that contain the remaining seeds, even if they are unchanged; the analysis charges both the visits of the input trees and these initializations. A call at level zero lists its actual seeds by descending a balanced tree that stores subtree minima, in $O(z)$ time per reported seed. During its Dijkstra search it uses the individual offers locally, keeping the forest updated and collecting the current local tree records for export when needed. A record transferred to the call is suspended while its individual seeds are in use. On a change of the forest, records outside the call are issued normally, and local records are suppressed until export, since all current offers below the ceiling are already tracked individually. A suspended record all of whose local seeds have been removed has been handled by these removals. There is no descent at level zero. During base processing, the handle of a local individual entry is kept at its offer leaf, independently of the handle of the tree. At export, the remaining local entries are enumerated, the tree of each is looked up, and its minimum is emitted once, using a stamp of the frame. This suffices even if a suspended tree has separated into several pieces: every piece without a local entry either has no offers or is already represented outside. All other queue work is charged in \tref{Section}{sec:sp-queues}.

\section{Integer Queues}\label{sec:sp-queues}

This section implements the queue interface of \tref{Section}{sec:sp-search-routing} and proves its cost bound, \tref{Lemma}{lem:sp-queue}. The recursive search of \tref{Section}{sec:sp-search} needs, at every open call, the records of the trees whose least offers lie in the call's cell; at a positive level it needs these records in batches, divided into the subcells that are visited next, and at level zero it needs individual offers in increasing order. The proof of \tref{Theorem}{thm:main} in \tref{Section}{sec:sp-total} combines the lemma with the number of records issued, which the later sections bound. We use the call contract and the seed bounds of \tref{Lemma}{lem:sp-bounded} and \eqref{eq:sp-partial}, the parameters of \tref{Lemma}{lem:pre-params}, and the external results \tref{Theorems}{thm:pre-split} and~\ref{thm:pre-sets}.

Throughout this section a \emph{record} is an entry of a queue structure that stands for the least offer of one tree, as in \tref{Section}{sec:sp-search-routing}. A record is \emph{valid} until it is canceled through its handle, and \emph{stale} afterwards; stale records are removed lazily. The \emph{frame} of an open call is the queue structure of that call. Its \emph{position} is the position $\hat L$ of the call (\tref{Section}{sec:sp-search-induction}), the floor of the interval that remains to be processed. At a positive level the position advances from $L$, and the cut of a partial return is the final position; at level zero the position stays $L$, and the cut is the capped next key. In both cases the records left in the frame at a partial return lie at or above the cut.

\begin{lemma}[Cost of the queue interface]\label{lem:sp-queue}
Consider an execution of the search of \tref{Section}{sec:sp-search} in which every tree has at most $J^{30}$ nodes at every transfer and every vertex is reserved at most once, as guaranteed by \tref{Sections}{sec:sp-links} and~\ref{sec:sp-regions}. Let $N_{\rm iss}$ be the number of fresh tree representatives issued, including the refreshes at positive preparations and the transfers into them, and not counting copies made inside the queue implementation. Given the offer and tree handles of \tref{Section}{sec:sp-search-routing}, every fixed such logical execution can be served in expected time
\[
 O((N+N_{\rm iss})z),
\]
including the choice of cells. Enumeration of base seeds and lookup of representatives are allowed a further $O(z)$ amortized time per visited base seed or exported entry. The expectation is over the private coins of the digit dictionaries. Every word allocated by the queue structures is allocated within an operation that is charged at least one step per word, so the allocation is at most the time bound.
\end{lemma}

A positive frame stores the records between its position and its ceiling in three parts: an \emph{ordinary pool} of records that arrived individually (\tref{Section}{sec:sp-queues-pool}), \emph{inherited sequences} of records handed up by children that returned partially (\tref{Section}{sec:sp-queues-residual}), and a \emph{front buffer} that divides the next batch of records among the subcells to be visited (\tref{Section}{sec:sp-queues-front}). No call lists all its seeds, except at level zero, where the search uses individual offers (\tref{Section}{sec:sp-queues-local}).

\subsection{A Pool with Large Prefix Deletions}\label{sec:sp-queues-pool}

We first give two deterministic tools: routing of many records among few boundaries, and linear selection.

\begin{lemma}[Routing over few boundaries]\label{lem:sp-few}
Fix a constant $\Xi\ge1$. Let $X$ be a set of $\lvert X\rvert\ge1$ distinct tagged records, each a word integer, with $\log\lvert X\rvert=O(w)$, and let at most $\Xi\sqrt{\lvert X\rvert}$ distinct word boundaries be given in sorted order, each with a type that specifies whether a record equal to it belongs to the interval to its left or to its right. Then the index of the interval between consecutive boundaries that contains each record can be computed for all records of $X$ in $O(\lvert X\rvert)$ deterministic time.
\end{lemma}

\begin{proof}
Below the untagged value of every key, and above the tag of a record, insert a two-bit code: $0$ for a boundary that sends equal records to the right, $1$ for a record, and $2$ for a boundary that sends equal records to the left; a boundary gets the zero tag. In the resulting order a record equal in value to a boundary lies on the side of the boundary that the type prescribes, and the interval of a record is determined by the number of boundaries that precede it. Apply the splitting of \tref{Theorem}{thm:pre-split} to the disjoint union of the coded records and boundaries. All coded keys are distinct, the records by their tags, the boundaries among themselves by their values, and records from boundaries by the code, so every part has at most the square root of the population, which is $O(\sqrt{\lvert X\rvert})$. Scan the parts in order and keep the number of boundaries in earlier parts as a running offset. For a part with at most $w^2$ boundaries, insert these boundaries into a dynamic set of \tref{Theorem}{thm:pre-sets}, which takes constant time per operation at this size; for each record of the part, its rank among the boundaries of the part plus the running offset is its interval number. For a part with more than $w^2$ boundaries, sort the part by comparisons, splitting it in halves recursively and merging sorted lists in linear time at every depth, and read the interval numbers off the sorted order. Since there are at most $\Xi\sqrt{\lvert X\rvert}$ boundaries in total, there are $O(\sqrt{\lvert X\rvert}/w^2)$ parts of the second kind, each of size $O(\sqrt{\lvert X\rvert})$, so their total cost is
\[
 O\Bigl(\frac{\sqrt{\lvert X\rvert}}{w^2}\cdot\sqrt{\lvert X\rvert}\log(2+\lvert X\rvert)\Bigr)=O\Bigl(\frac{\lvert X\rvert\log(2+\lvert X\rvert)}{w^2}\Bigr)=O(\lvert X\rvert),
\]
because $\log\lvert X\rvert=O(w)$. The splitting, the scan and the parts of the first kind cost $O(\lvert X\rvert)$.
\end{proof}

\paragraph{Linear selection.}
We also select an element of any requested rank in a multiset $X$ of distinct tagged words in $O(\lvert X\rvert)$ deterministic time, by the algorithm of Blum, Floyd, Pratt, Rivest and Tarjan~\cite{BlumFPRT73}, which we recall. Divide $X$ into groups of five, find the median of the group medians recursively, and partition $X$ around it. Apart from rounding, for each side at least half of the groups have at least three entries on that side of the pivot, so each side of the partition has at most $7\lvert X\rvert/10+O(1)$ entries. The two recursive calls, for the pivot and for the side that contains the requested rank, therefore have sizes summing to at most $\lvert X\rvert/5+7\lvert X\rvert/10+O(1)$. Recursing only into the required side after finding the pivot, and sorting directly below a fixed cutoff, gives linear time by induction.

\paragraph{Ordinary records.}
Fix a positive level $i$ and write $M=M_i$ and $\Pi^{\rm pool}_i=1000H_i$. A record can be canceled, which leaves a stale entry. Every record receives a fresh serial number as a low tag, so that the records are distinct and totally ordered even when two of them, for example two stale ones, have the same key. Valid records have distinct untagged keys, since they are offers at distinct heads (\tref{Lemma}{lem:pre-ranks}). The \emph{ordinary arrivals} of a frame are its new representatives and the records reinserted from its front buffer (\tref{Section}{sec:sp-queues-front}); the inherited sequences are kept separately.

We keep the ordinary population of a frame below $\Pi^{\rm pool}_i/2$: whenever it reaches this bound, we clear the stale entries by a scan and rebuild the pool by reinserting the valid ones. At most $A_i+4H_i+1$ distinct live offers can lie in the cell of a call at level $i$ at any one time. Indeed, only the initial seeds of the call and the scans made by the call can supply offers in its cell; there are at most $A_i$ seeds, and by \tref{Lemma}{lem:sp-bounded} the call makes at most $2H_i$ settlements, each of which scans at most two physical arcs. This count includes the offers held temporarily at vertices reserved by this call, and a reservation of a strict ancestor cannot be released while this call runs. Since $A_i+4H_i+1\le6H_i$, half of the budget exceeds the live bound by a factor at least $3$; this is the only use of the multiplier $1000$. Hence at a rebuild at least $\Pi^{\rm pool}_i/2-6H_i\ge2\cdot6H_i$ stale entries are discarded, at least twice as many as the survivors. We charge the reinsertion of every survivor to the discarded entries and restart the analysis of the ordinary pool after the rebuild, counting one new insertion per survivor. If $N_{\rm new}$ is the number of first insertions into a frame and $N_{\rm reb}$ the number of reinsertions at rebuilds, then every entry is discarded at most once, so
\[
 N_{\rm reb}\le\tfrac12(N_{\rm new}+N_{\rm reb}),\qquad\text{hence}\qquad N_{\rm reb}\le N_{\rm new} .
\]

\paragraph{The interface of the pool.}
The pool must expose its first $M+1$ ordinary records and allow the removal of any prefix of at most $M$ of them. We need the set of the first records and the key of the next one; no order is required inside the extracted prefix. A \emph{full-sized} pull takes $M$ records of the combined queue of the frame (\tref{Section}{sec:sp-queues-residual}). We show that the total cost is
\[
 O\Bigl(1+\log\frac{\log\Pi^{\rm pool}_i}{\log M}\Bigr)
\]
per insertion, plus $O(M)$ per full-sized pull and time linear in the number of records taken on a smaller pull, plus $O(1+\log(\log\Pi^{\rm pool}_i/\log M))$ for initialization and cleanup and a linear scan for export. At level zero we use the same pool with $M=1$ and $\Pi^{\rm pool}_0=1000H_0$, replace $\log M$ by $1$ in the cost formulas, and use the larger bottom capacity given in \tref{Section}{sec:sp-queues-local}.

\paragraph{Levels and buckets.}
Take capacities $c_0=16M$ and, for $j\ge0$, let $c_{j+1}$ be the largest multiple of eight that is at most $c_j^{3/2}$; stop at the first index $j^*$ with $c_{j^*}>4\Pi^{\rm pool}_i$. Then
\[
 j^*=O\Bigl(1+\log\frac{\log\Pi^{\rm pool}_i}{\log M}\Bigr),
\]
and consecutive ratios $c_{j+1}/c_j$ exceed $100$ for sufficiently large $n$. The capacities are computed once per search level by integer binary searches in time polynomial in $\log n$.

The pool consists of levels $0,\dots,j^*$, ordered by key, with nondecreasing upper boundaries. Initially every upper boundary is infinite, and the upper boundary of the last level is always infinite. A record is inserted into the first level whose upper boundary admits its key; this level is found in a dynamic set of \tref{Theorem}{thm:pre-sets} on the tagged boundaries, in constant time since there are only $j^*+1=O(\log n)$ of them. The indices of the nonempty levels are kept in a second such set. Level zero is unsorted. For $j>0$ write $b_j=c_{j-1}$ for the \emph{bucket size} of level $j$. A level $j>0$ consists of an unsorted \emph{buffer} of fewer than $b_j$ records and a sequence of ordered \emph{buckets}, each of size in $[b_j,2b_j]$ except possibly the last, which may be smaller. Records are held in linked lists, and each bucket header stores the bucket maximum.

\paragraph{Flushing a buffer.}
When the buffer of level $j>0$ reaches size $b_j$, route its records over the bucket maxima by \tref{Lemma}{lem:sp-few}, in time linear in $b_j$. The number of boundaries is $O(c_j/b_j)=O(\sqrt{b_j})$, since the buckets other than the last have at least $b_j$ records and $c_j\le b_j^{3/2}$. Records beyond the last maximum are appended to the last bucket, which is created if necessary. A flush appends lists to buckets using the interval numbers of \tref{Lemma}{lem:sp-few}; it does not scan bucket contents, except to split overflowing buckets, and an insertion into the middle of a bucket requires no local sorting. No interleaving is introduced: the keys sent to a bucket lie strictly above the maximum of the preceding bucket and at most at its own old maximum, except in the past-end case. The header maximum is updated from the appended keys or while scanning a split. A bucket that exceeds $2b_j$ after a flush has size at most $3b_j$; it is split into two nearly equal parts by linear selection and a partition pass. Scanning the headers costs $O(b_j)$.

A fresh level of size $\tau\le2c_j$ is built in $O(\tau)$ time: apply the splitting of \tref{Theorem}{thm:pre-split} to the fresh records, and accumulate consecutive parts into a bucket until it reaches $b_j$ records. Every part has at most $\sqrt{2c_j}\le b_j$ records, so every bucket except the last has size in $[b_j,2b_j)$; a final shorter bucket is allowed.

\paragraph{Promotions.}
Test the capacity after each external insertion and after each whole incoming promotion batch. When a level $j$ reaches or exceeds its capacity $c_j$, select its smallest $c_j/2$ entries, keep them, and set the upper boundary of level $j$ to the largest kept key. Rebuild level $j$ on these entries, and move all other records as one batch to level $j+1$. They fit the key interval of level $j+1$, whose upper boundary is unchanged. The batch is appended to the buffer of level $j+1$ with the usual flushes, and level $j+1$ is tested for promotion only after the whole batch has arrived, so no boundary changes while a batch is received. By induction every promotion sends between $c_j/2$ and $c_j$ entries, since a level that was below its capacity receives at most $c_{j-1}\le c_j/100$ records at once, by the capacity ratios, or a single entry. The bucket counts above allow this overshoot. Upward cascades finish before the next external operation. The top level cannot overflow, since $c_{j^*}>4\Pi^{\rm pool}_i$.

\paragraph{Preparing level zero.}
To expose the first $M+1$ records, we proceed as follows while level zero has fewer than $M+1$ records and some higher level is occupied. Take the first nonempty level $j\ge1$, move its smallest
\[
 \tau=\min\bigl(c_{j-1}/4,\ \text{size of level }j\bigr)
\]
records down to level $j-1$, and set the upper boundary of level $j-1$ to the largest moved key. The receiving level is empty unless it is level zero. Then repeat. Afterwards the preview uses level zero alone. A descent that does not finish the preparation and goes to an empty level creates a new lowest nonempty level above zero, and a transfer to level zero either fills the preview or empties the sender, so the procedure never loops without movement.

These moves preserve the assignment of keys to levels, also when upper boundaries coincide. Removing a prefix of a level does not decrease its upper boundary. When a receiving boundary is increased on a descent, all keys left in the sender are larger than the new boundary. When a promotion decreases a boundary, the lower levels still satisfy their old bounds, since all kept keys were in the promoting level. Equal boundaries can therefore only produce empty intervals, and the level index breaks ties in the dynamic set of boundaries.

A downward move of $\tau$ records costs $O(\tau)$, apart from the credits for bucket maintenance. If it takes the whole level, scan the level, visiting only nonempty buckets. Otherwise $\tau=b_j/4$, and the buffer and the first bucket of level $j$ together contain the smallest $b_j/4$ records of the level. If level $j$ has at most one bucket, the buffer and that bucket, which may be short, form the whole level. Otherwise the first bucket is not the last, so it has at least $b_j$ records, all smaller than the records of later buckets. Select these $b_j/4$ records from the union of the buffer and the first bucket and remove them, leaving the unused buffer entries in the buffer. If the first bucket becomes smaller than $b_j$, combine it with the next bucket if there is one, and split the result evenly if it exceeds $2b_j$. Rebuild the maxima in $O(b_j)=O(\tau)$ time, and build the receiving level as a fresh level as above. No buffer grows on the sending side. A move into level zero is a concatenation of lists, since level zero is unsorted. The sending level and its first bucket are located in constant time through the set of nonempty indices and a pointer to the first list.

\paragraph{Moved volume.}
Let $N_{\rm ext}$ be the number of external insertions into the pool since its last rebuild. We show that the total number of records moved between levels is $O((j^*+1)N_{\rm ext})$. Fix the boundary between levels $j$ and $j+1$, and let $\xi$ be the number of records in levels $0,\dots,j$. Use the potential $\xi$ until the first promotion across this boundary and $\lvert\xi-c_j/2\rvert$ afterwards. Before the first promotion nothing lies above the boundary, since all upper boundaries there start infinite.
\begin{itemize}
\item A promotion across the boundary happens at $\xi\ge c_j$ and leaves at least $c_j/2$ records below it, so it decreases the potential by at least the number of moved records; at the first promotion the potential drops from $\xi$ to $\xi-(\text{moved})-c_j/2$.
\item A downward move across the boundary goes from the first nonempty level $j+1$, so levels $1,\dots,j$ are empty and level zero has at most $M\le c_0/16\le c_j/16$ records. The move transfers at most $c_j/4$ records, so $\xi$ stays below $c_j/2$ and the potential decreases by the number of moved records.
\item Moves across other boundaries preserve $\xi$, when each move is counted as a whole transfer.
\item An external arrival or removal changes the potential by at most one.
\end{itemize}
Summing over the $j^*$ boundaries gives the bound, since removals are at most insertions. Routing a buffer flush is paid by the arrivals. To pay for the splits during flushes, consider at a fixed level the sum, over its buckets, of the excess of the bucket size over $b_j$. An append increases it by at most the number of appended records; a split of a bucket of size $g\in(2b_j,3b_j]$ into two halves of size at least $b_j$ decreases it from $g-b_j$ to $g-2b_j$, that is, by $b_j$, and costs $O(b_j)$; rebuilds and repairs increase it by at most their linear work. This proves the stated cost of the ordinary pool, since a scan of level zero sees at most $c_0$ entries, and an underfull combined pull sees only the records it actually takes.

For a positive level, \tref{Lemma}{lem:pre-params} gives $\log(1000H_i)/\log M_i\le2\psi+1$, and $\log\psi=100000z$. Hence
\[
 j^*=O\bigl(1+\log(2\psi+1)\bigr)=O(z),
\]
so every positive pool has $O(z)$ levels and costs $O(z)$ per insertion.

\subsection{Residual Sequences and Combined Pulls}\label{sec:sp-queues-residual}

A call that returns partially leaves records in its cell at or above its cut. We hand them to the parent without touching them individually at later returns, as in~\cite{GrishinZ26a}.

\paragraph{Residual batches.}
At a partial return of a call at level $o<h$, gather all its remaining valid ordinary records, its buffer records and its closing exports into one \emph{batch of origin $o$}; at level zero, use the exported records. By the live-offer bound of \tref{Section}{sec:sp-queues-pool}, the batch has at most $A_o+4H_o+1\le6H_o$ records. Split it once by \tref{Theorem}{thm:pre-split} into ordered \emph{blocks}, with arbitrary order inside each block, of size at most
\[
 \sqrt{6H_o}\le\frac{M_{o+1}}{h+1}.
\]
Indeed, $M_{o+1}=\lfloor A_o/J^{100}\rfloor\ge H_o/(4J^{100}2^{J^{1100}})$ for large $n$, and $\sqrt{H_o}\ge2^{J^{1200}/2}\ge4\sqrt6\,(h+1)J^{100}2^{J^{1100}}$ for large $n$, since $H_o\ge H_0=2^{J^{1200}}$ and $h\le2+J/(100000z)$ by \tref{Lemma}{lem:pre-params}.

The returning call passes on all its remaining inherited sequences intact. A parent keeps one sequence for each origin below its level and prepends the child's sequence of that origin by linked concatenation. This keeps every sequence ordered: all residual records of the child lie inside the child's cell, and every inherited record that remains in the parent is at least the upper endpoint of that cell. The latter holds even for stale records, by the rule of the front buffer in \tref{Section}{sec:sp-queues-front}. Buffer records that the parent restores go to its ordinary pool. Export involves no traversal of inherited records. The residual blocks of every origin $o<i$ meet the block bound $M_i/(h+1)$ of a parent at level $i$, since $M_i$ increases with $i$. No sorted order between different origins is required. Splicing costs $O(h+1)$ per partial child.

The heads of the sequences are kept in one global array indexed by frame level and origin, allocated once with $O(h^2)$ words. At most one frame per level is open, so the row of level $i$ is reused by successive frames at that level. A frame resets only the entries it touched, and it keeps a linked list of its nonempty origins.

\paragraph{Combined pulls.}
A pull at a positive frame takes the first records of the \emph{combined queue}, the union of the ordinary pool and all inherited sequences. Maintain the total count. If it is at most $M$, take everything: scan the occupied sequences only, and empty the ordinary levels through their set of nonempty indices, keeping their interval boundaries. These external removals may occur at any level in the potential argument of \tref{Section}{sec:sp-queues-pool}. Otherwise prepare level zero of the ordinary pool as in \tref{Section}{sec:sp-queues-pool}, and preview up to $M+1$ inherited records as in \tref{Algorithm}{alg:sp-preview}. A \emph{piece} is formed by combining consecutive whole blocks of a sequence temporarily until it reaches $h+1$ entries or the sequence is exhausted; one current piece is kept per sequence, with its maximum.

\begin{algorithm}[htbp]
\caption{Preview of the inherited records at a pull}\label{alg:sp-preview}
\begin{algorithmic}[1]
\For{each sequence}
  \State combine consecutive whole blocks into a piece until it reaches $h+1$ entries or the sequence is exhausted
  \State keep it as the current piece of the sequence, with its maximum
\EndFor
\While{fewer than $M+1$ candidates have been moved and some piece remains}
  \State move the current piece of smallest maximum to the candidate list
  \State advance its sequence to a new current piece
\EndWhile
\State add all current pieces to the candidates
\end{algorithmic}
\end{algorithm}

The maxima of the moved pieces increase. Every record that has not been examined lies after the current piece of its own sequence, and the current piece of a sequence always has maximum at least the last moved maximum; hence every unexamined record lies above the last moved maximum. All moved records are at most this maximum, so a prefix of length $M+1$ of the combined queue never needs an unexamined record. If all sequences are exhausted, the candidates are all the inherited records.

Each piece has at most $h+1+M/(h+1)$ records, since a block has at most $M/(h+1)$ records, and only the last piece of a sequence can have fewer than $h+1$. There are at most $h$ sequences. Hence $O(M+h^2)=O(M)$ records are read, using $M\ge M_1\gg h^2$, and finding the successive minima by scans of the at most $h$ current maxima costs $O(M+h^2)$ as well. Apply linear selection to the candidates and level zero to obtain the pull and the next key. Unlink the selected records and leave the nonempty remainders of blocks in place. A full-sized pull therefore costs $O(M)$. A smaller pull visits all records and costs time linear in their number plus a constant, with the ordinary movement costs already paid. On a full return, discard the remaining stale inherited records, charging each discarded record once. Thus every new batch is charged once for its construction, and its later appearances are paid only through pulls and splices.

\subsection{Local Dijkstra and Digit Dictionaries}\label{sec:sp-queues-local}

\paragraph{Level zero.}
At level zero the search uses individual offers (\tref{Section}{sec:sp-search-routing}). They are kept in an ordinary pool alone, pulled one at a time, with canceled records skipped. We replace $c_0=16M$ by $c_0=2^{20}$, so that the capacity ratios are at least $2^{10}>100$ and the pool has $O(\log\log H_0)=O(\log J)$ levels; the scans of level zero then have constant cost. The movement argument of \tref{Section}{sec:sp-queues-pool} applies with $M=1$ and this larger fixed capacity. For a peek, remove the first valid individual entry and hold it outside the pool until it is settled or exported. A rebuild at level zero has the same insertion count as above and is paid by the base insertions. At export, current representatives are exported in place of individual offers: a representative is found for each remaining seed through its tree, and repetitions are suppressed.

\paragraph{Dijkstra in a reserved set.}
At closure a call resolves its reserved sets by a least-offer search within each set (\tref{Section}{sec:sp-search}). For this we use the dynamic sets of \tref{Theorem}{thm:pre-sets} directly. When a set is processed, build one dynamic set on the finite scalar offers of its members. A scan that improves the offer of a member of this set replaces its entry immediately; a scan that improves the offer of another reserved head updates only its scalar field. A reserved set has at most $J^{10}$ members, a number polynomial in $J$, so every operation takes constant time. Each vertex enters such a set at most once, by the reservation rule of \tref{Section}{sec:sp-regions}, and there are $O(N)$ scans in total, so these searches cost $O(N)$.

\paragraph{Digit dictionaries.}
The only further requirement is a set of occupied digits of $J^{1000}$ bits, each with a list of records, that supports minimum, insertion and removal. We use the recursion of van Emde Boas~\cite{vEB75}: bisection of the bits of the universe with a separately stored minimum. A key other than the minimum is stored recursively under its low half, in the bucket selected by its high half, and the occupied bucket numbers are kept in a recursive summary. Creating a bucket with a single key, or emptying a bucket that holds a single key, costs constant time apart from the summary operation. When a new minimum is inserted, it is exchanged with the old minimum, which is then inserted recursively. When the minimum is deleted, it is replaced by the minimum of the first occupied bucket, which is deleted there. Thus at most one recursive update per level is not constant, also with satellite data; a direct map from digit to list handles repeated digits. The bit count is split into its floor and ceiling halves down to one bit, where an array of two entries suffices, so the height is $O(\log J^{1000})=O(z)$. At every node the minimum is kept outside the buckets and the summary stores exactly the occupied high halves, so the substitution at a minimum deletion preserves the represented set. Bucket pointers are kept in the hashed dictionaries described next.

\paragraph{Hashing.}
A sparse dictionary uses chaining in a table of $2^\tau$ buckets, doubling and halving at loads two and one quarter, with minimum capacity two. At every rebuild it draws a fresh uniform odd multiplier $a$ of $\bar w$ bits and maps a key $x$ to the high $\tau$ bits of $ax\bmod2^{\bar w}$. This is the multiplicative hashing of Dietzfelbinger, Hagerup, Katajainen and Penttonen~\cite{DietzfelbingerHKP97}; we include the short proof of its collision bound. Let $x\ne x'$ and write $x-x'=2^j\cdot u$ with $u$ odd. Then $a(x-x')\bmod 2^{\bar w}$ is uniform among the $2^{\bar w-j-1}$ residues of $2$-adic valuation exactly $j$. A collision requires the circular difference of $ax$ and $ax'$ to be less than one bucket width $2^{\bar w-\tau}$. If $2^j\ge2^{\bar w-\tau}$, this is impossible. Otherwise, of the residues of valuation $j$, those with circular absolute value less than $2^{\bar w-\tau}$ are the odd multiples $2^jv$ with $\lvert v\rvert<2^{\bar w-\tau-j}$, and there are $2^{\bar w-\tau-j}$ of them. The collision probability is therefore at most
\[
 \frac{2^{\bar w-\tau-j}}{2^{\bar w-j-1}}=\frac{2}{2^\tau}.
\]
At load at most two, the expected cost of a lookup is constant. A rebuild relinks each entry once, by insertion at the head of a chain. After a resize the load is one or one half, so the number of operations between resizes is linear in the capacity, up to rounding by a constant, and the amortized rebuilding work is constant. Keys fit a constant enlarged word. The randomness of the dictionaries is private: the decisions of the algorithm, including the order in which it enumerates digits, are independent of the hashing, and we condition on all other coins.

Each stored key costs $O(z)$ expected time, including the recursive structure. Inserting a distinct digit creates at most a constant number of headers per level of the recursion, and empty headers are freed on deletion, so every allocated header is paid by the operation that creates it. The resident keys are also linear per depth of the recursion. Call the number of keys of a node minus one its \emph{excess}; a node with one key stores it as its minimum and has no children. A node with $s\ge2$ keys and $b\ge1$ occupied buckets has the $b$ buckets, with $s-1$ keys in total, and the summary, with $b$ keys, as children. Their total size is $s-1+b\le2(s-1)$, twice the excess of the node, and their total excess is $(s-1+b)-(b+1)=s-2$. Hence the total excess does not increase from one depth to the next, and the total size of each depth is at most twice the total excess of the depth above. If the top holds $q\ge1$ keys, the top depth therefore holds $q$ keys, every positive depth holds at most $2(q-1)$ keys, and every depth holds at most $2q$ keys in total. An empty structure has no nodes. The indices of digit positions, of which there are $O(w)$, are kept in the dynamic sets of \tref{Theorem}{thm:pre-sets} instead.

\subsection{The Front Buffer and Frame Changes}\label{sec:sp-queues-front}

\paragraph{Loading the buffer.}
At a positive call with pull size $M=M_i$, load the front buffer by a combined pull of at most $M$ records. Let $\alpha$ be the lower end of the buffer; it equals the position $\hat L$, except during the test at quota described at the end of this section, where it serves as a separate cursor. If another record exists, let $\alpha^+$ be its untagged key, raised to $\alpha$ if it is below; otherwise let $\alpha^+$ be the ceiling. Discard the canceled records in the pull. If a valid pulled record has untagged key equal to $\alpha^+$, hold it out and restore it to the ordinary pool; there is at most one such record, since valid keys are distinct. The buffer now covers the interval $[\alpha,\alpha^+)$. If this interval is empty, repeat. When an equal key alone prevents progress, such a repetition discards at least $M-1$ stale records. More generally, an empty buffer can be skipped up to $\alpha^+$ and refilled.

After a load, all live keys of the call below $\alpha^+$ are represented in the buffer. The unpulled records are at or above $\alpha^+$, except possibly stale records below $\alpha$. Such records are removed by successive pulls before a nonempty buffer is started: if the next raw key is below $\alpha$, then every pulled entry is below $\alpha$ and hence stale, since no live offer is below $\alpha$. Indeed, no live offer is below the position (\tref{Claim}{cl:sp-loop}), and no live offer lies between the position and the cursor during the test at quota, as shown at the end of this section.

\paragraph{Cells of a load.}
Let $a$ be the lower end $\alpha$ of the buffer when a load is completed. The load covers $[a,\alpha^+)$, and $a$ is saved with it. The load is divided into cells that are proper subcells of the call. This division is implicit, and it is fixed: all cell lookups of the load use the pair $(a,\alpha^+)$ until the next reset or the exhaustion of the buffer, also after the lower end $\alpha$ has moved. The lower end $\alpha$ describes the unprocessed suffix $[\alpha,\alpha^+)$ of the load. We use the following division, based on the radix trie of the cells, whose digits have $J^{1000}$ bits. If $a=\alpha^+-1$, use one singleton. Otherwise let $j_0$ be the position of the first (highest) digit in which $a$ and $\alpha^+-1$ differ; the positions are counted from the low end, and a cell of width $F^j$ fixes all digits at positions $j$ and above.
\begin{itemize}
\item \emph{Intermediate children.} The cells of width $F^{j_0}$ whose digit at position $j_0$ lies strictly between those of the two endpoints.
\item \emph{Left side.} Within the child of width $F^{j_0}$ that contains $a$: the singleton $\{a\}$, and every other key $x$ in $[a,\alpha^+)$ belongs to the cell that fixes the digits of $x$ down to the first position $j<j_0$ where $x$ differs from $a$. This cell has width $F^j$, and its digit at position $j$ exceeds that of $a$.
\item \emph{Right side.} Symmetrically, within the child that contains $\alpha^+-1$: the singleton $\{\alpha^+-1\}$, and cells of width $F^j$ given by the first position $j<j_0$ in which a key differs from $\alpha^+-1$, with a smaller digit at that position.
\end{itemize}
These disjoint sets of cells cover exactly $[a,\alpha^+)$. They are proper subcells of the call even if the load spans the whole cell of the call, since both endpoints lie in that cell and so $F^{j_0}$ is less than its width. The cells are ordered first by side (left side, intermediate children, right side), then by position, and then by digit. On the left side smaller positions come first, on the right side larger positions come first, and within a position digits increase; the singletons $\{a\}$ and $\{\alpha^+-1\}$ are listed explicitly at the two ends. The position $j_0$ is obtained from the exclusive or of the endpoints by the highest set bit and a division by $J^{1000}$, so the cell of a key and its bounds are found in constant time, with a special case for width one.

We store the buffer with a set of positions for each side, using \tref{Theorem}{thm:pre-sets}, a digit dictionary of \tref{Section}{sec:sp-queues-local} for each occupied position, and a list of records for each occupied cell. One may append a handle to each position key and search with the minimum suffix, or use a sparse map; the handle distinguishes the associated lists and does not change the order of distinct positions. Inserting into an occupied cell appends to its list. Removing the last record of a cell deletes the empty keys and headers up to the position set. This costs $O(z)$ expected time per buffered record, and a run of empty cells requires no enumeration.

\paragraph{Visits.}
Visit the first occupied cell, after removing the stale entries in it and skipping empty lists. Transfer all its valid representatives to the child call, or settle the unique key directly if the cell has width one (\tref{Section}{sec:sp-search-routing}). Insertions into this frame during the visit lie beyond the visited cell; they go to the buffer if they are below $\alpha^+$, and to the ordinary pool otherwise.

If the child returns partially, reset the buffer by returning its remaining valid entries to the ordinary pool, and prepend the inherited sequences of the child as in \tref{Section}{sec:sp-queues-residual}. The inherited entries of the child all lie inside its interval, so the ordering of each sequence of one origin is kept even if the front buffer contained records of several origins, and no inherited record left in the parent can interleave with the child's interval. An inherited entry that was taken into the buffer is no longer in a sequence.

The export of a child is processed as a batch before the frame advances again. The order required for prepending holds for the following reason. Immediately after a load, all unpulled keys are at least $\alpha^+$ whenever the load is used. Later inherited records can enter only at a partial return, which ends this load. The child's cell lies entirely below $\alpha^+$. This remains true if the child has itself reset its own buffer. During a closing pass, freshly issued local records are held for export and no further visits are made in that frame; in particular, a released vertex with key in $[\theta,B)$ is not put back into the old cell decomposition.

\paragraph{Resets.}
When $M$ new buffer arrivals have accumulated since the load, flag a reset immediately and divert further arrivals to the ordinary pool. The diverted arrivals can lie below $\alpha^+$, so the buffer no longer represents all live keys of its interval. Therefore a flagged reset is executed before the next operation that relies on this coverage: a visit, a skip of empty or stale cells, an advance to $\alpha^+$, and the test at quota below. The reset returns the valid entries of the buffer to the ordinary pool, and the next load starts at the position. If a child returns partially while a reset is flagged, the two resets are performed as one. Thus every child receives at most $2M$ representatives, and hence, since every tree has at most $J^{30}$ nodes at a transfer, at most
\[
 2M_iJ^{30}\le A_{i-1}
\]
seeds, by \tref{Lemma}{lem:pre-params}. When the buffer is exhausted, advance to $\alpha^+$; during the test at quota below, the advance moves only the cursor $\alpha$.

\paragraph{The next subcell and exhaustion.}
The loop condition of \tref{Algorithm}{alg:sp-call} asks whether a live offer below the ceiling $B$ remains, and stale records do not establish this. To take the next nonempty subcell, the frame first executes a flagged reset. It then visits the first occupied cell of the buffer whose list contains a valid record, discarding stale records and empty cells; if the buffer contains none, it advances to $\alpha^+$ and loads again. This pull-and-skip procedure ends with a valid record, whose cell is the next subcell, or with the buffer, the ordinary pool and the inherited sequences all exhausted, in which case no live offer below $B$ remains: every live offer of the call below $B$ is represented by a valid record of the frame (\tref{Section}{sec:sp-search-routing}), apart from offers of reserved vertices, which are not live. Outside the test at quota below, an advance in this procedure is part of the skip of the gap before the next step of \tref{Algorithm}{alg:sp-call}; if the procedure ends with exhaustion instead, the cut is $B$ and the position is not used.

When the quota is reached, the call saves $p=\hat L$, executes a flagged reset, and performs the same procedure without visiting, with the lower end $\alpha$ of the buffer as a separate cursor, initialized to $p$, that describes the unprocessed suffix: skips and advances move $\alpha$, the position stays $p$, and cell lookups use the saved division of the current load. The test makes no settlement and no scan, so no record arrives during it. Every buffer that it skips has no valid record and, since no reset is flagged, represented all live keys of the call in its interval; hence at every time of the test no live offer lies in $[p,\alpha)$, which is the fact used in the discard rule of loads. On exhaustion the cut is $B$, also if the quota is reached at the same time; otherwise the cut is $p$, the position after the last child or unit step, as in \tref{Algorithm}{alg:sp-call}. In the second case the call is partial. Its export consists of the valid records of the buffer, including those loaded during the test, the remaining valid ordinary records, and the records issued by the closure and the releases; these form the new batch of \tref{Section}{sec:sp-queues-residual}, and every remaining inherited sequence, including the remainder of a partially pulled one, is spliced unchanged. All these valid records lie in $[p,B)$: before the closure no live offer is below $p$ by \tref{Claim}{cl:sp-loop}, and after the closure no live offer is below $\theta=p$ by~\ref{it:sp-r1}. The discarded stale records are paid by their insertions. If an enclosing call stops while the buffer is nonempty, the valid contents of the buffer are likewise included in the export batch.

\paragraph{Costs of frame changes.}
A reset at a partial return costs $O(M_i)$ reinsertions, paid by the at least $H_{i-1}$ settlements of the partial child. A reset caused by buffer overflow costs $O(M_i)$ and is paid by the $M_i$ new arrivals, wherever it is executed, and a reset that coincides with that of a partial return is paid once; a reinserted record is in the ordinary pool and cannot count as a new arrival when it is loaded again. Restorations of an equal key cost at most one per full-sized load. Formally, if $N_{\rm pull}$ records are pulled in total, there are at most $N_{\rm pull}/\min_iM_i$ such restorations, which is absorbed since every pulled record consumes one issue or reinsertion; unpulled transfers of sequences create no copies. Pulls at level zero have their own accounting. A partial child at level $i-1$ settles at least $H_{i-1}$ vertices, and settlement sets at one level are disjoint, so there are at most $N/H_{i-1}$ partial children at level $i-1$, each costing $O(h+M_i)$ for splicing and reset. Since $M_i/H_{i-1}\le J^{-100}2^{-J^{1100}}$, the total is
\[
 \sum_{i=1}^{h}O\Bigl(\frac{(h+M_i)N}{H_{i-1}}\Bigr)=O(N).
\]
Underfull pulls cause no large scan in the pool. The sequence of one origin can be much longer than a single batch of that origin; the combined pulls use only the bound on block sizes, which is preserved under splicing and partial removal. Export and cleanup scan only ordinary and buffer entries, and empty level lists are initialized lazily. Every nonroot call can be charged to a valid transferred record. This proves the stated costs of the frame changes, including all cancellations.

\begin{proof}[Proof of \tref{Lemma}{lem:sp-queue}]
Every positive call has $O(z)$ ordinary levels, by the bound on $j^*$ at the end of \tref{Section}{sec:sp-queues-pool}. Each issue, transfer or reinsertion of a record therefore costs $O(z)$ expected amortized time, including the operations of the digit dictionaries, and the removal of a stale record is paid by its earlier insertion. Calls at level zero pay $O(z)$ per entry or initialization, including their individual offers; there are $O(N)$ of these by the bounds on base seeds and scans below. The reserved sets have size polynomial in $J$, which is within the constant-time range of \tref{Theorem}{thm:pre-sets}.

To see the total without assuming any bound on $N_{\rm iss}$, consider how records enter and leave the structures.
\begin{itemize}
\item Every arrival from outside these pools is paid by $N_{\rm iss}$, by a base or unit action, or by an offer edit.
\item A moved entry is consumed by the pull that takes it; the restorations and resets are counted above.
\item An entry exported unpulled as part of a new batch leaves the ordinary pool once and is then inherited until it is pulled or discarded. Passing on old blocks costs only splicing, even when all their records have become stale.
\item Deleting entire buffer dictionaries at cleanup is charged entry by entry.
\item Retries with an empty buffer that do not end the call consume records.
\item Opening a call costs $O(z)$ besides its first load; the $O(z)$ level headers of the ordinary pool of a frame are allocated lazily within this charge, and the sequence heads use the global array of \tref{Section}{sec:sp-queues-residual}, allocated once.
\item A transfer to a call at level zero is paid by a seed there.
\end{itemize}
There are $O(N)$ changes of offers and reservations, and $O(N)$ individual entries at level zero over all calls: the full base seeds number at most $N$, since their vertices settle by return and settlement sets at level zero are disjoint; the partial base seeds are bounded by \eqref{eq:sp-partial}; and the base calls make at most $N$ settlements, each scanning at most two arcs. Hence the total time is $O((N_{\rm iss}+N)z)$ in expectation over the dictionary coins. The structures consist of linked pool records, the occupied records of the recursive dictionaries, the global array of sequence heads and the precomputed parameters; every word of them is allocated within an operation charged at least one step for it. This proves \tref{Lemma}{lem:sp-queue}.
\end{proof}

\section{The Successor System and the Cycle Rules}\label{sec:sp-links}

This section specifies the preparation that a call at a positive level performs before it opens its first child, and the links that decide which offers are grouped. It defines the successor system and its stored part (\tref{Section}{sec:sp-links-system}), the traversal of a preparation (\tref{Section}{sec:sp-links-traversal}), and the costs that the implementation of the traversals must meet (\tref{Proposition}{prop:sp-trav}, proved in \tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}). It then gives the ordinary links with their wiring and running tests (\tref{Section}{sec:sp-links-links}), the root search that installs links (\tref{Section}{sec:sp-links-search}), the cycle rules (\tref{Definition}{def:sp-cycle-rules} and \tref{Lemma}{lem:sp-cycle-rules}) and the order in which the actions of one preparation are executed (\tref{Section}{sec:sp-links-batch}). The final regions, which take vertices out of this system, are the subject of \tref{Section}{sec:sp-regions}. All later sections of the shortest-path part use these definitions. We use the call contract and the reservation rule of \tref{Section}{sec:sp-search-contract} and the perturbed lengths, cells and caps of \tref{Section}{sec:pre-ranks}. The grouping of offers under a minimum representative adapts the grouping of Duan, Mao, Shu and Yin~\cite{DuanMSY26}; the separation of a preparation from the recursive search, and the retention of information about short cycles, draw on Grishin and Zabokritskiy~\cite{GrishinZ26b}.

Throughout, a preparation belongs to a call on a cell $[L,B)$ of width $W=B-L$, and $T=W/F$ is its cap. Every length compared with a width, a cap or a test is a perturbed length $c(e)$ of a physical arc $e$, port-cycle arcs included.

\subsection{Two Graphs on the Same Auxiliary Nodes}\label{sec:sp-links-system}

Every call at a positive level performs one preparation before any child is opened. The preparation works on \emph{auxiliary nodes}, also called identities: offer leaves, ports, junctions, relays and decisions. An identity exists from its allocation to its retirement. Auxiliary nodes are never called vertices; vertices are physical.

\paragraph{The system.}
The \emph{system} is a partial function on identities with fan-in at most two: every identity has at most one value and is the value of at most two identities. A defined value is a \emph{successor}, and we draw an \emph{arrow} from an identity to its successor. An arrow may carry a nonnegative \emph{requirement}; it \emph{passes} at cap $T$ if its requirement is at most $T$. Unconditional arrows have requirement zero and always pass. The finite live offers are separate leaves without incoming arrows. A seed of the call is a finite live offer below its ceiling $B$ (\tref{Section}{sec:sp-search-contract}); the seeds are the sources of the preparation.

\paragraph{Stored arrows.}
Apart from the edits of the system, the algorithm maintains a changing subset of the current system arrows, the \emph{stored} arrows. They form rooted trees in which the arrows point toward the root. A cycle of the system need not be a stored cycle, and stored cycles are forbidden. Between preparations every stored component has at most $2k$ nodes and is of one of two kinds:
\begin{itemize}
\item a \emph{skeleton tree}, a tree all of whose leaves are offers, represented in the queue of its call by its minimum; or
\item a \emph{dormant path}, an offerless directed path.
\end{itemize}
Singletons are allowed. An edit of an arrow first removes the arrow from storage and creates no new stored arrow. A node is retired only after all its incident arrows have been removed.

\paragraph{The bare-path rule.}
When a stored tree loses an input and a leaf without an offer results, the algorithm separates the maximal \emph{bare path} that starts at this leaf and ends just before the first junction with two children, or runs through the root if no such junction comes first. This costs at most one additional cut per edit and restores the invariant that every leaf of a skeleton tree is an offer. A new offer begins a new tree. A dormant upper path produced temporarily by this rule keeps all its actual system arrows.

\subsection{What a Preparation Does}\label{sec:sp-links-traversal}

A preparation freezes the system and the offers. Witnesses are chosen and worklists processed in fixed orders that do not depend on the randomness of the data structures. The rules below specify a traversal up to the indicated choices. A node reached for the first time in the preparation is \emph{active} and is marked for this preparation.
\begin{enumerate}
\item \emph{Activation.} In all stored trees that contain a seed, activate the union of the paths from the seeds toward the root along passing stored arrows. Cut at the first failing arrow on each path, and detach the unreached inputs of active nodes. Keep the active trees as separate \emph{trace} starts. The trees left inactive have all their offers at least $B$; we call them \emph{high} offers. Apply the bare-path rule at the cuts. The implementation in \tref{Section}{sec:sp-trees} may detach an inactive input just before it activates the head of that input, together with a proof that the head is reached.
\item \emph{Extension.} Extend each trace start once, as follows. Its whole starting tree counts in its size.
\begin{itemize}
\item At a node without successor (a \emph{missing successor}) or with a failing successor (a \emph{failure}), stop and report that node for the corresponding action.
\item At the end of a stored piece, if the successor passes and the size of the trace is at least $k$, stop for \emph{quota} without taking that arrow.
\item Missing successors and failures have priority over quota. In particular every failure that was already cut during activation is reported exactly once.
\item Otherwise follow the passing successor. A hit on an active node records a \emph{join} and ends this trace. On a hit on an inactive node, take the path inside that stored piece from the hit node through the root, or up to its first failing tail. Detach the inactive inputs of this path, activate the path immediately, append it to the trace and continue at its end.
\end{itemize}
We count as \emph{transmissions} all arrows of the initial active trees (both inputs at a merge included), the passing arrows used to extend a trace, and the joins that end traces, including joins that are omitted later. A failure cut during the initial activation is already the stop at that piece end and is never an extra stop.
\item \emph{Joins, cycles and packing.} Every trace has at most one outgoing join, so the joins form a partial function on the traces. On each cycle of this function, omit one join and count a stop there. If the whole weak component of the cycle has fewer than $k$ auxiliary nodes, summed over its traces, report the cycle together with the path summaries required by the cycle rules (\tref{Section}{sec:sp-links-rules}); otherwise charge this stop to the volume. Pack the remaining forest by cutting off rooted subtrees whose sizes lie in $[k,2k]$, leaving remainders of fewer than $k$ nodes, and separate the bare paths created by the packing cuts. The precise order, which allows small intermediate representations, is given in \tref{Section}{sec:sp-entries-cycles}. Issue minima for the resulting offer trees; an inactive tree that merely lost nodes above all its offers keeps its old record.
\item \emph{Actions.} Execute the actions on the frozen reports. The actions are system edits and reservations under the call contract (\tref{Section}{sec:sp-search-contract}). At every edit that changes an offer set, cancel the old representatives and issue the new ones. Intermediate queue changes within the batch may be postponed by keeping handles for the consumed records and for the records finally exported.
\end{enumerate}

\paragraph{Consequences.}
Every starting tree contains a different seed, so there are at most as many traces as seeds. A hit ends a trace, so the sets of nodes newly activated by different traces are disjoint. A trace activates fewer than $3k$ new nodes: before its last piece it has fewer than $k$ nodes, since otherwise it would have stopped for quota, and the last piece adds at most $2k$. Every reached node can be traced back to a seed within its own trace by at most $3k$ passing arrows; this includes an arrival at a failed tail. Traces never need to propagate a distance through a join, since links transmit no offers. A small reported cycle has fewer than $k$ arrows. For the cycle actions the traversal provides ordered path summaries of the links on the cycle, with ages, tests, flexibility, serials and extremal witnesses, as specified in \tref{Section}{sec:sp-links-rules}.

\subsection{Costs to Be Proved}\label{sec:sp-links-costs}

Over the whole execution let $N_{\rm birth}$ be the number of identity births, $N_{\rm edit}$ the number of edits of system arrows, including initialization and retirement, $N_{\rm stop}$ the number of stops, including omitted joins, and $\mathcal A$ the total number of active node occurrences. The analysis may designate $N_{\rm exc}$ occurrences as \emph{exceptional}, subject to two requirements:
\begin{enumerate}
\item every other occurrence entails the retirement of the node by the return of its call; and
\item the depths of the successive activations of each offer leaf form a run of consecutive integers, apart from $O(N_{\rm exc})$ breaks in total.
\end{enumerate}
An exceptional occurrence is counted together with its bounded number of incident events. Both requirements are verified in \tref{Section}{sec:sp-total-count}, for the exceptional occurrences designated by \tref{Lemma}{lem:sp-wit}. Write
\begin{equation}\label{eq:sp-links-R}
 R=1+N_{\rm birth}+N_{\rm edit}+N_{\rm stop}+N_{\rm exc}+\mathcal A/k .
\end{equation}

\begin{proposition}[Traversal bound]\label{prop:sp-trav}
Fix a logical execution that satisfies the two requirements above; it does not depend on the rotation coins of the sequence representation. Then the traversals of the main preparations and their edits of the stored forest take $O(Rz+(\mathcal A/k)z^3)$ expected time over these coins, excluding the actions and the costs of the queues. They cause $O(R)$ issues of representatives and transfers of records into preparations of positive-level calls. The implementation also supports a second system consisting of paths only, the flagged paths of \tref{Section}{sec:sp-cache}, at $O(z)$ expected amortized cost per walk, edit, birth, exceptional occurrence or independent point read; a \emph{point read} reads the stored view at a single vertex by a general access, without requesting a walk or making an edit, as a root query without correction does (\tref{Section}{sec:sp-cache-views}).
\end{proposition}

The proof is in \tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}. By requirement~1, a node activated nonexceptionally in a call $C$ is retired by the return of $C$; hence any later activation of it lies in a strict descendant of $C$. The logical traversal and its simple volume bounds of \tref{Section}{sec:sp-links-traversal} hold without the requirements.

\subsection{Ordinary Links, Wiring and the Running Test}\label{sec:sp-links-links}

\paragraph{Service.}
Recall from \tref{Section}{sec:sp-search-contract} that a physical vertex is live if it is neither settled nor reserved. Every vertex starts in \emph{ordinary} service. The only changes of status are to final service (\tref{Section}{sec:sp-regions}), to reservation, possibly followed by release, and to settlement. A vertex dies when it leaves the live set (\tref{Section}{sec:sp-search-contract}), by settlement or by reservation. In particular an ordinary vertex that leaves ordinary service never returns to it: a release makes a vertex live again only as a \emph{released vertex}, never as an ordinary one. The cap $T=W/F$ of the call is used throughout its preparation.

\paragraph{Links.}
An ordinary live vertex $x$ has at most one \emph{link} $x\to b$, whose head $b$ is a live vertex; links are also called virtual links, since a link need not be a physical arc. A link carries a test $t$, which is a power of $F$, and a distinct birth serial; serials increase with time. The link \emph{passes} if $t\le T$. Away from the exceptional neighborhoods of \tref{Section}{sec:sp-locality}, every link is justified by a physical walk from $x$ to $b$ of at most $k$ arcs, each of length at most $t$. A link never transmits an offer. At its tail $x$ the algorithm maintains the \emph{running test} $Q_x$, initially zero: the largest test of a link installed at $x$ or of an explicit raise at $x$ by a transfer (\tref{Definition}{def:sp-cycle-rules}). It is kept even after the link is removed, and it never decreases. When a vertex dies, all its incident links are removed.

A vertex may leave ordinary service permanently by entering a final region. It then loses its outgoing link and keeps its receiving wiring (its input port). A released vertex receives fresh standard input wiring (an offer slot, a virtual chain and one slot for each physical incoming arc), has no outgoing step, and obeys the same death rule, which includes the removal of incident retained arcs and links. All old port identities of a vertex retire at its death. Incoming lists with cross-pointers allow every link to be deleted once.

\paragraph{Wiring.}
The input links of a vertex are combined by a private binary \emph{combining chain}. At every insertion of an input link a new junction is added next to the receiving port, and junctions are kept even when they become empty, until the receiver dies. Thus every input costs a constant number of edits, its destruction included. The first arrow of an input link carries the test and serial of the link. Junctions have no tests or serials and are identified with the receiving vertex for witnessing (\tref{Section}{sec:sp-locality-wit}). The offer and a constant number of other inputs are also combined by binary junctions. Concretely, each physical vertex has a fixed binary tree that combines its offer slot, a slot fed by the virtual chain and at most two slots for routes from final components along physical arcs (the in-degree is at most two, \tref{Lemma}{lem:pre-ports}); the output of this tree is the \emph{vertex port}. A virtual arrival may come from anywhere, but its insertion subdivides the last edge of the chain by a fresh node with one additional input, or creates the first node of the chain, and therefore takes $O(1)$ arrow edits. At the bottom of a link the port of the tail has a single arrow into this wiring, carrying the test and the serial. The old input chain is kept even when the vertex becomes final. Offers are treated as unconditional inputs.

These conventions have three consequences used later.
\begin{itemize}
\item A junction without actual inputs cannot be reached unless it acquires an input. Every visited wiring position of a receiver therefore witnesses a physical arrival there, even if a quota stops the trace before the port. All these identities disappear when the receiver dies.
\item Every cycle of the system consists of whole links and their wiring. Indeed, routes in final regions never lead back to ordinary vertices, because retained arcs are internal to a region or point backward (\tref{Section}{sec:sp-regions-assign}), and routes inside a region are acyclic (\tref{Section}{sec:sp-regions-splits}); released vertices have no outgoing step; and offers have no inputs.
\item Since unconditional arrows always pass, a stop in the middle of unconditional wiring is only a stop for quota or an omitted join.
\end{itemize}
The empty junctions only lengthen the wiring; the cost of traversing them is paid by the quota or by the volume. Actions use the state frozen for the traversal.

\subsection{Tickets, Marks and the Root Search}\label{sec:sp-links-search}

\paragraph{Flexible and permanent links.}
An installed link starts \emph{flexible}. A cycle rule can \emph{promote} it to \emph{permanent} without changing its test or serial. A promoted tail never installs a link again, even if the head of its link dies; it then requests a final assignment whenever a trace visits it without its link. In regular operation every permanent link of test $p$ has a physical \emph{return}: a walk from its head back to its tail of fewer than $J^{17}$ arcs, each of length at most $p$ (\tref{Section}{sec:sp-validity-closure}). At a test every arc satisfies the bound separately. No walk is stored.

\paragraph{Rounded lengths and marks.}
Physical lengths are rounded up to powers of $F$: for $c(e)>1$ the rounded length is $F^{\lceil(\hsb(c(e)-1)+1)/J^{1000}\rceil}$, since $\lceil\log c(e)\rceil=\hsb(c(e)-1)+1$ and $\log F=J^{1000}$, and for $c(e)=1$ it is $1$. Since every cap and every test is a power of $F$, $c(e)\le t$ holds exactly when the rounded length of $e$ is at most $t$. Each physical port $(y,b)$, that is, the arc from $y$ to $b$ identified at its tail $y$, can be \emph{marked} once, with a test $p$. In regular operation the mark certifies a physical walk from $b$ back to $y$ of fewer than $J^{17}$ arcs at $p$ (\tref{Section}{sec:sp-validity-closure}). A mark raises the rounded length of the port to at least $p$, for root searches only, and the raise is learned lazily. Marks have no effect on relaxation, on final regions, on the reservation test or on links already installed. Installing or cutting a link does not discard a mark. The tests proposed by root searches are nonnegative powers of $F$. Each port has a stable identifier at its physical tail. The \emph{effective value} of a port in a copy of a view (\tref{Section}{sec:sp-cache-views}) is the last value learned there, initially its rounded length.

\paragraph{Ordinary stops.}
A trace that stops at a failed link requests a final assignment at the tail of the link. A \emph{vacant root} is an ordinary live vertex without a link that is reached by a trace. At a vacant root $x$ the algorithm requests a final assignment if $Q_x>T$ or if $x$ has already been promoted. At every other vacant root $x$ it performs a root search using the cache of flagged ordinary links of \tref{Section}{sec:sp-cache}. A \emph{flag} belongs to one link occurrence and requires both endpoints to be ordinary; it is removed when either endpoint leaves ordinary service, even if the link itself survives.

\paragraph{The root search.}
For every grid test $t$ with $\max(1,Q_x)\le t\le T$ let $S(t)$ consist of $x$ and the vertices that lead to $x$ by flagged links with tests at most $t$. The current view at $x$ is used both for this definition and for the search; its port records may include dead external heads. The search explores $S(t)$ from $x$ along physical ports whose stored rounded length, learned raises included, is at most $t$. An \emph{event} at $t$ is one of the following:
\begin{itemize}
\item \emph{volume}: the search reaches at least $k$ vertices within $k$ hops;
\item \emph{exit}: from a vertex reached in fewer than $k$ hops, the search finds an enabled port of stored length at most $t$ to a vertex outside $S(t)$.
\end{itemize}
The search takes the least test with an event and prefers volume at equality. All candidates must be evaluated, because enlarging $S(t)$ can eliminate exits: volume is monotone in $t$, but exits are not. Both are constant between consecutive values of the set consisting of $\max(1,Q_x)$, the effective port values and the link tests in the range, since between two such values neither the filtered tree nor its searchable ports change. Hence the least test with an event is one of these candidates, and it suffices to try them. If $Q_x\le T$ the candidate set contains a value at most $T$. If no test has an event, $x$ requests a final assignment. If the least event is volume, the search stops without change.

\paragraph{Exits and installation.}
For an exit, with ties broken by packed position, the algorithm retrieves the actual last port $(y,b)$ of the walk, its \emph{ticket}. If the head $b$ is dead, the port is disabled in the cache. Otherwise, if the actual mark of the port exceeds $t$, the raise is learned there. Either correction ends the action. Otherwise the algorithm installs the link $x\to b$ with test $t$. It stores the ticket, as an exact physical port address kept for the lifetime of the link, and a bit that makes the link \emph{certified} precisely when the ticket is already marked at query time, that is, when its actual mark $p$ satisfies $p\le t$. The birth depth is stored with the serial. The running test $Q_x$ is updated to $t$ when the installation commits, even if the link is canceled later. Since every candidate test is at least $Q_x$, every installation at $x$ sets $Q_x=t$; consequently a later raise of $Q_x$ to a value above $t$ is a strict increase.

The head satisfies $b\notin S(t)\ni x$, so $b\ne x$. In a correct view all vertices on the walk of the proposal before the ticket have flagged paths back to $x$ at the test $t$, and the actual walk has at most $k$ arcs, the ticket included, each of length at most $t$; only its last arc may leave $S(t)$. Ports on this prefix may carry marks not yet learned; this does not affect the walk, since marks only filter searches. A certified link has, in regular operation, a physical return at $t$: the walk certified by the mark of its ticket, from $b$ to $y$ at $p\le t$, followed by the flagged path from $y$ to $x$, whose tests are at most $t$. By \tref{Section}{sec:sp-validity-closure} this return has fewer than $J^{17}$ arcs.

\subsection{The Cycle Rules}\label{sec:sp-links-rules}

Consider a small reported cycle, and write $x\to b$ for its newest link and $t$ for the test of that link. We show in \tref{Lemma}{lem:sp-cycle-rules} that $x\to b$ is flexible and unflagged. The \emph{rest} of the cycle is the path of links from $b$ back to $x$, and $q$ denotes the largest test on the rest ($q=0$ if the rest is empty). Orders along the cycle are taken from $b$ toward $x$, and ``preceding'' refers to the cyclic order of all links of the cycle, the newest link $x\to b$ included, ignoring the wiring arrows. Thus $q$ and the maxima of the rules are taken over the rest alone, while the flexible links counted and the links preceding a given link are taken over the rest followed by $x\to b$.

\begin{definition}[Cycle rules]\label{def:sp-cycle-rules}
On a small reported cycle with newest link $x\to b$ of test $t$ and largest test $q$ on the rest, the algorithm applies the first applicable rule.
\begin{enumerate}
\item If $q\le t$, \emph{cancel} the newest link $x\to b$ and admit a flag on the first unflagged link of the rest of the cycle, from $b$ toward $x$ (\tref{Section}{sec:sp-cache-views}). If the rest has no unflagged link, the action is rejected (\tref{Section}{sec:sp-locality-guards}).
\item If $q>t$ and some flexible link attains $q$, promote the \emph{last flexible maximum}, the last flexible link of test $q$ in the order from $b$ to $x$. Cut the flexible link that precedes it in cyclic order, skipping permanent links.
\item Otherwise $q>t$ and every link of test $q$ is permanent. Take the \emph{last maximum}, the last link of test $q$ in the order from $b$ to $x$, and let $v\to b'$ be the flexible link that precedes it in cyclic order. The run from $b'$ through that maximum consists of permanent links.
\begin{enumerate}
\item If $v\to b'$ is uncertified, cut it, and mark its ticket $(y,b')$ with test $q$ if the ticket is unmarked.
\item If $v\to b'$ is certified and the cycle has at least two flexible links, promote $v\to b'$ and cut the flexible link that precedes it in cyclic order.
\item If $v\to b'$ is certified and is the only flexible link of the cycle, cut it and raise $Q_x$ to $q$; here $v=x$. This is a \emph{transfer}.
\end{enumerate}
\end{enumerate}
Every cut deletes exactly the indicated link. In every execution, the change made by a rule (a mark, a promotion, a raise or a flag admission) commits only together with its cut, and only after all required guards of \tref{Section}{sec:sp-locality-guards} have passed. A rejected action is left undone and is charged as a stop (\tref{Section}{sec:sp-locality-guards}), so its cycle may persist in the system; an unreported cycle may persist as well. A promotion leaves every flag unchanged.
\end{definition}

The flag admission of Rule~1 follows the flags from $b$ to the first unflagged step $u\to v$ before $x$, flags this step and assigns the merged view along the flagged path from $v$ (\tref{Section}{sec:sp-cache-views}). The admitted link is therefore an older occurrence on the cycle that is not canceled, which \tref{Section}{sec:sp-count-cancel} uses. A promotion at a flexible maximum takes the \emph{last} flexible maximum, and a transfer is charged to the \emph{last} maximum; the distinction matters at ties, and the reason for the choice of the last maximum is explained in \tref{Section}{sec:ov-cycles} and used in \tref{Section}{sec:sp-count-transfers}.

\paragraph{Summaries.}
The choices of the rules are made with the ordered path summaries of \tref{Section}{sec:sp-trees-repr}, ignoring wiring. For the links of the cycle they provide the first and last flexible link, the number of flexible links, the maximum flexible test with its first and last witnesses, and the maximum test over all links with its first and last witnesses. A constant number of exposed subpaths or cyclic subpaths gives all choices of the rules (\tref{Section}{sec:sp-entries-cycles}): the maximum $q$ and its witnesses are computed on the rest, with $q=0$ if the rest is empty, and the flexible links and cyclic predecessors on the rest followed by the newest link. When a link is promoted, the promotion bit is also changed in the stored aggregates, by splitting at that item and restoring, in $O(z)$ expected amortized time. No flag structure needs this bit.

\begin{lemma}[Properties of the cycle rules]\label{lem:sp-cycle-rules}
The following hold for every execution; the statements about returns and certificates hold in regular operation, that is, away from the exceptional neighborhoods of \tref{Section}{sec:sp-locality}.
\begin{enumerate}
\item The newest link $x\to b$ of a small reported cycle is flexible and unflagged.
\item The cases of \tref{Definition}{def:sp-cycle-rules} are exhaustive, for every executed rule every link that it refers to exists, and every executed rule cuts exactly one flexible link.
\item Every promoted link has a return at its own test.
\item Every mark has a certificate: a physical walk at its test from the head of the marked port back to its tail, of fewer than $k^2+k$ arcs. Every port is marked at most once.
\item A permanent link is removed only with its head or its tail: when its head dies, or when its tail dies or leaves ordinary service.
\item A promoted tail never installs a link again.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) New links start unflagged and flexible. A flag admission and a promotion happen only through a reported cycle, and each of them commits together with a cut on that same cycle. Since the system is a function, every link lies on at most one cycle. All other links of the cycle are older than $x\to b$, and links are never reinstalled under the same serial, so the installation of $x\to b$ closed this cycle. Hence a promotion or a flag admission on the current cycle after the installation of its newest link would have broken the cycle, and a deletion ends the occurrence. Changes of the input wiring preserve this reasoning, since a cycle consists of whole links and their wiring (\tref{Section}{sec:sp-links-links}). Therefore the cycle has existed unchanged since its newest installation, and no rule has promoted or flagged its newest link since then. The newest link could not have been promoted in its own installation batch either, because reports use the frozen system.

(2) If $q\le t$, Rule~1 applies, and it cuts the newest link, which is flexible by (1). Otherwise $q>t$. If some flexible link attains $q$, it differs from the newest link, whose test is $t<q$; so the cycle has at least two flexible links, and the flexible link preceding the promoted one in cyclic order exists and is distinct from it. Rule~2 cuts that link. If every link of test $q$ is permanent, the last maximum is permanent and the newest link is flexible, so a flexible link $v\to b'$ preceding the last maximum exists, and all links strictly between $b'$ and the maximum are permanent by the choice of $v\to b'$. The three subcases of Rule~3 are exhaustive. In Rule~3(c) the newest link is flexible, so the only flexible link is the newest one and $v=x$. In each subcase exactly one flexible link is cut. Each cut deletes only the indicated link.

(3) In Rule~2 the promoted link has test $q$, and the rest of the cycle from its head around to its tail has all tests at most $q$: the tests on the rest are at most $q$ by definition, and the newest link has test $t<q$. The justifying walks of these links, of at most $k$ arcs each, form a return at $q$. In Rule~3(b) the promoted link $v\to b'$ is certified, and its return is the one at its installation (\tref{Section}{sec:sp-links-search}), at its own test.

(4) Consider Rule~3(a). Every flexible test on the cycle is strictly smaller than $q$: the newest test is $t<q$, and no flexible link of the rest attains $q$. The rest of the cycle from $b'$ to $v$ has all tests at most $q$. The proposal of $v\to b'$ had test $t_v<q$, so every arc of its walk from $v$ to the ticket tail $y$ works at $q$. The cycle from $b'$ to $v$, followed by this proposal prefix from $v$ to $y$, is therefore a physical walk from $b'$ to $y$ at $q$. The cycle has fewer than $k$ links with walks of at most $k$ arcs, and the prefix has fewer than $k$ arcs, so the walk has fewer than $k^2+k$ arcs. A port is marked only in Rule~3(a) and only if it is unmarked.

(5) Every rule cuts a flexible link (by (2)), so no rule removes a permanent link. The other removals of a link are the death of its head, the death of its tail and the departure of its tail from ordinary service.

(6) This is part of the rule for promoted tails in \tref{Section}{sec:sp-links-search}: a promoted vertex without its link requests a final assignment instead of a root search.
\end{proof}

All certificate statements refer to regular neighborhoods; \tref{Section}{sec:sp-validity-closure} turns them into the bound of fewer than $J^{17}$ arcs on every return used by the analysis. Returns are never expanded recursively.

\subsection{Batch Order}\label{sec:sp-links-batch}

The actions of one preparation form a batch. They are executed in the following order:
\begin{enumerate}
\item cycle changes, port corrections and installations;
\item splits and deletions of failed external arcs (\tref{Section}{sec:sp-regions});
\item final assignments;
\item reservations.
\end{enumerate}
All cache reads for all reports precede the writes of the batch. All decisions are stored before any of them is committed, including whether a ticket was already marked. If another action marks a port in this batch, the change first affects proposals in later batches. All sinks decide from the state before the batch.

Links are maintained on the current physical ports, so the effect of a report is well defined even if its proposed head changes status later in the batch. Serial numbers break ties among simultaneous births. In the frozen function, the actual paths into distinct vacant roots, and the paths on different cycles, lie in separate basins, so these actions do not interfere; a port has its tail in one basin, so port corrections and searches do not conflict either. A failed link elsewhere can request an assignment in the same basin, and this is why assignments are delayed until after the installations and cycle changes. New links into another basin are initially unflagged. After an installation an ordinary root can have incoming paths from arbitrary other basins. Old links never change their test in place. Cycle changes use the links in cyclic order, ignoring all wiring arrows. A final assignment requested at a vertex already taken in this batch is skipped. No propagation uses a partially updated system. Reservations come last and use the tests of the state before the batch; this is conservative, because earlier reservations only remove heads.

\section{Final Regions}\label{sec:sp-regions}

This section describes what happens when a vertex requests a final assignment: the forward exploration along light arcs with its two size checks, the hierarchy of strong components with their thresholds $\lambda(C)$, the routing of offers through this hierarchy, the execution of splits, and the exact test by which a sink component is reserved. The main result is \tref{Lemma}{lem:sp-finalimpl}, which bounds the cost of all final regions by $O(Nz)$ and their system edits by $O(N)$. The reservation test is the only place where the grouping machinery uses the reservation rule of \tref{Section}{sec:sp-search-contract}. It decides on the actual graph, so every reservation obeys the rule independently of links, marks, names and the cache, and a poor grouping can cost time but cannot affect the exactness of the search (\tref{Lemma}{lem:sp-frontier}). We use the successor system, the stops and the batch order of \tref{Section}{sec:sp-links}, the reservation rule and \tref{Lemma}{lem:sp-frontier}, and the dynamic sets of \tref{Theorem}{thm:pre-sets}. That the size checks succeed in regular operation is proved in \tref{Lemma}{lem:sp-closure}. The next section, \tref{Section}{sec:sp-cache}, describes the cache of flagged ordinary links on which the root searches of \tref{Section}{sec:sp-links-search} operate.

As in \tref{Section}{sec:sp-links}, $T=W/F$ is the cap of the preparation, and a physical arc $e$ is light if $c(e)\le T$ (\tref{Section}{sec:pre-ranks}). Lengths are perturbed lengths on the physical graph, port-cycle arcs included.

\subsection{Final Assignments and the Exploration}\label{sec:sp-regions-assign}

\paragraph{The exploration.}
The assignment requests of a batch are processed one at a time, in the fixed order of the batch and after the cycle changes and installations (\tref{Section}{sec:sp-links-batch}). A request whose start has already been taken is skipped. Otherwise the algorithm grows the forward closure of the start along light physical arcs among the vertices that are still ordinary and live, by breadth-first search with temporary marks that are reset at the touched vertices. Breadth-first search uses a first-in first-out list and enters every vertex once, so it discovers the vertices in order of their minimum hop distance from the start: all vertices discovered from one layer enter the list behind that layer, and they are exactly its neighbors not yet seen. The algorithm makes two checks.
\begin{itemize}
\item \emph{Hop check.} The attempt is abandoned as soon as a vertex is discovered whose minimum hop distance from the start is $K=J^{15}$. The path by which breadth-first search discovered this vertex is then a simple path of $K$ arcs from the start in the closure.
\item \emph{Component check.} If the hop check does not abandon the attempt, the algorithm computes the strong components of the light graph induced on the closure, and abandons the attempt if one of them has more than $k$ members.
\end{itemize}
After either rejection the routing is left unchanged. Thus the hop check can reject only if the closure contains a simple path of $K$ arcs from the start, and the component check only if some strong component of the closure has more than $k$ members. \tref{Lemma}{lem:sp-closure} proves that neither condition holds, so that both checks pass, for every request whose start is at distance greater than $6r_{\rm sh}$ from the exceptional set $\mathcal E$ of \tref{Section}{sec:sp-locality-shift} and is still ordinary when the request is executed; this is a stronger margin than the regularity of actions, which requires distance greater than $4r_{\rm sh}$ (\tref{Section}{sec:sp-locality-shift}), and it is the margin used in \tref{Section}{sec:sp-total-count}; it does not claim the converse, and the algorithm never searches for a longest path. A vertex can have a simple path of $K$ arcs from the start and still a smaller minimum hop distance; the hop check does not reject because of it.

Since the physical degrees are bounded, a rejected attempt touches $2^{O(J^{15})}$ vertices and arcs, and this bounds its work, the strong-component computation included. The scratch space of these linear searches is reused. A successful attempt on $n_{\rm reg}$ vertices takes $O(n_{\rm reg})$ time in this stage.

\paragraph{Regions and retained arcs.}
After a successful attempt the closure becomes one \emph{final region}, and its vertices leave ordinary service permanently. The algorithm \emph{retains} every light arc between two vertices of the region, and every light arc from the region to a live vertex that became final earlier, released vertices included. Every light arc from the region to a vertex that was ordinary and live at this time lies inside the closure. Hence all retained arcs between different regions point backward in the order of creation, and no later assignment adds a retained exit to this region. In particular every cycle of retained arcs lies inside one region, and no retained arc leads to an ordinary vertex. Only retained arcs are used in the construction of components below; in every quantitative test they keep their length $c$.

\paragraph{Components and thresholds.}
Within every final region the algorithm keeps the strong components of the retained arcs. At the birth of the region it precomputes the hierarchy of these components under deletion of the retained arcs in decreasing order of $c$, arcs of equal length together. A current component $C$ with at least two members has the \emph{threshold} $\lambda(C)$, the least value such that the internal retained arcs of $C$ of length at most this value make $C$ strongly connected; a singleton has threshold $\lambda(C)=0$. Self-loops are ignored. Any two members of $C$ are joined by a path of fewer than $k$ arcs of length at most $\lambda(C)$ (\tref{Lemma}{lem:sp-regions-scc}(1)). A \emph{split} of $C$ removes all internal retained arcs of $C$ of length at least $\lambda(C)$, which leaves its children, the strong components of the remaining internal retained arcs; they have strictly smaller thresholds, and the shorter arcs between them are retained. One current component can be split at its own threshold without splitting any other component, and any arc between two components can be removed without changing the partition. Before a member is deleted individually, its component is split repeatedly until the member is a singleton; this rule also applies at settlement. A reserved component is retired as a whole, since none of its members stays in the partition.

\begin{lemma}[Final-region implementation]\label{lem:sp-finalimpl}
For every sequence of these assignments, splits, member removals and external deletions, the construction and maintenance of the final regions on the whole graph take $O(Nz)$ total work and $O(N)$ system edits. This bound excludes the unsuccessful explorations, the traversals, the constant cost of each sink query, and the ordinary links, flags and receiving chains, which are charged to their births even when they are removed at the death of a final vertex. A component whose test passes can route an offer from an entering member to any tail in it by fewer than $k$ light physical steps.
\end{lemma}

The proof occupies the rest of this section: \tref{Section}{sec:sp-regions-hierarchy} builds the hierarchy, \tref{Section}{sec:sp-regions-splits} executes splits, routes offers and maintains the exit lists, and \tref{Section}{sec:sp-regions-reserve} treats sink components and reservations. We begin with the facts about strong components on which the independence of splits rests.

\begin{lemma}[Strong components]\label{lem:sp-regions-scc}
Let $C$ be a current component.
\begin{enumerate}
\item Any two members of $C$ are joined by a simple path inside $C$ that uses internal retained arcs of length at most $\lambda(C)$ only; it has fewer than $k$ arcs.
\item If $C$ has at least two members, deleting all internal retained arcs of length at least $\lambda(C)$ leaves at least two strong components.
\item Splitting one component does not create a cycle through another component, and deleting an arc between two components does not destroy a path inside a component.
\end{enumerate}
\end{lemma}

\begin{proof}
A strong component is a maximal set of mutually reachable vertices. Every vertex on a path between two members of $C$ is mutually reachable with them, so the path lies inside $C$. Contracting the strong components gives a directed acyclic graph, since a cycle of the quotient would contradict maximality. With the internal retained arcs of length at most $\lambda(C)$ the component $C$ is strongly connected, so a path between two members can be chosen simple, and it has fewer than $k$ arcs because $C$ has at most $k$ members. This proves~(1). If $C$ remained strongly connected after the deletion of the top length class and all heavier arcs, the threshold would be smaller than $\lambda(C)$, contradicting minimality; this proves~(2). A cycle through another component after a split would already have existed before the split, since a split only deletes arcs, contradicting the acyclicity of the quotient; and a path inside a component uses no arc between components. This proves~(3). These observations justify independent splits, including splits made only to remove one member.
\end{proof}

\subsection{Building the Hierarchy}\label{sec:sp-regions-hierarchy}

The hierarchy of a region with $n_{\rm reg}$ vertices is built in $O(n_{\rm reg}z)$ time.

\paragraph{Strong components in linear time.}
Strong components are found by the algorithm of Kosaraju and Sharir~\cite{Sharir81}, two depth-first searches, the second on the transpose graph, in time linear in the number of vertices and arcs. Every graph to which we apply it is either a subgraph of the physical graph or, in the median recursion below, a contraction of such a subgraph; a contracted graph can have parallel arcs and vertices of large degree. In both cases the graph is given by its vertices and an explicit list of its arcs, each arc keeping the identifier of its physical arc. Before the two searches the algorithm builds the outgoing and the incoming adjacency lists of the graph by one scan of this list, so the computation takes time linear in the number of vertices and arcs of the graph, whatever its degrees.

\paragraph{Median recursion.}
Inside a strong component the algorithm divides the sorted distinct lengths of its internal arcs at the median, finds the strong components at the lower threshold, recurses inside each of them with the lower lengths, and recurses on the contracted graph for the larger thresholds. This is the recursion of Tarjan for hierarchical clustering by strong components~\cite{Tarjan83}. The details are the following.
\begin{itemize}
\item The contracted problem retains all crossing arcs and clamps the lower ones to the current \emph{base} threshold. At a recursive call with median $\tau$, the upper problem uses $\tau$ as its new base, and the lower subproblems inherit the previous base, initially zero. The clamped base value is always included in threshold tests and is excluded from the list of candidate lengths to bisect. The base arcs form a directed acyclic graph after contraction. Internal arcs longer than the median are not needed for connectivity in the lower subproblems.
\item When the median is taken, the lower middle value belongs to the lower part and is excluded from the upper part. A length interval that contains only one new value merges its base vertices at that value if the problem is nontrivial, because they form a directed acyclic graph at the base and the problem is strongly connected at the upper endpoint. A single threshold step thus gives the children directly, and singleton subproblems are finished immediately.
\item The crossing arcs and the internal arcs passed to the recursive calls form disjoint lists, and isolated vertices are output immediately. A contracted nontrivial problem has no isolated vertex.
\item A contracted vertex refers to the root of the hierarchy computed for its strong component at the lower threshold. For every higher test, paths in the projection lift through these components, and every path projects. Consequently splicing the lower hierarchies at the leaves of the upper answer gives exactly the required hierarchy.
\end{itemize}

\paragraph{Cost.}
A region can be much larger than $k$, so the algorithm sorts only the internal arcs of each initial strong component, separately, by comparisons at the birth of the region. An initial component has at most $k$ members, hence at most $2k$ internal arcs, and there are $O(n_{\rm reg})$ such arcs in total; sorting by merging sorted halves costs $O(n_{\rm reg}\log(2+k))=O(n_{\rm reg}z)$. Afterwards the arcs are filtered in order into the subproblems in linear time per recursion depth, with the clamped arcs kept separately, and the distinct lengths for the next median are collected by a scan. In a contracted problem it suffices to keep the identities of the physical arcs, even for parallel arcs. The arc lists of the subproblems at one recursion depth are disjoint, so by the bounded physical degree they hold $O(n_{\rm reg})$ arc records in total; the lower subproblems at one depth have disjoint vertex sets, and a nontrivial contracted subproblem has no isolated vertex, so it has at most twice as many vertices as arcs. Hence the subproblems at one depth have $O(n_{\rm reg})$ vertices and arcs together, and the strong-component computations and the filtering take $O(n_{\rm reg})$ time per depth. Every branch of the recursion halves the number of distinct candidate lengths, up to rounding, so its depth is $O(\log(2+k))=O(z)$. Every internal node of the hierarchy has at least two children, so the hierarchy has $O(n_{\rm reg})$ nodes. Together with the $O(n_{\rm reg})$ exploration, a successful region costs $O(n_{\rm reg}z)$, and every vertex becomes final at most once.

\subsection{Executing Splits}\label{sec:sp-regions-splits}

\paragraph{Prelisted deletions.}
At the birth of a region the algorithm determines for every internal arc the split at which it is deleted. Let $e$ be an internal arc, and let $\xi$ be the lowest common ancestor of the leaves of its two endpoints in the split hierarchy; $\xi$ is the last split at which $e$ is still internal just before the split. On the path from the root of the hierarchy down to $\xi$, inclusive, the arc is listed at the first node $\zeta$ with $\lambda(\zeta)\le c(e)$, if there is one, and the split of $\zeta$ deletes it. Otherwise it survives the split of $\xi$ as a crossing arc. Indeed the thresholds strictly decrease down the hierarchy, and a heavy internal arc must be removed even if its endpoints stay together in one child; waiting for $\xi$ alone could keep a heavy internal arc after an earlier split.

The lowest common ancestor and the highest qualifying ancestor are found by binary ancestor jumps. The jump tables are built separately for the initial strong components by doubling, a jump of $2^j$ parent steps being the composition of two jumps of $2^{j-1}$ steps, in $O(n_{\rm reg}\log(2+k))$ total time. To find a lowest common ancestor, equalize the depths and then take, in decreasing order, the largest jumps that keep the two ancestors distinct, finishing with one parent step if necessary. To find the highest qualifying ancestor, start at the lowest common ancestor if it qualifies and take the largest jumps that still qualify; this is correct because the qualifying nodes form a final segment of the path from the root. Each arc costs $O(\log(2+k))=O(z)$.

\paragraph{Moving members.}
Each subtree of the hierarchy stores its contiguous interval in a fixed order of the leaves, and its size. These are exact, because a member is removed only after its component has been split down to a singleton. At an actual split the largest child keeps the identifier of the component, that is, its list handle, and the other children receive new component identifiers. The algorithm then scans all vertices of the smaller children and processes every arc incident with a moved vertex, using a timestamp to avoid duplicate work. An arc that becomes crossing has at least one moved endpoint. A removed arc is assigned to its precomputed deletion list irrespective of these moves. A vertex moves only into a child that has at most half the members of its old component, so it moves $O(\log(2+k))=O(z)$ times. The largest-child convention concerns list handles only; a retired routing identity is never reused.

\paragraph{Routing.}
The component hierarchy itself serves as a combining tree, with every multiple branch binarized; its internal nodes are \emph{relays}. From a member port, a route goes up to the root of the current component, which has a single outgoing arrow, the \emph{test arrow}, to its own \emph{decision} node, with requirement $\lambda(C)$. A failed test stops the trace at the tail of the test arrow and requests one split; consequently a failed component test cannot also initiate an exit from this decision. At the decision the route uses a retained arc leaving the component, the current \emph{choice}. The choice arrow runs from the decision directly to the input slot of the head that belongs to this physical arc (every physical incoming arc has a fixed port), and its requirement is the length $c$ of the arc; a failed choice is deleted. Choices are taken from lists and retained until they are invalidated or the component splits. Specifically, when a component is created or loses its choice, it picks the first retained crossing arc of its list, and its choice is null exactly when the list is empty. No crossing arc becomes internal, a split at the head does not change the choice, and every arc becomes external at most once. A split retires only the wiring above the new children and the old decision. These routes are acyclic, by the order of the quotient within a region and because retained arcs between regions point backward.

By \tref{Lemma}{lem:sp-regions-scc}(1), the internal retained arcs of length at most $\lambda(C)$ survive until $C$ splits, so a component whose test passes, $\lambda(C)\le T$, routes from an entering member to any tail in it by fewer than $k$ light physical arcs; this is the routing statement of \tref{Lemma}{lem:sp-finalimpl}. Crossing arcs between the children of a split are shorter than its threshold and form a directed acyclic graph.

A surviving internal relay always represents a fixed nonempty set of members, none of which has been removed, and it retires no later than the first removal from this set. The entry witness of such a relay is the member through which it was entered. A passed decision witnesses all members of its component, while the position just before the component test witnesses at least the entering member.

\paragraph{Edits.}
The binarized hierarchy has linear size, and the root of every child acquires its own test arrow and decision at most once. Only the disappearance of the chosen arc, the destruction of the component or a split forces an edit of a choice, and a retained arc first becomes crossing in at most one split. Together with one port per physical incoming arc and the removals at death, the wiring and choice edits number $O(N)$.

\paragraph{Exit lists.}
For the sink test the algorithm keeps, at the final component of its tail, every physical arc that leaves the component and whose two ends are live, whether the arc is retained or not; this list is separate from the list of retained choices. A move of a member changes $O(1)$ list entries per touched arc. A change of liveness touches the physical incidences of the vertex, of bounded degree, separately from its virtual incoming list. By the halving argument above there are $O(Nz)$ list changes in total. Every list has $O(k)$ arcs. With the arc lengths made distinct by unique port suffixes, each list is a dynamic set of \tref{Theorem}{thm:pre-sets} of size $O(k)\le\bar w^{O(1)}$, so every change and every minimum query takes $O(1)$ time, and smaller-child moves incur no second logarithmic factor. The list maintenance thus takes $O(Nz)$ time.

\subsection{The Sink Test and Reservations}\label{sec:sp-regions-reserve}

\paragraph{The sink test.}
A \emph{sink decision} is a decision without a chosen exit. When a trace passes the test of a component $C$ and reaches its sink decision, the algorithm determines the minimum length $c(e)$ over \emph{all} physical arcs $e$ that leave $C$ for another live vertex, port-cycle arcs included, irrespective of retention and of any search mark. This minimum is read from the exit list of $C$ in constant time.
\begin{itemize}
\item If the minimum is at least $W$, including the case of no such arc, the algorithm reserves $C$.
\item Otherwise it does not reserve $C$, and the trace stops without change.
\end{itemize}
The test concerns the state before the reservations of the batch. Splits and deletions requested at other components cannot affect the validity of a reservation.

\paragraph{Reserving, settling and releasing.}
A reserved component is removed from the system. Since an entire current component leaves at once, its subtree of the hierarchy and its decision are retired outright. When a single member is settled, its forced splits come first, and then the singleton is retired. In both cases all incident retained arcs and virtual links are removed and the port wiring of the members is retired; the work is charged to the retired objects. An arc removed at a reservation never needs to be retained again. At a release the released members are restored as released vertices (\tref{Section}{sec:sp-links-links}), and the physical exit lists are updated for these heads. A released vertex itself stops a trace. The exit minima are maintained by the same smaller-child scans and by updates at individual status changes, in $O(Nz)$ total time, as shown above.

\paragraph{The reservation rule.}
Every vertex is reserved at most once. Every trace has at most one reservation stop, and there are at most as many traces as seeds (\tref{Section}{sec:sp-links-traversal}). Every reserved set is a current component, so it has at most $k\le J^{10}$ members, and the number of vertices reserved in one preparation is at most $k$ times the number of seeds. Thus the reservations obey the rule of \tref{Section}{sec:sp-search-contract}.

A component that is actually reserved has no exit shorter than $W$ to a vertex that is still live outside it: reserving other components first can only shrink this set of heads. Distinct reported sinks have disjoint member sets, and housekeeping on other components does not split a requesting sink. A newly assigned region is used first in a later preparation. These facts verify all conditions of the reservation rule, independently of the accuracy of the cache, of the marks and of the names. A quota stop needs no assignment.

\paragraph{Total cost.}
We collect the bounds. Every vertex becomes final at most once, and a successful region on $n_{\rm reg}$ vertices costs $O(n_{\rm reg}z)$ for exploration and hierarchy (\tref{Section}{sec:sp-regions-hierarchy}); prelisting and jump tables cost $O(z)$ per arc; member moves and the updates of the exit lists cost $O(Nz)$ in total; and the wiring and choice edits number $O(N)$ (\tref{Section}{sec:sp-regions-splits}). Retirements are charged to the retired objects. This completes the proof of \tref{Lemma}{lem:sp-finalimpl}. \qed

\section{Learned Trees, Names and Directories}\label{sec:sp-cache}

This section describes the cache that a root search of \tref{Section}{sec:sp-links-search} consults: the flagged links learned from earlier cycles, and the packed records through which a search reads them. Root queries must not enumerate the passing incoming vertices one by one, and the count of cancellations in \tref{Section}{sec:sp-count} needs flags that persist until their links are removed, through all depths of the recursion. We prove that the flags form a forest in every execution (\tref{Lemma}{lem:sp-flag-forest}), describe what is written to a flagged path when a cycle rule or a port correction changes it (\tref{Section}{sec:sp-cache-views}), show that all operations on a view take $O(z)$ time on a constant number of words (\tref{Lemma}{lem:sp-pack}), bound the directories that recover exact addresses (\tref{Lemma}{lem:sp-dir}), and realize the assignment of a view to a path by lazy tags on a second instance of the paths of \tref{Section}{sec:sp-trees} (\tref{Section}{sec:sp-cache-assign}). The section uses the cycle rules (\tref{Definition}{def:sp-cycle-rules} and \tref{Lemma}{lem:sp-cycle-rules}), the batch order of \tref{Section}{sec:sp-links-batch}, the parameters of \tref{Lemma}{lem:pre-params} and the settlement bound of \tref{Lemma}{lem:sp-bounded}. That the data read from the cache are exact in regular situations is proved in \tref{Section}{sec:sp-validity}; the guards that keep every execution bounded and the locality of views are in \tref{Section}{sec:sp-locality}. The retention of information about short cycles draws on \cite{GrishinZ26b}.

Two terms are used throughout. An \emph{exchange cut} is any cut of a link by a cycle rule other than a cancellation; transfers are included. A \emph{port correction} is either a disable of a port whose head is dead or a learned raise of the search length of a port. A \emph{witness} of a vertex is a short light walk from a seed, as specified in \tref{Section}{sec:sp-locality-wit}; in particular the vertices on reported cycles and on passing cache walks are witnessed.

\subsection{The Flag Forest and Names}\label{sec:sp-cache-forest}

The cache consists of individually flagged ordinary links. Recall from \tref{Section}{sec:sp-links-search} that a flag belongs to one link occurrence and requires both endpoints to be ordinary. New links start unflagged, a flag is admitted only by a cancellation (Rule~1 of \tref{Definition}{def:sp-cycle-rules}), and the deletion of a link removes its flag; so does the departure of either endpoint from ordinary service, even when the link itself survives.

\begin{lemma}[Flag forest]\label{lem:sp-flag-forest}
In every execution the following hold.
\begin{enumerate}[label=(\roman*)]
\item No cycle of links is flagged entirely; in particular, the newest link of every reported cycle is unflagged.
\item The flags form a forest, whose trees are directed toward their roots.
\item The cycles reported in one batch are vertex-disjoint, and so are the flagged paths walked by the admissions of one batch; the flag trees involved in distinct admissions of a batch are disjoint.
\end{enumerate}
These statements do not depend on the guards: they hold even when other actions of the batch fail their guards.
\end{lemma}

\begin{proof}
Links never change in place; a link only appears by installation and disappears by removal. Since every ordinary vertex has at most one outgoing link, the links form a functional graph, and at any time a link lies on at most one cycle of links.

(i) Consider a cycle $C$ of links and its newest link $x\to b$. All other links of $C$ are older, so $C$ exists, unchanged, from the installation of $x\to b$ until one of its links is removed. Suppose that $x\to b$ is flagged. A flag is admitted only on a link of a reported cycle $C'$ whose newest link $x'\to b'$ is canceled, and $x'\to b'$ is newer than the admitted link. Thus $C'$ contains $x\to b$ and a link newer than $x\to b$, so $C'\ne C$. But $C'$ was reported after the installation of $x'\to b'$, hence after the installation of $x\to b$, and at that time the only cycle through $x\to b$ was $C$. This is a contradiction. Hence the newest link of every cycle, and in particular of every reported cycle, is unflagged.

(ii) By~(i) no cycle of links consists of flags. Since the flags are links and every vertex has at most one outgoing link, the flags form a forest with arrows toward the roots. There is also a direct argument by induction over batches. Every admission commits only together with the cancellation of the newest link of its cycle. Installations of the batch are unflagged. A cycle of flags after the batch would consist of links that existed before the batch and would contain an admitted link $u\to v$ (otherwise it existed before the batch); it would therefore be the unique cycle through $u\to v$ in the frozen function, that is, the reported cycle of that admission, whose newest link has been removed.

(iii) Distinct cycles of a functional graph are vertex-disjoint. An admission walks two flagged paths, both on its own reported cycle: the first from $b$ to the first unflagged step $u\to v$, the second from $v$ along flags to their end $a$, which is reached at the latest at $x$, since $x\to b$ is unflagged by~(i). The roots $u$ and $a$ of the two trees combined by an admission lie on that cycle. A flagged path from a vertex of another cycle follows the links of that cycle and never reaches $u$ or $a$, and a flagged path from a vertex of the same tree cannot leave it. Hence the trees of distinct admissions are disjoint.
\end{proof}

\paragraph{Names and references.}
Every physical vertex receives an independent uniform \emph{name} of
\[
 \beta=2^{\lfloor J/8\rfloor}
\]
bits, obtained by truncating a random word. The names are independent of the shift $Z$ and of all implementation coins. Names are used only for equality tests in parallel. Separately, an \emph{exact reference} identifies each vertex record of a view, including both of its ports. A port stores the name of its head, even if that head is not in the view. \tref{Section}{sec:sp-locality-range} bounds the range within which a false match of names can matter. A test is coded by its exponent, in $O(1+\log w)$ bits, together with constantly many special tags. A positive length is rounded to the grid by taking the ceiling of its logarithm, dividing by $J^{1000}$ and rounding up.

\subsection{What Is Written to a Path}\label{sec:sp-cache-views}

\paragraph{Views.}
A \emph{view} at a vertex $a$ describes a flagged tree into $a$, possibly together with extra ancestors of $a$. It stores, by position:
\begin{itemize}
\item the names and exact references of its vertices;
\item their physical ports with the names of their heads, an enabled bit per port, and the effective rounded length of each port, that is, the rounded physical length together with any learned raise;
\item the tree edges, each pointing to the parent, with their tests;
\item the ancestor relation, including equality.
\end{itemize}
The actual links remain individually accessible. The intended read at $a$ gives the passing incoming tree at the cap $T$, together with all ports to live heads; a dead head outside the tree may remain in the record. A missing view reads as the singleton $a$ with its actual ports, omitting heads that are not live. No map from all vertices to their roots is needed.

A read at $a$ keeps $a$ and all vertices whose stored parent path to $a$ passes at the cap, and it drops the outgoing step of $a$. A physical port can point to a vertex outside the restricted tree, so heads are compared in the common name space. Suppressing a dead port clears its enabled bit.

\paragraph{Writes.}
All walks of a batch use the frozen flags of the pre-batch state. The cache is changed by the following operations.
\begin{itemize}
\item \emph{Cancellation} of the newest link $x\to b$ of a reported cycle. Follow flags from $b$ to the first unflagged step $u\to v$ before reaching $x$. Then follow flags from $v$ to their end $a$, which may be $x$. Read the views at $u$ and at $a$. Flag $u\to v$, combining the two trees by this edge, and assign the combined view to the entire path $v,\dots,a$. These are exactly the ancestors that acquire descendants. All tests on the two paths pass at the cap.
\item \emph{Exchange cut} of a flagged link $u\to v$. Walk the same second path, from $v$ along flags to their end $a$, and assign to $v,\dots,a$ the view at $a$ with the subtree of $u$ deleted. The cut does not change the view at $u$. An exchange cut of an unflagged link needs no such work.
\item \emph{Port correction}. When a port at $y$ is found dead or underpriced in the search at a vacant root $x$, walk the flagged path from $y$ to $x$ and assign the corrected view at $x$ to that path. A root query without such a correction merely reads the view of the root; this is a point read in the sense of \tref{Proposition}{prop:sp-trav}.
\end{itemize}
The vertices of the path to which a write assigns a view are the \emph{recipients} of the write: $v,\dots,a$ for a cancellation or an exchange cut, and the walked path from $y$ to $x$ for a port correction.
Other removals, namely deaths and entries into final service, do not send view updates; the flags concerned are cut physically. A path that uses such a removal can no longer pass all tests up to an ordinary witnessed root; this is proved in \tref{Section}{sec:sp-validity}.

\paragraph{Disjointness of the walks.}
The two walks of a successful cancellation are disjoint: they are the segments $b,\dots,u$ and $v,\dots,a$ of the reported cycle, which has the missing step $u\to v$ in addition to its unflagged newest step $x\to b$. Walks of different cycles are disjoint by \tref{Lemma}{lem:sp-flag-forest}(iii). In regular operation every correction walk ends at its own vacant root, and the paths of the frozen function into distinct vacant roots lie in distinct basins; so the correction walks are mutually disjoint and disjoint from the cycle walks.

\paragraph{Size and height guards.}
At depth $d$ the \emph{raw stored views}, that is, the views as written, before a read restricts them to the passing tree at the cap, are guarded on reads by $2^d$ positions and height $1+d(k+1)$, counted in physical vertices, and on writes by the same bounds with $d+1$ in place of $d$. The union of two guarded reads has at most $2\cdot2^d=2^{d+1}$ positions. In regular operation a path in the union ascends an old tree, takes the new edge and follows part of a cycle of fewer than $k$ steps, so its height is at most
\[
 1+d(k+1)+k\le 1+(d+1)(k+1).
\]
Restricting and deleting do not increase the height. The bounds include the extra ancestors that a view stores beyond its recipient. No such unconditional bound is imposed on an actual flag tree; the read invariant of \tref{Lemma}{lem:sp-clean} implies the bounds on the passing trees that are needed. The guards themselves are listed in \tref{Section}{sec:sp-locality-guards}.

\subsection{Constant-Word Parallel Operations}\label{sec:sp-cache-packed}

\begin{lemma}[Packed view operations]\label{lem:sp-pack}
At any depth, a checked view and a bounded list of recipients take a constant number of words each. Restriction, path comparison, disjoint union with one new edge, deletion of a subtree, a port correction, and simultaneous root queries at all candidate thresholds each take $O(z)$ time, uniformly in $w$.
\end{lemma}

\begin{proof}
This proof treats the names and relations; the exact references are stored in a separate vector, whose size is bounded in \tref{Lemma}{lem:sp-dir}.

\emph{Layout.} We use
\[
 P=2^{h+4}
\]
positions per axis. At most ten axes are needed, and we allow $P^{16}$ fields for padding and intermediate products. A field width $\Delta=O(\beta+1+\log w+J+P)$ suffices, rounded up to a power of two; it includes guard bits for summing $P^{16}$ terms and the padding needed for the layout conversion in the proof of \tref{Lemma}{lem:sp-dir}. There is no factor of $w$ per name. All of this fits in $O(w)$ bits. Indeed, by \tref{Lemma}{lem:pre-params}, $h\le2+J/(100000z)$ with $z\ge2$, so
\[
 P^{16}\beta=2^{16h+64+\lfloor J/8\rfloor}\le 2^{96+0.00008J+J/8}<2^{J-1}<\log(n+16)
\]
for large $n$, and similarly $P^{16}(1+J+P)\le 2^{17(h+4)}(J+2)=o(\log n)$. For the term $\log w$, the function $(\log w)/w$ is nonincreasing for $w\ge3$ and $w\ge\lceil\log n\rceil$, so
\[
 \frac{P^{16}\log w}{w}\le\frac{P^{16}\log\lceil\log n\rceil}{\lceil\log n\rceil}\longrightarrow0 .
\]
Hence $P^{16}\Delta=O(\log n+w)=O(w)$.

Consecutive $\Delta$-bit fields are written in lexicographic order of their coordinates, field number $\iota$ starting at bit $\Delta\iota$ from the low end. The powers of $P$ beyond those of the data cover padding and intermediate products. Masks and multipliers for each depth are constructed once, by loops over positions, in time polynomial in $\log n$, using shifts for whole fields.

\emph{Broadcast and summation.} Let the stride of one axis be $\tau$ bits. Multiplying by $\sum_{\iota<P}2^{\tau\iota}$ broadcasts the field at coordinate zero to all coordinates of the axis. The same product, read at coordinate $P-1$, sums the axis. Terms that cross into the next slab of the axis have coordinates below $P-1$ there and cannot interfere: the possible positions are $\iota+\iota'$ with $0\le\iota,\iota'<P$, and for each $\iota$ there is exactly one term at $P-1$. The sum fields are then masked and shifted back to coordinate zero. No carries cross fields, since at most a fixed number of axes are reduced before Boolean results are reset to indicators.

\emph{Comparisons and masks.} Guarded field subtraction, masks and zero tests implement parallel comparisons: for data $u',v'$ below $2^{\Delta-1}$, the high bit of $(2^{\Delta-1}+u')-v'$ is one exactly when $u'\ge v'$. Subtracting an indicator from the guard bit and clearing the guard expands the indicator to a data mask. Occupancy masks are included in all tests. Axes are moved by broadcasting, selecting equal coordinates and summing out the old axis. A selected list is compressed by computing, in parallel, the number of earlier selected indices, and writing each selected entry, by equality with its new index, through broadcast and summation. This allows renumbering both axes of a relation, joining arrays and testing disjointness of local identities. A selected field is extracted by the same operations.

\emph{Tree operations.} Write $\Desc(\iota,\iota')=1$ if row $\iota$ descends from row $\iota'$ (including $\iota=\iota'$). To filter paths at a threshold, reject a descendant $\iota$ of the specified ancestor $\iota_a$ if some edge on its path to $\iota_a$ exceeds the threshold: an edge at row $\upsilon$ lies on that path if $\Desc(\iota,\upsilon)\Desc(\upsilon,\iota_a)=1$ and $\upsilon\ne\iota_a$, and we sum the indicator of an excessive test over $\upsilon$. On a join, add the rectangle of the incoming descendants against the ancestors of $v$. On a restriction, keep the induced ancestry. The height is the maximum number of ancestors of a row. For a path comparison, test the consecutive names of the path against the parent entries and require the endpoints in order. Trees are built from singletons by these operations only, so the transitive closure is never recomputed.

\emph{Root queries.} In parallel for all thresholds $t$, form $S(t)$ and the physical adjacency among its rows by equality of head names, using only enabled ports of effective length at most $t$. Add the diagonal on the included rows and form the $k$-th and the $(k-1)$-st powers by binary powering, with $O(\log k)$ Boolean matrix products; each product broadcasts into triples, takes the AND and sums with a test for nonzero. With the diagonal on included rows only, the $l$-th power for $l\ge1$ detects walks of at most $l$ hops, by concatenation and padding. The $k$-th power gives the volume test, and the $(k-1)$-st power gives the tails of exits. No walk is written out. The numbers of reached rows and the arcs to heads not matched in $S(t)$ are parallel comparisons and sums. Each row supplies at most two physical thresholds and one link threshold, besides the cap and the historical test $\max(1,Q_x)$; so the at most $3P+2$ thresholds are kept, with duplicates, in a constant number of parallel arrays of length $P$. Candidates are compared by test, event priority, position, port and finally array position, and the minimum is found by rejecting every candidate that has a better rival in an all-pairs comparison. The axes for threshold, row, column, middle, port and copies for comparisons suffice. The cost is $O(1+\log k)=O(z)$, including the structural checks.
\end{proof}

\subsection{Directories and Address Recovery}\label{sec:sp-cache-dir}

The exact references of a view are kept in a \emph{reference vector}, which uses the same occupied positions as the names but a different field width and padding. Group the depths into \emph{bands}
\[
 \{0\},\ \{1\},\ [2,4),\ [4,8),\ \dots,
\]
truncated at $h$. At the first depth $d$ of a band, every call creates a fresh \emph{directory}, used in that call and its descendants at depths in the band. A written view records its writing depth and its directory. Only an older write at a smaller depth can be read, and a read within the same band requires the same directory (both are guards of \tref{Section}{sec:sp-locality-guards}). All directories and all written views are kept as immutable records until the end; a directory can only be appended to. Directories are stored in doubling arrays indexed by slot number, with an enduring header; geometric growth gives constant amortized cost per append, and no array is allocated at the size of the upper bound below.

\paragraph{Slots.}
A slot of a directory is created only in two ways:
\begin{itemize}
\item a \emph{singleton default}, when a read finds no view and creates the singleton with its actual ports; the slot gives the full address of that vertex;
\item an \emph{import}, when a read takes a view written in an earlier band; then \emph{one} slot is allocated, pointing to the old view, and all entries refer to that slot together with their respective positions in the old view.
\end{itemize}
A reference within the same directory is copied as it is, and a read of a view from the same band creates no slot.

\begin{lemma}[Directories]\label{lem:sp-dir}
\begin{enumerate}[label=(\roman*)]
\item In every execution, every directory created at depth $d$ receives at most $H_{h-d}J^{60}$ slots, for sufficiently large $n$.
\item With the precomputed slot bound, slot numbers have $O(1+z+\psi^{-\max(0,d-1)}\log n)$ bits, and a reference vector at any depth of the band of $d$, together with its padding, takes a constant number of words.
\item The actual address of an entry of a view is recovered in $O(1+\log(2+h))=O(z)$ time, without iterating over the entries of any view.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We enumerate the slot creations; the enumeration is deterministic and holds in every execution, including irregular ones and actions that are rejected by guards. Each read creates at most one slot. A root query reads once, a cancellation twice (at $u$ and at $a$), and an exchange cut once (at $a$); correction walks and same-band reads create none. Every trace begins at a starting tree, and distinct starting trees contain distinct seeds (\tref{Section}{sec:sp-links-traversal}), so there are at most as many traces as seeds; every trace ends in at most one terminating stop, and a reported cycle is one action shared by the traces that it joins. Hence a preparation creates at most a constant number of slots per seed, far fewer than $J^{50}$.

It remains to count seeds. Let the directory belong to a call at depth $d$, that is, at level $h-d$, and fix a level $i\le h-d$ in its subtree. The calls at level $i$ in this subtree have disjoint settlement sets, all inside the settlement set of the call at level $h-d$, which by \tref{Lemma}{lem:sp-bounded} has at most $2H_{h-d}$ members. The seed heads of a full call are settled by its return, so the full seeds at level $i$ number at most $2H_{h-d}$. A partial call at level $i$ settles at least its quota $H_i$, so there are at most $2H_{h-d}/H_i$ of them, each with at most $A_i$ seeds; they contribute at most $2H_{h-d}A_i/H_i\le2H_{h-d}$ seeds. Summing over the at most $h+1$ levels, the number of slots is at most
\[
 (h+1)\cdot4H_{h-d}\cdot J^{50}\le H_{h-d}J^{60}
\]
for large $n$, since $h+1=O(J)$.

As a safeguard that makes the field widths below independent of this count, the algorithm checks, before allocating a slot, that the directory has fewer than $H_{h-d}J^{60}$ slots, and otherwise rejects the requesting action, which then counts as a stop (\tref{Section}{sec:sp-locality-guards}). By the count just given this guard never rejects an action.

(ii) By the minimality of $h$ and \tref{Lemma}{lem:pre-params}, $\log H_{h-d}=O(\psi^{-\max(0,d-1)}\log n)$, and $\log J^{60}\le60z$; so slot numbers below $H_{h-d}J^{60}$ have $O(1+z+\psi^{-\max(0,d-1)}\log n)$ bits. Positions have $\log P=h+4=O(J)$ bits. The reference vector of the band of $d$ has capacity
\[
 P_d=2^{2d+5},
\]
which is constant ($32$ and $128$) for the first two bands, but only $\min(P,P_d)$ positions are ever used, since a view has at most $P$ positions. Its fields hold a slot number or a position, with width the bound above plus $O(J)$ bits; one tag bit distinguishes direct slots from references to positions of old views. The widths are computed from the integer bit lengths of the slot and position bounds. In the bands with $d\ge2$, including padding as in the proof of \tref{Lemma}{lem:sp-pack}, the field budget in bits is at most a constant times
\[
 \min(P,P_d)^{10}\bigl(J+P+\psi^{-\max(0,d-1)}\log n\bigr).
\]
For $d\ge2$ we have $\min(P,P_d)^{10}\psi^{-(d-1)}\le2^{20d+50-100000z(d-1)}\le1$, since $z\ge2$; and $\min(P,P_d)^{10}(J+P)\le P^{10}(J+P)\le2^{11(h+4)}J=o(\log n)$ by the bound on $h$. So the budget is $O(\log n)=O(w)$ bits. In the bands $\{0\}$ and $\{1\}$ the capacity is constant, a write has at most $2$ and $4$ positions, far below $32$ and $128$, and each of the constantly many fields of $O(1+z+\log n)$ bits uses its own word. All masks are precomputed as in the proof of \tref{Lemma}{lem:sp-pack}.

\emph{Synchronizing the two layouts.} The name and relation data are stored in the fixed layout of \tref{Lemma}{lem:sp-pack}, occupied positions first. In a band starting at $d$, all input and output lists have size at most $P_d$, and also at most $P$. Filtering, restriction and concatenation require transferring one selection bit per position from the name layout to the vector layout. We gather these bits into a dense bit string and scatter them to the new stride. For $\xi$ bits in fields of width $\Delta'>2\xi$, with bit $\iota$ at position $\Delta'\iota$, multiply by
\[
 \sum_{\iota'<\xi}2^{(\Delta'-1)\iota'}.
\]
The term for the pair $(\iota,\iota')$ lies at position $\Delta'\iota+(\Delta'-1)\iota'$. The window of $\xi$ bits beginning at position $(\Delta'-1)(\xi-1)$ contains exactly the terms with $\iota+\iota'=\xi-1$, at position $(\Delta'-1)(\xi-1)+\iota$, so it gives the bits in order; all terms have distinct positions, and since $\Delta'>2\xi$ the other diagonals miss the window. For the reverse direction, multiply the dense bits by the same sum and mask the positions $\Delta'\iota$, which receive exactly the terms with $\iota'=\iota$. We take $\xi=\min(P,P_d)$, padding both field widths to exceed $2\xi$ where necessary, which still fits. The reference vector is then compacted and concatenated by the same parallel counts as in the proof of \tref{Lemma}{lem:sp-pack}. No general permutation is needed: restrictions keep the stable order, and a union puts the second list after the first. Validity bits and range checks prevent dereferencing nonexistent entries. At depth $d'$ in a band starting at $d\ge1$ we have $d'+1\le2d$, so both inputs, with at most $2^{d'}$ positions each, and the guarded output, with at most $2^{d'+1}\le2^{2d}<P_d$ positions, fit the capacity; the dimensions are checked before copying.

(iii) A singleton has a direct slot that gives its full address. On a read of a view from the same band, the input order and the references are retained. On an import, the new vector is built from broadcasts and precomputed indices only, using the actual positions of the old view \emph{before} filtering; the full vector of the old view never has to be repacked, and even a read used only to recover an address can index the old view directly. Only joins, restrictions, deletions and corrections produce new vectors. For example, if positions $0,3,5$ are kept when a view is first imported, they receive the new positions $0,1,2$, with the common import slot and the old indices $0,3,5$; later joins in that band move these references intact, and no old directory is ever copied.

Consequently a position in an immutable view resolves, by induction on the writing depth, to the singleton that first supplied that row, irrespective of all name comparisons. Each indirection goes back at least one band, and there are $O(1+\log(2+h))$ bands. Hence retrieving an individual exit tail costs $O(1+\log(2+h))=O(z)$, and no step iterates over the entries of a view. Each stored view uses constant space.
\end{proof}

\subsection{Realizing a Path Assignment}\label{sec:sp-cache-assign}

The flagged paths are represented by a second instance of the dormant paths of \tref{Section}{sec:sp-trees}, without any offer skeleton.

\paragraph{Wiring.}
Every physical receiver has a separate binary receiving chain for its flagged inputs, apart from a private start port. Each admission adds a junction next to the receiver, and the admission guard allows no more than $h+2$ admissions per receiver over its lifetime. A flag carries its test on its first step into the chain. The artificial input and the top of the chain have distinct slots at the physical receiver. On death or departure from ordinary service, the receiver and all its junctions are retired. Apart from this disposal, only constantly many arrows change per admission, and removing a flag only cuts its first arrow into the chain. This second system needs binary fan-in although views omit the auxiliary wiring.

\paragraph{Walks.}
A walk starts by an artificial input to its first vertex, a private input port that is used once and then removed, and follows the flagged function up to its end, including the receiving chains. The two walks of a cancellation are separate walks. In regular operation the walks use fewer than $k$ flagged links for cycle work and at most $(h+1)(k+1)$ for a correction; each such link expands into at most $k$ physical arcs, which matters only for locality. Each step traverses at most $h+O(1)$ junctions, so a walk has at most $((h+1)(k+1)+1)(h+3)<J^{12}$ nodes. All paths use the same name layout, even when their tags point to views in different directories.

\paragraph{Lazy tags.}
Ropes are the search trees on sequences of \tref{Section}{sec:sp-streams-ropes}, with the shortening stacks of \tref{Section}{sec:sp-trees-repr}; outside the cost analysis, only the invariant displayed below is used. The assignment of a view to a walk is a lazy replacement tag on the rope assembled for the walk. The tags are maintained by the following rules.
\begin{itemize}
\item A pending tag is pushed to both children before a rotation, a split or a change of children, in constant work per touched node.
\item A tag is assigned only on a closed tree without an open shortening stack.
\item Before a search path is projected, the tags on that path are pushed down in top-down order, using the path stored on the ascent; and tags are pushed before nodes are placed on a shortening stack. Thus a remaining stack never conceals a pending replacement above the ordinary tail, and a whole detached subtree keeps its tag.
\item An assignment replaces older pending tags on its rope.
\end{itemize}
Pushing a tag to both children before separating or moving them preserves the meaning of the tags, so we have the following invariant:
\begin{quote}
\emph{at any physical vertex, a read returns the last tag assigned to any walk containing that vertex, or the singleton default if there is none.}
\end{quote}
A single read by general exposure costs $O(z)$ expected amortized time; a read that belongs to no walk and makes no edit is a point read of \tref{Proposition}{prop:sp-trav}.

\paragraph{Assembling a walk.}
Each walk begins at its artificial input and takes consecutive suffixes of dormant ropes, splitting off the inactive prefixes. The suffixes are reassembled in walk order, and the assembled rope is cut at the end of the walk and at the artificial input. Suffixes are marked immediately. No internal activation, packing or high-tree work is required. Stops, first blocks, hits on marked paths and general cuts cost a bounded number of events per walk or edit. A walk is limited to $J^{12}$ nodes, and a last block is split at the limit if necessary. Artificial inputs have one-element streams, and their edits are counted.

The cost analysis of simple entries in \tref{Section}{sec:sp-entries-simple} applies to this system, with the larger polynomial size bound $3J^{12}$ in place of $2k$, which is still negligible against the inverse of the minimum analysis weight $J^{-100}$; this is carried out in \tref{Section}{sec:sp-entries-flags}. Hence the expected work of the second system is $O(z)$ times the total number of walk starts, births, edits, exceptional node occurrences and point reads, as stated in \tref{Proposition}{prop:sp-trav}.

\section{Guards, Locality and Exceptional Events}\label{sec:sp-locality}

This section isolates the places where the randomness of the algorithm can make the cache of
\tref{Section}{sec:sp-cache} wrong or the grouping of \tref{Section}{sec:sp-links} wasteful, and
bounds their cost. It proves five facts. First, a list of guards that every action checks against
the actual graph and the actual flags makes all cache operations safe for every outcome of the
randomness (\tref{Section}{sec:sp-locality-guards}). Second, even an incorrect match of names
affects only a bounded physical range, deterministically (\tref{Lemma}{lem:sp-range}). Third, name
collisions within this range are so rare that all work near them can be paid directly, and away
from them every name comparison is faithful (\tref{Lemma}{lem:sp-collision}). Fourth, the vertices
near the marks of the random shift, enlarged by any fixed polynomial radius, have negligible
expected number (\tref{Lemma}{lem:sp-shift}), and away from them every activation is retired by
the return of its call and no reserved vertex is released (\tref{Lemma}{lem:sp-wit}). Fifth,
sink decisions of final regions that cannot reserve because of a short physical exit occur
$O(N)$ times in expectation (\tref{Lemma}{lem:sp-loss}). The validity of the cache
(\tref{Section}{sec:sp-validity}), the count of link changes (\tref{Section}{sec:sp-count}) and
the total cost (\tref{Section}{sec:sp-total}) rest on these facts. We use the search contract and
its exactness (\tref{Lemmas}{lem:sp-frontier} and~\ref{lem:sp-bounded}), the bound
\eqref{eq:sp-partial} on partial seeds, the rules of \tref{Sections}{sec:sp-links}
and~\ref{sec:sp-regions}, and the cache of \tref{Section}{sec:sp-cache}.

Throughout, distances between physical vertices are \emph{undirected} hop distances in the
physical graph. Since in-degree and out-degree are at most two, every vertex has undirected degree
at most four, so a ball of radius $\zeta\ge0$ contains at most
$1+4+\dots+4^{\lceil\zeta\rceil}\le4^{\zeta+2}$ vertices. For a set $Y$ of physical vertices,
$Y^{+t}$ is the set of vertices at distance at most $t$ from $Y$. As in
\tref{Section}{sec:sp-cache}, an \emph{exchange cut} is any cut made by a cycle rule other than a
cancellation (a transfer included), and a \emph{port correction} is a disable or a learned raise.

\subsection{Unconditional Guards}\label{sec:sp-locality-guards}

The cache is only advice: links never transmit offers, every settlement uses actual offers, and
every reservation is tested on the actual graph (\tref{Section}{sec:sp-regions-reserve}). Its
data may nevertheless be wrong, for example after a collision of names. The following guards
bound the damage for every outcome of the shift and the names. Every action validates all its
reads, walks and required writes before it commits, and the guards apply also to the initial case
of a singleton view, with its actual ports. An action that fails a guard is \emph{rejected}: it is
left undone and charged as a stop. This applies also to a reported cycle, whose omitted join then
remains a cut. A rejection does not make a vertex a permanent end of the traces; the only such
vertices are the released vertices, which have no outgoing step (\tref{Section}{sec:sp-links-links}). A failed size check of a final assignment likewise leaves the
old routing in place. A failed update may leave a cycle of the system for later consideration,
and the flags still form a forest (\tref{Lemma}{lem:sp-flag-forest}). For the maintenance of views
on cycles, every exchange cut is treated with the exchange rule of
\tref{Section}{sec:sp-cache-views}, and the terms dead-port walk and dead-port update cover both
kinds of port correction.

\paragraph{Agreement with the actual graph.}
\begin{itemize}
\item An exit must be an actual port with the indicated head name and rounded physical length. A
  new link needs a live head distinct from the installing tail. A learned raise needs a real
  improvement. A port is disabled only if its head is actually dead, and only if it is still
  enabled.
\item For a correction, the tail row and the port are verified by name and port number, and the
  proposed new value must agree with the actual port record. Before walking for a dead-port update,
  the tail must still be ordinary; otherwise the update is rejected.
\item For length data the physical code is kept separately from any learned raise. A cycle change,
  including a promotion or the mark of a ticket, is validated before it commits. No check relies
  on a numerical address guessed from a short name.
\item A missing view creates a singleton with the actual physical ports to live heads. Each
  singleton uses the actual vertex, and exit ports use actual references, even on a collision of
  names.
\end{itemize}
No test of the cache can change a settlement, the graph or a reservation test.

\paragraph{Structure of views and walks.}
\begin{itemize}
\item The algorithm checks the view size, the height, distinct identities on merging, the
  presence of the required endpoints and links in the views being edited, the path limits and the
  admission bound. The size and height bounds are those of \tref{Section}{sec:sp-cache-views}:
  at depth $d$, the bounds for $d$ previous preparations on reads and for $d+1$ on writes.
\item Views are formed only by copying records, by joining two views with an actual step at its
  endpoints, located by name, and by restricting and correcting. The tree structure is verified in
  the packed data: a unique root, strict ascent from each row to its parent, the ancestor
  recurrence at each row, distinct vertex names within a tree, and the indicated tree edge for a
  deletion. Concretely, the ancestor set of each nonroot row must be the ancestor set of its parent
  plus the row itself, hence strictly larger, the root's set must consist of the root alone, and
  every occupied row other than the root must have exactly one parent. The strict growth of the
  sets precludes cycles and forces the stored relation by induction.
\item A walk follows only passing flagged steps and is rejected at a failure or at a hit on a
  previously marked position. To inspect a stop on a walk, the algorithm uses the individually
  accessible outgoing link of the physical endpoint. Tests on stored steps are checked by the
  maxima of the ropes, as in the main forest (\tref{Section}{sec:sp-trees}).
\item A dead-port update requires the actual walk to end at the specified root, with the
  specified port in its view. Cycle walks are processed before dead-port walks.
\item If the first walk of a cancellation, from $b$ toward $x$, reaches $x$ without finding an
  unflagged step, the action is rejected (\tref{Section}{sec:sp-links-rules}).
\item A proposed tag is rejected if its tree does not contain the recipient path as a path, in
  order. When the two walks of an admission are assembled, only the second walk needs this check.
\item An endpoint outside the checked path is never overwritten. At a recipient of a tag, the
  restriction to its descendants is implicit: a tag stores the whole immutable view, and a later
  read selects by the recipient's own name.
\item An action whose allocation of directory slots would exceed the precomputed bound of
  \tref{Lemma}{lem:sp-dir} is rejected (\tref{Section}{sec:sp-cache-dir}).
\end{itemize}

\paragraph{Age and directory guards.}
A read of a previously written view must be of a view written at a strictly smaller depth, and,
if the depth of the writer lies in the same band as the current depth, in the same directory. For
a cycle update and for every flagged walk, all traversed virtual links, including the link
proposed for admission, must have birth depth strictly smaller than the current depth. This
includes the first walk of a cancellation, from $b$ to $u$. The check uses a maximum aggregate
over the entire reported cycle or walked path. In regular operation these guards pass, because
the tail is witnessed both at the birth of each such link and now (\tref{Lemma}{lem:sp-clean}).

\paragraph{Implementation of the guards on ropes.}
This paragraph refers to the ropes, the search trees on sequences of
\tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries} that store the flagged paths
(\tref{Section}{sec:sp-cache-assign}); the rest of this section uses only that every guard is
decided by a constant number of aggregate queries per walk. For the path-membership check of a
proposed tag, the ropes aggregate, by concatenation, a packed list of the names of the physical
vertices on the walked portion (junctions are ignored), with capacity $P$ and an overflow indicator,
and the consecutive pairs are compared in parallel. Names are concatenated by a shift of fields and
a Boolean OR, saturating the length at overflow. The lists use names in the common layout, also
across bands, and the ropes maintain both the component stamp and this order-sensitive summary. A
failed check need not identify the first erroneous name.

A rejected action does not roll back the splitting and reassembly of the walked paths; the
logical flags and view values on those paths are unchanged. Even on rejection, paths are cut at
stops and read-only walks retain the actual values. The pass, age and length limits of a walk are
applied to whole suffixes by aggregates, splitting at the first violation, and a rejected walk
ends there. Thus even a rejection pays only one terminating general operation in addition to its
traversed blocks. Repeated reads, and structural changes outside walks, are general rope
operations that separate series of shortenings as in \tref{Section}{sec:sp-trees}. In particular
a batch can perform the root reads first, then the walks, saving the tags at their tops, and then
the planned changes. A read that ends a walk can use a general operation, and no general read per
entry is needed. A root read that belongs to no walk and makes no edit is a point read, and point
reads are counted in $R_f$ (\tref{Proposition}{prop:sp-trav} and
\tref{Section}{sec:sp-entries-flags}), at a constant number per stop or small cycle report.

\subsection{Locality Even on Collisions}\label{sec:sp-locality-range}

Put
\[
 D_d=J^{30(d+1)}\quad(0\le d\le h)\qquad\text{and}\qquad D'=2^{\lfloor J/32\rfloor}.
\]
In the following lemma a \emph{row} of a view is located by following its exact reference,
without regard to its stored parent, and the \emph{neighbor} at a port of a row is the actual
other end of the row's physical port. The \emph{local contacts} of a logical action are the
physical vertices whose records it reads, compares, walks through or writes: the positions of the
trace that requested it, the vertices on its cache walks and on its physical searches, the rows of
the views it reads together with their neighbors, the heads and tickets of the links it installs or
inspects, the members and crossing arcs it examines in final wiring, and the vertices seen by a
final exploration.

\begin{lemma}[Range of views and links]\label{lem:sp-range}
For every outcome of the shift and the names the following hold.
\begin{enumerate}
\item Every row of a view written at depth $d$, together with the neighbors at its ports, lies
  within distance $D_d$ of every recipient of the write.
\item Every virtual link installed at depth $d$, with its head and its ticket, lies within
  distance $D_d$ of its tail.
\item All local contacts of the logical actions requested from one seed, including possible
  conflicts with other walks at their intersections, lie within distance $D'$ of the seed.
\end{enumerate}
Moreover $J^{200}(1+D_h)<D'$ for all sufficiently large $n$.
\end{lemma}

\begin{proof}
The inequality comes first. By \tref{Lemma}{lem:pre-params}, $h\le2+J/(100000z)$, and
$\log J\le z$. Hence
\[
 \log\bigl(J^{200}(1+D_h)\bigr)\le1+200z+30(h+1)z\le1+290z+\frac{30J}{100000},
\]
which is less than $\lfloor J/32\rfloor$ for large $n$.

We prove the first two claims together by induction on the depth $d$. Three facts make the
induction work even when names collide.
\begin{enumerate}[label=(\alph*)]
\item By the depth guard, every view read at depth $d$ is a singleton or a tag written at a
  depth $d'<d$.
\item By the lazy-tag invariant of \tref{Section}{sec:sp-cache-assign}, a read at a vertex $x$
  returns the last tag assigned to a walk containing $x$, or the singleton default. Rope tags are
  assigned only to the actual walked positions, and moving a tag in a change of representation
  preserves its recipients.
\item By the induction hypothesis at depth $d'$, the rows of that tag lie within $D_{d'}$ of
  \emph{every} recipient on its walk, not only of the endpoints of the walk.
\end{enumerate}
The claim concerns the whole immutable view stored in the tag, not the restriction that the
recipient selects by its own name. A collision may make the recipient select a wrong row, but
every row of the view, and so every selected row, is within the bound. The walks, including any
head at which a walk stops, follow the actual flag forest, not the stored views.

At depth zero, every read is a singleton, and no link passes the age guard, since no birth depth
is negative. So no cycle update or walk succeeds at depth zero. The only writes at depth zero are
corrected singletons at the vacant roots of the root call, whose rows lie within distance $1\le
D_0$ of the recipient, and an installation at depth zero takes its head and ticket from a port of
the singleton view of its tail, at distance $1$.

Let $d\ge1$ and assume the claims at all smaller depths. Every view read at depth $d$ has its rows
within $D_{d-1}$ of the reader, by (a)--(c).
\begin{itemize}
\item An installation at depth $d$ uses an exit from a row of the view of its root. The ticket
  $(y,b)$ is the port of that row and $b$ its neighbor, so both lie within $D_{d-1}\le D_d$ of
  the tail.
\item An update copies at most two old views, read at the endpoints of its walks. The recipients
  and those endpoints are connected by the checked walks and the admitted step. For an admission
  (a cancellation of $x\to b$ that flags $u\to v$ and writes to $v,\dots,a$) the two endpoints $u$
  and $a$ lie on the same reported cycle, and the recipients lie on the second walk. For a
  deletion of a flag by an exchange cut the second walk alone connects the endpoint $a$ to
  the recipients. For a correction the start row was in the view of the root, and the walk ends at
  that root. Each walk has at most $J^{12}$ links (\tref{Section}{sec:sp-cache-assign}), and by
  the age guard every traversed or admitted link has birth depth less than $d$, so by the
  induction hypothesis its head lies within $D_{d-1}$ of its tail. Hence every recipient is joined
  to every copied endpoint by at most $3J^{12}+5$ links of length at most $D_{d-1}$, and the rows
  of the copied view, with their neighbors, lie within $D_{d-1}$ of the endpoint. Altogether the
  rows of the written view and their neighbors lie within
  \[
   (3J^{12}+5)D_{d-1}+D_{d-1}+1\le(3J^{12}+7)D_{d-1}\le J^{30}D_{d-1}=D_d
  \]
  of every recipient.
\end{itemize}
This proves the first two claims. The induction uses no bound on the age of the links of the main
traversal.

For the third claim, consider only the logical trace paths and the local actions and checks they
request. A trace has at most $3k$ positions (\tref{Section}{sec:sp-links-traversal}). An arrow
into a virtual combining chain counts the full distance from the tail of its link to the head at
its first step, and all positions in the chain represent that head; by the second claim this
distance is at most $D_h$. Within final wiring we charge at most $k$ physical hops between members
of the same current strongly connected component, even for a failing test, and one more hop for a
crossing arc. An action has at most two cache walks, each of at most $J^{12}$ links of length at
most $D_h$, and possibly a reported cycle of fewer than $k$ such links. The views it reads have
their rows within $D_h$ of the reading vertex, and the heads of the ports of these rows and the
tickets it inspects add at most a constant number of further steps of length at most $D_h+1$. A
final exploration, including the physical growth before a failed assignment guard, sees many
vertices, but every one of them within $K=J^{15}$ hops. A rejected walk is stopped at the limit
even if the first link failing an age check is found by a path aggregate. Adding these
contributions, every contact lies within
\begin{equation}\label{eq:sp-locality-contact}
 3k(D_h+k+1)+(2J^{12}+k+5)(1+D_h)+K<J^{20}(1+D_h)<J^{200}(1+D_h)<D'
\end{equation}
of the seed; the first inequality holds since $D_h+k+1\le2(1+D_h)$ and $k=J^3$. A possible conflict with another walk lies at an intersection of two such walks and is
covered by the same bound.
\end{proof}

\paragraph{Collisions of names.}
Let $\mathcal E_{\rm col}$ be the set of physical vertices whose ball of radius $10D'$ contains two
distinct vertices with the same name. Each name has $\beta=2^{\lfloor J/8\rfloor}$ bits
(\tref{Section}{sec:sp-cache-forest}), and $\beta$ is much larger than $D'$. The set $\mathcal
E_{\rm col}$ depends on the names alone. For an action we fix a \emph{location}: for a root query
its vertex, for a cycle the tail of its newest link, for the handling of a failed link or a final
assignment request the requesting vertex, and for a final decision any member of its component. These choices are interchangeable up to a constant increase of the margin multipliers
below and the separate allowance for names.

\begin{lemma}[Collisions]\label{lem:sp-collision}
\begin{enumerate}
\item For every fixed $c_{\rm m}>0$ and sufficiently large $n$,
\[
 \E\,\bigl\lvert\mathcal E_{\rm col}^{+c_{\rm m}D'}\bigr\rvert\le N2^{O((c_{\rm m}+1)D')-\beta}.
\]
\item Fix an outcome of the shift and the names, put $\sigma=J^{20}(1+D_h)$, and let $\alpha$ be an
  action whose location $x$ lies outside $\mathcal E_{\rm col}^{+2D'}$. The links that $\alpha$
  \emph{inspects} are those on the trace that requested it, on its walks, including a rejected
  walk up to its stop, and on its reported cycle.
  \begin{enumerate}[label=(\alph*)]
  \item\label{it:sp-coll-contacts} \emph{Contacts.} All local contacts of $\alpha$, including
    those of its failed checks and of its reported cycle, lie within $\sigma$ of $x$. For every
    link that $\alpha$ inspects, all local contacts of the root query that installed it lie within
    $\sigma$ of the tail of the link, hence within $2\sigma$ of $x$.
  \item\label{it:sp-coll-links} \emph{Links.} Every name comparison made by $\alpha$ is faithful,
    that is, it matches names of the same physical vertex. Every link whose tail lies outside
    $\mathcal E_{\rm col}$, in particular every link that $\alpha$ inspects, whether or not it
    passes a guard, was installed by a root query whose name comparisons were faithful, and it has
    an actual physical walk from its tail to its head of at most $k$ arcs, each of rounded length
    at most the test of the link: a path of fewer than $k$ arcs to its ticket tail, followed by the
    ticket.
  \item\label{it:sp-coll-history} \emph{Stored data.} All name comparisons in the bounded history
    of $\alpha$, defined in the proof, are faithful. Every view written in this history has as rows
    actual vertices, with their immutable physical ports and the restrictions and learned raises
    carried by the copies, and as tree edges
    \emph{historical flags}: links that were flags of the actual flag forest when a write of the
    history walked or admitted them.
  \end{enumerate}
\end{enumerate}
\end{lemma}

Part~\ref{it:sp-coll-history} says nothing about the current state of a copied tree edge: a death
or a final entry can remove a flag without notifying the views that copied it. That the passing
tree in a required read is the current one is proved separately, by \tref{Lemma}{lem:sp-clean}.

\begin{proof}
For the first claim, fix a vertex $v$. Its ball of radius $10D'$ has at most $4^{10D'+2}$
vertices, hence fewer than $4^{20D'+4}$ pairs, and two fixed distinct vertices have equal names
with probability $2^{-\beta}$, since names are independent and uniform. By the union bound,
$\Prb[v\in\mathcal E_{\rm col}]\le4^{20D'+4}2^{-\beta}$. Deterministically,
$\lvert Y^{+c_{\rm m}D'}\rvert\le4^{c_{\rm m}D'+2}\lvert Y\rvert$ for every set $Y$. Summing over
the $N$ vertices gives the bound. A local comparison with a false match can therefore only occur
within the reach of these marks; this applies to all rows of one view, to merges, to path
comparisons and to the actual ports.

For the second claim, fix $\alpha$ at depth $d$ with location $x\notin\mathcal E_{\rm
col}^{+2D'}$.

\emph{The contact bound of one action.} Every action has all its local contacts within $\sigma$ of
its own location, for every outcome and whether or not its guards pass. Its trace has at most $3k$
positions with steps of length at most $D_h+k+1$, as in the proof of the third claim of
\tref{Lemma}{lem:sp-range}, and without any age restriction, since \tref{Lemma}{lem:sp-range}(2)
bounds every link whatever its age. Its two possible walks, its reported cycle, the rows of the
views it reads with the heads of their ports, the tickets it inspects, its physical searches of at
most $k$ hops and a final exploration of at most $K$ hops are bounded as there. By
\eqref{eq:sp-locality-contact}, all these contacts lie within $\sigma$ of the location of the action.

\emph{Part~\ref{it:sp-coll-contacts}.} The first assertion is the contact bound for $\alpha$. A
link that $\alpha$ inspects has its tail among the contacts of $\alpha$. The root query that
installed it is an action whose location is that tail, so the contact bound applies to it.

\emph{Part~\ref{it:sp-coll-links}.} Since $x\notin\mathcal E_{\rm col}$, the ball of radius $10D'$
around $x$ contains no two distinct vertices with equal names. The vertices whose names $\alpha$
compares are its contacts and the heads stored in the ports of its contacts and of the rows it
reads, all within $\sigma+1<D'$ of $x$. A port stores the name of its actual head, and rows are
located by exact references. Hence every equality of names that $\alpha$ tests is an equality of
the same physical vertex.

Now let $\ell$ be a link whose tail $y$ lies outside $\mathcal E_{\rm col}$, and let $\gamma$ be the
root query at $y$ that installed it. By the contact bound, every vertex whose name $\gamma$
compares lies within $\sigma+1$ of $y$, inside the collision-free ball of radius $10D'$ around $y$,
so the comparisons of $\gamma$ are faithful. Every row that $\gamma$ uses descends, through exact
references, from the immutable data of an actual physical port: its port numbers, the names of its
heads and its rounded length codes. Disabling a port, filtering out a part of a view or raising an
enabled length only removes ports or increases lengths, so no enabled length is below the rounded
physical length of its port. The root row of the search of $\gamma$ was matched with $y$ by name,
so it is the row of $y$. Every adjacency that the search matched, from a port of one row to a row
with the name of its head, is therefore an actual physical arc whose rounded length is at most its
enabled length, and hence at most the test. The search reached the ticket tail by fewer than $k$
such arcs, and the ticket itself is the actual port of that row, of rounded length at most the
test. This gives the claimed walk of at most $k$ arcs from $y$ to the head of $\ell$. The argument
uses neither the completeness of the view read by $\gamma$ nor the size of any unexamined flag tree.
If $\ell$ is inspected by $\alpha$, then $y$ lies within $\sigma<D'$ of $x$, so $y\notin\mathcal
E_{\rm col}$.

\emph{The bounded history.} Let $\mathcal H_0=\{\alpha\}$. For $j\ge0$ let $\mathcal H_{j+1}$
consist of the following actions, for every $\gamma_1\in\mathcal H_j$ at depth $d_{\gamma_1}$:
\begin{itemize}
\item the action that wrote a view read by $\gamma_1$, namely the last tag assigned at the vertex
  read (by the lazy-tag invariant of \tref{Section}{sec:sp-cache-assign}), provided that it was
  written at a depth smaller than $d_{\gamma_1}$;
\item the installation of each link that $\gamma_1$ traverses on one of its walks, or finds on its
  reported cycle, provided that the birth depth of the link is smaller than $d_{\gamma_1}$.
\end{itemize}
The links of the trace that requested $\gamma_1$ are not followed, and neither is the trace itself;
for $\alpha$ they are covered by parts~\ref{it:sp-coll-contacts} and~\ref{it:sp-coll-links}. A
dependency of larger or equal depth fails the depth or the age guard
(\tref{Section}{sec:sp-locality-guards}); such a guard rejects $\gamma_1$ at that read or link, and the
history stops there. If $\gamma_1$ committed a write, all its guards passed, so every view it copied
and every link it walked or admitted has its writer or its installation in $\mathcal H_{j+1}$. The
\emph{bounded history} of $\alpha$ is the union of the sets $\mathcal H_j$. Every member of
$\mathcal H_j$ acts at depth at most $d-j$, so $\mathcal H_j=\emptyset$ for $j>d$, and there are at
most $d+1\le h+1$ stages.

\emph{Distances, by induction on the stage.} We show that all local contacts of every member of
$\mathcal H_j$ lie within $(2j+1)\sigma$ of $x$. For $j=0$ this is part~\ref{it:sp-coll-contacts}.
Let $\gamma_1\in\mathcal H_{j+1}$. If $\gamma_1$ wrote a view read by $\gamma_2\in\mathcal H_j$ at a vertex
$a$, then $a$ is a contact of $\gamma_2$, hence within $(2j+1)\sigma$ of $x$, and $a$ was a recipient
of the write of $\gamma_1$. By the proof of \tref{Lemma}{lem:sp-range}, every recipient is joined to
the location of $\gamma_1$, which lies on its walks or its reported cycle or is its root, by at most
$3J^{12}+5$ links of length at most $D_h$, so within distance $\sigma$. If $\gamma_1$ installed a link
traversed or reported by $\gamma_2$, the location of $\gamma_1$ is the tail of that link, which is a
contact of $\gamma_2$. In both cases the location of $\gamma_1$ lies within $(2j+2)\sigma$ of $x$, and its
contacts lie within $(2j+3)\sigma$ by the contact bound. Consequently every contact in the bounded
history, and every vertex within $\sigma$ of the tail of a link inspected by $\alpha$, lies within
\[
 (2h+3)\sigma\le J^{200}(1+D_h)<D'
\]
of $x$, by \tref{Lemma}{lem:sp-range}.

\emph{Faithful names in the history.} Every contact of the history, every head stored in a port of
a contact, and every row of a view read in the history lies within $D'+1$ of $x$, inside the
collision-free ball of radius $10D'$ around $x$. As for $\alpha$ itself, every equality of names
tested in the history is an equality of the same physical vertex, and the packed operations act
there as exact matches. The margin $2D'$ instead of $0$ makes these conclusions independent of the
choice of the location: any other contact $x'$ of $\alpha$ lies within $D'$ of $x$, so
$x'\notin\mathcal E_{\rm col}^{+D'}$, and the ball of radius $10D'$ around $x'$ is free of
collisions as well.

\emph{Stored views, by induction on the writing depth.} Let $\gamma_1$ be a member of the history that
wrote a view. It committed, so the views it copied were written by members of the history at
smaller depths, or are singletons, and the links it walked or admitted were installed by members of
the history. A singleton is the actual vertex with its actual ports, by the convention that a
missing view creates it. The copied views satisfy the claim by induction. The write joins them by
its admitted step, whose endpoints are located by name, faithfully, and by the walked links, which
are links of the actual flag forest at the time of the walk, since walks follow the actual flags.
It restricts and corrects the result using actual port records, and filtering out an excessive part
does not change the remaining rows. Hence the rows of the written view are actual vertices, with their
immutable physical ports and the restrictions and learned raises carried by the copies, and each tree edge was a flag when this write or an earlier write
of the history walked or admitted it. This proves part~\ref{it:sp-coll-history}.
\end{proof}

\paragraph{Charging work near collisions.}
All occurrences whose seed head lies in $\mathcal E_{\rm col}^{+4D'}$, which is part of the exceptional
set $\mathcal E$ of \tref{Section}{sec:sp-locality-shift}, are charged directly. This covers every
action whose location lies in $\mathcal E_{\rm col}^{+2D'}$, where \tref{Lemma}{lem:sp-collision}(2)
does not apply: all its local contacts, its location included, lie within $D'$ of its seed head by
\tref{Lemma}{lem:sp-range}(3), so the seed head lies in $\mathcal E_{\rm col}^{+3D'}$. Each physical head is a seed
in at most $h+1$ full calls, one per depth, since a seed of a full call settles by its return. In
a partial call an unchanged seed can recur at one level, so for partial calls we use instead the
global bound \eqref{eq:sp-partial} on occurrences. In particular we never multiply
\eqref{eq:sp-partial} by the size of a ball of radius $D'$; such a factor, $2^{O(D')}$, would exceed
$2^{J^{1100}}$. Each seed pays for fewer than $J^{80}$ local occurrences, by the trace, walk and
action limits, and even a factor $2^{O(J^{15})}$ for unsuccessful explorations is still negligible,
since $\beta$ is much larger than $D'$ and $J^{15}$.

Conversely, consider a seed whose head $u$ lies outside $\mathcal E_{\rm col}^{+4D'}$. By
\tref{Lemma}{lem:sp-range}(3), every local contact of the trace from $u$ and of the actions it
requests lies within $D'$ of $u$, hence outside $\mathcal E_{\rm col}^{+3D'}$. So every such action
has its location outside $\mathcal E_{\rm col}^{+2D'}$, \tref{Lemma}{lem:sp-collision}(2) applies
to it, and every link on the trace or on the walks and cycles of its actions has its tail outside
$\mathcal E_{\rm col}$ and the physical walk of \tref{Lemma}{lem:sp-collision}(2)\ref{it:sp-coll-links}.
Thus, for seeds outside the collision allowance, all remaining arguments can use polynomial
physical radii, including for the contacts of a partial call. We call this the \emph{dichotomy for
seeds}: a seed head either lies in $\mathcal E_{\rm col}^{+4D'}\subseteq\mathcal E$, or all links
used from it have physical walks at their tests.

\subsection{One Random Shift for the Whole Execution}\label{sec:sp-locality-shift}

All distances, ranks and physical arcs before adding the shift are fixed. Put
\[
 r_{\rm sh}=J^{200}.
\]
By \tref{Lemma}{lem:pre-ranks}, the possible keys are, up to the common translation by $Z$, fixed
in advance: the true ranks $\delta(v)$ and the possible seed keys, namely the source key and the
$2N$ extensions $\delta(u)+c(uv)$ of true ranks by one physical arc, each associated with its
vertex (the head, for an offer). We use finite keys only; the ceiling of the root cell, the
padded universe, cannot be crossed by a finite key.

\begin{definition}[Shift marks and exceptional set]\label{def:sp-locality-marks}
A physical vertex $v$ is \emph{shift-marked} if for some finite key $\xi$ associated with $v$,
some physical arc $e$ within distance $r_{\rm sh}$ of $v$, and some width $W=F^j<U$ with $W\ge
Fc(e)$, a multiple of $W$ lies in the window $(\xi,\xi+r_{\rm sh}c(e)]$. Let $\mathcal E_{\rm
sh}$ be the set of shift-marked vertices together with all heads of seeds of partial calls. Let
\[
 \mathcal E=\mathcal E_{\rm sh}\cup\mathcal E_{\rm col}^{+4D'}.
\]
An event count is \emph{negligible} if its expectation is at most $N2^{-J^{500}}$ for
sufficiently large $n$.
\end{definition}

The enlargements and factors used with this terminology are bounded explicitly: the largest
neighborhood of $\mathcal E$ used in \tref{Sections}{sec:sp-validity}--\ref{sec:sp-total} is
$\mathcal E^{+10r_{\rm sh}}$. Inside the proof of \tref{Lemma}{lem:sp-wit}, applied with $c_{\rm
m}=10$, it becomes $\mathcal E^{+11r_{\rm sh}}$, multiplied by the factor
$J^{80}(h+1)2^{O(J^{15})}\le J^{81}2^{O(J^{15})}$. \tref{Lemma}{lem:sp-shift} below holds for every
fixed $c_{\rm m}$, and with $c_{\rm m}$ at least $81$ and at least the constant in the exponent
$O(J^{15})$ it covers both. The sets $\mathcal
E_{\rm sh}$ and $\mathcal E$ are random; they depend on the shift, on the names, and, through the
partial seeds, adaptively on the execution. The bounds that use them are pointwise: for each outcome
of the shift and the names, a count is bounded by a deterministic quantity plus a multiple of
$\lvert\mathcal E^{+c_{\rm m}r_{\rm sh}}\rvert$ or of the left side of \eqref{eq:sp-partial}, and
only this exceptional term is put into an expectation. We never enlarge $\mathcal E_{\rm sh}$ by
the collision radius $D'$; the shift and partial-call neighborhoods are enlarged only by
polynomial radii. We say that an action is \emph{near} if its location lies in $\mathcal
E^{+c_{\rm m}r_{\rm sh}}$ for the fixed constant $c_{\rm m}$ under discussion.
A \emph{short action} is an action requested at a single stop of a trace: a root query, a cycle
action on a small reported cycle, the handling of a failed link, or a final assignment request.
The \emph{start} of a short action is the vacant root for a root query, the newest tail for a cycle
action, and the requesting vertex for a failed link or a final assignment request. A short action is
\emph{regular} if its start lies outside $\mathcal E^{+4r_{\rm sh}}$; \emph{regular
operation} and \emph{regular locations} are meant in the same sense. Where a statement is applied
at related locations, a larger fixed multiple of $r_{\rm sh}$ replaces $4r_{\rm sh}$
(\tref{Section}{sec:sp-validity}). Like $\mathcal E$, regularity is a property of a location for
each fixed outcome of the shift and the names, determined retrospectively for the whole execution.

\begin{lemma}[One shift]\label{lem:sp-shift}
For every fixed $c_{\rm m}>0$ and sufficiently large $n$,
\[
 \E\bigl[J^{c_{\rm m}}\lvert\mathcal E_{\rm sh}^{+c_{\rm m}r_{\rm sh}}\rvert\bigr]
 \le NJ^{O(c_{\rm m}+1)}2^{O((c_{\rm m}+1)r_{\rm sh})}\bigl(1/F+2^{-J^{1100}}\bigr)\le
 N2^{-J^{500}}
\]
and
\[
 \E\bigl[2^{c_{\rm m}J^{15}}J^{c_{\rm m}}\lvert\mathcal E^{+c_{\rm m}r_{\rm sh}}\rvert\bigr]\le
 N2^{-J^{500}}.
\]
\end{lemma}

\begin{proof}
Fix a key $\xi_0+Z$ with $\xi_0$ fixed, a physical arc $e$ and a width $W=F^j<U$ with $W\ge
Fc(e)$. Every such $W$ divides $U/2$, so the translated key is uniform modulo $W$. The window
$(\xi,\xi+r_{\rm sh}c(e)]$ contains a multiple of $W$ only if $\xi\bmod W$ lies in a set of
at most $r_{\rm sh}c(e)$ residues strictly below a boundary, which has probability at most $r_{\rm
sh}c(e)/W$. Summing over the eligible widths, starting at the first one, which is at least
$Fc(e)$, gives at most
\[
 \sum_{j\ge0}\frac{r_{\rm sh}c(e)}{Fc(e)F^{j}}=\frac{r_{\rm sh}/F}{1-1/F}=O(r_{\rm sh}/F).
\]
We count all possible neighboring arcs before any search choice, with no union bound over time
and no conditioning on the observation of a particular cell. A vertex has at most four associated
keys (its rank, at most two offers along incoming arcs, and possibly the source key), and at most
$2\cdot4^{r_{\rm sh}+2}$ arcs lie within distance $r_{\rm sh}$. So the expected number of
shift-marked vertices is at most $N2^{O(r_{\rm sh})}/F$. For the adaptive marks at partial seed
heads we enlarge their deterministic bound \eqref{eq:sp-partial}, $O(NJ2^{-J^{1100}})$, directly.
An enlargement by radius $c_{\rm m}r_{\rm sh}$ multiplies sizes by at most $4^{c_{\rm m}r_{\rm
sh}+2}$, and the factor $J^{c_{\rm m}}$ is polynomial in $J$. This gives the first bound, since
$2^{O(J^{200})}$ and polynomials in $J$ are negligible against $F=2^{J^{1000}}$ and $2^{J^{1100}}$.
No conditional randomness of the recursive schedule is needed.

For the second bound, $\lvert\mathcal E^{+c_{\rm m}r_{\rm sh}}\rvert\le\lvert\mathcal E_{\rm
sh}^{+c_{\rm m}r_{\rm sh}}\rvert+\lvert\mathcal E_{\rm col}^{+5D'}\rvert$, since $c_{\rm m}r_{\rm
sh}<D'$. The first term is bounded as above, now with the extra factor $2^{c_{\rm m}J^{15}}$, which
is still negligible against $F$. The second term has expectation at most $N2^{O(D')-\beta}$ by
\tref{Lemma}{lem:sp-collision}, and $2^{c_{\rm m}J^{15}}J^{c_{\rm m}}2^{O(D')-\beta}\le2^{-J^{500}}$
because $\beta=2^{\lfloor J/8\rfloor}$ is much larger than $D'=2^{\lfloor J/32\rfloor}$ and than
$J^{500}$. Only linearity of expectation is used, so no independence between the names and the
shift is needed. The same slack applies to the partial seed bound.
\end{proof}

\subsection{Witnesses and Multiplicities}\label{sec:sp-locality-wit}

A vertex is \emph{witnessed} in a preparation if a walk of at most $J^{40}$ light physical arcs
leads to it from a seed of the preparation. The following lemma shows that witnessed vertices away
from $\mathcal E$ behave as the overview describes: they settle by the return of the call, they
are never released, and liveness and ordinary status propagate backward along short light walks.

\begin{lemma}[Witnesses and multiplicities]\label{lem:sp-wit}
Fix a constant $c_{\rm m}\ge10$. Call \emph{exceptional} every activation in a partial preparation
and every activation whose supplying seed head lies in $\mathcal E^{+c_{\rm m}r_{\rm sh}}$; the
nearby short actions may be counted in the same way, with a constant increase of $c_{\rm m}$.
\begin{enumerate}
\item The numbers of exceptional occurrences in both traversal systems, each counted with up to
  $2^{O(J^{15})}$ work per seed for failed attempts, are negligible.
\item Every other activation is of an identity that is retired by the return of its call.
\item No release occurs away from $\mathcal E^{+r_{\rm sh}}$: every member of a released
  reservation lies in $\mathcal E^{+r_{\rm sh}}$.
\item Consider a preparation and a walk lying outside $\mathcal E^{+r_{\rm sh}}$. Every suffix of
  at most $J^{100}$ light physical steps that ends at a live vertex consists of live vertices. If
  the endpoint is ordinary, the entire suffix is ordinary.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Multiplicities.} We first count the near events. For seeds in $\mathcal E_{\rm
col}^{+4D'}\subseteq\mathcal E$ we use the direct charge described after
\tref{Lemma}{lem:sp-collision}: full occurrences are charged to their seeds, at most $h+1$ per head,
and partial occurrences by \eqref{eq:sp-partial}; this includes every action located in $\mathcal
E_{\rm col}^{+2D'}$. For a seed whose head lies outside $\mathcal E_{\rm col}^{+4D'}$, by the
dichotomy for seeds after \tref{Lemma}{lem:sp-collision}, the physical expansions of links and all
actual contacts are local on the polynomial scale. Each fixed head supplies at most
one full seed at each depth, since its vertex settles by the return of that call. Thus all
positions within $c_{\rm m}r_{\rm sh}$ of $\mathcal E_{\rm sh}$ in this region are covered by full
seeds within $(c_{\rm m}+1)r_{\rm sh}$ and by the global count of partial seeds. This also covers a
request issued far from a collision whose seed is near one, by charging the latter directly. There
are fewer than $J^{80}$ local charges per seed apart from the physical growth of regions, by the
trace, walk and action limits. Even all positions of an abandoned or successful exploration can be
counted at $2^{O(J^{15})}$ per request if it is near. Incidences at exceptions are included, but
the destruction of long historical input lists is charged to their births. Altogether, for every
outcome of the shift and the names, the number of exceptional occurrences is at most
\[
 J^{80}2^{O(J^{15})}\Bigl((h+1)\bigl\lvert\mathcal E^{+(c_{\rm m}+1)r_{\rm sh}}\bigr\rvert
 +\sum_{\rm partial}\#\text{seeds}\Bigr).
\]
Since $h+1\le J$, the first term is at most $2^{c'J^{15}}J^{c'}\lvert\mathcal E^{+c'r_{\rm
sh}}\rvert$ for a fixed constant $c'\ge\max\{81,c_{\rm m}+1\}$ that is also at least the constant
in the exponent $O(J^{15})$. So \tref{Lemma}{lem:sp-shift} with $c'$ in place of $c_{\rm m}$, and
\eqref{eq:sp-partial}, make its expectation at most $N2^{-J^{500}}$. This proves the first claim.

\emph{Polynomial distances.} Consider a seed whose head $u$ lies outside $\mathcal E_{\rm
col}^{+4D'}$; by the dichotomy for seeds, every link used from it has its tail outside $\mathcal
E_{\rm col}$. Each main trace starts at a seed and has at most $3k$ positions. In its starting tree we use the path from the seed that reaches the
desired position. Entering a virtual input witnesses the receiver, even if the traversal stops
inside the combining chain. In final wiring we use the entering member until the threshold test
passes, then a path of at most $k$ light arcs to any member of the component, including the chosen
tail (\tref{Lemma}{lem:sp-finalimpl}); each followed crossing arc passes separately. Each passing
link has a light physical walk of at most $k$ arcs by
\tref{Lemma}{lem:sp-collision}(2)\ref{it:sp-coll-links}. Thus every activated position has a witness of fewer than $J^{30}$ light physical steps. A cache walk starts
on a reported cycle or at a port tail reached by a physical search of at most $k$ hops, and it uses
at most $J^{12}$ arrows, with at most $k$ physical hops per passing flag. Even on rejection we
activate only through passing arrows, counting a hit before transmission as a stop at the
transmitting tail. These witnesses, any attempted installation and the growth of an assignment
extend a walk from $u$ to fewer than $J^{40}$ light steps for the live vertices reached. In
particular, the start of every action requested from such a seed lies within $J^{40}<r_{\rm sh}$
of $u$. For a seed head in $\mathcal E_{\rm col}^{+4D'}$ we claim no witness; such a head lies in
$\mathcal E$ itself. Merely
inspecting data, for example the head of a nonpassing link or a stored incoming branch, need not
give a forward witness; such data lie within $J^{50}$ undirected steps, by the height, path and
expansion bounds.

\emph{Retirement.} Suppose a light walk of at most $J^{100}$ steps starts at a seed of a full call
whose head is not shift-marked, and ends at a live vertex $v$. Then $v$ settles by the return of
the call. Indeed, let $\xi<B$ be the key of the seed offer, which bounds the rank of its own head.
If the walk has no arc, then $v$ is the seed head and $\delta(v)\le\xi<B$. Otherwise let $e^*$
be an arc of largest length on the walk; then $\delta(v)\le\xi+J^{100}c(e^*)
\le\xi+r_{\rm sh}c(e^*)$. The cell has width $W\ge Fc(e^*)$, since the arcs are light, and its ceiling
$B$ is a multiple of $W$. If $\delta(v)\ge B$, the window $(\xi,\xi+r_{\rm sh}c(e^*)]$ would
contain $B$, and the seed head would be shift-marked. For the root call we use instead that all
finite ranks are below the universe bound. Hence $\delta(v)<B$, and the contract of the full call
(\tref{Lemma}{lem:sp-bounded}) settles $v$ by its return. Together with the witnesses above, this
proves the second claim for physical ports, their input junctions, offer leaves, the decision nodes
and the relays of final regions (a relay retires by the removal of its entry member), and positions
of flags. Artificial inputs retire immediately.

\emph{Releases.} Consider a released reservation, and let $x$ be the location of the passed final
decision that made it, a member of its component. The component is strongly connected and has at most
$k$ members, since the component check is unconditional, so a simple internal route has at most
$k-1$ arcs and all members lie within $k$ of $x$. If $x\in\mathcal E_{\rm col}^{+2D'}$, the
members lie in $\mathcal E_{\rm col}^{+2D'+k}\subseteq\mathcal E_{\rm col}^{+4D'}\subseteq\mathcal E$.
Otherwise let $u$ be the head of the seed whose trace requested the decision. By
\tref{Lemma}{lem:sp-range}(3), every contact of that trace and of the decision lies within $D'$ of
$u$ and hence within $2D'$ of $x$; since $x\notin\mathcal E_{\rm col}^{+2D'}$, every link used on
the trace has its tail outside $\mathcal E_{\rm col}$ and has the physical walk of
\tref{Lemma}{lem:sp-collision}(2)\ref{it:sp-coll-links}. As in the paragraph on polynomial distances,
every member of the reservation then has a forward witness of fewer than $J^{40}$ light physical
steps from $u$, and it was live when reserved. If the seed belonged to a full call and $u$ were not
shift-marked, every member would settle by the return of that call, by the retirement argument, and
would not be released. Hence $u$ is a partial seed head or shift-marked, that is, $u\in\mathcal
E_{\rm sh}$, and every member lies within $J^{40}<r_{\rm sh}$ of $u$. In both cases the members of
a released reservation lie inside $\mathcal E^{+r_{\rm sh}}$. This proves the third claim. In particular,
elsewhere a vertex that is not live never becomes live again.

\emph{Backward liveness.} Consider a walk as in the fourth claim, in a preparation with cell
$[L,B)$ and cap $T=W/F$, and a suffix of at most $J^{100}$ light steps ending at a live vertex.
Suppose some vertex of the suffix is not live, let $u$ be the last such vertex, and let $u'$ be its
successor on the suffix, which is live. Let $e^*$ be an arc of largest length on the part of the
suffix after $u$.
\begin{itemize}
\item If $u$ were settled, then, since it was settled before the preparation, $\delta(u)<L$ by the
  order of floors (\tref{Claim}{cl:sp-search-floors}), while the live endpoint has rank at
  least $L$ by~\ref{it:sp-e2}, and its rank is at most $\delta(u)+J^{100}c(e^*)$. So the window
  $(\delta(u),\delta(u)+r_{\rm sh}c(e^*)]$ would contain the boundary $L$, a multiple of $W\ge Fc(e^*)$,
  and $u$ would be shift-marked, contrary to the walk lying outside $\mathcal E^{+r_{\rm sh}}$. If
  $L=0$ no vertex is settled, and there is nothing to prove.
\item If $u$ were reserved, then $u'$ was live and outside the reserved set at the time of the
  reservation, since liveness only decreases here by the third claim. As in the proof of
  \tref{Lemma}{lem:sp-frontier}, the reservation rule makes the arc $uu'$ at least as long as the
  width of the reserving call, which encloses the current cell and so has width at least $W>T$.
  This contradicts the lightness of the arc.
\end{itemize}
Both cases are impossible, so the suffix consists of live vertices.

\emph{Backward ordinary status.} Any past preparation that witnesses a still live vertex locally
must be a strict ancestor of the current call, or the current preparation itself, since it was full
and required the vertex to settle by its return. Its cap is therefore at least the current cap.
Suppose a vertex $u$ of the suffix is final. It was witnessed at its assignment. Its next step on
the suffix was light at that cap, and the next vertex was live then, so the closure made that
vertex final if it was not final already. Repeating along the suffix, the endpoint is final. This
works also for earlier assignments in the current batch, at equal cap. An ordinary endpoint
therefore forces ordinary status throughout the suffix.
\end{proof}

\subsection{Loss of Light Arcs in Final Regions}\label{sec:sp-locality-loss}

A sink component of a final region whose test passes and which has no chosen exit checks the
exact minimum over all physical arcs leaving it for another live vertex
(\tref{Section}{sec:sp-regions-reserve}). If this minimum is less than the width $W$, the component
is not reserved, and the decision was wasted. The next lemma bounds these wasted decisions. It
needs care because retained arcs are deleted in several ways, some of them lazily. We call a
current component $C$ \emph{stale} at a preparation with cap $T$ if $\lambda(C)>T$; its test then
fails, and the trace requests a split of $C$ (\tref{Section}{sec:sp-regions-splits}), which deletes
the internal arcs of $C$ of length at least $\lambda(C)$.

\begin{lemma}[Lost light arcs]\label{lem:sp-loss}
The expected number of passed final sink decisions that cannot reserve because of a physical exit
shorter than the width is $O(N)$.
\end{lemma}

\begin{proof}
The proof has three steps. First we list the ways in which an arc can be missing from the retained
lists and check that the list is complete. Second, we show that each of these ways can hide a
light exit from a later full call only if some vertex has its rank just below the floor of that
call, within a short walk of the tail of the exit; such tails are near the shift marks and have
negligible expected number. Third, we count the remaining wasted decisions, which are caused by
intermediate exits.

\emph{Exceptional actions.} Actions in the exceptional neighborhoods, and partial actions or
actions whose witnessed vertices escape the ceiling of a full call, are charged by
\tref{Lemma}{lem:sp-wit}. A deletion made at one of these preparations can affect later ordinary
full uses at most $h+1$ times per deleted arc: the tail of the arc settles by the return of each
such use, so the uses nest with distinct depths, and its component has only one decision in a
preparation. The number of arcs deleted per request here is at most $2^{O(J^{15})}$, including the
failed retentions on the creation of a region. With this allowance made, consider a later full call
with cell $[L,B)$ of width $W$ and cap $T=W/F$, and a passed sink decision of a live final
component that finds a physical exit $e$ with $c(e)<W$ to another live vertex. We ignore released
vertices and incidences to released heads, which were already charged locally
(\tref{Lemma}{lem:sp-wit}). If $e$ is intermediate, $T<c(e)<W$, it is treated in the third step.
Otherwise $e$ is light, and since the component has no chosen exit, its list of retained crossing
arcs is empty, so $e$ is \emph{missing}: it was lost earlier or never retained. Its tail $t$ is a
live member of the component, so $\delta(t)\ge L$ by~\ref{it:sp-e2} of the later call; the
preparation takes place at its entry.

\emph{Step 1: the ways an arc can be missing.} The arc $e$ was deleted at an earlier event. In
kinds (a)--(c) below this event is a failed test at a preparation; we write $W_0$ for the width of
its call and $T_0=W_0/F$ for its cap. In kind~(d) the event is the settlement of a member, which
may be a unit step or a Dijkstra step at level zero, in a full or a partial call.
\begin{enumerate}[label=(\alph*)]
\item \emph{Failed retention at an assignment.} If the head of $e$ is live at the later use and was
  never released, it was live at the assignment. A light arc at the cap of the assignment would then
  have been internal to the closure or led to an earlier final region, and would have been retained.
  So $c(e)>T_0$, and the tail of $e$ is witnessed by the assignment search.
\item \emph{Discarded as nonlight.} An examined crossing arc, or a failed choice, is deleted for
  being nonlight; then $c(e)>T_0$. Its tail has a short light witness, because the component test
  passed.
\item \emph{Split of a stale component $C$.} Each deleted arc has $c(e)\ge\lambda(C)>T_0$, and by
  \tref{Lemma}{lem:sp-regions-scc}(1) its tail is reachable from the witnessed entering member of $C$
  by fewer than $k$ arcs of length at most $\lambda(C)\le c(e)$. Only the entering member is
  guaranteed a light witness by this traversal; the path from it to the tail uses the larger bound
  $\lambda(C)$.
\item \emph{Forced split at a settlement.} Before a member $u$ is settled, its component is split
  repeatedly until $u$ is a singleton. The member $u$ belongs to the current component $C'$ of each
  of these splits, even when the deleted arc lies inside a newly created smaller child, so it
  reaches the tail of each deleted arc by fewer than $k$ arcs of length at most $\lambda(C')\le
  c(e)$. This holds also when the settlement is in a partial call.
\item \emph{Death of a member.} A removal on the death of an endpoint cannot affect a later use
  with both endpoints live unless a release occurred, and releases were charged.
\item \emph{Retirement of a reserved component.} It leaves no surviving ordinary internal
  incidences.
\end{enumerate}
Crossing arcs retained in an internal split are tested separately, so they are not deleted by the
split. These cases exhaust the deletion rules of \tref{Section}{sec:sp-regions}. Deletions of
kinds (a)--(c) in a partial preparation are on the exceptional account, at most $2^{O(J^{15})}$
per seed including region searches. A deletion of kind~(d) needs no such charge, also in a partial
call, since Step~2 treats it at every settlement.

\emph{Step 2: a rank just below the floor.} Let $e$ be missing at the later use, by a deletion
of kind (a)--(c) at a preparation that is not exceptional, or of kind~(d) at any settlement. We find a vertex $x$ with $\delta(x)<L$
and a walk from $x$ to the tail $t$ of at most $k$ arcs, each of length at most $c(e)$.
\begin{itemize}
\item \emph{Kinds (a)--(c), caused by a failed lightness or threshold test.} Let $x$ be the
  witnessed vertex: the tail in (a) and~(b), the entering member in~(c). It is reached from a seed of
  the full preparation by at most $J^{40}$ light arcs, so it settles by the return of that call, by
  the retirement part of the proof of \tref{Lemma}{lem:sp-wit}. The later use of $e$ as a light exit
  requires $W\ge Fc(e)>FT_0=W_0$, so the later call is neither the call of the deletion nor one of
  its descendants, whose widths are at most $W_0$. The later use takes place at the preparation of
  the later call, at its entry, after the deletion, whereas every ancestor of the call of the
  deletion was entered before it. Since calls are nested, the call of the deletion has therefore
  returned before the later call is entered, $x$ is already settled then, and $\delta(x)<L$ by the
  order of floors (\tref{Claim}{cl:sp-search-floors}).
\item \emph{Kind (d), forced by a settlement.} Let $x=u$ be the settled member. It was settled
  before the later preparation, at whatever time and in whatever call, so $\delta(u)<L$ by the last
  assertion of \tref{Claim}{cl:sp-search-floors}. No width comparison is needed here.
\end{itemize}
In all cases $\delta(x)<L\le\delta(t)\le\delta(x)+kc(e)$. In particular $x\ne t$; the case $x=t$
cannot occur. So the window $(\delta(x),\delta(x)+r_{\rm
sh}c(e)]$ contains the floor $L$. The later call is not the root, since $\delta(x)<L$ forces $L>0$,
so $L$ is a multiple of its width $W=F^j<U$, and $W\ge Fc(e)$. The arc $e$ lies within distance
$k+1\le r_{\rm sh}$ of $x$. By \tref{Definition}{def:sp-locality-marks}, $x$ is shift-marked, and the
tail $t$ lies in $\mathcal E_{\rm sh}^{+k}$. A tail belongs to at most $h+1$ nonexceptional full
activations, at distinct depths, since it settles by the return of each. So the number of wasted
decisions of this kind, even enlarged by all reverse neighborhoods of radius $J^{100}$ of these
tails, is at most $(h+1)\lvert\mathcal E_{\rm sh}^{+r_{\rm sh}}\rvert$, which is negligible by
\tref{Lemma}{lem:sp-shift}. This counts a tail once if it has any harmful later use, without
requiring independence of the times of the deletions.

\emph{Step 3: intermediate exits.} For an intermediate exit $e$, with
$W/F<c(e)<W$, there is only one possible width $W$, the power of $F$ just above $c(e)$. The tail of a
physical sink exit, witnessed through the valid component, settles by the return of the full call,
so two distinct full calls of the same width cannot both use it: neither is an ancestor of the
other, so the later one is opened after the return of the earlier one, when the tail is no longer
live. Hence there is at most one ordinary full use per
physical arc, and there are at most $2N$ physical arcs to charge. This pays for every sink left in
place by the physical exit test; in particular its check uses only one minimum, even if the
component has many outgoing physical arcs.
\end{proof}

\section{Validity of Learned Trees and Hidden Exits}\label{sec:sp-validity}

This section proves two properties of regular operation on which the link count of \tref{Section}{sec:sp-count} and the cost bounds rest. First, away from the exceptional sets of \tref{Section}{sec:sp-locality}, every read of the learned forest is exact, every action finds the walks, admissions and updates that the rules of \tref{Sections}{sec:sp-links} and~\ref{sec:sp-cache} prescribe, and all guards except the size checks of final assignments pass (\tref{Lemma}{lem:sp-clean}). The proof is an induction over depths, needed because a view may have been written in a different call from the one that reads it. Second, every final assignment request whose start lies outside $\mathcal E^{+6r_{\rm sh}}$ and is still ordinary when the assignment is executed passes both size checks of \tref{Section}{sec:sp-regions-assign}, although raised running tests and marks hide light arcs from root searches (\tref{Lemma}{lem:sp-closure}); this is the argument about hidden exits outlined in \tref{Section}{sec:ov-hidden}. The section uses the cycle rules (\tref{Definition}{def:sp-cycle-rules} and \tref{Lemma}{lem:sp-cycle-rules}), the cache of \tref{Section}{sec:sp-cache} (\tref{Lemmas}{lem:sp-flag-forest} and~\ref{lem:sp-dir} and the tag invariant of \tref{Section}{sec:sp-cache-assign}), and the locality results \tref{Lemmas}{lem:sp-range}, \ref{lem:sp-collision} and~\ref{lem:sp-wit}.

Throughout, $\rho=J^{60}$ is the induction margin, $r_{\rm sh}=J^{200}$ the shift radius, and $\mathcal E$ the exceptional set of \tref{Section}{sec:sp-locality-shift}; distances are undirected distances in the physical graph. Witnessed vertices are those of \tref{Section}{sec:sp-locality-wit}: reached by at most $J^{40}$ light steps from a seed. The start of an action is defined in \tref{Section}{sec:sp-locality-shift}. As in \tref{Section}{sec:sp-cache}, an exchange cut is a cut by a cycle rule other than a cancellation, and a port correction is a disable or a learned raise.

\subsection{The Local Cache Invariant}\label{sec:sp-validity-clean}

A \emph{required read} of an action is a read of a stored view that the rules of \tref{Section}{sec:sp-cache-views} prescribe for that action: the read at the vacant root of a root query, the reads at $u$ and at the end $a$ of the second walk of a cancellation, and the read at the end $a$ of the second walk of an exchange cut.

\begin{lemma}[Local cache invariant]\label{lem:sp-clean}
Consider an ordinary root query, a cycle action, a failed ordinary link or a final assignment request whose start lies outside $\mathcal E^{+4r_{\rm sh}}$. In the cache in use:
\begin{enumerate}[label=(\roman*)]
\item every required read at a witnessed ordinary vertex $a$, restricted at the current cap, gives exactly the actual passing flagged tree into $a$;
\item every port to a live head is enabled with its physical data, and its search length includes exactly the raises explicitly learned at its tail, possibly lagging behind the actual mark;
\item a port disabled by a dead-head update stays disabled in the record of its tail and in every required read that contains that tail as a passing descendant;
\item all applicable guards pass, except the two size checks of final assignments, which are treated in \tref{Lemma}{lem:sp-closure}.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof handles the possibility that a view was written in a different call from the one that now uses it. We write $d$ for the depth of the current preparation, so that a descent through depth $d$ has made $d+1$ preparations.

\paragraph{Earlier witnessing preparations.}
In the region of the argument, any earlier preparation that witnessed a vertex that is still live is a strict ancestor of the current one. Indeed, by \tref{Lemma}{lem:sp-wit}, its seed was unmarked, its call was full, and the vertex was due to settle by the return of that call. Since nested cells have nonincreasing caps, the cap at a later witnessing preparation of the vertex is at most the cap of the earlier one. We use this property only for witnesses within the margins below, not for arbitrary vertices stored in an incoming tree.

\paragraph{The induction.}
For every depth $d$ we prove the following two assertions.
\begin{enumerate}
\item[(A$_d$)] At distance greater than $r_{\rm sh}+(2d+1)\rho$ from $\mathcal E$, every witnessed ordinary recipient at depth $d$ has a correct pre-batch read, even if it is only a potential endpoint of a walk. Here a witness may use up to $J^{40}$ light steps from a seed. The pre-batch size and height limits are $2^{d}$ and $1+d(k+1)$. Correctness includes all corrections made so far at the tail of each port.
\item[(B$_d$)] At distance greater than $r_{\rm sh}+(2d+2)\rho$, the cycle actions and root actions at depth $d$ have the claimed valid walks, admissions and updates. In the state immediately after the flag and port updates of the batch, before final service and deaths, the new tags are correct after restriction to each recipient at the writing cap, and their raw size and height obey $2^{d+1}$ and $1+(d+1)(k+1)$.
\end{enumerate}
Distances are measured from the start of the action. The proof of (A$_d$) uses (B$_{d'}$) for $d'<d$, and the proof of (B$_d$) uses (A$_d$) for the reads of the same batch. Initially there are no flags, and an absent view reads as the actual singleton. At every step, copies retain the actual port data, except that dead heads may be omitted and recorded raises are added for searches; in particular no enabled port has a fictitious length. As a bookkeeping convention we count a successful explicit correction at its physical tail even when it is written by a path tag.

\paragraph{From earlier writes to a read: proof of (A$_d$).}
Fix a witnessed ordinary vertex $a$ at depth $d$ in the region of (A$_d$). By the tag invariant of \tref{Section}{sec:sp-cache-assign}, the read at $a$ returns the last tag assigned to a walk containing $a$; consider this last assignment. If there is none, we use the initial empty flag forest with the singleton convention. Otherwise the walk of that write passed through $a$ and witnessed it, so the write was made by a strict ancestor, at a depth $d'<d$. If the write lies in the same band as the read, its directory is the same, since the ancestor at the beginning of that band is common to both; otherwise the import from the earlier band is valid (\tref{Lemma}{lem:sp-dir}). By (B$_{d'}$), whose margin applies by the paragraph on margins below, the stored tree restricted at the writing cap $T'$ was exact. The current cap $T$ satisfies $T\le T'$, and filtering the same data now at $a$ at the cap $T$ is equivalent to applying both filters in succession. The raw size and height at the last write obey $2^{d'+1}\le2^d$ and $1+(d'+1)(k+1)\le1+d(k+1)$, the current pre-batch bounds.

We compare the current passing flag paths into $a$ with this filtered record.

\emph{No passing path is missing from the record.} Consider an actual passing path into $a$ that contains a link admitted since the write, and take the last admission $u\to v$ on that path. Since $u\to v$ is the last admission on the path, every other flag of the path was admitted before it and has persisted since; so when $u\to v$ was admitted, the other links of the path existed with the same flags. Hence the part of the path from $v$ to $a$ consisted of flags at that time, and it is a prefix of the flag path from $v$, which follows the reported cycle up to the end of the second walk of the admission, at the latest at the unflagged newest link. Thus $a$ lies on the second walk, and the admission assigned a tag to $a$, after the write, contrary to the choice of the last write. The same argument applies when there is no previous write. A successful admission requires the actual walk to its end, even under the guards, so it indeed witnessed $a$. Every actual path made entirely of surviving old flags passes at $T'\ge T$ and was therefore included at the writing cap. So no passing descendant is missing.

\emph{No path of the record is extra.} Conversely, take a path into $a$ that passes now in the record. All its steps were actual flags at the write, by (B$_{d'}$); by itself, \tref{Lemma}{lem:sp-collision}(2) would give only historical flags. By the height guard, its expanded physical walk has at most $(1+(h+1)(k+1))k$ arcs, all light at $T$. Every intermediate vertex is live now, by the backward floor and reservation argument of \tref{Lemma}{lem:sp-wit}, and was live at every earlier time, since there is no release here (\tref{Lemma}{lem:sp-wit}). Moreover no vertex of the walk has entered final service. Suppose one had, and consider its next physical step. At its assignment the vertex had a witness, so the assignment was made at a cap at least the current one; its light step led to a vertex that was live then, and the closure of final regions made that neighbor final, either already or in the same region. Applying this along the walk, using the assignment of each successive vertex, would make $a$ final, a contradiction. This excludes unnoticed losses by death or by change of status.

Consider now the first other loss of a flag on the stored path. A canceled newest link never had a flag (\tref{Lemma}{lem:sp-flag-forest}(i)). An exchange cut of a flagged link must follow the intact flagged suffix of the path through $a$, because the newest link of its cycle is unflagged; that suffix lies on the short reported cycle, so the deletion walk refreshed $a$, contradicting the choice of the write. This excludes any extra passing path in the record.

\emph{Ports.} For a port on a surviving path, every head that is live now was live at the write, so its data survived. If the tail $y$ of the port was explicitly corrected after the write, the correction walk from $y$ ended at a vacant root; it followed the intact flags through $a$, and would have updated $a$. Corrections before the write are included by induction. In the singleton case, a successful correction at $a$ would itself be a write. This proves (A$_d$), including the port properties (ii) and~(iii).

\paragraph{From reads to the current actions: proof of (B$_d$).}
\emph{A missing step exists on a cancellation.} Let $x\to b$ be the newest link of a reported cycle, of test $t$, canceled by Rule~1, and suppose that there were no missing step on the return from $b$ back to $x$, that is, that every return link were flagged. All return links have tests at most $t$ by Rule~1. The cycle has existed continuously since the installation of $x\to b$, and no return link can have acquired a flag in that period, because the flagging action would have broken this very cycle. The preparation that installed $x\to b$ witnessed $x$, and it is a strict ancestor of the reporting preparation; the report uses the same persistent forest. We claim that all return links were already flagged before the installation batch. No link installed in that batch is flagged, since new links are unflagged and could not acquire a flag later; so if the return contains such a link, a missing step exists. Otherwise all arrows of the return path were in the frozen function of the installation batch and led to the then vacant root $x$. No arrow of that path lay on a frozen cycle, so none of them was newly flagged in that batch, because a flag acquired in a batch belongs to a preexisting reported cycle, which is opened at its newest tail. Hence the return path was flagged in the pre-batch state of the installation. By (A$_{d''}$) at the depth $d''<d$ of the installation, $b$ was in $S(t)$ in the search of that installation, which contradicts the exit rule. Thus a missing step exists.

\emph{Walks and new views.} The first missing step $u\to v$ separates two distinct flagged trees, with roots $u$ and the endpoint $a$ of the second walk. The path from $v$ stays on the cycle until an unflagged step, at the latest the newest one. For an exchange cut of a flagged link the same holds for its second walk. All tests on these walks pass at the reporting cap, so the walks, considered before any guard is applied, are short, and their endpoints are witnessed. Assertion (A$_d$) at the endpoints gives the exact passing input trees. On an admission, their union with the new edge $u\to v$ is the new passing tree at $a$, and its restriction at each of $v,\dots,a$ is the correct tree there, since these are exactly the receiving ancestors. On an exchange cut, the removed subtree is exactly the subtree of $u$. No other recipient is needed.

For either kind of port correction, the query reached the tail of the port in the true passing tree, so the walk goes to the specified root. Correcting the record there and broadcasting it along that walk gives precisely all the affected restrictions, and these operations also propagate previous corrections. A learned raise is strictly needed when it is requested, since the selected ticket passed the stored test while its actual mark exceeds it; a dead selected head was still enabled. At an installation the head cannot equal the root, since the root belongs to $S(t)$, and the exact reference retrieves the port whose name matched. All guards on these choices therefore succeed. Incoming branches with excessive tests may be left out of a write, but any later read of that recipient can only lower the cap.

\emph{Guards.} All such paths have at most $2^{d}$ physical vertices per input tree, and hence fit in the packed recipient lists. Their height and the limits of the receiving chains imply the walk bounds. For the admission limit, every earlier admission at a receiver that is still ordinary was witnessed, and so made at a smaller depth, at most one per depth. Similarly, every link on a reported cycle or used by a walk has a witnessed live tail and was installed at a preparation that witnessed that tail, so its birth depth is strictly smaller than $d$, and the age guard passes. Names are faithful here, by \tref{Lemma}{lem:sp-collision}(2), since the actions considered lie outside $\mathcal E\supseteq\mathcal E_{\rm col}^{+4D'}$. The raw size and height of the new tag satisfy (B$_d$) by the doubling and height estimates of \tref{Section}{sec:sp-cache-views}. The guards on disjointness and on path membership now follow from the actual paths. In particular an earlier walk cannot cause a valid walk to be rejected by a hit on a position it has marked: cycle walks are disjoint portions of disjoint cycles, and all correction walks whose start could reach the same position come from root queries near that position and, by (A$_d$), follow actual paths to their own distinct vacant roots. This proves (B$_d$).

\paragraph{Margins.}
The arguments above are local even when other actions fail. A stored path used for a comparison has at most $1+(h+1)(k+1)$ physical vertices before expansion; a reported cycle has fewer than $k$ steps; a tentative cache walk has at most $J^{12}$ positions; and a physical query path has at most $k$ steps. Hence an action that wrote at $a$, removed a link on a stored path by an exchange cut, or assigned a suffix vertex to a final region starts within $J^{50}$ undirected steps of $a$. For the last admission on an actual path of unknown length we use only that its suffix to $a$ follows the short cycle. A conflicting walk, even a rejected one, starts within the same bound of the conflict, since the physical path to a proposed correction exists even when the cache data are incorrect. Allowing for all these distances and for the input reads of those actions costs less than $\rho$ per induction step: an action used for (A$_d$) or (B$_d$) at depth $d'<d$ starts at distance greater than
\[
 r_{\rm sh}+(2d+1)\rho-J^{50}>r_{\rm sh}+(2d'+2)\rho
\]
from $\mathcal E$. Deaths and changes of service that send no update were handled by physical paths, without induction over intermediate sibling calls. A successful write, a flag change affecting $a$ as above, or an exchange cut that follows the intact suffix witnesses $a$, whatever the accuracy of the cache before. So every invocation of an assertion at a smaller depth, or of (A$_d$) within the current batch, is legitimate. Finally, since $h=O(J)$,
\[
 r_{\rm sh}+(2h+2)\rho<2r_{\rm sh},
\]
so all margins fit within distance $3r_{\rm sh}$ of a start outside $\mathcal E^{+4r_{\rm sh}}$, which also accommodates the walks and witnesses of the action. This proves (A$_d$) and (B$_d$) for every $d$, hence the lemma.
\end{proof}

\paragraph{Regular actions.}
Recall from \tref{Section}{sec:sp-locality-shift} that a short action is \emph{regular} if its start lies outside $\mathcal E^{+4r_{\rm sh}}$, for each fixed outcome of the shift and the names; this is the hypothesis of \tref{Lemma}{lem:sp-clean}. The statement on final assignments, \tref{Lemma}{lem:sp-closure} below, needs the larger margin $6r_{\rm sh}$ and a start that is still ordinary when the assignment is executed; this is the form used in \tref{Section}{sec:sp-total}. Every bound below that uses regularity holds pointwise, for each such outcome; only the number of exceptional occurrences is put into an expectation. When the lemma is applied at related locations we use the margins $5r_{\rm sh}$, $6r_{\rm sh}$, or a larger fixed multiple of $r_{\rm sh}$, at most $10r_{\rm sh}$. All excluded actions cost a negligible amount by \tref{Lemma}{lem:sp-wit}. In particular, in regular operation a port pays for at most one learned raise and one disable: each such write includes its physical tail, and every later relevant read includes that correction. Stops at released vertices are exceptional by the release bound of \tref{Lemma}{lem:sp-wit}.

\subsection{Hidden Exits and the Size Checks of Final Assignments}\label{sec:sp-validity-closure}

Raising a running test or marking a port can hide even a light physical exit from a root search. The following lemma bounds what can remain hidden: it bounds the lengths of simple paths and the sizes of strong components, but not the number of vertices reached. Its conclusion is a sufficient condition for the two size checks of \tref{Section}{sec:sp-regions-assign}, not a description of them: the hop check rejects only if the closure contains a simple path of $K$ arcs from the start, and the component check only if some strong component has more than $k$ members.

\begin{lemma}[Assignment checks]\label{lem:sp-closure}
Consider a final assignment request whose start is at distance greater than $6r_{\rm sh}$ from $\mathcal E$, and suppose that the start is still ordinary when the assignment is executed. Then the forward light exploration among the currently live ordinary vertices has no simple path of $K=J^{15}$ arcs from its start, and every strongly connected component that it reaches has fewer than $k$ members. Hence both size checks succeed.
\end{lemma}

\begin{proof}
Fix the requesting vertex $x$ and the current cap $T\ge1$. We work in the graph of the live ordinary vertices just before this assignment, with the physical arcs of length at most $T$; we call it the \emph{current graph}, and its walks \emph{light}. The proof has four steps. First, the cycle rules leave historical \emph{return certificates}: short walks back from the heads of marked ports, certified links and promoted links to their tails. Second, every light arc hidden from a search by a raised test or a mark leads, through these certificates, to an earlier search at another vertex that also had no event at the cap $T$. Third, a search without an event at $T$ has a closure of fewer than $k$ vertices once the ports marked before it are removed. Fourth, tracing a simple light path from $x$ through the resulting chain of earlier searches, each stage consumes fewer than $k$ vertices of the path and goes to a strictly smaller depth, which bounds simple paths; the same procedure applied to a route into a strong component covers the component by one small closure.

\paragraph{Locality.}
All earlier events invoked below lie within $J^{50}$ undirected steps of $x$. Indeed, by the bounds established below, the tracing has at most $h$ stages, and each stage adds at most $2J^{21}$ steps of walks, plus a reported cycle, its forward justifications, and searches or internal paths of at most $k$ hops. All inspected events and justifications of returns therefore lie within $J^{40}$ steps of $x$, even including the initial route. This route is either a prefix of $K$ arcs of a light path from $x$, when we bound simple paths, or a shortest, hence simple, light path into a strong component, which has fewer than $(h+2)(k+1)$ vertices by the path bound proved below; in both cases it has at most $K=J^{15}$ arcs. Including the actions whose earlier writes they read, all events lie within $J^{50}$ steps of $x$. A competing action, or an earlier write needed by \tref{Lemma}{lem:sp-clean}, is covered by its own margins. Hence every earlier installation at a vertex used in the argument is regular, including one that was canceled later, since its start is that very vertex at all such times. A past preparation that witnessed a currently live vertex lies on the one chain of ancestors of the current preparation, with cap at least $T$. A passing physical walk to a currently ordinary vertex consists of ordinary vertices, by \tref{Lemma}{lem:sp-wit}, also after earlier assignments of this batch.

\paragraph{Return certificates.}
We collect the walks back from heads to tails that the cycle rules certify.
\begin{itemize}
\item \emph{Marks.} A mark on the port $(y,b')$ at $q$ supplies a walk from $b'$ to $y$ of at most $k^2+k$ arcs, each of length at most $q$: the rest of the reporting cycle after the cut link, from $b'$ to its tail $v$, followed by the proposal prefix of that link from $v$ to $y$. The mark was authorized at a permanent maximum $q$ that strictly exceeds all flexible tests, so every arc of the prefix works at $q$. All these forward justifications exist by the physical search and by faithful matching of names.
\item \emph{Certified installations.} A certified installation at test $t$ has a return at $t$: the walk of the mark of its ticket $(y,b)$, which was checked to be at most $t$, followed by the then flagged path from $y$ to the installing tail, which adds at most $J^{12}k$ arcs.
\item \emph{Promotions.} A promotion at a flexible maximum has the rest of its cycle as a return at its own test, and a promotion of a certified link uses the return of its installation.
\end{itemize}
Hence every such return has fewer than $J^{17}$ arcs, and no return is expanded recursively. These statements are historical: they do not depend on any later loss of a link or a vertex. They require only regularity at the nearby births, admissions and cycle reports, which is guaranteed by the fixed margins and the short forward paths.

In particular, a promoted tail that is still ordinary but has lost its link has $Q_x>T$. Indeed, by \tref{Lemma}{lem:sp-cycle-rules} a permanent link disappears only with its head or its tail, so the link vanished at the death of its head. If $Q_x\le T$, the test of the link would be at most $T$, its return would be light, and \tref{Lemma}{lem:sp-wit} would force the head to be live and ordinary now, with no earlier death.

\paragraph{Two ways to find an earlier high test.}
\emph{Marks.} Suppose that a physical port of length at most $T$ into a currently ordinary vertex $b'$ was marked above $T$. At that marking, a run of permanent links from $b'$ included a link attaining the value of the mark. Let $u$ be the tail of the first link of test greater than $T$ on this run. The prefix from $b'$ to $u$ uses only permanent links of tests at most $T$; their forward walks and their returns give light walks in both directions between $b'$ and $u$. In particular $u$ is currently ordinary. The high link at $u$ was installed strictly before the mark, and at or before this installation $Q_u$ first exceeded $T$.

\emph{Transfers.} Suppose instead that a transfer at a currently ordinary vertex $v$ first raised $Q_v$ above $T$. Its only flexible link was certified and had test at most $T$, since $Q_v$ was at most $T$ before; so it also gives light walks in both directions between $v$ and its head. Follow this link and then the permanent run up to its first high link, as before. Its tail $u$ is currently ordinary, and $Q_u$ was already above $T$ at an earlier installation.

In both cases the walks in each direction have fewer than $J^{21}$ steps, by the bounds above, and all their vertices are ordinary by the backward rule of \tref{Lemma}{lem:sp-wit}. At the mark, the cycle witnesses $b'$ and $u$; at the transfer it witnesses $v$ and $u$; and installations witness their tails. So these are past events on the chain of ancestors. Going to the first high event at $u$ strictly decreases the depth of the preparation, since the high link already existed on the frozen cycle. This holds even if the old permanent links have disappeared since.

\paragraph{A search with neither event.}
If $Q_x\le T$, start with the current unsuccessful query at $T$. Otherwise take the first event that made $Q_x>T$; this covers a failed link, whose test is at most $Q_x$, and the lost promoted link as well. If this first high event is a transfer, apply the second way above. If it is an installation, its search had neither event at $T$: the old running test admitted $T$, the old cap was at least $T$, and the chosen test was strictly larger, while all thresholds between successive candidates are equivalent. The same reasoning applies whenever we reach a first high event at another vertex.

For such a search without an event, made at a vertex $v$, let $C_v$ be the closure of $v$ in the current graph after removing exactly the ports that were marked above $T$ \emph{before that search}. Then
\[
 \lvert C_v\rvert<k .
\]
Indeed, the vertices that are ordinary now were live at the time of the search. Each remaining arc has rounded length at most $T$, because $T$ is a power of $F$, and no value learned by that time could exceed $T$ on that arc, since a learned value is at most the mark. Take the first $k$ discoveries, if there are that many, of a breadth-first search of $C_v$ from $v$. Their discovery paths have at most $k-1$ arcs. If one of these paths leaves the old set $S(T)$, its first departure is an exit, by \tref{Lemma}{lem:sp-clean} applied to that search. Otherwise all $k$ discoveries lie in $S(T)$ and were seen, which gives volume. Marks that were not yet learned can only add searchable arcs. Either way the search had an event at $T$, a contradiction. Only a bounded neighborhood is used, even if the closure was not known at the time.

\paragraph{Tracing a path.}
We keep an outstanding walk from the current witness vertex to the desired destination; initially it is the given light path from $x$, and the witness vertex is $x$. We proceed in stages.
\begin{itemize}
\item At a transfer, prepend the light walk from the earlier vertex $u$ back to the tail of the transfer, and continue at the earlier event.
\item At a search without an event at a vertex $v$, consume the part of the outstanding walk in $C_v$ up to the first removed port, or finish if there is none. At that port, into $b'$, drop the port itself, prepend the light walk from $u$ back to $b'$ to the remaining suffix, and continue at the earlier first high event of $u$. The mark already existed at the search at $v$, whose reads precede all writes of its batch, so again the depth strictly decreases.
\end{itemize}
The first stage may be the current search, at the request depth, and every later stage is at a strictly smaller depth. Preparations exist only at positive levels, that is, at depths $0,\dots,h-1$, so there are at most $h$ stages, and the procedure terminates. At a stage, the consumed part of the given path lies in $C_v$, so at most $k-1$ vertices of the given simple path are consumed, including the tail of a removed port, even if the prepended parts repeat vertices. Hence:
\begin{quote}
\emph{every simple light path from $x$ in the current graph has fewer than $(h+2)(k+1)$ vertices.}
\end{quote}
Since $(h+2)(k+1)<J^{15}=K$, applying the procedure to the prefix of $K$ arcs of a hypothetical simple light path of at least $K$ arcs, which is itself simple and has $K+1>(h+2)(k+1)$ vertices, rules out any simple path of $K$ arcs.

\paragraph{Covering a component.}
Let $C$ be a strong component of the exploration, and choose a shortest light path from $x$ to a vertex of $C$; it is simple, so by the bound just stated it has fewer than $(h+2)(k+1)$ vertices. Run the procedure above on it, with the following additional rule at a stage that finishes, that is, at a search without an event at a vertex $v$ whose closure $C_v$ contains the rest of the outstanding walk, which ends at a vertex $y\in C$.
\begin{itemize}
\item If $C\subseteq C_v$, stop: then $\lvert C\rvert\le\lvert C_v\rvert<k$.
\item Otherwise, since $C$ is strongly connected in the current graph, a simple path inside $C$ leads from $y$ to a vertex of $C$ outside $C_v$. The closure $C_v$ is closed under all arcs of the current graph except the removed ports, so this path leaves $C_v$ first by a removed port into some $b'\in C$; the part before it is a simple path in $C_v$, so together with the port it has at most $\lvert C_v\rvert<k$ arcs. Append this part and the port to the outstanding walk. The destination is now $b'\in C$, and the stage continues as in the second rule above: drop the port, prepend the light walk from $u$ back to $b'$, and continue at the earlier first high event of $u$, at a strictly smaller depth.
\end{itemize}
An interruption of the outstanding walk before it reaches $C$ is handled by the second rule as before. Every stage adds fewer than $k$ steps of extension and fewer than $J^{21}$ steps of prepended walk, and goes to a strictly smaller depth, so there are at most $h$ stages, which keeps all events within the locality bound above. Every continuation goes to an earlier event that exists, at a strictly smaller depth, and depths are nonnegative; so after at most $h$ stages the procedure reaches a stage at which no continuation is needed. In the covering procedure such a stage stops with $C\subseteq C_v$. Hence $\lvert C\rvert<k$.
\end{proof}

\section{A Linear Number of Link Changes}\label{sec:sp-count}

This section proves that the successor system of \tref{Section}{sec:sp-links} changes only a linear
expected number of times (\tref{Proposition}{prop:sp-events}). This is the bound on which the whole
cost analysis rests: by \tref{Proposition}{prop:sp-trav}, the traversals cost
$O(Rz+(\mathcal A/k)z^3)$, that is, $O(z)$ per birth, edit, stop or exceptional occurrence and
$O(z^3)$ per $k$ activated node occurrences, and the links are the only part of the system whose
number of changes is not linear by a direct count. The proof charges every link occurrence to an event of which there
are $O(N)$, according to how the occurrence ends. It uses the cycle rules
(\tref{Definition}{def:sp-cycle-rules} and \tref{Lemma}{lem:sp-cycle-rules}), the locality and
exceptional estimates of \tref{Section}{sec:sp-locality} (\tref{Lemmas}{lem:sp-range},
\ref{lem:sp-collision}, \ref{lem:sp-shift} and~\ref{lem:sp-wit}), and the exactness of regular
cache reads (\tref{Lemma}{lem:sp-clean}).

\begin{proposition}[Link changes]\label{prop:sp-events}
For every input, the expected numbers of link births, cuts, promotions, flag admissions and flag
removals, and small cycle reports are all $O(N)$. The expectation is over the shift and the names.
\end{proposition}

The proof has two kinds of parts. The charges for transfers, promotions and cancellations
(\tref{Sections}{sec:sp-count-transfers} and~\ref{sec:sp-count-cancel}, and the corresponding rows
of \tref{Table}{tab:sp-count-fates}) are combinatorial and hold for every execution. Regularity is
used in two places. The argument for tickets (\tref{Section}{sec:sp-count-tickets}) uses it only at
fixed locations: at the installing tails, at the tail of the ticket, and at the tail of a second
use of the ticket. The count of small cycle reports at the end of the proof of
\tref{Proposition}{prop:sp-events} uses that every guard passes at regular locations
(\tref{Lemma}{lem:sp-clean}) and bounds the remaining reports by \tref{Lemma}{lem:sp-wit}.

\subsection{The Fate of an Occurrence}\label{sec:sp-count-fates}

We count link \emph{occurrences}: an occurrence is one installation, and a repeated installation of
the same ordered pair is a new occurrence. We use the actual order of time, and we retain even links
on cycles whose reports are delayed.

\paragraph{Facts used.} The count relies on the following properties of the rules
(\tref{Section}{sec:sp-links-links} and \tref{Lemma}{lem:sp-cycle-rules}).
\begin{itemize}
\item The tests installed at one tail $x$ never decrease: an installation has test at least $Q_x$,
  and $Q_x$ is a running maximum that includes the raises of transfers.
\item Every executed cycle rule cuts exactly one flexible link, so a permanent link is never cut. A
  permanent link disappears only by the death of its head or when its tail leaves ordinary
  service.
\item A promoted tail never installs again. Hence each tail has at most one permanent occurrence
  in the whole execution, and there are at most $N$ promotions.
\item Final vertices and released vertices lie on no cycle.
\item The newest link of a reported cycle is flexible and unflagged.
\end{itemize}
The last fact holds because the newest link of a reported cycle has been in place since the cycle
formed, and no step of the cycle has changed since then: a deletion ends an occurrence, and a
promotion or a flag admission on the cycle comes with a cut that breaks it. A flag requires breaking
a cycle with a newer step, so the newest link is unflagged, and a link is promoted only by a rule
executed on a cycle, so it is flexible. Attaching more incoming paths cannot change the virtual
cycle.

\paragraph{Fates.}
\tref{Table}{tab:sp-count-fates} lists what pays for each occurrence, according to its eventual
fate. In the rows for ports we set aside the exceptional charges of
\tref{Section}{sec:sp-count-tickets} and the last birth at each tail.

\begin{table}[ht]
\centering
\begin{tabular}{@{}p{0.55\textwidth}p{0.38\textwidth}@{}}
\toprule
Fate of the occurrence & Charged to\\
\midrule
Still in place at the end, or the tail leaves ordinary service & The last birth at that tail\\
Cut together with a promotion & The promoted tail\\
Cut in a transfer & The last permanent maximum\\
Uncertified cut without a promotion & The mark of the ticket\\
Removed by the death of its head & The physical port of the ticket\\
Canceled & A flag admission on a link that is not canceled\\
\bottomrule
\end{tabular}
\caption{What pays for a link occurrence, by its fate.}\label{tab:sp-count-fates}
\end{table}

The table is complete. If an occurrence is not the last at its tail, the tail installs again, so it
was never promoted and remained ordinary until that later installation. The possible fates of the
occurrence are then: a cut as the preceding flexible link of a promotion (Rule~2 of
\tref{Definition}{def:sp-cycle-rules}, or Rule~3(b)); a cut in a transfer (Rule~3(c)); an
uncertified cut (Rule~3(a)); a cancellation (Rule~1); and the death of its head, which
includes its reservation. Port corrections, splits of final components and deletions of external
arcs touch no main link. If the head leaves ordinary service the link stays until the head dies. The
last birth at a tail absorbs the occurrences still in place at the end and those whose tail leaves
ordinary service.

\subsection{Transfers and the Last Maximum}\label{sec:sp-count-transfers}

A transfer is charged to the \emph{last} permanent link of maximum test on the return to $x$, in the
order from $b$ to $x$. The example of \tref{Section}{sec:ov-cycles}, with permanent tests
$F^3,F^6,F^2,F^6,F^4$ on the return and a flexible link of test $F^5$, shows why the last maximum,
here the fourth link, is chosen. The following lemma holds for every execution.

\begin{lemma}[Transfers]\label{lem:sp-count-transfer}
No link occurrence is charged by two transfers. Hence there are at most $N$ transfers.
\end{lemma}

\begin{proof}
Let a transfer at $x$ at time $\tau_1$, on a cycle with maximum $q$, be charged to the occurrence
$e$ of test $q$. After the charge, the suffix of the return from the head of $e$ to $x$ consists of
permanent links of tests strictly below $q$, since $e$ is the last maximum. Suppose that a second
transfer, at time $\tau_2>\tau_1$ on a cycle $C_2$, is charged to the same occurrence $e$. Then $e$
is still in place, and we claim that the permanent suffix is still there up to $x$. A permanent link
disappears only at the death of its head or the retirement of its tail, and its promoted tail can
never install again. Follow the old suffix one step at a time. Each intermediate tail lies on $C_2$,
so it is live and ordinary, because final and released vertices lie on no cycle. Its outgoing link
on $C_2$ must therefore be the same permanent occurrence. Hence $C_2$ follows the old suffix and
reaches $x$. Three cases remain for the link of $x$ on $C_2$.
\begin{itemize}
\item If $x$ is the only flexible tail of $C_2$, its link was installed after $\tau_1$, so its test
  is at least $Q_x\ge q$. Then $q$ does not strictly exceed the flexible test, which precludes a
  transfer charged to a link of test $q$.
\item If the link of $x$ is permanent, its test is at least $q$ for the same reason, and it lies
  after $e$ on the permanent return before the new flexible tail is reached. There is no wrap
  around, since the segment from $e$ to $x$ consists of permanent links and the newest link is
  flexible. So $e$ is not the last maximum.
\item If the link of $x$ is flexible but $x$ is not the only flexible tail, the rule executed on
  $C_2$ is not a transfer.
\end{itemize}
In each case the second charge is impossible. Every charged occurrence is permanent, each tail has
at most one permanent occurrence, and there are at most $N$ promotions. Hence there are at most $N$
transfers.
\end{proof}

\subsection{Protection of a Ticket Path}\label{sec:sp-count-tickets}

This subsection bounds the occurrences removed by the death of their heads or by uncertified cuts.
Apart from the count of failed guards at the end of the proof of \tref{Proposition}{prop:sp-events},
it is the only part of the proof that uses regularity.

\paragraph{Included ports.}
Regularity (\tref{Section}{sec:sp-locality-shift}) is a property of a location, for each outcome
of the shift and the names. The bound below is pointwise: for each outcome we bound
the count by at most two occurrences per included port plus a number of exceptional occurrences, and
only the exceptional count is put into an expectation. We call a physical port $(y,b)$
\emph{included} if its tail $y$ lies outside $\mathcal E^{+8r_{\rm sh}}$. If $(y,b)$ is included,
then every tail $v$ that installs a link with ticket $(y,b)$ is regular, by the following chain of margins.
\begin{enumerate}
\item By \tref{Lemma}{lem:sp-range}, $y$ lies within $D_h<D'$ of $v$, deterministically.
\item Since $\mathcal E\supseteq\mathcal E_{\rm col}^{+4D'}$, the vertex $v$ lies outside
  $\mathcal E_{\rm col}^{+3D'}$, in particular outside $\mathcal E_{\rm col}^{+2D'}$.
\item By \tref{Lemma}{lem:sp-collision}(2)\ref{it:sp-coll-links}, applied to the link installed
  at $v$, whose tail $v$ lies outside $\mathcal E_{\rm col}$, the root query at $v$ compared names
  faithfully. Hence the selected row $y$ is reached from $v$ by a genuine physical path of fewer than
  $k$ hops.
\item Hence $v$ lies outside $\mathcal E^{+8r_{\rm sh}-k}$, and so outside $\mathcal E^{+4r_{\rm
  sh}}$: the action at $v$ is regular.
\end{enumerate}
Now \tref{Lemma}{lem:sp-clean} applies at $v$: its required read is exact, so the search at $v$ is
the true search on the actual passing flag tree.
The collision radius $D'$, which is much larger than $r_{\rm sh}$, enters only in the second step,
to exclude contamination by a collision; the conclusion on the scale $r_{\rm sh}$ comes from the
genuine physical path of fewer than $k$ hops. The same chain applies to the tail $v'$ of a second use of the
ticket below, and to all later installations at the same tails, since they occur at the same
locations. The ticket lies within $k$ physical steps of each installing tail, and its flagged path
and all cycles meeting that path lie within $J^{50}$ steps when reported, by the bounds on the
length of their expansions below. This includes both ends of any comparison of uses.

If $(y,b)$ is not included, then either the installing tail lies within $3D'$ of $\mathcal E_{\rm
col}$, or the search at $v$ is faithful and $v$ lies within $9r_{\rm sh}$ of $\mathcal E$, with its
seed within $10r_{\rm sh}$. In both cases the installation is an exceptional occurrence of
\tref{Lemma}{lem:sp-wit} (with a constant enlargement of the margin, using the separate allowance
$D'$ only for collisions of names). So the number of installations using tickets that are not
included is negligible. This counts even many uses of one such ticket in partial calls.

\paragraph{Protection.}
Consider an installation $v\to b$ of test $t$ with ticket $(y,b)$, where $(y,b)$ is included and
$v$ later installs again. Let $\Pi$ be the flagged path from $y$ to $v$ at the time of the birth of
$v\to b$; all its links have tests at most $t$, since $y\in S(t)$ at $v$. We need protection only
while this occurrence survives. Since $v$ installs again, $v$ is never promoted, so $v\to b$ stays
flexible until its removal, including during the action that removes it.

\begin{lemma}[Protection]\label{lem:sp-count-protect}
While $v\to b$ is in place, the vertices of $\Pi$ are live and ordinary, and no link of $\Pi$ is
removed.
\end{lemma}

\begin{proof}
\emph{Liveness and ordinary status.} The later installation at $v$ comes after the removal of $v\to
b$ and has cap at least $Q_v\ge t$. The view at $v$ was exact at the birth (\tref{Lemma}{lem:sp-clean}),
so by the height guard $\Pi$ has at most $1+(h+1)(k+1)$ vertices. They are rows of the view read
at $v$, hence within $D_h<D'$ of $v$ by \tref{Lemma}{lem:sp-range}(1), and so outside $\mathcal
E_{\rm col}$, since $v\notin\mathcal E_{\rm col}^{+3D'}$. Each link of $\Pi$ has, by
\tref{Lemma}{lem:sp-collision}(2)\ref{it:sp-coll-links}, a physical walk of at most $k$ arcs of length at most its test,
hence at most $t\le Q_v$. So $\Pi$ expands to a light walk, at the cap of the later installation, of
at most
\[
 \bigl(1+(h+1)(k+1)\bigr)k<J^{100}
\]
arcs, ending at the ordinary vertex $v$. The walk lies within $J^{100}$ of $y$, hence outside
$\mathcal E^{+7r_{\rm sh}}$. By \tref{Lemma}{lem:sp-wit}, all its vertices are live and ordinary at
the later installation. Liveness can only decrease here, since no release occurs away from
$\mathcal E^{+r_{\rm sh}}$, and ordinary service is never regained. So all vertices of $\Pi$ were live
and ordinary throughout the lifetime of $v\to b$, and no death or final assignment occurs on $\Pi$
in this period. In particular no flag of $\Pi$ is removed for these reasons.

\emph{The batch of the birth.} The path $\Pi$ was already in place in the batch of the birth. It
leads to the vacant root $v$, so it lies in a different basin of the frozen function from every
frozen cycle, and the other actions of the batch cannot cut it.

\emph{No cycle action cuts $\Pi$.} Suppose a cycle action cuts a link of $\Pi$ before the removal of
$v\to b$, and consider the first such cut. The cycle contains the cut link and, following the intact
suffix of $\Pi$, passes through $v$ and the link $v\to b$. A link of $\Pi$ cannot be the newest link
of the cycle: it was flagged at the birth of $v\to b$ and is older than $v\to b$. A cancellation and
a transfer cut only the newest link. Consider the remaining rules.
\begin{itemize}
\item \emph{Promotion at a flexible maximum (Rule~2).} The cut link precedes the promoted link in
  cyclic order, with only permanent links between them. If the cut is on $\Pi$, then in the
  traversal starting just after the cut the promoted link comes no later than the flexible link at
  $v$. A promotion at $v$ is excluded, so the promoted link lies strictly earlier on $\Pi$ and has
  test at most $t$. It is then beaten by $v\to b$ in magnitude or in last position. If $v\to b$ is
  the newest link, the maximum $q$ must strictly exceed $t$, which is impossible. If $v\to b$ is not
  the newest, it is a later flexible link with test at least that of the promoted link, so the
  promoted link is not the last flexible maximum.
\item \emph{Permanent maximum strictly exceeding all flexible tests (Rule~3).} The cut is either the
  flexible link preceding the run that leads to the maximum, or, at a certified promotion, one
  flexible step further back with that preceding link promoted. In the latter case the promoted
  link must again lie strictly before $v$ if the cut is on $\Pi$. In both cases the permanent run
  from the head of that flexible link through the maximum cannot pass through $v$, which is still
  flexible. So the permanent maximum occurs on $\Pi$ before $v$. This is impossible, since it
  exceeds every flexible test, in particular $t$, whereas the links of $\Pi$ have tests at most
  $t$.
\end{itemize}
The comparison by
last position is unambiguous: there is no wrap past the newest link in the portion from a link of
$\Pi$ up to, but excluding, $v$. All links in that portion were already in place before the
installation at $v$. If $v\to b$ itself is not the newest link, it therefore comes later in the
linear order on the complement of the newest link. The argument also covers a first cut in the very
batch that removes $v\to b$, since cycle actions precede assignments and reservations.
\end{proof}

\paragraph{Second use of a ticket.}
One installation per tail, the last, is charged freely. Count the remaining occurrences that are
removed by the death of their heads or by an uncertified cut; they have the later installation
required above. Let $v\to b$ be such an occurrence, with included ticket $(y,b)$ and test $t$. While
it survives, $y$ leads through $v$ to $b$, by \tref{Lemma}{lem:sp-count-protect}.

Suppose a second installation with the same ticket occurs at a tail $v'$ with test $t'$ while $v\to
b$ survives. Then $y\in S(t')$ at $v'$, so a flagged route with tests at most $t'$ leads from $y$ to
the vacant root $v'$. The successor function is single valued, so the flagged route from $y$
follows the flagged path $\Pi$ from $y$ to $v$, which is intact by
\tref{Lemma}{lem:sp-count-protect}. None of the vertices from $y$ through $v$ is vacant, since each of
them has its link; in particular the route does not end at $v$. A flagged route continues past a
vertex only along its flagged outgoing link, so the link $v\to b$ is flagged and the route continues
to $b$. Hence the route from $y$ to $v'$ runs through $v\to b$, and $b$ lies on it, possibly
$b=v'$. So $b$ leads to $v'$ by flagged links with tests at
most $t'$, or $b=v'$, and in both cases $b\in S(t')$. Since $v'$ is regular, its read is exact by
\tref{Lemma}{lem:sp-clean}, so the search at $v'$ saw $b$ inside $S(t')$. This contradicts the exit
rule, which takes the head of the ticket outside $S(t')$.

The two queries cannot share a batch either, since their common ticket tail would then lead to two
vacant roots in the frozen function. Nor can a query lie in the batch that removes $v\to b$ by a
cycle action, since before any change $y$ leads into that cycle and not to a vacant root. If the
removal is by the death of $b$, a simultaneous installation with the same ticket is excluded in the
same way, since installations precede reservations in the batch. After its death, $b$ does not
become live again: $b$ is adjacent to $y$, which lies outside $\mathcal E^{+8r_{\rm sh}}$, so $b$
lies outside $\mathcal E^{+r_{\rm sh}}$, and by \tref{Lemma}{lem:sp-wit} no release occurs there.
Moreover the port identities of $b$ retire at its death (\tref{Section}{sec:sp-links-links}). This
applies also to a death between preparations. Hence the counted occurrences with one ticket have
pairwise disjoint lifetimes, and at most one of them is removed by the death of its head.

After an uncertified cut, the ticket is marked, whether the cutting action marked it or found the
mark already there. Marks are permanent, and the query checks the actual mark, so every later
installation on this ticket is certified, and a certified link is never removed by an uncertified
cut. Thus for each included port at most one counted occurrence is removed by an uncertified cut,
and at most one by the death of its head. There are at most $2N$ physical ports.

\subsection{Cancellations}\label{sec:sp-count-cancel}

The following lemma holds for every execution.

\begin{lemma}[Cancellations]\label{lem:sp-count-cancel}
The number of cancellations is at most the number of installations that are not canceled.
\end{lemma}

\begin{proof}
Every executed cancellation admits a flag on an older occurrence: the first unflagged step $u\to v$
on the actual cycle, found by a walk along actual flags, and the guard rejects the action if no such
step exists. A link occurrence is admitted at most once, because a flag persists until the link is
removed or an endpoint leaves ordinary service, and after that the link can never again lie on a
cycle.

An admitted occurrence is never canceled. At its admission it lay on a cycle with a newer link.
Consider any later cycle containing the admitted occurrence, and follow the old cycle from the head
of the occurrence. The new cycle must differ from the old continuation somewhere, at the latest at
the canceled step, which was cut at the admission. At the first difference, the new outgoing link was
installed after the admission, possibly as a new occurrence of the same ordered pair. So the admitted
occurrence is never the newest link on such a cycle, and only the newest link is canceled.

Hence the map from cancellations to admitted occurrences is injective, and its image consists of
occurrences that are not canceled.
\end{proof}

\begin{proof}[Proof of \tref{Proposition}{prop:sp-events}]
Promotions pay for the cuts made together with them, and there are at most $N$ of them. Links still
in place at termination, and links retired with their tails, cost at most one last occurrence per
tail. Transfers number at most $N$ by \tref{Lemma}{lem:sp-count-transfer}. By
\tref{Section}{sec:sp-count-tickets}, for each outcome of the shift and the names, the occurrences
removed by the death of their heads or by uncertified cuts, other than the last at their tails,
number at most two per included port, hence at most $4N$, plus the installations with tickets that
are not included, whose number is negligible. By the completeness of
\tref{Table}{tab:sp-count-fates}, this gives $O(N)$ expected installations other than those removed
by cancellation. By \tref{Lemma}{lem:sp-count-cancel}, cancellations are at most as many. This proves
that the expected numbers of link births, promotions and cuts are $O(N)$. Flag admissions are in
one-to-one correspondence with executed cancellations, and flag removals are at most the
admissions, so the flag edits are $O(N)$ in expectation as well.

Finally, every small cycle report either deletes a link, since each executed rule cuts exactly one
link, or fails a guard. In regular locations every guard passes (\tref{Lemma}{lem:sp-clean}), so the
reports that fail a guard are exceptional occurrences, and their number is negligible by
\tref{Lemma}{lem:sp-wit}. This proves the proposition.
\end{proof}

\section{Changes of Inputs and Splitting Prefixes}\label{sec:sp-streams}

This section proves two estimates on which the implementation of the traversals in \tref{Sections}{sec:sp-trees}--\ref{sec:sp-entries}, and hence the proof of \tref{Proposition}{prop:sp-trav}, rests. Between preparations every node keeps as \emph{stored} arrows the incoming arrows that were used at its last activation. The first estimate, \tref{Lemma}{lem:sp-streams}, shows that a used arrow has to be added to the stored arrows, or a stored arrow dropped, only $O(z)$ times per birth, edit, stop or exceptional occurrence. Its main step is the inequality~\eqref{eq:sp-union} for the depth-gap potential $\Phi$ of the lists of depths at which the two inputs of a node are used. The second estimate, \tref{Lemma}{lem:sp-stack}, bounds the expected cost of a series of splits on shrinking prefixes of a sequence kept in a search tree with randomized splaying, in terms of analysis weights that \tref{Section}{sec:sp-entries} chooses. The first estimate uses only the form of the traversals of \tref{Section}{sec:sp-links-traversal} and the hypotheses of \tref{Proposition}{prop:sp-trav}. Both use the bound $h\le2+J/(100000z)$ of \tref{Lemma}{lem:pre-params} in the form $\log(2+h)\le\log(4+J)=O(z)$, and the second also uses $\log(J^{O(1)})=O(z)$.

\subsection{Changes of Inputs}\label{sec:sp-streams-gaps}

\paragraph{Histories.}
The estimate is stated for an abstract history, which in the main traversals of \tref{Section}{sec:sp-links-traversal} is specialized as follows: the sources are the offer leaves of the seeds, the transmissions are the arrows that the traces use, namely the arrows of the initial active trees (both inputs at a junction where two active inputs meet), the passing arrows used to extend a trace and the joins that end traces, and the stops are the stops of the traversal. We count every join as a transmission before the arrows on cycles of traces are omitted, and charge each omission as an \emph{extra cut} (defined below). The transmitted arrows may therefore form cycles; the argument is local at a node and does not use acyclicity.

Throughout this subsection the depth of a preparation is the depth $d=h-i$ of its call. Consider a sequence of preparations. At each of them there is a successor system on auxiliary nodes, that is, a partial function with fan-in at most two, together with a set of nodes called \emph{sources}, which have no incoming arrows. The preparation activates the sources and follows successors, possibly stopping on the way, and the nodes reached are \emph{active}. Every active node \emph{transmits} along at most one arrow, the arrow to its successor, and every active node other than a source receives a transmission along at least one of its incoming arrows. If an active node has a successor but does not transmit to it, the preparation \emph{stops} at that node. Each node is activated at most once per preparation. The systems may change between preparations by births and removals of nodes and by edits of arrows.

\paragraph{Stored arrows.}
An arrow is \emph{stored} if it was used, that is, transmitted along, at the last activation of its head, unless it has been deleted since. A stored arrow is deleted when the successor of its tail changes (a changed successor includes the deletion of the old stored arrow), when a preparation stops at its tail, and by a specified \emph{extra cut}. Changes and stops delete the old stored arrow even if the old head is not active at that time. At an activation of a node $v$, a used incoming arrow that is not stored has to be \emph{added}, and a stored incoming arrow of $v$ that is not used at this activation is \emph{dropped}. The statement concerns these logical final changes; temporary changes during a traversal are accounted for separately in \tref{Section}{sec:sp-entries}.

\paragraph{Counts and stream conditions.}
For a history we write $N_{\rm birth}$ for the number of node identities ever allocated, $N_{\rm edit}$ for the number of initial successor arrows and of all later changes of arrows, including the removal of nodes, $N_{\rm cut}$ for the number of stops at nodes that have a successor plus the number of extra cuts, and $N_{\rm exc}$ for the number of occurrences designated as \emph{exceptional}. For the main traversals these are the counts of \tref{Section}{sec:sp-links-costs}, with $N_{\rm cut}\le N_{\rm stop}$ plus the extra cuts. An exceptional occurrence of a node is counted together with all its incident arrow occurrences, of which there are at most three. We require the following.
\begin{enumerate}[label=(\roman*)]
\item Apart from the exceptional occurrences, the depths of the successive activations of each node strictly increase and lie in $[0,h]$.
\item The depths of the activations of a source are consecutive integers, apart from additional breaks whose number is $O(N_{\rm exc})$ in total. Removing exceptional occurrences may also split these lists at the removed positions.
\end{enumerate}
Write
\[
N_{\rm all}=N_{\rm birth}+N_{\rm edit}+N_{\rm cut}+N_{\rm exc}.
\]

\begin{lemma}[Changes of inputs]\label{lem:sp-streams}
In every history with fan-in at most two that satisfies (i) and (ii), the number of additions of used arrows and of drops of stored arrows is $O(zN_{\rm all})$.
\end{lemma}

The fan-in hypothesis is no restriction: a node with more inputs would be replaced by a binary tree of actual combining nodes, each with its own activations, and the successor systems of \tref{Section}{sec:sp-links-links} are built in this way. Hence we need the inequality~\eqref{eq:sp-union} below only for two inputs, and for one input the trivial identity that the list of the head equals that of the input.

\paragraph{The depth-gap potential.}
For a sorted list $\mathcal L=(d_1<d_2<\dots<d_{|\mathcal L|})$ of distinct depths in $[0,h]$ put
\[
\Phi(\mathcal L)=\sum_{j=1}^{|\mathcal L|-1}\log(d_{j+1}-d_j),
\]
which is zero for lists with at most one element. Every gap is an integer between $1$ and $h$, so every term lies in $[0,\log h]$.

\begin{lemma}[Elementary changes of $\Phi$]\label{lem:sp-streams-phi}
Let $\mathcal L$ be a sorted list of distinct depths in $[0,h]$.
\begin{enumerate}[label=(\alph*)]
\item Splitting $\mathcal L$ into consecutive parts does not increase the total potential, and decreases it by at most $\log(2+h)$ per break. Equivalently, joining consecutive parts into $\mathcal L$ increases the total potential by at most $\log(2+h)$ per break. Discarding some of the parts decreases the total further.
\item Deleting an interior element of $\mathcal L$, whose adjacent gaps are $\epsilon_1$ and $\epsilon_2$, changes $\Phi$ by $\log(\epsilon_1+\epsilon_2)-\log\epsilon_1-\log\epsilon_2=\log(1/\epsilon_1+1/\epsilon_2)\le1\le\log(2+h)$. Deleting the first or the last element does not increase $\Phi$.
\item If $\mathcal L$ consists of consecutive integers apart from $n_{\rm br}$ breaks, then $\Phi(\mathcal L)\le n_{\rm br}\log(2+h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A break between $d_j$ and $d_{j+1}$ removes exactly the term $\log(d_{j+1}-d_j)\in[0,\log h]$, which gives (a). In (b), the two terms $\log\epsilon_1$ and $\log\epsilon_2$ are replaced by $\log(\epsilon_1+\epsilon_2)$, and $1/\epsilon_1+1/\epsilon_2\le2$ since $\epsilon_1,\epsilon_2\ge1$; deleting an endpoint removes one nonnegative term. In (c), all gaps inside the consecutive stretches are $1$ and contribute $\log1=0$, and each of the $n_{\rm br}$ remaining gaps contributes at most $\log h$.
\end{proof}

\paragraph{Binary unions.}
Let $\mathcal D_1$ and $\mathcal D_2$ be sorted lists of distinct depths in $[0,h]$, and let $\mathcal D=\mathcal D_1\cup\mathcal D_2$; we call the elements of $\mathcal D$ \emph{positions}. For a position $\tau$ other than the least, let $\tau^-$ be the preceding position. The list $\mathcal D_\iota$ \emph{supplies} the positions it contains, and it \emph{returns} at $\tau\in\mathcal D_\iota$ if $\tau$ is the least element of $\mathcal D_\iota$ (its first appearance), or if $\tau^-\notin\mathcal D_\iota$, that is, if $\mathcal D_\iota$ missed the immediately preceding position. Returns are counted separately for the two lists.

\begin{lemma}[Returns in a binary union]\label{lem:sp-streams-union}
The number of returns of $\mathcal D_1$ and $\mathcal D_2$ in their union $\mathcal D$ satisfies
\begin{equation}\label{eq:sp-union}
\#\text{returns}\le O(\log(2+h))+2\bigl(\Phi(\mathcal D_1)+\Phi(\mathcal D_2)-\Phi(\mathcal D)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Call a position a \emph{double} if both lists supply it, and a \emph{single} otherwise. For a position $\tau$ other than the least, and a list $\mathcal D_\iota\ni\tau$ in which $\tau$ is not the least element, let $\tau^-_\iota$ be the preceding element of $\mathcal D_\iota$, and define the \emph{excess}
\[
\Delta(\tau)=\sum_{\iota}\log(\tau-\tau^-_\iota)-\log(\tau-\tau^-),
\]
where the sum ranges over the lists that supply $\tau$ and appeared before $\tau$. Each term of $\Phi(\mathcal D_\iota)$ is the logarithm of the gap from an element of $\mathcal D_\iota$ to its predecessor in $\mathcal D_\iota$, and each term of $\Phi(\mathcal D)$ is the logarithm of the gap from a position to the preceding position. Hence
\[
\sum_{\tau}\Delta(\tau)=\Phi(\mathcal D_1)+\Phi(\mathcal D_2)-\Phi(\mathcal D),
\]
the sum ranging over all positions except the least. We use three facts.
\begin{enumerate}[label=(F\arabic*)]
\item If a list that supplies $\tau$ appeared before $\tau$, then $\tau^-_\iota\le\tau^-$, so its term is at least $\log(\tau-\tau^-)$, and $\Delta(\tau)\ge0$. Otherwise all lists supplying $\tau$ appear there for the first time; this happens at most at two positions, since each list has one first appearance, and there $\Delta(\tau)\ge-\log h$.
\item After the least position, at most one list returns at any position: the preceding position is supplied by at least one list, which does not return.
\item At a single $\tau$ whose supplier also supplied $\tau^-$, the excess is $\log(\tau-\tau^-)-\log(\tau-\tau^-)=0$.
\end{enumerate}

Divide the positions into \emph{stretches}: the singles strictly between two consecutive doubles form a closed stretch, which we take together with the double that ends it; the singles before the first double, including the least position if it is a single, form the initial stretch, together with that double if it exists; the singles after the last double form the final stretch. If there is no double, the initial stretch contains all positions and has no ending double. Inside a stretch, group the singles into maximal runs $\mathcal U_0,\mathcal U_1,\dots,\mathcal U_l$ supplied by the same list, in increasing order, so that the supplier changes $l$ times. Let $\tau_j$ be the least position of $\mathcal U_j$, and, for $\tau_j$ other than the least position, let $\xi_j=\tau_j-\tau_j^-$ be the \emph{first gap} of the run. Every gap is at most $h$.

\emph{A closed stretch} between the doubles $\tau'<\tau''$. If it has no singles, then both lists supply $\tau'=\tau''^-$, nobody returns at $\tau''$, and $\Delta(\tau'')\ge0$. Otherwise there are $l\ge0$ switches, and the returns are exactly those at the switches $\tau_1,\dots,\tau_l$ and one at $\tau''$, by the list that does not supply $\mathcal U_l$; this is $l+1$ returns. Both lists supply $\tau'$, so no first appearance occurs. We bound the excess.
\begin{itemize}
\item At the first position of $\mathcal U_0$ and at every non-first position of a run the excess is $0$ by (F3), because the supplier also supplied the preceding position ($\tau'$ in the first case).
\item At a switch $\tau_j$, $j\ge1$, the returning list missed the whole run $\mathcal U_{j-1}$, so its preceding occurrence is at most $\tau_{j-1}^-$, the position before $\mathcal U_{j-1}$. Since $\tau_j^-\ge\tau_{j-1}$, its gap is
\[
\tau_j-\tau^-_{j-1}=(\tau_j-\tau_j^-)+(\tau_j^--\tau_{j-1})+(\tau_{j-1}-\tau^-_{j-1})\ge\xi_j+\xi_{j-1}.
\]
Hence, using $1+y\ge2\sqrt y$,
\[
\Delta(\tau_j)\ge\log(\xi_{j-1}+\xi_j)-\log\xi_j=\log(1+\xi_{j-1}/\xi_j)\ge1+\tfrac12\log(\xi_{j-1}/\xi_j).
\]
\item At $\tau''$ one list continues from $\mathcal U_l$, and its term cancels the subtracted logarithm. The other list missed $\mathcal U_l$, so its gap is at least $\tau''-\tau^-_l=(\tau''-\tau_l)+\xi_l\ge1+\xi_l$, and $\Delta(\tau'')\ge\log(1+\xi_l)\ge\max(1,\log\xi_l)$.
\end{itemize}
Summing, the switches telescope and the stretch has excess at least
\[
l+\tfrac12\log(\xi_0/\xi_l)+\max(1,\log\xi_l)\ge l+\tfrac12,
\]
because $\log\xi_0\ge0$ and $\max(1,y)-y/2\ge\frac12$ for $y\ge0$. This includes $l=0$. Hence the $l+1\le2l+1$ returns of the stretch are at most twice its excess.

\emph{The initial stretch.} If the least position is a double, the initial stretch consists of it alone; it carries the two first appearances and no excess. Otherwise the least position is the first position of $\mathcal U_0$ and carries one return, a first appearance, and no excess; the other positions of $\mathcal U_0$ have excess $0$ by (F3). The first switch $\tau_1$, if any, is the first appearance of the second list and has excess at least $-\log h$ by (F1). For $j\ge2$ the returning list at $\tau_j$ supplied $\mathcal U_{j-2}$ and missed $\mathcal U_{j-1}$, so the bound $\Delta(\tau_j)\ge1+\frac12\log(\xi_{j-1}/\xi_j)$ of closed stretches applies; these bounds telescope with $\xi_1$ as the starting gap. If the stretch ends in a double, then for $l\ge1$ that double has excess at least $\max(1,\log\xi_l)$ as before, and for $l=0$ it is the first appearance of the second list and has excess $0$, as the term of the continuing list cancels. So the initial stretch has at most $l+2$ returns and excess at least $-\log h+(l-1)-\frac12\log h$, and its number of returns exceeds twice its excess by at most $3\log h+4=O(\log(2+h))$.

\emph{The final stretch} has $l$ returns, at its switches, and excess at least $l+\frac12\log(\xi_0/\xi_l)\ge l-\frac12\log h$ by the same calculation without the ending double, so $l\le2\cdot(\text{excess})+\log h$.

The stretches partition the positions, and the returns and excesses of the positions are distributed accordingly. Adding the bounds over the stretches, of which only the initial and the final one have an additive term, the number of returns is at most twice the total excess plus $O(\log(2+h))$, which proves~\eqref{eq:sp-union}.
\end{proof}

\begin{proof}[Proof of \tref{Lemma}{lem:sp-streams}]
\emph{Segments.} For every node $v$ that is not a source, break the sequence of its nonexceptional activations at every change of an arrow incident to $v$, at every extra cut of an incoming arrow of $v$, between any two consecutive nonexceptional activations of $v$ between which an exceptional activation of $v$ was omitted, and at every activation at which $v$ receives a transmission from an exceptional occurrence; an activation of the last kind forms a segment by itself, and we call it a \emph{singular} segment. The other maximal unbroken parts are the \emph{regular} segments of $v$. Thus two consecutive activations of a regular segment are consecutive activations of $v$ in the whole history, exceptional ones included. Every node starts with one segment, every edit and every extra cut breaks the histories of a bounded number of nodes, every exceptional occurrence breaks the history of its own node at most once, and it transmits to at most one node and receives from at most two. Hence the number of segments is $O(N_{\rm all})$, with at most $N_{\rm exc}$ breaks of the third kind, and so is the number of nodes and arrows involved in a singular segment or at an exceptional occurrence. Additions and drops at these places are $O(1)$ each, as the fan-in is two, and they are charged to $N_{\rm exc}$.

\emph{Additions and drops inside a regular segment.} Fix a regular segment $\zeta$ of $v$. Its incoming arrows are fixed during $\zeta$, and no extra cut deletes them. Let $\mathcal D(\zeta)$ be the list of depths of the activations of $v$ in $\zeta$, which is strictly increasing by (i), and let $\mathcal D_\iota(\zeta)$ be the list of depths at which the $\iota$-th incoming arrow transmits to $v$. A transmission into $v$ happens only at an activation of $v$, and every activation of $v$ receives one because $v$ is not a source. Hence $\mathcal D(\zeta)=\mathcal D_1(\zeta)\cup\mathcal D_2(\zeta)$, or $\mathcal D(\zeta)=\mathcal D_1(\zeta)$ if $v$ has one input.

At an activation of $v$ at depth $\tau\in\mathcal D(\zeta)$ that is not the first of $\zeta$, the preceding activation of $v$ is the one at depth $\tau^-$, since no exceptional activation of $v$ lies between two consecutive activations of a regular segment. Hence the $\iota$-th input is stored if and only if it transmitted at $\tau^-$ and was not deleted afterwards; within $\zeta$ only a stop at its tail can delete it. So an addition of the $\iota$-th input at $\tau$ is either a return of $\mathcal D_\iota(\zeta)$ at $\tau$, or follows the deletion of this arrow by a stop at its tail. Stops and extra cuts can each cause one further insertion: a stop deletes one stored arrow and thereby causes at most one addition, and an extra cut breaks the segment and causes at most one addition at the start of the next segment. Additions at the first activation of a segment, including the initialization of a list at its first event, are $O(1)$ per segment. For the same reason, a drop of the $\iota$-th input at $\tau$ means that this input transmitted at the preceding activation $\tau^-$ and does not transmit at $\tau$, so it ends a run of consecutive positions of $\mathcal D_\iota(\zeta)$ at $\tau^-$; every such run started at a return in $\zeta$ or at the start of $\zeta$. Hence drops cost at most as much as returns, plus $O(1)$ per segment. Altogether the number of additions and drops is at most
\[
O(N_{\rm all})+2\sum_{\zeta}\#\text{returns in }\zeta,
\]
the sum over regular segments. By \tref{Lemma}{lem:sp-streams-union}, applied to every regular segment with two inputs (with one input, $\mathcal D_1(\zeta)=\mathcal D(\zeta)$ has at most one return),
\begin{equation}\label{eq:sp-streams-sum}
\sum_\zeta\#\text{returns in }\zeta\le O(N_{\rm all}\log(2+h))+2\sum_\zeta\Bigl(\sum_\iota\Phi(\mathcal D_\iota(\zeta))-\Phi(\mathcal D(\zeta))\Bigr).
\end{equation}

\emph{Telescoping.} It remains to show that the last sum is $O(N_{\rm all}\log(2+h))$. We look at the other end of the arrows. For every node $u$ let $\mathcal H_u$ be the list of depths of its nonexceptional activations; by (i) it is strictly increasing. Delete from $\mathcal H_u$ the \emph{omissions}: the activations at which $u$ has a successor but does not transmit to it, which are stops counted in $N_{\rm cut}$, and the activations whose transmission goes to an exceptional occurrence or forms a singular segment of the head, which are charged to $N_{\rm exc}$. The activations at which $u$ has no successor are discarded: the periods without successor begin and end with edits, so they split $\mathcal H_u$ at edits and discard whole parts. Finally split the remaining list at every change of the successor of $u$ and at every break of a segment of the current successor. Every resulting part is exactly one list $\mathcal D_\iota(\zeta)$: for a fixed successor $v$ and a fixed regular segment $\zeta$ of $v$, the depths at which $u$ transmits to $v$ within $\zeta$ are consecutive in the list after omissions, because at any time $u$ transmits to at most one head and a change of successor is a break. Conversely every list $\mathcal D_\iota(\zeta)$ of a regular segment arises in this way, since its transmissions come from nonexceptional occurrences.

By \tref{Lemma}{lem:sp-streams-phi}(b), every omission raises the potential by at most $\log(2+h)$ (in fact by at most $1$), and by \tref{Lemma}{lem:sp-streams-phi}(a) splitting and discarding do not raise it. Hence
\[
\sum_{\zeta}\sum_\iota\Phi(\mathcal D_\iota(\zeta))\le\sum_u\Phi(\mathcal H_u)+O\bigl((N_{\rm cut}+N_{\rm exc})\log(2+h)\bigr).
\]
For a node $u$ that is not a source, $\mathcal H_u$ is the concatenation of its regular and singular segments; a singular segment has potential $0$, and restoring the breaks costs at most $\log(2+h)$ each by \tref{Lemma}{lem:sp-streams-phi}(a). So $\Phi(\mathcal H_u)\le\sum_{\zeta\text{ of }u}\Phi(\mathcal D(\zeta))+\log(2+h)$ times the number of breaks of $u$; this includes the breaks at omitted exceptional activations of $u$, of which there are at most $N_{\rm exc}$ over all nodes. On the sending side such a break splits the lists of at most two inputs of $u$, which does not raise their potential by \tref{Lemma}{lem:sp-streams-phi}(a). For a source, (ii) and \tref{Lemma}{lem:sp-streams-phi}(c) give $\Phi(\mathcal H_u)\le\log(2+h)$ times the number of its breaks, since unit gaps have logarithm zero. The number of breaks is $O(N_{\rm all})$ in total. Substituting,
\[
\sum_\zeta\Bigl(\sum_\iota\Phi(\mathcal D_\iota(\zeta))-\Phi(\mathcal D(\zeta))\Bigr)\le O(N_{\rm all}\log(2+h)).
\]
Together with~\eqref{eq:sp-streams-sum}, the number of additions and drops is $O(N_{\rm all}\log(2+h))=O(zN_{\rm all})$, because $\log(2+h)=O(z)$.
\end{proof}

The same proof applies to the second system of \tref{Section}{sec:sp-entries}, the flag walks, whose sources are single-use artificial inputs: a source activated once has a list of one element and potential zero, and the endpoints at breaks and at exceptional occurrences again have bounded incidence.

\subsection{Splitting a Succession of Prefixes}\label{sec:sp-streams-ropes}

The unary chains of the stored forest are kept as sequences in binary search trees. The traversals take, again and again, a suffix of what remains of such a sequence, and we need a bound for these splits that is sharper than $O(z)$ each. The analysis adapts the weighted potential of Sleator and Tarjan for self-adjusting search trees~\cite{SleatorT85}, with a different treatment of the side that remains after an access and with rotations chosen by fresh random bits; \tref{Section}{sec:sp-trees} combines it with a path decomposition in the spirit of their dynamic trees~\cite{SleatorT83}. We prove the inequalities we need and use no time bound of theirs.

\paragraph{Ropes.}
A \emph{rope} is an ordered sequence of length at most a fixed polynomial in $J$, with handles to its items, constant-size item data and associative summaries, such as sizes, endpoints and extrema with witnesses. Every item $x$ has an \emph{analysis weight} $\omega(x)$ with
\[
\eta=J^{-100}\le\omega(x)\le1;
\]
$\eta$ is the common lower bound. For a set $\mathcal Y$ of items, $\omega(\mathcal Y)$ is its total weight, its \emph{mass}. The weights are used only in the analysis and are invisible to the data structure. A \emph{split} at an item $x$ isolates $x$ and returns the two strict sides of $x$ separately. A \emph{series of shortenings} is a sequence of splits in which each split is on the remaining strict prefix of the preceding split, and this prefix has undergone no other structural operation and no change of weight in between. Other operations may be interleaved on the detached parts, and a series can be ended (\emph{closed}) at any time.

A rope is stored as a binary search tree in sequence order. For an item $x$ let $\mathcal T_x$ be its subtree, and let
\[
\mathcal P=\sum_x\log\bigl(\omega(\mathcal T_x)/\eta\bigr),
\]
summed over all items of all ropes. The potential of the data structure is $C_{\mathcal P}\mathcal P$ for a sufficiently large constant $C_{\mathcal P}$, plus the stack credits described below. Every term of $\mathcal P$ is nonnegative, and since the mass of a rope is at most its length, every term is $O(\log J)=O(z)$. We write $[y]_+=\max(y,0)$.

\begin{lemma}[Series of shortenings]\label{lem:sp-stack}
Let $x_1,x_2,\dots$ be the accesses of one nonempty series of shortenings, let $\omega_j$ be the weight of $x_j$ just before its split, and let $\mathcal M_j$ be the mass taken by the $j$-th split, that is, of $x_j$ and its strict suffix. Suppose that the operations and the analysis weights are independent of the private rotation bits. Then the expected total cost of these splits and of closing the series, including the changes of potential, is
\begin{equation}\label{eq:sp-stack}
O\Bigl(z+\sum_j\bigl(1+\log(\mathcal M_j/\omega_j)\bigr)+\sum_{j>1}\bigl[\log(\omega_{j-1}/\omega_j)\bigr]_+\Bigr).
\end{equation}
Moreover:
\begin{enumerate}[label=(\alph*)]
\item a general split, including an optional search by summaries for the item at which to split, costs $O(z)$ expected amortized time;
\item joining two ordinary trees under an isolated intervening item $x$, the \emph{connector}, takes constant work and increases $\mathcal P$ by $\log(\omega(\mathcal T_x)/\omega(x))$, where $\mathcal T_x$ is the joined tree;
\item changing the weight of an isolated item costs constant work plus its signed change of potential.
\end{enumerate}
\end{lemma}

The proof occupies the rest of this subsection.

\paragraph{The stack.}
The stack holds the right spine created by the previous split of a series, so that the next split on the shrinking prefix starts at the tail instead of at the root. Precisely, we keep a possibly empty initial segment of the right spine of the tree as a \emph{stack}, with the deepest member on top. Its items are \emph{stacked}. In sequence order, the rope consists of the stack items with their left subtrees, followed by one ordinary subtree $\mathcal T$, the \emph{tail}, which is the right subtree of the deepest stack item and may be empty. Initially the stack is empty. Each stack item stores its own left subtree and a cumulative summary of the sequence up to and including that item; the summary of $\mathcal T$ completes the summary of the rope. Stacked items and the root of $\mathcal T$ have pointers to the rope header, so that one can ascend from any handle to the header. The stack is maintained as a doubly linked spine with these back pointers. An ascent from inside a left subtree stops at the first stacked item, so popping through an item $u$ need not walk along the unpopped prefix. While stacked, an item keeps its left summary and the cumulative summary instead of relying on the summary of its changing right subtree. The potential $\mathcal P$ is computed on the conceptual binary tree even while the summaries on the spine are lazy. A push stores a constant credit, enough for a later pop, including the restoration of ordinary subtree summaries and pointers. Closing the series pops the whole stack, from the deepest item to the shallowest; this leaves the binary tree unchanged and is paid for by the stored credits, however long the stack is.

\paragraph{The local tree and the projection.}
To split at $x$, ascend from $x$ until reaching a stack item or the root of $\mathcal T$. In the second case work inside $\mathcal T$. In the first case, pop the stack through the encountered stack item $u$ inclusive, and work inside the restored subtree of $u$; then $x=u$ or $x$ lies to the left of $u$. The tree we work in is the \emph{local tree}. Write $\mathcal M_{\rm loc}$ for its mass, $\mathcal M_{\rm tk}$ for the mass taken (of $x$ and everything to its right), and $\mathcal M_x=\omega(\mathcal T_x)$ for the old mass of the subtree of $x$. All remaining stack items lie to the left of $x$, their subtree masses can only decrease, and their cumulative summaries need no update.

In the local tree, project the search path from the root to $x$ onto the ancestors of $x$ that are smaller than $x$ and those that are larger, separately. The smaller ancestors, in root-to-leaf order, form a right spine, each retaining its left subtree, and the spine ends in the old left subtree of $x$. The larger ancestors form a left spine, each retaining its right subtree, ending in $x$ with only its right subtree. The second tree consists of $x$ and its strict suffix, and has mass $\mathcal M_{\rm tk}$. One way to project is to record the search path and then work from $x$ toward the root, prepending each ancestor, with its untouched side subtree, to the corresponding spine. Each projection skips the ancestors of the other kind, and every new subtree is contained in the old subtree of the same item, because all inserted descendants are lower on the search path or in its retained branches. Hence the projection increases no subtree mass. We perform the following two changes before returning.

\paragraph{Fresh spine.}
Let $\alpha$ be the number of smaller ancestors, $v_1,\dots,v_\alpha$ in root-to-leaf order, and let $\mathcal M^{\rm sp}_j$ be the mass of the old subtree of $v_j$ (before the projection), with $\mathcal M^{\rm sp}_{\alpha+1}=\mathcal M_x$. The masses $\mathcal M^{\rm sp}_j$ are nonincreasing in $j$, $\mathcal M^{\rm sp}_1\le\mathcal M_{\rm loc}$ and $\mathcal M^{\rm sp}_{\alpha+1}\ge\omega(x)$.

Group $v_1,\dots,v_\alpha$ from the top into groups of sixteen, ignoring a final incomplete group. In each complete group form the eight disjoint consecutive pairs $(v_j,v_{j+1})$, and choose one of the eight uniformly with three fresh random bits. Rotate the second item of the chosen pair above the first by a left rotation. Perform the selected rotations bottom up. Then push the resulting right spine onto the retained stack, leaving the old left subtree of $x$ as the new tail $\mathcal T$. This takes $O(1+\alpha)$ work, including the new credits.

We bound the change of the ranks of $v_1,\dots,v_\alpha$ relative to the tree \emph{before} the projection. For a rotated pair $(v_j,v_{j+1})$ the new top $v_{j+1}$ has mass at most $\mathcal M^{\rm sp}_j$. The demoted item $v_j$ keeps its own left subtree and receives the left subtree of $v_{j+1}$; it retains nothing from the old subtree of the next smaller ancestor $v_{j+2}$, or from the old subtree of $x$ in the last pair. So its mass is at most $\mathcal M^{\rm sp}_j-\mathcal M^{\rm sp}_{j+2}$, and the change of $\mathcal P$ caused by the pair is at most
\[
\log\bigl(\mathcal M^{\rm sp}_j/\mathcal M^{\rm sp}_{j+1}\bigr)+\log\bigl((\mathcal M^{\rm sp}_j-\mathcal M^{\rm sp}_{j+2})/\mathcal M^{\rm sp}_j\bigr).
\]
Unselected items have no increase, because a rotation preserves the subtree mass seen from above. Over all $8\lfloor\alpha/16\rfloor$ candidate pairs, the first terms are nonnegative and sum to at most $\log(\mathcal M^{\rm sp}_1/\mathcal M^{\rm sp}_{\alpha+1})\le\log(\mathcal M_{\rm loc}/\omega(x))$. The second terms are never positive. At most $\log(\mathcal M_{\rm loc}/\omega(x))$ candidate pairs have $\mathcal M^{\rm sp}_{j+2}<\mathcal M^{\rm sp}_j/2$: the candidate pairs are disjoint and consecutive, so the intervals $[j,j+2]$ abut, and the ratios $\mathcal M^{\rm sp}_j/\mathcal M^{\rm sp}_{j+2}$ telescope to a product at most $\mathcal M^{\rm sp}_1/\mathcal M^{\rm sp}_{\alpha+1}\le\mathcal M_{\rm loc}/\omega(x)$. Every other candidate pair saves at least one bit in the second term. Averaging over the eight choices in each group, the fresh spine contributes in conditional expectation at most
\[
\tfrac18\Bigl(\log\frac{\mathcal M_{\rm loc}}{\omega(x)}-\Bigl(8\Bigl\lfloor\frac{\alpha}{16}\Bigr\rfloor-\log\frac{\mathcal M_{\rm loc}}{\omega(x)}\Bigr)\Bigr)=\tfrac14\log\frac{\mathcal M_{\rm loc}}{\omega(x)}-\Bigl\lfloor\frac{\alpha}{16}\Bigr\rfloor
\]
to the change of $\mathcal P$. The averaging makes the coefficient $\frac14$ small enough to be paid from two successive accesses.

\paragraph{Taken side.}
Splay $x$ to the top of the projected left spine by zig-zig steps and a possible final single rotation, and then isolate the root $x$, whose right subtree is the strict suffix. Write $\operatorname{rk}(y)=\log\omega(\mathcal T_y)$ for the rank of an item, and primes for values after a step. Consider a zig-zig step with parent $y$ and grandparent $y'$ of $x$. The new subtree of $y'$ and the old subtree of $x$ are disjoint parts of the new subtree of $x$, so $\operatorname{rk}'(y')+\operatorname{rk}(x)\le2\operatorname{rk}'(x)-2$ by concavity of the logarithm. With $\operatorname{rk}'(x)=\operatorname{rk}(y')$, $\operatorname{rk}'(y)\le\operatorname{rk}'(x)$ and $\operatorname{rk}(y)\ge\operatorname{rk}(x)$ this gives
\[
2+\Delta\mathcal P=2+\operatorname{rk}'(y)+\operatorname{rk}'(y')-\operatorname{rk}(x)-\operatorname{rk}(y)\le3\bigl(\operatorname{rk}'(x)-\operatorname{rk}(x)\bigr).
\]
A single rotation increases $\mathcal P$ by at most the rank gain of $x$. Summing, for $\alpha'$ larger ancestors the rotations contribute at most $3\log(\mathcal M_{\rm tk}/\omega(x))-\alpha'+1$ to $\Delta\mathcal P$, since the rank of $x$ rises from at least $\log\omega(x)$ to $\log\mathcal M_{\rm tk}$. In addition, the projection at $x$ and the isolation together save at least $\log(\mathcal M_x/\omega(x))$. Indeed, the projection lowers the rank of $x$ from $\log\mathcal M_x$ to the logarithm of its projected mass, the rotations are accounted for above, and the isolation lowers it from $\log\mathcal M_{\rm tk}$ to $\log\omega(x)$; the two changes outside the rotations sum to at most $-\log(\mathcal M_x/\omega(x))$, because the mass just before isolation, $\mathcal M_{\rm tk}$, is at least the projected mass at $x$. If a stack item $u\ne x$ was popped, then $u$ is a larger ancestor of $x$ and the root of the local tree, and its projection separately saves at least $\log(\mathcal M_{\rm loc}/\mathcal M_{\rm tk})$, since its mass falls from $\mathcal M_{\rm loc}$ to at most $\mathcal M_{\rm tk}$.

\paragraph{Transfer between accesses.}
Let $\Sigma_{\rm sav}\ge0$ be the sum of these savings: $\log(\mathcal M_x/\omega(x))$ in all cases, plus $\log(\mathcal M_{\rm loc}/\mathcal M_{\rm tk})$ if a stack item $u\ne x$ was popped. Choose $C_{\mathcal P}$ so large that the negative linear terms $-\lfloor\alpha/16\rfloor$ and $-\alpha'+1$, multiplied by $C_{\mathcal P}$, cover the traversal of the search path, the rotations, the summary updates and the pushes. In units of $C_{\mathcal P}$, the conditional expected amortized cost of the split is then at most
\begin{equation}\label{eq:sp-streams-local}
O(1)+\tfrac14\log\frac{\mathcal M_{\rm loc}}{\omega(x)}+3\log\frac{\mathcal M_{\rm tk}}{\omega(x)}-\Sigma_{\rm sav}.
\end{equation}
We bound the second term in three cases.
\begin{itemize}
\item If we popped through $u$, then $\log(\mathcal M_{\rm loc}/\omega(x))\le\Sigma_{\rm sav}+\log(\mathcal M_{\rm tk}/\omega(x))$: for $u\ne x$ this is $\log(\mathcal M_{\rm loc}/\mathcal M_{\rm tk})+\log(\mathcal M_{\rm tk}/\omega(x))$, and for $u=x$ we have $\mathcal M_{\rm loc}=\mathcal M_x$.
\item For the first split of the series without a pop, $\log(\mathcal M_{\rm loc}/\omega(x))=O(z)$, because all masses are at most a fixed polynomial in $J$ and $\omega(x)\ge\eta=J^{-100}$.
\item For any later split $j$ without a pop, the tree searched is exactly the old left subtree of $x_{j-1}$ left over as the tail at the preceding access, since the prefix has not changed since. Its mass is at most the old mass $\mathcal M_{x_{j-1}}$ of the subtree of $x_{j-1}$, so
\[
\log\frac{\mathcal M_{{\rm loc},j}}{\omega_j}\le\log\frac{\mathcal M_{x_{j-1}}}{\omega_{j-1}}+\Bigl[\log\frac{\omega_{j-1}}{\omega_j}\Bigr]_+,
\]
and the first term on the right is at most the saving $\Sigma_{{\rm sav},j-1}$ of the preceding split.
\end{itemize}
Each saving is therefore used at most twice with coefficient $\frac14$, once locally and once at the next split, against its own coefficient $-1$ in~\eqref{eq:sp-streams-local}. Summing~\eqref{eq:sp-streams-local} over the series, the savings cancel and what remains is the bound~\eqref{eq:sp-stack}; the term $O(z)$ covers the first split, and closing is paid by the credits.

More formally, condition at each step on the entire previous history of the representation. The local bound~\eqref{eq:sp-streams-local} then involves only masses that are determined before the fresh pairs of this step are chosen, and the operations and weights do not depend on the bits. Apply iterated expectation and sum, using the inequalities between successive masses pathwise on the right-hand sides. The mass $\mathcal M_{{\rm loc},j}$ in a conditional estimate is the actual random mass before split $j$. The potential includes all outstanding pop credits, and closing spends them however long the stack is.

\paragraph{The remaining assertions.}
A general split first closes the current series, if any, and then performs a series of one split; by~\eqref{eq:sp-stack} this costs $O(z)$, since all mass ratios are at most a fixed power of $J$. To search by summaries, close before descending, and then split at the item found, so that the descent is covered by the same path bound. Tests that reject the whole rope use only its header. For an access by handle the local procedure works even before the identity of the rope is known; if the access then turns out to be general, include the split as a final step of the current series, paying $O(z)$ extra for its terms in~\eqref{eq:sp-stack}, and close the series. This proves~(a). Restoring after such a split is a connector join. For~(b), joining two ordinary trees as the subtrees of an isolated item $x$ changes only the subtree of $x$, whose term in $\mathcal P$ rises from $\log(\omega(x)/\eta)$ to $\log(\omega(\mathcal T_x)/\eta)$. For~(c), the term of an isolated item is $\log(\omega(x)/\eta)$, and no other term depends on $\omega(x)$. This completes the proof of \tref{Lemma}{lem:sp-stack}.

\paragraph{Implementation consequences.}
A concatenation of two nonempty ordinary ropes needs no new item: isolate the last item of the first rope by a general split and use it as the connector, paying $O(z)$ expected amortized time, since all relevant mass ratios are at most a fixed power of $J$. An empty side is returned unchanged. A split into two pieces with the split item on one side uses the same connector rule. Isolated branching nodes and leaves count as one-item trees in $\mathcal P$ even when no explicit rope exists for them; thus a change between storage in a sequence and storage as a single record never loses a contribution to the potential. All rope operations restore parent pointers, first and last handles and associative summaries bottom up, in constant work per touched node. For a request that needs only the header, the cumulative summary of the stack and the summary of the tail suffice, and when the tail is empty the deepest stacked item is available directly.

\section{Representing Skeleton Trees and Dormant Paths}\label{sec:sp-trees}

This section and \tref{Section}{sec:sp-entries} prove \tref{Proposition}{prop:sp-trav}. This section gives the data structures behind the traversals of \tref{Section}{sec:sp-links-traversal}: how the stored forest is represented and queried (\tref{Section}{sec:sp-trees-repr}), how a preparation activates the trees that contain seeds and extends its traces through inactive material (\tref{Section}{sec:sp-trees-activate}), and why the inactive trees with high offers rarely branch when they are entered (\tref{Section}{sec:sp-trees-high}). \tref{Section}{sec:sp-entries} treats cycle reports and packing, bounds the cost of the frequent simple entries, and assembles the proof. The construction is a path decomposition in the spirit of the dynamic trees of Sleator and Tarjan~\cite{SleatorT83}. It uses the top trees of \tref{Theorem}{thm:pre-toptrees}, the ropes and the bound~\eqref{eq:sp-stack} of \tref{Lemma}{lem:sp-stack}, the bound on changes of inputs of \tref{Lemma}{lem:sp-streams}, and, for the tokens of \tref{Section}{sec:sp-trees-high}, the retirement guarantee of \tref{Lemma}{lem:sp-wit}.

The tolerance for work per operation differs for paths and for branching trees. We can afford $O(z)$ each on $O(R)$ branching operations, where $R=1+N_{\rm birth}+N_{\rm edit}+N_{\rm stop}+N_{\rm exc}+\mathcal A/k$ is the count of \tref{Section}{sec:sp-links-costs}. A branch, however, can switch $O(Rz)$ times in total by \tref{Lemma}{lem:sp-streams}, so the operations that follow such switches need a sharper bound. We prove an expected cost, over the private rotation bits, of $O(Rz)$, plus $O(z^3)$ expected amortized time per extraction of a packed piece and $O(R)$ queue events; the $O(\mathcal A/k)$ cuts made for packing are part of the volume allowance. The counting arguments are independent of the amortized time bounds. A \emph{general} operation on a rope is charged $O(z)$ expected amortized time, including its signed change of potential, by \tref{Lemma}{lem:sp-stack}(a).

In a positive preparation the successor system of \tref{Section}{sec:sp-links} is frozen and has fan-in at most two. Recall from \tref{Section}{sec:sp-links} that an arrow passes at cap $T$ if its requirement is at most $T$. A failed test stops the trace at the tail and requests a repair, and some sinks also request actions. All changes to the system are deferred until the traversal finishes. In this section a \emph{seed leaf} of a stored tree is an offer leaf whose offer is below the ceiling $B$, that is, the leaf of a seed of the current call; an offer at least $B$ is \emph{high}.

\subsection{Private Randomness}\label{sec:sp-trees-random}

The logical execution, with all its orders and tie breaks, is fixed independently of the rotations of the ropes; the general argument is given under ``Private randomness'' in \tref{Section}{sec:sp-total-proof}. For the structures of this section it means the following. The position of an incoming arrow in the binary system is fixed until an explicit edit; in particular, an active child that replaces an inactive one does not obtain its order from a rotation. The order of compressed children, the order of the starts of traces and the order of requests are independent of the representation of the ropes, and the rope operations report only information about the sequences, never a choice that depends on the shape of a tree. Hence, conditional on all choices other than the rotation bits, the sequence of accesses, logical links, stamps, series boundaries and retrospective weights used below is fixed, and all amortized bounds for ropes in this section and in \tref{Section}{sec:sp-entries} hold in expectation over the independent rotation bits, as \tref{Lemma}{lem:sp-stack} requires.

\subsection{Representation and Path Queries}\label{sec:sp-trees-repr}

\paragraph{Skeleton trees, dormant paths and stamps.}
Only stored arrows are used in this description; all successor arrows that are not stored remain individually accessible. The stored arrows form disjoint trees with arrows toward their roots, each of size at most $2k$ between preparations: the skeleton trees, all of whose leaves are finite offer leaves, and the dormant paths, singletons included, which contain no offers (\tref{Section}{sec:sp-links}). Initially all nodes are isolated. Between preparations all nodes of one stored tree or path have the same most recent activation, or none. We keep this \emph{stamp} (the identifier and the depth of the preparation) on the container. Cuts inherit the stamp. Activating a whole piece overwrites the stamp, and we link only pieces that are both active. Temporarily separated portions that have not yet been reached keep their old stamps.

\paragraph{Ropes and compressed trees.}
In a skeleton tree, maximal chains of unary nodes are compressed into ropes (\tref{Section}{sec:sp-streams-ropes}) in successor order; leaves and binary junctions are single records. A dormant path is one rope. The unary run above the last junction of a skeleton tree, or above its only offer, is kept separately as the \emph{top rope} (see below). For each skeleton tree we keep the opening and closing parentheses of the compressed ordered tree in a balanced sequence. Its summaries are:
\begin{itemize}
\item the total expanded size (the number of auxiliary nodes, counting every node of every rope);
\item the minimum and maximum offer, with witnesses;
\item the maximum requirement of a stored arrow, with witnesses;
\item for the arrows that carry a link (\tref{Section}{sec:sp-links-links}), which we simply call links: the maximum birth serial and the maximum birth depth; the extremal tests with witnesses in both orders; the number of flexible links, the first and the last flexible link; and the maximum test of a flexible link with its first and last witnesses.
\end{itemize}
Wiring arrows are ignored in the fields for links. These ordered summaries combine under concatenation by addition, comparison and selection of ties from the appropriate side, so they are associative. We store them on ropes and on compressed paths, including the maximum birth depth used by the age check on flag walks (\tref{Section}{sec:sp-locality-guards}). The arrows inside a rope are summarized by their tails, and the arrow that leaves the end of a rope is handled separately. Tests are placed on closing parentheses in postorder, and in successor order inside a rope. During temporary work we also keep leaf markers for leaves without offers.

\paragraph{Balanced sequences.}
The parenthesis sequences are ordinary height-balanced sequences with split and concatenation in logarithmic time, for example $2$--$3$ trees; the bounds are recalled below. We keep parent pointers. Since every component has size polynomial in $J$, these costs are $O(z)$, also during packing. Access to an individual rope item, including finding its container by exposing the item, takes $O(z)$ expected amortized time by \tref{Lemma}{lem:sp-stack}(a). At a dormant entry we combine this exposure with the actual split, as described in \tref{Section}{sec:sp-trees-activate}. A rope header stores the information about its container and is recovered during the upward traversal, so no extra search is needed to decide which kind of entry occurs.

\paragraph{Edits.}
A link or a cut splices a subtree interval, splitting a rope at the attachment point when needed. A binary junction that loses one input becomes unary and is concatenated with the adjacent unary runs; a link into a unary run does the reverse. Thus only constantly many sequence operations are needed. When a leaf ceases to carry an offer, or a cut leaves a new leaf without an offer, we strip the whole resulting bare path of \tref{Section}{sec:sp-links}, up to but excluding the next binary junction, or through the root if there is none. It becomes a single dormant path, and at most one junction has to be suppressed. This works because all other leaves carry offers. A cut inside a dormant path splits it. System changes make only cuts and create isolated nodes, since new links may wait until they are used. All incident links are removed before a node is retired. These rules cost $O(z)$ expected amortized time per edit. A changed test on an otherwise unchanged arrow is treated as a deletion followed by an insertion. A new offer starts as a singleton, and an old offer is deleted together with its leaf. When several offers are removed, the rule is applied to each of them individually.

\paragraph{The top rope.}
The unary run beyond the last junction, or beyond the sole offer, is kept separately as the top rope. Its bottom attachment, its tests and its aggregate live at the tree header, outside the balanced sequence, so a change that only shortens this run needs no balanced update. Possible tests of arrows are kept with the individual nodes, including a test at the last node only when its outgoing link is being tested. For example, a sequence is summarized by its last item and by the maximum requirement excluding that item; this avoids changing the prefix tree when the last item is detached. The rope header of the top rope has a back pointer to the tree header. Thus a tree can change its root without changing its identity in the queue.

The requirement and serial of a unary node are given to its outgoing arrow, even when that arrow leaves its rope. For a compressed edge we store the concatenation of the arrow of its lower endpoint and of all unary arrows through the step to its upper endpoint. An internal summary is combined with the actual last step only when that step is included. This permits taking a strict suffix with a single split, without editing the preceding item.

\paragraph{Ordered lists.}
More explicitly, a rope of a compressed edge can have a pair of parentheses of its own around the lower compressed subtree, whose opening is weighted by the number of unary nodes of the rope; along this opening they are counted in reverse rope order, and its closing represents the consecutive upward tests. Every single node has its own pair of parentheses as well. The separate top rope precedes the opening of the root in preorder and is last on the path upward. To find seeds, real offer values are stored only on the openings of leaves. The last eligible opening before a specified interval is found by ascending to the first qualifying left sibling subtree and then descending, rightmost first; the symmetric search gives the first eligible opening after the interval. To enumerate the seeds of a base frame we perform a traversal pruned by minima, which visits only ancestors of outputs and their children; it costs $O(z)$ per seed in a tree known to have one.

\paragraph{The list bounds.}
We use $2$--$3$ trees, whose leaves have equal depth. A join of two trees whose heights differ by $\Delta$ descends that difference on the appropriate spine and costs $O(1+\Delta)$, including the splits of overfull nodes. A split joins the subtrees off the search path, separately on each side, from the bottom up. On each side the accumulated tree has height at most $l+2$ after the off-path siblings of height $l$ are added, so every join costs $O(1)$ plus the increase of the accumulated height, and these increases telescope to the height of the tree. Hence a split costs $O(z)$ on our trees. Parent pointers also suffice to find the header of a component by ascent.

\paragraph{Top trees.}
On the compressed skeleton trees we use the top trees of \tref{Theorem}{thm:pre-toptrees}. These trees have size polynomial in $J$, so every link, cut or exposure costs $O(z)$; counting edges instead of vertices changes the sizes only by additive constants. Exposures are reverted before a link or a cut. Isolated vertices are kept explicitly and need no edge cluster. We use undirected trees and record the orientations as data. The path between the two boundary vertices of a cluster is its \emph{cluster path}; exposing two vertices makes the path between them the cluster path of the root cluster.

\paragraph{Path queries.}
The top trees are applied to the compressed skeleton only. An edge carries the entire summary of the intervening rope, including the test from its lower endpoint and excluding the test of its upper endpoint. The separate top rope is inspected after reaching the top compressed vertex. All operations on the compressed trees cost $O(z)$. Selecting a position inside a rope, or locating its first failure when needed, uses the general split and restoration of \tref{Lemma}{lem:sp-stack}(a), at $O(z)$ expected amortized cost, and this happens only a constant number of times per path query.

We maintain counts and extrema with witnesses for every whole tree and for its exposed path. Data of a vertex can equivalently be kept on a private pendant edge, with zero weight for the auxiliary counts; top trees allow unrestricted vertex degree, including this additional incidence. The aggregates combine in constant time, because the cluster path of a parent cluster consists of the cluster paths of the applicable children in order, or of a single child's cluster path. Thus one can find a specified position on a path by descending by lengths, or the first failing edge on a path by its maximum requirement. The root is kept marked. An aggregate of a rooted subtree is obtained by a temporary cut and relink. For a path we keep both orders, with the extremum, its first and last maximizing positions, and the length. Contributions are edge-disjoint, so vertices shared by clusters are not counted twice. A change of one compressed edge is made by cutting and relinking it. Preorder positions and subtree sizes can alternatively be obtained from the two parentheses and the weighted openings alone; for a position inside a rope, the subtree contains the lower subtree of the rope and the portion of the rope that ends at the position. A query on a root path with a unary endpoint can split the compressed edge there and make the endpoint temporarily explicit, reversing this afterwards. In this way no general query ever has to modify a balanced list at every unary item.

\paragraph{The highest seed-free ancestor.}
Internal activation (\tref{Section}{sec:sp-trees-activate}) needs the following query. Let $x$ be a vertex of a tree that contains a seed leaf, such that the subtree of $x$ contains no seed leaf; we want the highest ancestor of $x$ whose subtree contains no seed leaf. We maintain also a balanced parenthesis list of the tree in depth-first order, as described under ordered lists, with the minima of the offers on the openings. By descending with these minima we find, in $O(z)$ time, the last eligible opening before the interval of the subtree of $x$ and the first eligible opening after it, when they exist; eligibility is decided by the current ceiling. Every subtree is an interval of this order, so the lowest ancestor of $x$ that has a seed leaf at or below it is the deepest common ancestor of $x$ with one of these at most two vertices, and we take the one whose common ancestor with $x$ is deeper.

For a vertex $y$ let $\varepsilon_y$ be its expanded depth, the number of arrows on the path from $y$ to the root of its tree, counting every unary node of every rope and including the top rope by the same convention, and let $\operatorname{len}(x,y)$ be the expanded length of the tree path between $x$ and $y$. All three quantities are expanded lengths, obtained from the expanded sizes in the summaries by a constant number of exposures. The common ancestor of $x$ and $y$ has expanded depth
\[
\tfrac12\bigl(\varepsilon_x+\varepsilon_y-\operatorname{len}(x,y)\bigr).
\]
On the root path of $x$ we then select, by descending by lengths, the child of this common ancestor toward $x$. That child is the desired highest seed-free ancestor of $x$. The status of a leaf changes only locally at cuts and links, and these operations need no table of full offer values.

\subsection{Activating Trees and Extending Traces}\label{sec:sp-trees-activate}

\paragraph{Internal activation.}
A preparation starts with all stored pieces that contain seeds. In each of them it takes the closure toward the root from the seeds along passing stored arrows, as required by the first rule of \tref{Section}{sec:sp-links-traversal}. The following procedure is output-sensitive. It keeps a worklist of trees with seed leaves, initially the seed pieces, and applies the bare-path rule after every cut, so that no tree in this routine has a leaf without an offer. For a tree on the worklist it uses the aggregates to find either a failing stored arrow or a leaf that is not a seed leaf, that is, a leaf with a high offer. A bad leaf is found by the maximum offer over the leaves; the test whether a subtree contains a seed leaf uses the minimum offer over its leaves, compared with $B$. (Both extrema range over the offer leaves.)
\begin{enumerate}
\item \emph{No offense.} If there is neither a failing arrow nor a leaf with a high offer, the whole tree is active, since every node has a leaf descendant and all leaves are seed leaves. The tree is finished. The test on the external successor of the root of an active piece is used separately, by the continuation.
\item \emph{A failing arrow above a seed leaf.} If an arrow fails, its tail is the \emph{offending} node. If the subtree of the offending node contains a seed leaf, trace from one such seed leaf upward to the first failure on the way through this arrow, cut at that failure, scheduling its repair, and continue with the resulting trees that contain seed leaves. A witnessed failure separates an active tail from the part above, and the lower piece still contains the witnessing seed, so the external failure is recorded at its root immediately.
\item \emph{An offense without seed leaf below.} Otherwise the offending node, a failing tail or a leaf with a high offer, has no seed leaf anywhere at or below it. Take the maximal seed-free subtree containing it, by the query for the highest seed-free ancestor. Its parent has a witnessing seed leaf in another child, since only leaves carry offers. First test the path from that seed leaf to the parent. If an arrow on it fails, cut at the first failure as in the preceding case. Otherwise detach the seed-free subtree from its parent, which is certified active by this passing path.
\end{enumerate}
Only the resulting nonempty trees with seed leaves are pushed onto the worklist. A tree left without seed leaves is inactive; the detached portions without seed leaves are visited only by continuations. Each pass either finishes a tree or makes a cut, and the routine costs $O(z)$ expected amortized time per initial tree, per cut and per resulting piece. Each cut splits one tree into two, so the resulting pieces number at most the initial trees plus the cuts. All active paths from seed leaves remain reachable, because a later cut is made only at a failure or removes a seed-free part.

Some details make compressed path queries sufficient. An offending test inside a compressed edge uses the subtree of the lower endpoint of the edge. When the offender lies inside a unary run with no seed leaf below, the whole run is seed-free, and the search can start at the lower endpoint of the run. Detaching a maximal seed-free branch cuts just below a binary junction. To avoid initializing individual markers, the final pieces receive component labels, which are stamped with the preparation. An inactive part that contains no seed stays free of seed leaves until it is entered. The initial internal activations of all seed pieces are performed before any continuation.

\paragraph{Continuations.}
Each resulting active tree starts one trace, and the whole starting tree counts toward the size of the trace. At the root of the tree and at the end of every subsequent piece the trace processes sinks and failures, and it stops for quota when it has accumulated at least $k$ nodes. Otherwise it follows the passing external arrow. On reaching an active node it records a join to that node and ends. All initial active trees are stamped before any trace starts.

Every continuation through inactive territory takes just the upward path from the arrival through the root or to the first failing tail, whichever comes first. The failed arrow is cut and the stop recorded, all side subtrees below this path are detached, and after any such cut bare paths are stripped as usual. The newly covered path is appended to the trace. Each step that takes such a path is an \emph{entry}. Directed cycles are allowed. Every taken extension is stamped active immediately, even for arrivals from the same trace; in particular, the headers of the separated suffix and of the arrival singleton are tagged before the trace continues. A return to any active piece ends the trace with a join. If this is a hit on an extension of the same trace that is still under construction, the header found on the ascent is used and the handle of the destination is saved. On an isolated connector this costs constant time. In an ordinary suffix the ascent is paid for by a general split and restoration there, which changes only its internal shape and preserves its mass. The same treatment works in finished extensions, and in the starting tree the ordinary general access is used. Thus no separate search tests each block.

Each trace has fewer than $3k$ nodes: before its last piece it has fewer than $k$, and a visited piece has at most $2k$ nodes. Every node on a trace is reached from one of the trace's own starting seeds by passing arrows, regardless of how many joins later point into it. This gives the short witnesses needed later, including for prefixes ending at a failed test. Quota stops charge disjoint volumes. Since the starting trees contain distinct seeds, a preparation has at most as many traces as seeds and activates fewer than $3k$ nodes per seed. A seed leaf has at most one nonexceptional occurrence per depth, so over the at most $h+1\le J+3$ depths (\tref{Lemma}{lem:pre-params}(b)) its traces activate fewer than $3k(h+1)\le3J^3(J+3)\le J^{40}$ nodes in total over its nonexceptional occurrences, and fewer than $3k$ at each exceptional occurrence.

\paragraph{Entries.}
An entry at an arrival node $x$ is one of the following two kinds.
\begin{enumerate}
\item \emph{Into a dormant path or an inactive top rope.} Split at $x$, taking $x$ and its strict suffix, and keep the prefix, possibly empty, in place. An inactive skeleton tree keeps the same offers and the same queue record. If an internal test fails, split again as needed, leaving the unused upper portion dormant. Apart from failures, the only search needed is the split itself, since the maximum internal test is available from the summary. A complete such suffix, without failure, is a \emph{simple entry}.
\item \emph{Into an inactive skeleton tree at or below a junction.} Walk up the compressed edges, processing each by its summary and splitting where needed. At every junction reached, detach the other child, and detach the portion below the arrival as well. (An offer cannot be entered, since it has no predecessors.) During this walk the stripping along the path being collected is deferred, and its lower end is kept as a temporary leaf. If $j$ junctions are reached, this leaves $j+1$ detached trees with offers, all high, and each points by its old root arrow into a newly active node; this includes both children at a junction if the entry is at the junction. A failure may leave an additional upper part, handled by the rules for cuts and stripping. The cost is $O((1+j)z)$ expected amortized time, including the concatenation of the traversed runs. If $j=0$ in this case, a failure occurred.
\end{enumerate}
For the classification, first split at the handle if it belongs to a rope. The recovered header identifies dormant paths and top ropes directly, and the stamps identify active extensions. A compressed position finds its component through the balanced pointers. The split is restored if needed in the general cases, including hits on active trees, which end traces. A simple entry never needs another ascent to check its old top attachment: its prefix stays under the same header, or the header records that the top is now empty, and the lower endpoint of a vanishing top is already known. Hence a simple entry has constant actual overhead besides its rope split and its eventual assembly (\tref{Section}{sec:sp-entries}). At an entry where a failure intervenes, the trace takes only the path through the first failing tail, found by the summary, and the whole entry is treated as general; such entries are charged to the failure. At an entry that is not into the top rope the walk continues only through the compressed junctions actually reached, since every intervening run has an aggregate. An upper portion left at a failure inherits the original stamp.

\subsection{Why High-Offer Trees Rarely Branch}\label{sec:sp-trees-high}

An entry of the second kind costs $O(z)$ expected amortized time per junction reached, plus the allowance of its failure when it reaches no junction, and an internal activation costs $O(z)$ expected amortized time per detachment of a maximal seed-free subtree; such a subtree has only high offers, and we call its detachment an \emph{internal high detachment}. We show that the numbers of these events are $O(R)$. The argument uses the guarantee of \tref{Lemma}{lem:sp-wit} that every nonexceptional activation of a node is followed by the retirement of that node by the return of its call; we need it only at the heads that receive the cut arrows.

\begin{lemma}[High-offer trees]\label{lem:sp-high}
Let $N_{\rm det}$ be the number of internal high detachments, and let $\sum j$ be the sum, over all entries into inactive skeleton trees, of the number $j$ of junctions reached, with $j=0$ for entries into a top rope. Then
\[
N_{\rm det}+\sum j=O(N_{\rm birth}+N_{\rm edit}+N_{\rm exc}).
\]
Entries of the second kind with $j=0$ are charged to failures. In particular, the lower trees created by entries of the second kind number at most $2\sum j$ plus the number of failures.
\end{lemma}

\begin{proof}
Every inactive skeleton tree that a continuation enters has only high offers. Indeed, the initial internal activations of all seed pieces are performed before any continuation (\tref{Section}{sec:sp-trees-activate}); the worklist keeps every tree with a seed leaf until it is finished as active, so the parts of seed pieces that remain inactive have no seed leaves. Every other stored tree contains no seed, since all stored pieces with seeds are taken at the start, and an inactive tree without seed leaves stays so until it is entered.

We use \emph{tokens}, an analysis device that the algorithm never maintains, with at most one token on each inactive tree with high offers. A token on such a tree certifies two facts: the root of the tree has an actual successor, which is a node due to be retired by the return of a currently open call, the \emph{certifying call}; and every offer of the tree is at least the ceiling of the certifying call. Hence the tree cannot enter internal activation before this deadline: all preparations until then belong to descendants of the certifying call, whose ceilings are at most its ceiling, so none of the offers of the tree is a seed of them. No other tree can be linked into it while it is inactive, since only active pieces are linked.

\emph{Erasing tokens.} On a system edit that affects a tree with a token, or that changes its outgoing root arrow, we erase the token and pay for it with the edit. This includes the removal of offers and cuts inside the tree. An edit affects a constant number of trees, counting its individual incident changes, so edits erase $O(N_{\rm birth}+N_{\rm edit})$ tokens in total. In particular, the retirement of the certified head removes its incident arrows, which is an edit that erases the token if the token lasts that long.

\emph{Creating tokens.} An internal high detachment creates a token on the detached tree, certifying its active parent and the current call, unless the activation of the parent is exceptional, in which case the detachment is charged directly to that occurrence. The head that witnesses a detachment remains reached, because its passing path from a seed leaf can be cut neither by a failure nor by a seed-free detachment. At an entry into a tree with only high offers, including a simple shortening, we replace its token, if any, by one token on each of the $j+1$ lower trees described in the second case of the entries, using the newly active heads and the current call. For a top rope $j=0$, and the new token is just on the shortened tree. We ignore any upper remainder left at a failure; it receives no token, since the old token, if any, was consumed in computing the net increase. A new token is omitted when the activation of its head is exceptional; each omission costs one exceptional incidence. Even a shortening that loses a token in this way is paid.

\emph{Counting omissions.} New certificates for the same active head in one preparation are for different incoming arrows: their tails are left below the head, and a second arrival at an already active head ends a trace. By binary fan-in, each exceptional occurrence therefore accounts for at most two omissions, and the omissions number $O(N_{\rm exc})$.

\emph{Summation.} At every internal high detachment the number of tokens increases by one, unless the detachment is charged to an exceptional occurrence; at every entry it increases by at least $j$ minus the omissions, since at most one token is removed and $j+1$ are created before omissions. No other change consumes tokens: only active trees take part in packing, and tokens cannot remain after the final return. These claims refer to the successive changes of the inactive material, even when the changes of the queues are batched, and temporary cuts during a query do not take part in this accounting. We start and finish with zero tokens. Hence the total increase equals the total number of erasures, and
\[
N_{\rm det}+\sum j\le O(N_{\rm birth}+N_{\rm edit})+O(N_{\rm exc}).
\]
Entries of the second kind with $j=0$ occur only at failures and are charged to them.
\end{proof}

\section{Cycle Reports, Packing and Simple Entries}\label{sec:sp-entries}

This section completes the proof of \tref{Proposition}{prop:sp-trav}.
\tref{Section}{sec:sp-trees} represented skeleton trees and dormant paths,
activated the trees with seeds, extended the traces, and showed that
high-offer trees rarely branch. Three tasks remain. First, after all traces
of a preparation have ended, the joins among them may close cycles, which
are reported or charged to volume, and the active forest is packed into
pieces of at most $2k$ nodes (\tref{Section}{sec:sp-entries-cycles}); these
steps and all other \emph{general} operations are paid at $O(z)$ each, and
we show that there are $O(R)$ of them apart from the extraction searches of
packing. Second, a simple entry is too frequent to be paid $O(z)$ from $R$:
we bound the number of simple entries by \tref{Lemma}{lem:sp-streams}, and
their cost by the rope estimate~\eqref{eq:sp-stack} of
\tref{Lemma}{lem:sp-stack}, with analysis weights that anticipate the return
of a displaced input (\tref{Section}{sec:sp-entries-simple}). Third, we
apply the same bounds to the flag walks of \tref{Section}{sec:sp-cache} and
define the count $R_f$ (\tref{Section}{sec:sp-entries-flags}). The proof of
\tref{Proposition}{prop:sp-trav} is assembled in
\tref{Section}{sec:sp-entries-proof}.

We keep the setting of \tref{Section}{sec:sp-trees}: $k=J^3$, $R$ is the
count of \tref{Proposition}{prop:sp-trav}, and the logical execution is
fixed independently of the rotation coins of the ropes, so that every
amortized rope bound below is an expectation over these coins
(\tref{Section}{sec:sp-trees-random}). General operations on ropes are
those of \tref{Section}{sec:sp-trees}, charged $O(z)$ expected amortized
time each, including the signed change of the rope potential $C_{\mathcal P}\mathcal P$
of \tref{Lemma}{lem:sp-stack}. Traces, joins, pieces, stamps, top ropes and
the two cases of an entry are those of
\tref{Section}{sec:sp-trees-activate}; a \emph{simple entry} is a complete
entry of the first case, which takes the arrival and its strict suffix from
a dormant path or an inactive top rope.

\subsection{Cycle Reports, Packing and General Operations}\label{sec:sp-entries-cycles}

\paragraph{The graph of traces.}
When all traces of a preparation have ended, the extension of each trace is
combined into a single unary run above its starting tree; the fast
implementation of this step is given at the end of
\tref{Section}{sec:sp-entries-simple}. Every trace ends in at most one join,
so the recorded joins form a partial function on the trace trees. In every
weak component of this function, the algorithm adds the expanded sizes of the
traces by visiting the join incidences in both directions. It finds every
cycle of joins by walking from unvisited traces along their joins and
keeping the traces of the current walk on a stack: a walk ends at a trace
without a join or at a visited trace, and it has found a cycle exactly when
that trace is on the current stack. This takes time linear in the
number of traces.

On every cycle the algorithm omits one joining arrow and counts its tail as
a stop. The remaining joins form a forest. Consider the weak component of a cycle.
\begin{itemize}
\item If the total expanded size of the component is at least $k$, the stop is charged
to volume and no cycle is reported. Only the closing join is omitted: all
other joins of the component are installed, and the component is packed
as described below.
\item If the total expanded size of the component is less than $k$, the
algorithm installs its remaining joins and then reports the cycle, formed by
the omitted arrow and the path from its head to the resulting root of the
component.
One general event is charged to this stop. No tree of this component needs
extraction, since the component has fewer than $k$ nodes.
\end{itemize}
In both cases the omitted arrows are extra cuts in the accounting of
\tref{Lemma}{lem:sp-streams}.

\paragraph{Cycle queries.}
A cycle report needs the quantities used by the cycle rules of
\tref{Definition}{def:sp-cycle-rules}: the newest link $x\to b$; the
largest test $q$ on the rest of the cycle, with its last maximizing link and
its last flexible maximizing link; the number of flexible links; the
flexible link that precedes a given link in cyclic order; and the age of
the cycle. They are obtained from the ordered path summaries of the links
(\tref{Section}{sec:sp-trees-repr}), which ignore the wiring positions:
maximum birth serial and maximum test, with witnesses and ties resolved in
path order, and flexible counts with the first and last flexible links,
also on either side of a specified position. Let $o$ be the omitted arrow,
and let $P$ be the upward path from the head of $o$ to its tail. The cycle
order is $o$ followed by $P$.
\begin{enumerate}
\item \emph{Newest link.} Let $a$ be the link of maximum birth serial on
the cycle, found from the summary of $P$ and from $o$ taken separately,
ignoring unmarked wiring. Then $a$ is the newest link $x\to b$.
\item \emph{The rest.} If $a=o$, let $D=P$. Otherwise split $P$ just
before and just after $a$, writing $P=P_1\,a\,P_2$, and let $D$ be $P_2$,
followed by $o$, followed by $P_1$. Thus $D$ lists the cycle in cyclic
order strictly after $a$ up to and excluding $a$, with the omitted arrow in
its place when it differs from $a$; that is, $D$ is the rest of the cycle in
the order from $b$ to $x$.
\item \emph{Last maximum.} The test $q$, its last maximizing link and the
last flexible link of test $q$ are computed on $D$ alone, by concatenating
the summaries of its at most three intervals, with $q=0$ if $D$ contains no
link. The newest link $a$ does not take part in this maximum.
\item \emph{Counts and predecessors.} The number of flexible links and the
age are computed on the whole cycle, in the order $D$ followed by $a$. The
flexible link that precedes $a$ in cyclic order is the last flexible link
of $D$. To find the flexible link that precedes a link $l$ of $D$, take the
last flexible link of the strict prefix of $D$ before $l$; if
there is none, take the last flexible link of the part of $D$ after $l$
followed by $a$, which wraps around the cycle. The rules ask for a
preceding flexible link only when one other than $l$ exists: in
Rules~2 and~3(b) the cycle has at least two flexible links, and in Rule~3
the last maximum is permanent while $a$ is flexible
(\tref{Lemma}{lem:sp-cycle-rules}(1)). If a rule asks for the flexible
link preceding that one, the search is repeated once.
\end{enumerate}
These are constantly many intervals of $P$, together with $o$ and $a$
taken separately, so constantly many queries of $O(z)$ expected amortized
time each give all choices of the rules. The age is checked on the whole
cycle, by the maximum birth depth, before a report is executed. A change of
flexibility (a promotion) updates every affected summary by a general access
to the item and a refresh of its compressed edge, or directly at the header
of a separate top rope. A boundary inside a compressed run is handled by a
general split and restoration. Thus even a cycle whose wiring contains many
more nodes than links is reported without listing its arrows. A
join into a trace is located by its handle after the extension has been
installed.

\paragraph{Packing.}
The active forest is cut into pieces as follows. Every active piece carries
one record and has at most one upward join, so the pieces form little trees
under the joins. The algorithm processes the recorded joins in postorder on
these little trees. At every piece it links the remainders passed up by its
children to the piece, extracts rooted subtrees as long as the current tree
has at least $k$ nodes, and passes the final remainder, of fewer than $k$
nodes, to the parent piece. Extracted subtrees, which have between $k$ and
$2k$ nodes, are sealed. A piece has at most $3k$ nodes, since a trace has at
most $3k$ nodes, and therefore at most $6k$ potential incoming attachments,
at most two per node by binary fan-in; each delivers fewer than $k$ nodes.
Hence the tree formed at a piece has $O(k^2)$ expanded nodes, even when the
component spans many traces.

One extraction from a current tree of size $s\ge k$ proceeds as in
\tref{Algorithm}{alg:sp-extract}. The
preorder of the tree is kept by the opening and closing parentheses of the
compressed rooted ordered tree in a balanced list
(\tref{Section}{sec:sp-trees-repr}); links and cuts splice intervals, the
openings are counted, and the order of children is arbitrary. Every subtree
is an interval of the preorder.

\begin{algorithm}[htbp]
\caption{One extraction from a current tree of size $s\ge k$}\label{alg:sp-extract}
\begin{algorithmic}[1]
\Loop
  \State locate the median vertex of the current tree in preorder\label{alg:sp-extract-median}
  \State $v\gets$ the lowest vertex on the ancestor path of the median whose subtree has more than $s/2$ vertices\label{alg:sp-extract-v}
  \If{$v$ has a child whose subtree has at least $k$ vertices}\label{alg:sp-extract-descend}
    \State descend to that child and repeat with it as the current tree
  \ElsIf{the subtree of $v$ has at least $k$ vertices}
    \State extract it; \Return
  \Else\Comment{$v$ has fewer than $k$ vertices}\label{alg:sp-extract-low}
    \State $u\gets$ the lowest ancestor of the median whose subtree has at least $k$ vertices
    \If{the other child of $u$, off the median path, has at least $k$ vertices}
      \State descend to it and repeat with it as the current tree
    \Else
      \State extract the subtree of $u$; \Return
    \EndIf
  \EndIf
\EndLoop
\end{algorithmic}
\end{algorithm}

In \tref{lines}{alg:sp-extract-median}--\ref{alg:sp-extract-v}, every subtree with more than $s/2$
vertices contains the median, and $v$ is found by sizes. A descent in
\tref{line}{alg:sp-extract-descend} goes to a tree of size at most $s/2$:
the child on the median path because $v$ is lowest, and any other child
because it misses the median. In the case of \tref{line}{alg:sp-extract-low},
the vertex $u$ exists since $s\ge k$, and its child on the median path has
fewer than $k$ vertices; if its other child has at least $k$ vertices, the
algorithm descends to it as in \tref{line}{alg:sp-extract-descend}, and this
child has at most $s/2$ vertices since it misses the median.
Within a child the algorithm uses the child's own subtree interval and size
for the new median and the half-size test. Each halving stage uses $O(z)$
probes by binary search, each probe taking $O(z)$ expected amortized time,
and there are $O(z)$ stages since the sizes are $O(k^2)$ and halve. Hence an
extraction takes $O(z^3)$ expected amortized time. For these probes an entire unary run is counted at its
preorder position, ordered from the root toward the leaves, and selection
inside a run is done by a rope split. Ancestor selection uses expanded
lengths on the exposed compressed path, followed by a rope split if
necessary. Temporary cuts made for probes do not strip bare paths.

During the actual packing, bare leaves are kept as placeholders (the
actual new leaves, counted with their actual size) and are stripped one by
one after packing. There is at most one new bare leaf per extraction cut.
Stripping stops at a junction, even if another branch at that junction will
be stripped later. A whole bare remainder becomes dormant.

\begin{lemma}[Packing]\label{lem:sp-entries-pack}
Every final piece has at most $2k$ nodes. Each extraction takes $O(z^3)$
expected amortized time, and there are at most $\mathcal A/k$ extractions. Extractions, packing
cuts and stripping cost a constant number of events per $k$ activated nodes,
and the number of skeleton trees output from active material is $O(R)$.
\end{lemma}

\begin{proof}
A qualifying vertex exists whenever an extraction is attempted, since the
current tree has at least $k$ vertices. Every descent to a child at least
halves the size, by the median test, so the procedure terminates. An
extracted vertex has no child with $k$ or more vertices, so its subtree has
at most $1+2(k-1)<2k$ vertices, and a remainder has fewer than $k$. Only an
unsealed remainder is passed up, so the sets of activated nodes taken by two
extractions are disjoint; each has at least $k$ nodes, which gives at most
$\mathcal A/k$ extractions. Each extraction makes one cut and at most one
new bare leaf, which is stripped once. The time bound was shown above.
Every final active component has a stop at its root before extraction: a
trace ends at a stop or at a join, and on a cycle the omitted join is
counted as a stop. Every output tree is either extracted or the remainder at
the root of a component, so there are at most $\mathcal A/k+N_{\rm stop}=O(R)$
of them.
\end{proof}

\paragraph{Records and starting trees.}
Every tree record that is taken into a positive preparation is consumed. We
count the records issued, independently of the number of traces. New records
come only from the following sources.
\begin{itemize}
\item Initialization and edits, which pay for their outputs.
\item Active outputs of packing, which number
$O(N_{\rm stop}+\mathcal A/k)$ by \tref{Lemma}{lem:sp-entries-pack}.
\item Inactive outputs: the high trees created by internal high
detachments, the lower trees of entries of the second case, and the parts
left at failures. An entry of the second case with $j\ge1$ junctions
creates $j+1\le2j$ lower trees. An entry of the second case with $j=0$,
and an upper remainder left at a failure, are charged to the failure, which
is a stop. Hence the inactive outputs number at most
$N_{\rm det}+2\sum j+O(N_{\rm stop})$, in the notation of
\tref{Lemma}{lem:sp-high}, which is
$O(N_{\rm birth}+N_{\rm edit}+N_{\rm exc}+N_{\rm stop})$ by that lemma.
\end{itemize}
A simple shortening keeps the old record of the shortened tree. Altogether
$O(R)$ records are issued. The queue changes of a preparation are performed
in one batch using handles, canceling old records and issuing the final
minima. Every positive transfer, that is, every transfer of a record into a
preparation of a positive-level call, consumes one issued record, so there
are $O(R)$ positive transfers; a split of a top rope is not charged an
additional record. Base visits are accounted separately.

\begin{lemma}[General operations]\label{lem:sp-entries-general}
Over the whole execution there are $O(R)$ starting trees, traces, joins to
active trees and nonsimple entries. These operations, the cycle queries,
the packing cuts and stripping, and all other general operations cost
$O(Rz)$ expected amortized time in total, apart from the extraction
searches.
\end{lemma}

\begin{proof}
The initial trees of the internal activations of a preparation are the
transferred seed pieces, so over the whole execution they are counted by
the $O(R)$ positive transfers. Internal activation
(\tref{Section}{sec:sp-trees-activate}) turns them into starting trees by
cuts, each of which splits one tree into two, so that each internal cut
increases the number of trees with seeds by at most one. These cuts are made
at failures, which are stops, or are internal high detachments, which
number $O(R)$ by \tref{Lemma}{lem:sp-high}. Hence there are at most as many
starting trees as positive transfers plus internal cuts, that is, $O(R)$.
Each starting tree starts one trace and contains a seed of its own, and
every trace ends in at most one join. A nonsimple entry with $j\ge1$
junctions costs $O(1+j)\le O(j)$ general operations, and the sum of these
$j$ is $O(R)$ by \tref{Lemma}{lem:sp-high}; a nonsimple entry with $j=0$
meets a failure, to which its constant number of general operations is
charged. Each join, each cycle report and each packing cut is a constant
number of general operations. Every general operation costs $O(z)$
expected amortized time.
\end{proof}

\subsection{Frequency and Cost of Simple Entries}\label{sec:sp-entries-simple}

Let $N_{\rm simple}$ be the number of simple entries over the whole
execution. A simple entry costs a rope split and its share of the
reassembly of the trace. This subsection proves the following lemma.

\begin{lemma}[Simple entries]\label{lem:sp-entries-simple}
$N_{\rm simple}=O(Rz)$, and all simple entries, including their rope splits
and the reassembly of the traces, cost $O(Rz)$ expected amortized time.
\end{lemma}

The proof has four steps. (1) $N_{\rm simple}=O(Rz)$ by
\tref{Lemma}{lem:sp-streams}. (2) The simple blocks of each trace are
grouped into runs along which the depth gap $g_i$ does not increase
(\tref{Claim}{cl:sp-entries-runs}); a switch that displaces a stored
predecessor is paired with the return of that predecessor when it is
eligible, that is, when both conditions of the pairing rule below hold, and
all but $O(R)$ simple entries have such an incoming pair
(\tref{Claim}{cl:sp-entries-pairs}), and the analysis weight installed at
the switch anticipates this return, which bounds the weighted mass of the
taken blocks~\eqref{eq:sp-entries-mass}. (3) With these weights the suffix
term and the weight-increase term of~\eqref{eq:sp-stack} telescope along
runs and series to $O(Rz)$. (4) The traces are reassembled by median trees
of connectors at constant cost per connector plus a change of potential
that the mass bound pays for.

\paragraph{The number of simple entries.}
We apply \tref{Lemma}{lem:sp-streams} to the main system. Its extra cuts
include stripping on edits, packing cuts, failures and omitted joins; they
number $O(R)$ by \tref{Section}{sec:sp-entries-cycles}. Removing an inactive
input at a newly active head is a logical change of the stored inputs, not an
extra cut. Indeed, after packing, the used arrows are stored except for the
omissions and the specified extra cuts, and the inactive inputs of active
heads are gone, as the lemma prescribes. Apart from the charged extra cuts,
a previously stored arrow that is removed and reused during the same
preparation must lead to an already reached head on reuse, so it costs at
most one per ending join. Intermediate changes of the compressed
representation do not count as cuts of logical arrows.

A simple entry arrives along an arrow that is not stored. Such an entry
either starts a run of use of that input, which is an addition counted by
\tref{Lemma}{lem:sp-streams}, or follows a charged interruption. An absent
input that was used on the preceding activation of its head must have been
cut by an edit, a stop or an extra cut. For this inference, a complete entry
that takes a still inactive head must use an arrow that was missing at the
beginning of the preparation or was removed by one of the charged cuts: an
arrow used internally would already have carried the activation to this
head, and every uncharged displacement made in this traversal detaches an
input at a reached head, so using such an arrow again would be an ending
join. Since the stops and extra cuts number $O(R)$,
\tref{Lemma}{lem:sp-streams} gives $N_{\rm simple}=O(Rz)$.

\paragraph{Blocks, sequences and runs.}
A simple entry takes a \emph{block} $x_iY_i$: the arrival $x_i$ followed by
its strict suffix $Y_i$. The two are kept separate until the trace is
reassembled; $x_i$ is an isolated item, the \emph{connector}, and $Y_i$ is
an ordinary rope. A block ends with the old root of its piece. Splitting
off a suffix does not touch any item of the prefix individually. The
consecutive simple entries along a trace are numbered $i=1,2,\dots$, and a
new sequence starts after the starting tree and after \emph{every} nonsimple
entry. These separators number $O(R)$ by
\tref{Lemma}{lem:sp-entries-general}.

The stamp found during the split, that is, the preparation and depth of the
last activation of the piece, is saved with the block. If the current
preparation has depth $d$ and the old stamp depth of the rope is
$d^{\rm old}_i$, put
\[
 g_i=d-d^{\rm old}_i .
\]
A block is \emph{invalid} if it has no stamp or if $g_i\le0$, and
\emph{valid} otherwise. Each sequence is split into \emph{runs} of
consecutive valid blocks with nonincreasing $g_i$; every invalid block forms
a part of its own. The selection of runs uses only stamps.

\begin{claim}\label{cl:sp-entries-runs}
There are $O(R)$ runs and invalid blocks.
\end{claim}

\begin{proof}
An invalid block is accounted for by a first activation or an exceptional
activation at its arrival, or by an exceptional occurrence of the
predecessor of this activation in the history of that node. Consider two
consecutive blocks $i-1$ and $i$ of a sequence. The last node $u$ of block
$i-1$ now transmits to $x_i$. All nodes of block $i-1$ had the common old
stamp depth $d^{\rm old}_{i-1}$, so $u$ was last activated at that depth. On
that activation $u$ transmitted to the same node $x_i$, unless a stop, a
change of arrow or a first use intervened; each such interruption is charged
once, at the next use of the tail. Otherwise $x_i$ was activated at depth
$d^{\rm old}_{i-1}$, and its last activation, at depth $d^{\rm old}_i$, is
not earlier. If the earlier transmission activated $x_i$ exceptionally, we
charge that transmission, and if the last activation of $x_i$ was
exceptional, we charge that activation. Otherwise the two activations at
$x_i$ are nonexceptional and therefore ordered by depth, so $d^{\rm
old}_i\ge d^{\rm old}_{i-1}$ and $g_i\le g_{i-1}$. Hence a run ends only at
a separator, at an invalid block or at a charged interruption, and all of
these number $O(R)$.
\end{proof}

\paragraph{Retrospective weights.}
The rope potential $\mathcal P$ of \tref{Lemma}{lem:sp-stack} uses analysis
weights $\omega(y)\in[\eta,1]$, $\eta=J^{-100}$. Initially every weight is
$\eta$. A weight changes only at the isolated arrival of a simple entry. A
weight of an item outside a rope is still regarded as assigned to its
isolated tree. The weights are invisible to the algorithm and serve the
potential only.

At a simple entry whose arrival $x_i$ has an old stored predecessor $v$,
the incoming arrow displaces $v$, since the incoming arrow was not stored.
There is at most one old stored predecessor here. Let $d_{\rm o}$ be the
depth of the old activation of $x_i$ (the depth at which $v$ last
transmitted to it) and $d_{\rm s}$ the depth of this switch. We \emph{pair}
the switch forward with the next simple entry at $x_i$, of depth $d_{\rm
t}$, if both of the following hold.
\begin{enumerate}
\item The old predecessor $v$ last transmitted at the activation of depth
$d_{\rm o}$, and at depth $d_{\rm t}$ it returns as the transmitting end of
the immediately preceding simple block of the same run, with no activation
of $v$ in between.
\item The activations of $x_i$ from that old activation through the one at
$d_{\rm t}$ inclusive are nonexceptional; hence $d_{\rm o}<d_{\rm s}<d_{\rm
t}$.
\end{enumerate}
At \emph{every} simple entry, the analysis resets the weight of the
isolated arrival $x_i$: to $1/(d_{\rm t}-d_{\rm o})$ if the entry displaces
a stored predecessor and this switch is paired forward, and to $\eta$
otherwise, in particular when the entry displaces no stored predecessor,
for example after an intervening cut. Thus a weight installed at a switch
lasts exactly until the next simple entry at $x_i$, which is its paired
return if the switch is paired. Since $d_{\rm t}-d_{\rm o}>d_{\rm
s}-d_{\rm o}=g_i$ for a paired switch on a valid block, and $\eta\le1/h$
for sufficiently large $J$, the new weight on every valid block is at most
$1/g_i$; it is at least $\eta$ since $d_{\rm t}-d_{\rm o}\le h$.

\begin{claim}\label{cl:sp-entries-pairs}
All but $O(R)$ simple entries have an incoming pair. At every paired return
the old weight of the arrival $x_i$ is exactly $1/g_{i-1}$.
\end{claim}

\begin{proof}
At each node consider the successive sets of transmitting predecessors on
its activations. Break the history of the node at
\begin{itemize}
\item edits of incident arrows;
\item stops of an incoming tail, also between transmissions;
\item cuts of stored inputs other than the ordinary displacement on a simple
entry (also when the old predecessor is the last compressed vertex under a
top rope, the displacement is ordinary and is not counted here);
\item exceptional activations.
\end{itemize}
All input removals other than ordinary displacements cost $O(R)$, since they
are internal cuts, side cuts at nonsimple entries, edits, packing or
stripping cuts, or stops. Also isolate the activations at which a missing
input is added other than by a simple entry; these arise from nonsimple
entries or ending joins, since internal propagation uses only stored arrows.
Include first uses, and isolate the first block of each run and the invalid
blocks. All these breaks and isolated positions number $O(R)$, using bounded
incidence; an interruption between activations needs to break only one
adjacency of the list.

Within an uninterrupted part of the history, a simple entry changes the set
of stored inputs to a singleton: a second arriving trace would make an
ending join, and the old input cannot continue internally into the inactive
piece. Between simple entries the set stays constant. After at most two
initial simple entries in the part, the singleton must alternate at every
change, by binary fan-in. Thus the preceding switch displaced exactly the
predecessor that now returns. Its last transmission was at the activation
immediately before that switch, and it could not have activated again
without transmitting or causing a break. This gives the incoming pair.

For a paired return at depth $d_{\rm t}=d$, the returning predecessor $v$
ends the preceding block of the current trace, so its old stamp in that
block is $d_{\rm o}$ and $g_{i-1}=d_{\rm t}-d_{\rm o}$. The connector $x_i$
last changed its weight at the very switch paired with this return, because
the pair goes to the \emph{next} simple entry at $x_i$. There can be many
activations of $x_i$ inside blocks in between, but none of them changes its
weight, since $x_i$ is not the arrival. Hence the old weight is
$1/(d_{\rm t}-d_{\rm o})=1/g_{i-1}$.
\end{proof}

\paragraph{The weighted mass of the taken blocks.}
Let $\mathcal M_i$ be the old mass of the block $x_iY_i$, before the isolation
of $x_i$, and $\mathcal M'_i$ its mass just after the reweighting of $x_i$. We
show
\begin{equation}\label{eq:sp-entries-mass}
 \sum_{i\text{ valid}} g_i\mathcal M_i=O(N_{\rm simple}+R),
 \qquad
 \sum_{i\text{ valid}} g_i\mathcal M'_i=O(N_{\rm simple}+R).
\end{equation}
Consider a weight $1/(d_{\rm t}-d_{\rm o})$ installed at an item at depth
$d_{\rm s}$. It is charged only at the activations of the item strictly
after the installation and through its paired return, since the weight is
reset at the next simple entry at the item, which is that return. All nodes of a taken
block have the same old stamp and all of them activate. So at each such
activation the item contributes its weight times the gap $d-d^{\rm old}$
between its current and its previous activation, and these gaps are disjoint
increments in $[d_{\rm s},d_{\rm t}]$, summing to at most $d_{\rm
t}-d_{\rm o}$. Each installed weight therefore contributes at most $1$, and
there are at most $N_{\rm simple}$ installations. The tiny weights $\eta$
contribute at most $2kh\eta=O(1)$ per block, since each block belongs to
one old piece of at most $2k$ items and $g_i\le h$. This proves the first
bound. The argument would fail for the untaken prefix, whose nodes need not
activate. The second bound follows since $g_i\mathcal M'_i\le g_i\mathcal M_i+1$,
the new weight of $x_i$ being at most $1/g_i$.

\paragraph{The suffix term.}
In~\eqref{eq:sp-stack} the split of block $i$ contributes the term
$\log(\mathcal M_i/\omega^{\rm old}(x_i))$, where $\omega^{\rm old}(x_i)$ is the
weight of $x_i$ just before the split. For a paired return,
\tref{Claim}{cl:sp-entries-pairs} gives
\[
 \log\frac{\mathcal M_i}{\omega^{\rm old}(x_i)}
 =\log(g_i\mathcal M_i)+\log\frac{g_{i-1}}{g_i}.
\]
The first term is at most $O(g_i\mathcal M_i)$, which sums to $O(N_{\rm
simple}+R)$ by~\eqref{eq:sp-entries-mass}. The second term telescopes
within a run, where all the ratios are at least one, and so contributes at
most $\log(h+1)=O(z)$ per run, $O(Rz)$ in total by
\tref{Claim}{cl:sp-entries-runs}. An unpaired access contributes
$\log(\poly(J)/\eta)=O(z)$ to this term, and there are $O(R)$ of them by
\tref{Claim}{cl:sp-entries-pairs}.

\paragraph{Starts of series and the weight-increase term.}
It remains to bound the number of series and the last sum
in~\eqref{eq:sp-stack},
\[
 \sum_{j>1}\big[\log(\omega_{j-1}/\omega_j)\big]_+ .
\]
An open
stack (a series in the sense of \tref{Lemma}{lem:sp-stack}) is kept only
for the remaining prefix of a dormant path or of an inactive top rope. It is
closed on any general operation touching the rope, including a change of
its attachment, and before the internal activation of its tree (there is
only one top rope per tree). A read of the summary alone does not close it.
If the prefix becomes empty, the series ends. A strict suffix is an ordinary
tree, so it enters the reassembly with no open stack. In particular the many
individual blocks of a trace are assembled before another trace is
processed. A final self-hit within a trace uses only the general access of
\tref{Section}{sec:sp-trees-activate} and changes no weight of an
unfinished connector.

Outside packing probes there are $O(R)$ starts of series. The only ropes
available for a first shortening come from initialization or edits, from
cuts and other general operations, and from the \emph{finished} trace
extensions, one per trace. A simple entry leaves just one possible
continuation of its series, the strict prefix. The internal activation of a
starting tree can cause one further restart. Each failed entry or general
hit can end one series and is already counted. Packing probes touch only
active material, on which the stacks have been closed, and use general
operations charged separately. Each start costs $O(z)$
in~\eqref{eq:sp-stack}, which gives $O(Rz)$. If a final split turns out to
be general, its additional term in~\eqref{eq:sp-stack} is covered by its
general charge.

Consider two successive simple shortenings of the same prefix, at
preparation depths $d$ and $d'$, and let $d^{\rm old}$ be the common old
stamp depth of the prefix. We \emph{discard} the adjacency if it involves an
invalid block, a shortening without an incoming pair, or a first shortening
without a forward pair. There are $O(R)$ discarded adjacencies: each pairing
has one start and one end, and an entry has at most one of each, so the
number of entries lacking a forward pair equals the number lacking an
incoming one, which is $O(R)$ by \tref{Claim}{cl:sp-entries-pairs}. Each
discarded adjacency costs at most $O(z)$.

For a retained adjacency, the first split displaced the last node of the
remaining prefix; the existence of a nonempty prefix ensures that the
displaced node lies in the rope itself. Its forward pair requires this node
to transmit again at a strictly larger depth, with no activation in
between. The very next shortening of the prefix activates this last node,
since it takes the entire suffix of the prefix. There is no earlier
activation of the node after the split and before this shortening: a dormant
path has no internal seed, an internal activation in a skeleton tree would
close the series, and entering the prefix by a continuation would either
shorten it or cause a general operation that ends the series. So this
shortening is precisely the next activation required by the pair, even if
several traces were processed in one preparation, and therefore $d'>d$.

Consequently the positive increases of $\log g$ along a series, with
$g=d-d^{\rm old}$, sum to $O(Rz)$: we break the series at discarded
adjacencies and telescope each increasing stretch, which contributes at most
$\log(h+1)$. For the old weight $\omega$ at a paired access we have
\[
 \log(1/\omega)=\log g+\log(g_{\rm prev}/g),
\]
where $g_{\rm prev}$ belongs to the preceding block on the \emph{current
trace}, not to the preceding shortening of the prefix. The correction
$\log(g_{\rm prev}/g)$ is nonnegative, and its sum is $O(Rz)$ by the
telescoping within runs above. Each retained increment of $\log(1/\omega)$
is at most the increment of $\log g$ plus the correction at its later
endpoint, and each entry is a later endpoint at most once. Therefore the
positive increases of $\log(1/\omega)$ along the series, which form exactly
the remaining term of~\eqref{eq:sp-stack}, sum to $O(Rz)$. Together with the
suffix term, the expected amortized cost of all splits of simple entries,
before reweighting, is $O(N_{\rm simple}+Rz)$.

\paragraph{Putting a trace back together.}
A general concatenation after every simple split would be too expensive.
Within a valid run, the algorithm groups consecutive blocks by the scale
$\hat g=2^{\lfloor\log g_i\rfloor}$, found by comparing highest set bits, so
that successive groups decrease by factors at least two. In each group it
reserves the first connector $x_i$ and gives it the entire preceding
concatenation of the run as its left subtree. The right subtree of $x_i$
holds the remaining connectors of the group in balanced median order, with
the intact strict suffixes as the gaps, starting with $Y_i$: it recurses on
the two halves around a median connector, and uses the unique gap when no
connectors remain. This preserves the sequence order and costs constant work
per connector, apart from the potential. The block handles are stored in a
contiguous temporary vector as they are taken, so that the median assembly
indexes the next connector in constant time. General concatenations are used
between runs, invalid blocks, nonsimple parts and the starting tree, only
$O(R)$ times.

For a connector $x_i$ in a valid run, let $\mathcal M^{\rm new}$ be the mass of
its newly built subtree at the time of its join, and $\omega^{\rm new}(x_i)$
its new weight. By \tref{Lemma}{lem:sp-stack} the join increases $\mathcal P$ by
$\log(\mathcal M^{\rm new}/\omega^{\rm new}(x_i))$, which is at most
\[
 \log(1+g_i\mathcal M^{\rm new})+\Big[\log\frac{1}{g_i\,\omega^{\rm new}(x_i)}\Big]_+ .
\]
The second term must account for small new weights. We combine it with the
\emph{signed} isolated reweighting $\log(\omega^{\rm new}(x_i)/\omega^{\rm
old}(x_i))$ instead of charging the reweighting separately. Since
$g_i\omega^{\rm new}(x_i)\le1$, the sum is exactly $\log(1/(g_i\omega^{\rm
old}(x_i)))$. This costs $O(z)$ for an unpaired return and equals
$\log(g_{i-1}/g_i)$ for a paired one, which telescopes as above.

It remains to sum the first term. For the reserved connectors we use
$\log(1+y)\le(\log e)\,y$ for $y\ge0$: the sum of $g_i\mathcal M^{\rm new}$ over reserved connectors
is $O(\sum_jg_j\mathcal M'_j)$, since the mass of each block occurs only with
its own group scale or with geometrically smaller ones, and this is
$O(N_{\rm simple}+R)$ by~\eqref{eq:sp-entries-mass}. For a connector at the
root of a median subtree with $n_c$ connectors,
\[
 \log(1+g_i\mathcal M^{\rm new})
 \le\log\big((n_c+1)^2+g_i\mathcal M^{\rm new}\big)
 \le 2\log(n_c+1)+O\big(\hat g\,\mathcal M^{\rm new}/(n_c+1)^2\big),
\]
using $g_i<2\hat g$. In a balanced tree on $n_g$ connectors there are at
most $2^\xi$ subtrees at depth $\xi\le\lfloor\log n_g\rfloor$, each with a
first term of size $O(1+\log(n_g/2^\xi))$. Substituting
$j=\lfloor\log n_g\rfloor-\xi$ bounds the sum of the first terms by
$O(n_g)\sum_{j\ge0}(j+1)/2^j=O(n_g)$, that is, constant per connector. In
the second sum each item contributes along a chain of ancestors whose values
$n_c+1$ increase geometrically, up to constant factors, by median splitting;
so it costs $O(\hat g)$ times its mass, and in total
$O(\sum_jg_j\mathcal M'_j)=O(N_{\rm simple}+R)$.

\begin{proof}[Proof of \tref{Lemma}{lem:sp-entries-simple}]
The bound on $N_{\rm simple}$ was shown first. The splits cost $O(N_{\rm
simple}+Rz)$ by the analysis of the suffix term and of the series, and the
reassembly, including the reweighting, costs $O(N_{\rm simple}+Rz)$ by the
last two paragraphs. The potentials of the trees start at zero, since new
isolated items have weight $\eta$, and they are nonnegative at termination.
Discarding isolated items only releases potential. With $N_{\rm
simple}=O(Rz)$ the total is $O(Rz)$.
\end{proof}

This analysis adapts the weighted splaying of
\cite{SleatorT85} and the path exposure of \cite{SleatorT83}, with a split
sensitive only to one side and weights determined by future returns.

\subsection{Applying the Bounds to Flag Walks}\label{sec:sp-entries-flags}

The second application of the representation is the flag forest of
\tref{Section}{sec:sp-cache}, whose walks are paths in a second system. We
detail it to fix the treatment of interrupted walks. An \emph{independent
point read} is a general read of a view at a single vertex, by general
exposure, that requests no walk and makes no edit, such as the read of the
view of a vacant root by a query without correction. Let $R_f$ be one plus
the numbers of walks requested, independent point reads, node births,
system edits (retirement included) and exceptional activated positions in
the flag forest, throughout the execution. A walk is counted even if it is
rejected. This system uses the
same preparation depth as the main traversal. We show that the flag walks
cost $O(zR_f)$ conditional expected time, apart from the packed
calculations of \tref{Section}{sec:sp-cache}.

\paragraph{Conventions for walks.}
\begin{itemize}
\item \emph{Starts.} For every attempted start the algorithm creates a
private artificial leaf, which sends one input into the receiver itself,
separate from the junction chain for real inputs. If several starts in one
batch specify the same receiver, only one actual artificial leaf is used
there, and the later attempts are rejected as hits. An already reached
starting position likewise causes immediate rejection. Artificial leaves are
isolated initially and have no stored arrows.
\item \emph{Hits.} A hit on an already reached position in the middle of a
walk stops \emph{before} transmitting into it. This convention changes nothing
on regular actions by \tref{Lemma}{lem:sp-clean}. Thus the activated graph
in one batch consists of disjoint paths, each with a single source.
\item \emph{Failure and truncation.} At a failure or a truncation, the
algorithm cuts a stored arrow after the last reached position, if there is
one. If no position is left under the limit, it stops before taking the next
arrow. A stop and a constant number of general cuts and reads suffice per
walk. The length and tests of the next block are known from the split. An
overlong block, or one containing a failure, can be restored and split
generally at the first limiting position. Only the reached part is appended,
and the stamps on unused material are preserved.
\item \emph{End of a walk.} After a stop the algorithm closes and assembles
the path, including any final general part, and detaches the artificial
input. A first hit discovered by ascent is charged a general access, which
restores the rope encountered. A tag is written only after all required
reads, while the walk is still one assembled ordinary rope. A flag for any
proposed assignment is stored on the header of the walk. A rejection leaves
all old point values undisturbed.
\end{itemize}

\paragraph{Specializations of the counts.}
With these conventions the counts of
\tref{Sections}{sec:sp-entries-cycles} and~\ref{sec:sp-entries-simple}
specialize as follows.
\begin{itemize}
\item Extra cuts and stops number $O(R_f)$. At an entry, the input already
stored at the arrival, if any, is displaced, and this is the only uncharged
incoming cut. A physical receiver has at most two inputs, one for its
receiving chain and one for a start, and changes of either are system
changes. \tref{Lemma}{lem:sp-streams} gives $O(R_fz)$ complete entries. By
the convention of disjoint paths no execution needs to put two incoming
arrows into a stored path.
\item All interruptions used in the alternating-predecessor argument of
\tref{Claim}{cl:sp-entries-pairs} number $O(R_f)$; they include first
blocks, unsuccessful last blocks, incidences of artificial leaves, reads
ending a walk, and hits. There are no high trees and no packing. The same
argument with stamps gives $O(R_f)$ runs, apart from the ordinary entries
inside them. A remaining prefix can be shortened only by another entry or by
an operation ending the series. An extra read is general and is counted in
$R_f$ as an independent point read, or is part of a walk; a cut of a
flagged link is general and is paid by the edit. The number of available fresh
ropes is therefore $O(R_f)$, using one assembled rope per walk.
\item The old stamps are still common to all nodes of a taken block. In the
estimate of the tiny weights, $2k$ is replaced by $3J^{12}$; since
$3J^{12}h\eta=O(1)$, the two telescoping arguments, the weighted mass
bound~\eqref{eq:sp-entries-mass} and the connector assembly give the same
$O(zR_f)$ expected bound. Propagating a replacement tag on a search path, or
pushing it before changing a child, costs constant work per visited node. An
untouched ordinary subtree keeps its pending value, and a retained stack has
no unpropagated replacement on any of its nodes. Thus the series analysis
still pays for all such work.
\end{itemize}

\subsection{\texorpdfstring{Proof of Proposition~\ref*{prop:sp-trav}}{Proof of Proposition 7.1}}\label{sec:sp-entries-proof}

We combine the bounds of \tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}
for a fixed logical execution satisfying the hypotheses of
\tref{Proposition}{prop:sp-trav}; all time bounds are expectations over the
rotation coins. The counting arguments do not depend on the amortized time
bounds.

\emph{Main system.} The rules of \tref{Section}{sec:sp-trees-repr} cost
$O(z)$ expected amortized time per edit. Internal activation costs $O(z)$
expected amortized time per initial tree, cut and resulting piece
(\tref{Section}{sec:sp-trees-activate}), and the resulting pieces number at
most the initial trees plus the cuts; its
cuts are at failures, which are stops, or are detachments of high subtrees,
which number $O(R)$ by \tref{Section}{sec:sp-trees-high}, and the initial
trees are counted by transfers (\tref{Lemma}{lem:sp-entries-general}). A nonsimple entry with $j$ junctions costs
$O((1+j)z)$ expected amortized time, and these entries and their $j$ sum
to $O(R)$. By
\tref{Lemma}{lem:sp-entries-general} all remaining general operations,
including the cycle reports and packing, cost $O(Rz)$ apart from the
extraction searches, and by \tref{Lemma}{lem:sp-entries-pack} the at most
$\mathcal A/k$ extractions cost $O((\mathcal A/k)z^3)$. By
\tref{Lemma}{lem:sp-entries-simple} all simple entries cost $O(Rz)$.
Retiring all remaining objects at the end is charged to births and edits.
All queue events were counted before the weighted analysis: every issued
representative belongs to an output tree of packing, to a high tree or to a
tree created by initialization or an edit, and every positive transfer
consumes an issued record (\tref{Section}{sec:sp-entries-cycles}), so there
are $O(R)$ representative issues and positive transfers. This gives the bound $O(Rz+(\mathcal A/k)z^3)$ of
\tref{Proposition}{prop:sp-trav}.

\emph{Second system.} By \tref{Section}{sec:sp-entries-flags} the flag
walks cost $O(zR_f)$ expected time, that is, $O(z)$ expected amortized per
walk, independent point read, edit, birth or exceptional occurrence. In this application, too,
retiring the remaining objects at the end is charged to births and edits.
This completes the proof of \tref{Proposition}{prop:sp-trav}.

\section{\texorpdfstring{Total Cost and Proof of Theorem~\ref*{thm:main}}{Total Cost and Proof of Theorem 1.1}}\label{sec:sp-total}

This section proves \tref{Theorem}{thm:main}. It counts the events of the logical execution, namely births and edits of the successor system, stops, exceptional occurrences, activated volume and the work of the cache, and substitutes these counts into the cost bounds of the traversals (\tref{Proposition}{prop:sp-trav}), the queues (\tref{Lemma}{lem:sp-queue}) and the final regions (\tref{Lemma}{lem:sp-finalimpl}). The counts rest on the linear bound on link changes (\tref{Proposition}{prop:sp-events}) and on the lemmas of \tref{Sections}{sec:sp-cache}--\ref{sec:sp-validity} on witnesses, exceptional events and valid reads. Correctness for every outcome of the random choices was proved in \tref{Section}{sec:sp-search}; here we check that nothing in the implementation affects it. \tref{Section}{sec:sp-total-count} and \tref{Section}{sec:sp-total-proof} up to the running time on any input apply to every input with $n$ vertices and $m$ arcs; the paragraphs from the restriction to the reachable vertices onward apply them to the part of the input that is reachable from $s$, which gives the bound in terms of $m$ alone.

\subsection{Counting the Logical Execution}\label{sec:sp-total-count}

All counts in this subsection refer to one fixed input, and expectations are taken over the random shift $Z$ and the vertex names. The arbitrary orders in the algorithm are fixed independently of the coins of the representation (\tref{Section}{sec:sp-total-proof}).

\paragraph{Births and edits.}
There are at most $2N+1$ offers from the input: the initial source key and one extension along each of the at most $2N$ physical arcs. There is at most one reservation and at most one release per physical vertex, since only final components are reserved and a released vertex never returns to ordinary service. Hence the new offer leaves, including replacements and restorations at releases, cost $O(N)$. The initial physical ports and their wiring cost $O(N)$. By \tref{Lemma}{lem:sp-finalimpl}, the births, retirements and choice edits of final regions number $O(N)$. By \tref{Proposition}{prop:sp-events}, the births of virtual links of the main system, their eventual removals and the associated wiring edits number $O(N)$ in expectation. A receiver of high in-degree is never charged its entire incidence list at each use: its junctions are created once each and can all be retired at its death. This gives
\[
 \E[N_{\rm birth}+N_{\rm edit}]=O(N)
\]
in the main system.

\paragraph{The stream condition and activated volume.}
We verify the requirement on activations in \tref{Section}{sec:sp-links-costs}, which \tref{Proposition}{prop:sp-trav} assumes. Take as exceptional the occurrences designated by \tref{Lemma}{lem:sp-wit}; all activations in partial preparations are among them, so every nonexceptional occurrence belongs to a full call. Consider two full occurrences at the same offer leaf. A seed at a leaf in a full call forces its vertex to settle by the return of that call, so full occurrences at one leaf are nested. Between two consecutive such occurrences at the same identity, the offer was neither replaced, reserved nor withdrawn. Its fixed key lies below every intervening ceiling on the descent to the second occurrence. The vertex is live, hence its rank, and therefore its offer, is at least each intervening floor. Every call at an intermediate depth on this descent is a positive frame with a preparation, since calls at level zero have no children and unit steps open no frame. Thus the leaf is a seed at each of these preparations, and its nonexceptional activations occur at consecutive depths. Partial occurrences are made exceptional together with their incidences, and their number is controlled by \eqref{eq:sp-partial}. Removing any other exceptional occurrence of a leaf introduces at most one further break per deletion. This verifies the stream condition of \tref{Proposition}{prop:sp-trav}. More generally, \tref{Lemma}{lem:sp-wit} gives
\[
 \E N_{\rm exc}\le N2^{-J^{500}}.
\]
Every other activation of one identity has a distinct depth, and nonexceptional activations occur only at preparations of positive calls, which have the $h$ depths $0,\dots,h-1$. Since $h\le2+J/(100000z)$ by \tref{Lemma}{lem:pre-params}, the recursion has depth $O(J/z)$, and
\begin{equation}\label{eq:sp-total-A}
 \mathcal A\le h\,N_{\rm birth}+N_{\rm exc},\qquad \E\mathcal A=O(NJ/z)=O(NJ).
\end{equation}

\paragraph{Stops.}
The following count includes every request, even when its outcome leaves the state unchanged.
\begin{enumerate}
\item \emph{Quota and volume stops of traversals.} A quota stop consumes at least $k$ distinct positions within one traversal. The same holds for the large cyclic components charged separately to volume, since these components are disjoint. Allowing for overlap, these stops number at most $2\mathcal A/k$. A small reported cycle is resolved or rejected, and these reports have expected number $O(N)$ by \tref{Proposition}{prop:sp-events}.
\item \emph{Ordinary stops.} For the volume event of an ordinary root query, charge $k$ distinct reached physical vertices. In regular actions they belong to the passing flag tree into that root, so two different roots in one preparation cannot charge the same vertex. Each of these vertices has a light physical witness and is live, so it belongs to the settlement set of the full call. Since full settlement sets at one depth are disjoint, there are $O(NJ/k)$ such regular events over all depths. Port corrections cause $O(N)$ regular events by \tref{Lemma}{lem:sp-clean}, since each of the at most $2N$ physical ports can learn a raise once and be disabled once. Here and below, an action whose start lies in $\mathcal E^{+6r_{\rm sh}}$ is counted with the exceptional occurrences of \tref{Lemma}{lem:sp-wit}, applied with $c_{\rm m}=10$. Indeed, let $u$ be its supplying seed head. If $u\in\mathcal E_{\rm col}^{+4D'}$, then $u\in\mathcal E$. Otherwise, by the dichotomy for seeds in \tref{Section}{sec:sp-locality-range}, all links used from $u$ have physical walks at their tests, and the start lies within fewer than $J^{40}<r_{\rm sh}$ light steps of $u$ (\tref{Section}{sec:sp-locality-wit}). In both cases $u\in\mathcal E^{+7r_{\rm sh}}\subseteq\mathcal E^{+10r_{\rm sh}}$. Every other action has its start outside $\mathcal E^{+6r_{\rm sh}}$. This larger margin implies regularity, the hypothesis of \tref{Lemma}{lem:sp-clean}, and for a final assignment request it supplies the distance hypothesis of \tref{Lemma}{lem:sp-closure}.

Every other ordinary stop installs a link or requests an assignment, apart from rejected actions. Installations are link births, counted above. Rejected actions are failed guards; by \tref{Lemma}{lem:sp-clean} they occur only within the margins, and they are counted with the failed guards by \tref{Lemma}{lem:sp-wit}. By \tref{Lemma}{lem:sp-closure}, an assignment request outside the enlarged margins succeeds, or is skipped because its start was taken earlier in the batch. Each successful or skipped request permanently removes its start from ordinary service, and this start requests only once in the batch, so there are at most $N$ such requests. Failed explorations cost at most $2^{O(J^{15})}$ each and are covered, together with failed guards, by \tref{Lemma}{lem:sp-wit}. Successful explorations visit at most $N$ vertices in total.
\item \emph{Final stops.} A final stop splits a component, deletes a chosen crossing arc, reserves a nonempty component, reaches a released vertex, or fails the physical exit test. The hierarchy has $O(N)$ splits, and there are $O(N)$ physical arcs and reservations. Occurrences at released vertices are negligible, since by \tref{Lemma}{lem:sp-wit} there is no release away from the exceptional set, and \tref{Lemma}{lem:sp-loss} bounds the expected number of the remaining failures of the exit test by $O(N)$.
\end{enumerate}
This exhausts the system: unconditional wiring has no further sink. Thus $\E N_{\rm stop}=O(N)$. With $k=J^3$ and \eqref{eq:sp-total-A}, the term $\mathcal A/k$ has expectation $O(N/J^2)$, and we obtain
\begin{equation}\label{eq:sp-total-R}
 \E R=\E\bigl[1+N_{\rm birth}+N_{\rm edit}+N_{\rm stop}+N_{\rm exc}+\mathcal A/k\bigr]=O(N).
\end{equation}

\paragraph{Cache and action work.}
There are only constantly many root calculations, path requests, independent point reads and tag operations per ordinary stop or small cycle report; a point read by a vacant-root query that requests no walk and makes no edit is one of them. Cache records other than the names of neighbors are made on demand for participants: a singleton can be started for each such endpoint, and a flag requires only constantly many new nodes at its admission. Keep one physical flag receiver per vertex, and generate the names in $O(N)$ total time. Each flag admission creates just one junction. Each artificial start, and the edits that remove it, cost one event. The disposal of a long receiving list is charged to the births of its entries. Since $R_f$ counts walks, births, edits, exceptional positions and independent point reads (\tref{Section}{sec:sp-entries-flags}), and all of them are bounded by a constant per stop, small report, flag admission or exceptional occurrence, \tref{Proposition}{prop:sp-events}, the bound on $\E N_{\rm stop}$ and \tref{Lemma}{lem:sp-wit} give for the flag-walk system
\begin{equation}\label{eq:sp-total-Rf}
 \E R_f=O(N).
\end{equation}
Every singleton read, directory insertion or import, check and packed operation occurs within a bounded number of such actions per stop or report. Hence \tref{Lemma}{lem:sp-pack} gives $O(Nz)$ expected work for these operations, including address recovery, which takes $O(\log h)=O(z)$ indirections by \tref{Lemma}{lem:sp-dir}; the costs of the ropes are added in \tref{Section}{sec:sp-total-proof}. The component lists and the construction of the hierarchy cost $O(Nz)$ by \tref{Lemma}{lem:sp-finalimpl}.

\subsection{\texorpdfstring{Proof of Theorem~\ref*{thm:main}}{Proof of Theorem 1.1}}\label{sec:sp-total-proof}

\paragraph{Private randomness.}
Fix the shift and all vertex names first. Every list or traversal order is realized by logical serials and the specified sequence operations. For example, the algorithm chooses a first offending leaf, or a test of maximum requirement with the first position in the stated order, and it uses fixed child orders that are unaffected by balancing. The digit buckets are processed by their digit keys and insertion lists, independently of the hash chains. Ties and the decision whether a guard passes never depend on the physical representation. This fixes the logical execution, including all depth histories, the pairing choices used in the analysis, and the numbers of queue operations. The two kinds of rope work and the rebuilding of the dictionaries use independent streams of fair bits, obtained from fresh independent random words. Conditioning on the shift, the names and the other streams leaves the coins of each stream independent, and a fresh rotation choice is uniform conditional on all earlier rotations.

\paragraph{Traversals.}
By \tref{Proposition}{prop:sp-trav}, applied to the main system and to the flag-walk system, the conditional expected time of the traversals and their edits is
\[
 O\bigl(Rz+(\mathcal A/k)z^3+R_fz\bigr).
\]
Averaging also over the shift and the names, by \eqref{eq:sp-total-A}, \eqref{eq:sp-total-R} and \eqref{eq:sp-total-Rf}, gives
\[
 O\bigl(Nz+NJz^3/k\bigr)=O\bigl(Nz+Nz^3/J^2\bigr)=O(Nz),
\]
because $k=J^3$ and $z\le J$.

\paragraph{Queues.}
The main forest causes $N_{\rm iss}=O(R+N)$ queue events, including initialization and offer edits: \tref{Proposition}{prop:sp-trav} bounds the representative issues and positive transfers by $O(R)$. Every positive nonroot call has at least one valid transfer, so its constant frame and directory costs are covered. Calls at level zero and unit steps cost $O(N)$ initializations in total. The further allowance of $O(z)$ per visited base seed or exported entry in \tref{Lemma}{lem:sp-queue} totals $O(Nz)$, since base seeds and exported individual entries number $O(N)$, by \eqref{eq:sp-partial} and settlement by return. Applying \tref{Lemma}{lem:sp-queue} conditionally on the logical execution and then averaging gives $O(Nz)$ expected time for the queues, including all auxiliary enumerations. At no point is a probability estimate for the shift conditioned on a search decision or on the size of a recursive call.

\paragraph{Allocation.}
On every execution the algorithm allocates no more words than its running time, counting a step for each allocated word, apart from the uninitialized array $\pi$ of the restriction below (\tref{Section}{sec:pre-model}). Dynamic arrays grow geometrically, large capacity bounds are used only numerically, and scratch space is reused; in particular, abandoned explorations of final regions reuse the same linear scratch, clearing only touched positions, and create no permanent records or fresh serials per visited vertex. These charges are included in the bounds above. Identifiers, birth numbers and serials have $O(\log n)$ bits after the reduction, as stated in \tref{Section}{sec:pre-model}, since $N\le2n^2$ and on every execution there are $O(NJ)$ seeds, at most $3k$ trace positions per seed and constantly many actions per trace, each action creates $J^{O(1)}$ nodes, and successful final regions create $O(Nz)$ records, so the number of created objects is at most $N\poly(J)$.

\paragraph{Termination and correctness.}
All searches terminate, also in the presence of rejected cache actions: a preparation consists of finitely many guarded walks, searches and edits, and a nonempty child either exhausts its cell or settles its quota. The selection and dictionary algorithms need no test of success probability and no unbounded retry, and every hash collision is resolved by exact comparison of keys. The only permissions that change the distance search are the checked reservation rule and the exact offer minima; the cache, the names, the hashing and the ropes never authorize a relaxation or a reservation. The seed bound $2M_iJ^{30}\le A_{i-1}$ of a child holds deterministically (\tref{Section}{sec:sp-queues-front}). Therefore \tref{Lemma}{lem:sp-bounded} proves that every settled value is the exact rank, for every outcome of the random words, and the root call settles all reachable physical vertices. Decoding by \tref{Lemma}{lem:pre-ranks}(c) at any copy of each input vertex gives its distance from $s$.

\paragraph{Running time on any input.}
The port reduction and the decoding take $O(m+n)$ time by \tref{Lemma}{lem:pre-ports}. The traversals, the queues, the cache and action work and the final regions take $O(Nz)$ expected time by the bounds above; this includes the scans of settlements and relaxations and the Dijkstra resolution of reserved sets, which are part of the search served by \tref{Lemma}{lem:sp-queue}. Since $N=O(m+n)$ and all constants are absolute, the expected time is $O((m+n)z)$ for every input. Below the cutoff $n_0$ of \tref{Section}{sec:pre-params}, Dijkstra's algorithm with direct minimum scans takes $O(n^2+m)=O(m+n)$ time, which is $O((m+n)z)$ since $z\ge2$. The constants do not depend on $w$: the shift needs $O(1)$ words since $\log U\le17w$, the recursion depth $h$ does not depend on $w$, the masks and parameters are computed in $\poly(\log n)$ operations that use $w$ only as an operand, the packed fields fit in $O(w)$ bits with absolute constants, and neither the splitting of \tref{Theorem}{thm:pre-split} nor the dynamic sets of \tref{Theorem}{thm:pre-sets} use a table whose size depends on $w$ (\tref{Section}{sec:pre-external}).

\paragraph{Restriction to the reachable vertices.}
The input vertices are $0,\dots,n-1$, with indexed outgoing lists (\tref{Section}{sec:pre-model}). The algorithm first finds the set $V'$ of vertices reachable from $s$ by a graph search from $s$, with a stack of discovered vertices whose lists remain to be scanned. To test whether a vertex has been discovered without initializing an array of $n$ words, it uses two arrays: an uninitialized array $\pi$ indexed by $0,\dots,n-1$, and an array $\lambda$ that lists the discovered vertices in the order of discovery, with a counter $n'$ of its length held in a logical word. The array $\lambda$ grows geometrically and is read only at positions below the current count $n'$. On discovery of $v$ the algorithm appends $v$ at the old count, that is, it sets $\lambda[n']=v$, stores the inverse $\pi[v]=n'$, and then increments $n'$, starting from $n'=0$. To test a vertex $v$, the algorithm reads $j=\pi[v]$ as an unsigned integer and first compares $j<n'$; only if this holds does it read $\lambda[j]$, and $v$ counts as discovered if and only if $\lambda[j]=v$. If $v$ was discovered, $\pi[v]$ was set then and neither entry was overwritten afterwards, so the test succeeds. If not, every position $j<n'$ of $\lambda$ has been written with a discovered vertex, so it does not hold $v$, and the test fails whatever value the unwritten word $\pi[v]$ holds. Each test takes constant time, each discovery takes constant amortized time by the geometric growth of $\lambda$, and $\lambda$ is never read at an unwritten position. Let $m'\le m$ be the number of arcs with tail in $V'$; their heads also lie in $V'$. Every scanned list belongs to a discovered vertex and is scanned once, and the list of $v$ is found from $v$ in constant time, so the search takes $O(n'+m')$ time. Every vertex of $V'$ other than $s$ is discovered along a scanned arc whose head it is, and different vertices have different discovering arcs, so
\[
 n'\le m'+1,
\]
and the search takes $O(1+m')$ time. Its result is $V'$ with the new names $\pi[v]\in\{0,\dots,n'-1\}$. In $O(1+m')$ further time the algorithm writes the indexed outgoing lists of the graph $G'$ on $V'$ with these $m'$ arcs, in the new names. No part of this reads a list of an undiscovered vertex, and no global count of the arcs or of the vertices is made.

Every walk in $G$ from $s$ consists of vertices of $V'$ and of arcs with tail in $V'$, so it is a walk in $G'$, and conversely. Hence the distance from $s$ to every $v\in V'$ is the same in $G$ and in $G'$. If $m'=0$, then $V'=\{s\}$, and the algorithm outputs the distance zero at $s$ and stops. Otherwise it applies the preceding sections to $G'$, with $n'$ vertices, $m'$ arcs and the source $\pi[s]=0$, and with $J$, $z$ and all parameters that depend on the number of vertices computed from $n'$; the absolute cutoff $n_0$ is not recomputed, and the fallback of \tref{Section}{sec:pre-model} is used if $n'<n_0$. This is an input as in \tref{Section}{sec:pre-model}, since $w\ge\max\{1,\lceil\log n\rceil\}\ge\max\{1,\lceil\log n'\rceil\}$, and nothing in those sections assumes that some vertex is unreachable. It outputs, for every $v\in V'$, the distance computed at $\pi[v]$, as a list of pairs indexed through $\lambda$.

\paragraph{Running time.}
The search and the construction of $G'$ take $O(1+m')$ time. If $m'=0$, nothing else is done, and the total time is constant; this includes every input with $m=0$, and also inputs whose arcs all have their tails outside $V'$. Otherwise $1\le m'\le m$ and $n'\le m'+1\le2m'$. Let $z'\le z$ be the value of $z$ for $G'$, computed with $n'\le n$. By the preceding paragraph on any input, the expected time on $G'$ is $O((m'+n')z')=O(m'z')=O(mz)$, and the output through $\lambda$ takes $O(n')$ time. Since $z=\Theta(\log\log\log n)$, the expected time is
\[
 O(1+m\log\log\log n)
\]
on every input, that is, $O(m\log\log\log n)$ for $m\ge1$ and constant for $m=0$, with constants that do not depend on $w$. This proves \tref{Theorem}{thm:main}.\hfill$\square$

\bodypart{Part II}{Arborescences}
\section{Ball Contractions in Rounds}\label{sec:ar-rounds}

This section proves the framework shared by the algorithms of \tref{Theorems}{thm:arb-det} and~\ref{thm:arb}: the preprocessing and the existence test, the partition into supernodes with its forest and dual invariant, the admissible balls of a phase, and the rounds of ball and cycle contractions (\tref{Lemma}{lem:ar-rounds}). It also proves the bound on the union--find structures (\tref{Lemma}{lem:ar-unionfind}) and fixes the representation of the arcs entering a supernode by sorted runs and clusters with offsets, which both algorithms use. The two algorithms differ only in how they find the admissible balls: \tref{Section}{sec:ar-det} does it with a deterministic queue and \tref{Sections}{sec:ar-implicit}--\ref{sec:ar-cost} with the recursive search of the shortest-path part. From the shortest-path part this section uses only the model (\tref{Section}{sec:pre-model}), the logical words (\tref{Section}{sec:pre-words}) and the dynamic sets of \tref{Theorem}{thm:pre-sets}. The contraction of tight arcs and the primal--dual argument are those of Edmonds~\cite{Edmonds67}; Tarjan~\cite{Tarjan77} describes an implementation that maintains the arcs entering contracted vertices. We prove the round rule and its implementation below.

\subsection{Preprocessing}\label{sec:ar-rounds-pre}

The input is a directed graph $G$ with $n\ge1$ vertices, $m$ arcs, a root $r$ and an integer cost $\kappa(e)\in(-2^{w-1},2^{w-1})$ on every arc $e$, given by indexed outgoing lists on the vertices $0,\dots,n-1$ as in \tref{Section}{sec:pre-model}, with loops and parallel arcs allowed. The required output is a minimum-cost spanning arborescence rooted at $r$, or the report that none exists. Both algorithms run on the machine of \tref{Theorem}{thm:main} with the conventions of \tref{Section}{sec:pre-model}: the input and the workspace are addressable, every integer we store has $O(w)$ bits and is held in a logical word of $\bar w$ bits (\tref{Section}{sec:pre-words}), and every allocated word is charged to running time, using lists, geometric growth of arrays and initialization on first use, apart from the one uninitialized array of the existence test below (\tref{Section}{sec:pre-model}). Only the algorithm of \tref{Theorem}{thm:arb} draws random words. Throughout, $J$ and $z$ are defined from the input $n$ as in \tref{Section}{sec:overview}.

\paragraph{Existence.}
A spanning arborescence rooted at $r$ exists if and only if every vertex is reachable from $r$: an arborescence contains a path from $r$ to every vertex, and conversely, if every vertex is reachable, the arcs by which a graph search from $r$ first discovers the vertices other than $r$ form a spanning arborescence. The algorithm runs a graph search from $r$ along outgoing arcs, with the two arrays $\pi$ and $\lambda$ and the counter $n'$ of the restriction to reachable vertices in \tref{Section}{sec:sp-total-proof}: $\pi$ is an uninitialized array of $n$ words, to test a vertex $v$, the algorithm reads $j=\pi[v]$ once, and $v$ counts as discovered if and only if $j<n'$ and $\lambda[j]=v$, where $\lambda[j]$ is read only after $j<n'$ has been checked; on discovery, $v$ is appended to $\lambda$ at the old count, its inverse is stored in $\pi[v]$, and the count is incremented. Only the lists of discovered vertices are read. Every discovered vertex other than $r$ is discovered along a scanned arc, and different vertices along different arcs, so $n'\le m'+1$, where $m'\le m$ is the number of arcs with tail among the discovered vertices; hence the search takes $O(1+m')=O(1+m)$ time. When the search ends, the algorithm compares $n'$ with the given $n$. If $n'<n$, some vertex is not reachable from $r$, and the algorithm reports that no spanning arborescence exists and stops. Otherwise every vertex is reachable from $r$, an arborescence exists, and
\[
 n=n'\le m+1 .
\]
In particular, all later steps of the preprocessing, which take $O(m+n)$ time, take $O(m+1)$ time.

\paragraph{Reduction.}
The algorithm deletes loops and arcs entering $r$, and among the arcs with the same ordered pair of ends it keeps one of least cost, with a pointer to it in the input. No arborescence contains a loop or an arc entering $r$, and replacing an arc of an arborescence by a parallel arc of no larger cost gives an arborescence of no larger cost; hence an optimum of the reduced graph is an optimum of the input. Reachability from $r$ is preserved, since a simple path uses no loop and no arc entering $r$, and every deleted parallel arc has a kept arc with the same ends. For the implementation, scan the outgoing list of every vertex $u$ and keep in an array indexed by heads the cheapest arc from $u$ seen so far for every head; after the scan of $u$ the touched entries are output and cleared. The same pass builds the entering lists. This takes $O(m+n)$ time. We number the remaining arcs; their number is
\[
 m_0\le n(n-1).
\]
In the rest of this part, an \emph{arc} is an arc of the reduced graph unless we say \emph{input arc}. If $n=1$ the answer is the empty arborescence. Below any of the absolute cutoffs $n_0$ on $n$ used in this part, the algorithm enumerates all sets of $n-1$ arcs of the reduced graph, tests the definition and keeps a cheapest arborescence; since $m_0\le n_0^2$, this takes $O(m+n)$ time with an absolute constant, including the reduction.

\paragraph{Reduced costs.}
Every vertex $v\ne r$ has an entering arc, since it is reachable from $r$. Let $\kappa_{\min}(v)$ be the least cost of an arc entering $v$, and define the \emph{reduced cost} of an arc $e$ with head $v$ by
\[
 \bar\kappa(e)=\kappa(e)-\kappa_{\min}(v)\in[0,2^w-2],
\]
where the upper bound is $(2^{w-1}-1)-(-2^{w-1}+1)$. Every arborescence contains exactly one arc entering each $v\ne r$, so its reduced cost differs from its cost by the constant $\sum_{v\ne r}\kappa_{\min}(v)$, and the two cost functions have the same optima. The difference is computed with signed arithmetic on logical words before it is stored. All lengths of the searches below are derived from $\bar\kappa$, never from a possibly negative input cost.

\subsection{Forest and Dual Invariant}\label{sec:ar-rounds-inv}

For a set $A$ of vertices, $\partial^-A$ denotes the set of arcs that enter $A$ from outside, that is, with head in $A$ and tail outside $A$. The algorithm keeps a partition of the vertices into \emph{supernodes}; $\sn(v)$ denotes the supernode containing $v$. The supernode of $r$ is always $\{r\}$. A supernode $x$ either has no parent or has a parent supernode and a \emph{chosen arc} $e_x\in\partial^-x$ whose tail lies in the parent. Followed from child to parent, these pointers form a forest of supernodes; the chosen arcs point from parent to child. The roots of the forest other than $\{r\}$ are \emph{active}. The algorithms store for a nonroot supernode $x$ only its chosen arc $e_x$: the parent of $x$ is the supernode that contains the tail of $e_x$, and it is found by a find in the partition of \tref{Section}{sec:ar-rounds-uf} whenever it is used. A contraction therefore changes no parent pointer of a supernode outside it.

For the analysis only, every nonempty set $A\subseteq V\setminus\{r\}$ has a dual value $y_A\ge0$, and the \emph{slack} of an arc $e$ is
\[
 \sigma(e)=\bar\kappa(e)-\sum_{A:\,e\in\partial^-A}y_A .
\]
An arc is \emph{tight} if its slack is zero. The algorithm maintains the following two properties.
\begin{enumerate}[label=(I\arabic*)]
\item All slacks are nonnegative, all chosen arcs are tight, and every set $A$ with $y_A>0$ lies inside one supernode.
\item For every supernode $x$ and every vertex $v\in x$, the supernode $x$ can be expanded into a spanning arborescence of $x$ rooted at $v$ that consists of tight arcs, and for every set $A\subseteq x$ with $y_A>0$ this arborescence contains exactly one arc of $\partial^-A$ if $v\notin A$ and none if $v\in A$.
\end{enumerate}
Initially every supernode is a single vertex, every vertex other than $r$ is an active root, and all duals are zero; then (I1) holds since $\sigma=\bar\kappa\ge0$, and (I2) holds trivially.

\paragraph{Optimality at the end.}
Suppose that no active root remains. Then every supernode other than $\{r\}$ has a parent, and the parent pointers lead from every supernode to $\{r\}$. Expand every supernode $x\ne\{r\}$ by (I2) at the head of its chosen arc $e_x$, and let $T$ be the union of the chosen arcs and of these expansions. Every vertex $v\ne r$ has exactly one entering arc in $T$: the chosen arc $e_x$ if $v$ is the head of $e_x$, and an arc of the expansion of $x=\sn(v)$ otherwise. Following the chosen arcs and the expansions from $r$ reaches every vertex, so $T$ is a spanning arborescence rooted at $r$. All its arcs are tight by (I1) and (I2). Let $A$ be a set with $y_A>0$, and let $x$ be the supernode containing it (I1). The arcs of $T$ with head in $A$ are arcs of the expansion of $x$ and possibly $e_x$; the arc $e_x$ enters $A$ exactly when its head lies in $A$, and by (I2) the expansion enters $A$ once if the head of $e_x$ is not in $A$ and not at all otherwise. So $T$ enters $A$ exactly once, and
\[
 \bar\kappa(T)=\sum_{e\in T}\sigma(e)+\sum_A y_A\,\lvert T\cap\partial^-A\rvert=\sum_A y_A .
\]
Every spanning arborescence $T'$ contains a path from $r$ into every nonempty set $A\subseteq V\setminus\{r\}$, hence an arc of $\partial^-A$, and the same identity with $\sigma\ge0$ gives $\bar\kappa(T')\ge\sum_Ay_A$. Thus $T$ is optimal, as in Edmonds' primal--dual argument~\cite{Edmonds67}.

\subsection{A Phase}\label{sec:ar-rounds-phase}

The algorithm works in rounds. At the start of a round, every active root $S$ is the root of a tree $\mathcal T_S$ of supernodes of the current forest. The trees of different active roots are disjoint, and none contains $\{r\}$. Each round has one \emph{phase} for every active root $S$, which contracts a ball of $\mathcal T_S$, and every supernode lies in exactly one round-start tree. The tree of $\{r\}$ has no phase, so every round-start tree has at most one phase per round.

\paragraph{The phase digraph.}
Let $S$ be an active root. The phase digraph $\Gamma_S$ has the supernodes of $\mathcal T_S$ as vertices. For every arc $e$ from a supernode $x$ of $\mathcal T_S$ into a supernode $u\ne x$ of $\mathcal T_S$, it has a \emph{reversed} arc from $u$ to $x$ of length $\sigma(e)$. Let $d_S(x)$ be the distance from $S$ to $x$ in $\Gamma_S$. The chosen arc $e_x$ of a nonroot supernode $x$ of $\mathcal T_S$ is tight, so $\Gamma_S$ has an arc of length zero from $x$ to its parent, and
\begin{equation}\label{eq:ar-rounds-parent}
 d_S(\operatorname{parent}(x))\le d_S(x).
\end{equation}
An arc whose head lies in a supernode $w$ of $\mathcal T_S$ and whose tail lies outside $\mathcal T_S$ is a \emph{terminal arc}. Let
\[
 t^*=\min\{\,d_S(w)+\sigma(e): e\text{ a terminal arc entering }w\,\},\qquad R_0=n2^w .
\]

\begin{observation}\label{obs:ar-rounds-tstar}
The value $t^*$ is finite and $t^*<R_0$.
\end{observation}

\begin{proof}
Since $S\ne\{r\}$ and every vertex is reachable from $r$, there is a path from $r$ to a vertex of $S$. Its first vertex $r$ lies outside $\mathcal T_S$. Let $e$ be the last arc of this path whose tail lies outside $\mathcal T_S$; it is a terminal arc entering some supernode $w$ of $\mathcal T_S$, and the part of the path after $e$ runs inside $\mathcal T_S$ from $w$ to $S$. Reversing this part and suppressing the arcs with both ends in one supernode gives a walk from $S$ to $w$ in $\Gamma_S$, so $d_S(w)$ is finite. The tree $\mathcal T_S$ has at most $n-1$ supernodes, so a shortest path from $S$ to $w$ in $\Gamma_S$ can be taken simple, with at most $n-2$ arcs, each of length $\sigma\le\bar\kappa\le2^w-2$. Adding $\sigma(e)\le2^w-2$ gives $t^*\le(n-1)(2^w-2)<R_0$.
\end{proof}

\begin{definition}[Admissible ball]\label{def:ar-ball}
An \emph{admissible ball} of $S$ consists of the following data.
\begin{enumerate}[label=(B\arabic*)]
\item A set $\mathcal B_S$ of supernodes of $\mathcal T_S$ that contains $S$, contains the parent of each of its members other than $S$, contains every $x$ with $d_S(x)<t^*$, and satisfies $d_S(x)\le t^*$ for all $x\in\mathcal B_S$.
\item A terminal arc $f$ entering a supernode $w_f\in\mathcal B_S$ with $d_S(w_f)+\sigma(f)=t^*$.
\item For each $x\in\mathcal B_S\setminus\{S\}$, an arc $\pi(x)$ from $x$ into a supernode $\operatorname{next}(x)\in\mathcal B_S$ with
\[
 d_S(x)=d_S(\operatorname{next}(x))+\sigma(\pi(x)),
\]
such that iterating $\operatorname{next}$ from every $x$ reaches $S$.
\end{enumerate}
\end{definition}

In (B3) the sequence $x,\operatorname{next}(x),\dots$ is a simple path ending at $S$: a repetition would make it cycle without reaching $S$. Along it $d_S$ is nonincreasing, since $\sigma\ge0$.

\tref{Algorithm}{alg:ar-round} lists the steps of a round; the proof of \tref{Lemma}{lem:ar-rounds} below describes each of them and its implementation. The admissible balls are found by the searches of \tref{Section}{sec:ar-det} or of \tref{Sections}{sec:ar-implicit}--\ref{sec:ar-cost}.

\begin{algorithm}[htbp]
\caption{One round of ball and cycle contractions}\label{alg:ar-round}
\begin{algorithmic}[1]
\For{every active root $S$}\Comment{the phase of $S$}
  \State find an admissible ball $\mathcal B_S$, $f$, $\operatorname{next}$, $\pi$ of $S$ and the distances $d_S$ on $\mathcal B_S$
  \State contract $\mathcal B_S$ into a new supernode $S'$ whose children are the members of $\mathcal B_S$
  \State save $f$ for $S'$\Comment{supernodes whose parent was in $\mathcal B_S$ now have parent $S'$}
\EndFor
\For{every new supernode $S'$}
  \State set $e_{S'}=f$\Comment{the parent of $S'$ is the supernode of the tail of $f$}
\EndFor
\State find the cycles of the projected pointers between the round-start trees
\State contract every cycle of supernodes into a new active root without a parent
\State save the projected pointers and unite the two ends of every projected pointer\Statex\hspace{\algorithmicindent}in the structure of the round-start trees (\tref{Section}{sec:ar-rounds-uf})
\end{algorithmic}
\end{algorithm}

\begin{lemma}[Rounds of balls and cycles]\label{lem:ar-rounds}
Suppose that in a round every active root $S$ is given an admissible ball together with the distances $d_S$ on it. Contracting every ball (one phase per active tree) and then contracting the cycles described in the proof preserves (I1) and (I2) and at least halves the number of active roots. A phase reduces the slack of every arc that enters a member $w\in\mathcal B_S$ from outside $\mathcal B_S$ by $t^*-d_S(w)$, and it does not change the slack of an arc whose head lies outside $\mathcal B_S$ or whose ends lie in one supernode. There are at most $1+\lfloor\log n\rfloor$ rounds, fewer than $2n$ phases and at most $3n$ contraction records, singleton balls included, and the numbers of children of all records sum to at most $4n$. Cycle detection and the final expansion take $O(n)$ work and $O(n)$ partition operations overall, not counting the structures that hold the entering arcs.
\end{lemma}

\begin{proof}
We first treat one ball, then the cycles of a round, then the counts and the implementation.

\emph{Contraction of a ball and the duals.} The phase contracts $\mathcal B_S$ into a new supernode $S'$ and saves $f$ as its chosen arc; the parent pointer of $S'$ is set at the end of the round. The members of $\mathcal B_S$ are the \emph{children} of $S'$. Supernodes of $\mathcal T_S$ outside $\mathcal B_S$ whose parent lies in $\mathcal B_S$ keep their chosen arcs, whose tails now lie in $S'$, so their parent is $S'$; no pointer changes. For the analysis, let $0=\tau_0<\tau_1<\dots<\tau_\alpha=t^*$ be the distinct values of $d_S$ on $\mathcal B_S$ together with $t^*$ (by (B1) all lie in $[0,t^*]$, and $d_S(S)=0$). For $0\le j<\alpha$ let
\[
 A^{(j)}=\bigcup\{\,w\in\mathcal B_S: d_S(w)\le\tau_j\,\}
\]
and increase $y_{A^{(j)}}$ by $\tau_{j+1}-\tau_j>0$. If $t^*=0$ then $\alpha=0$ and no dual changes. Every $A^{(j)}$ is nonempty, avoids $r$ and lies inside $S'$, so the last part of (I1) holds. An arc enters $A^{(j)}$ only if its head lies in a member $w$ with $d_S(w)\le\tau_j$ and its tail does not. We check every arc.
\begin{itemize}
\item An arc $e$ with head in a member $w$ and tail outside $\mathcal B_S$ enters exactly the sets $A^{(j)}$ with $\tau_j\ge d_S(w)$, so its slack falls by $\sum_{j:\,d_S(w)\le\tau_j<t^*}(\tau_{j+1}-\tau_j)=t^*-d_S(w)$. This is at most $\sigma(e)$: if the tail lies outside $\mathcal T_S$, then $e$ is terminal and $d_S(w)+\sigma(e)\ge t^*$ by the definition of $t^*$; if the tail lies in a supernode $x$ of $\mathcal T_S\setminus\mathcal B_S$, then $d_S(x)\ge t^*$ by (B1) and $d_S(x)\le d_S(w)+\sigma(e)$ by the reversed arc of $e$. In particular $f$ becomes tight by (B2).
\item An arc $e$ from a member $x$ into a different member $w$ enters exactly the $A^{(j)}$ with $d_S(w)\le\tau_j<d_S(x)$, so its slack falls by $\max(0,d_S(x)-d_S(w))\le\sigma(e)$, again by the reversed arc of $e$.
\item An arc with both ends in one member, or with head outside $\mathcal B_S$, enters no $A^{(j)}$ and keeps its slack.
\end{itemize}
So all slacks stay nonnegative. A chosen arc $e_x$ with $x,\operatorname{parent}(x)\in\mathcal B_S$ falls by $\max(0,d_S(\operatorname{parent}(x))-d_S(x))=0$ by \eqref{eq:ar-rounds-parent}, so it stays tight; every other chosen arc has its head outside $\mathcal B_S$ and keeps its slack. Hence (I1) holds after the phase.

\emph{Expansion of a ball.} Let $v\in S'$, and let $x_0$ be the child containing $v$. Take the path $x_0,\operatorname{next}(x_0),\dots,S$ of (B3) and the arcs $\pi(x)$ for its members $x\ne S$. Each $\pi(x)$ goes from $x$ into $\operatorname{next}(x)$, and its slack falls by $d_S(x)-d_S(\operatorname{next}(x))=\sigma(\pi(x))$, so it is now tight. For every child $x\ne S$ not on the path, take its old chosen arc $e_x$, which is tight as shown and has its tail in the parent of $x$, a member of $\mathcal B_S$ by (B1). Every child other than $x_0$ receives exactly one of these arcs: a path member $\operatorname{next}(x)$ receives $\pi(x)$ and an off-path child receives $e_x$. Every child is reached from $x_0$: an off-path child $x$ is reached from the first path member on its parent chain, which stays inside $\mathcal B_S$ and ends at $S$, and the path members are reached from $x_0$ along the $\pi$ arcs. So these arcs form an arborescence on the children rooted at $x_0$. Expanding $x_0$ at $v$ and every other child at the head of its arc, by (I2), gives a spanning arborescence of $S'$ rooted at $v$ whose arcs are tight.

We check the crossing counts. A new set $A^{(j)}$ is a union of children, so only arcs between children can enter it. An arc $e_x$ never does, since $x\in A^{(j)}$ implies $\operatorname{parent}(x)\in A^{(j)}$ by \eqref{eq:ar-rounds-parent}. Along the path $d_S$ is nonincreasing and $d_S(S)=0\le\tau_j$, so the path enters $A^{(j)}$ exactly once if $x_0\notin A^{(j)}$ and never if $x_0\in A^{(j)}$, that is, once if $v\notin A^{(j)}$ and never otherwise. An older set $A$ with $y_A>0$ lies inside one child $x$ by (I1). The arborescence enters $A$ through the arc between children that enters $x$, exactly when the head of that arc, which is the root of the expansion of $x$, lies in $A$, and by (I2) through the expansion of $x$ once if that root is not in $A$ and never otherwise. For $x\ne x_0$ this gives exactly one crossing, and $v\notin A$; for $x=x_0$ there is no arc between children entering $x_0$, and the expansion at $v$ gives the required count. Hence (I2) holds for $S'$, and it holds unchanged for every other supernode.

\emph{The cycles of a round.} The trees of a round are disjoint. The phase of $S$ changes only slacks of arcs with heads in $\mathcal B_S\subseteq\mathcal T_S$, and terminality is defined by membership in the round-start trees, so the phases of a round do not affect each other and can be analyzed with the data at the start of the round. After all phases, every new supernode $S'$ gets as parent the current supernode containing the tail of its arc $f$, with $e_{S'}=f$. Project these pointers onto the round-start trees: each active tree points to the tree that contains the tail of its $f$. Since $f$ is terminal, no tree points to itself, and the tree of $\{r\}$ has no outgoing pointer. Consider a cycle $\mathcal T_1\to\mathcal T_2\to\dots\to\mathcal T_\xi\to\mathcal T_1$ of this map, with $\xi\ge2$. The new root of $\mathcal T_j$ points to the supernode containing the tail of its arc $f$, which lies in $\mathcal T_{j+1}$. From there the parent pointers inside $\mathcal T_{j+1}$ reach the new root of $\mathcal T_{j+1}$: every parent chain of $\mathcal T_{j+1}$ led to its root, which lies in the ball, and the first ball member on the chain is now that new root. Concatenating these parent paths gives one cycle of supernodes. Conversely, every cycle of supernodes arises in this way, since pointers inside a tree lead to its root and so every cycle uses pointers of new roots. Every such cycle contains the new roots of at least two previously active trees. The algorithm contracts each cycle into a new active root without a parent and without changing slacks or duals. Property (I1) still holds, since the chosen arcs on the cycle become internal. For (I2), to expand at $v$, omit the cycle arc entering the child that contains $v$; the other chosen arcs of the cycle are tight and form a path through all children starting at that child, and the children are expanded as above. All arcs used are tight, the crossing counts for older sets follow as above, and no new dual set is needed. Afterwards the parent pointers form a forest. Its active roots are the contracted cycles, and each absorbs at least two old active roots, so their number is at most half the old one.

\emph{Counts.} Initially there are at most $n-1$ active roots, and every round at least halves their number, so there are at most $1+\lfloor\log n\rfloor$ rounds, and the number of phases is at most $(n-1)(1+1/2+1/4+\dots)<2n$. Each phase produces one ball record, singleton balls included. A contraction of $j$ children reduces the number of supernodes by $j-1$, and this number starts at $n$ and stays positive, so the values $j-1$ sum to at most $n-1$. Every cycle has $j\ge2$, so there are at most $n-1$ cycle records and at most $3n$ records in all. The numbers of children sum to $\sum(j-1)+(\text{number of records})\le(n-1)+3n<4n$.

\emph{Implementation.} To find the projected cycles, walk the projected pointers from every active tree not yet visited, marking the trees of the current walk; stop at the root tree, at a tree marked finished, or at a tree of the current walk. In the last case the cycle is exactly the suffix of the walk from the repeated tree. Then mark all trees of the walk finished. This takes time linear in the number of active trees of the round, $O(n)$ over all rounds. Only for a projected cycle does the algorithm walk along actual parents, each step being a find on the tail of a chosen arc, and every supernode met by such a walk becomes a child of the cycle record, so these walks are paid by the child count. For the final expansion, store with each record its list of children, their chosen arcs, the data of (B3) for a ball and the cycle arcs for a cycle. Number the input vertices, which are the leaves of the forest of records, in depth-first order of that forest. Then every record spans an interval of numbers, and a scan of its children finds the child containing a prescribed root. The path and off-path choices of a ball, or the choices of a cycle, take time linear in the length of the child list. Summing over all records gives $O(n)$ work, and the finds and unions used are $O(n)$ in number.
\end{proof}

\subsection{Partition Operations}\label{sec:ar-rounds-uf}

Both algorithms use two disjoint-set structures on the vertices. The first maintains the supernodes, with one union per child at every contraction, and stores at each representative a pointer to the current supernode object; the pointer is updated also when a singleton ball $\{S\}$ is replaced by a new supernode $S'$ with the same vertex set. This is one update per contraction. A find on the tail of $e_x$ gives the current parent of $x$, also after such a replacement, and each use of a parent is counted as a find where it occurs. The second maintains the round-start trees and is unchanged during a round; it answers whether the tail of an arc lies outside $\mathcal T_S$. At the end of a round the algorithm saves the projected pointers of the proof of \tref{Lemma}{lem:ar-rounds} and then unites the two ends of every projected pointer. These unions give exactly the new round-start trees, since contractions preserve weak connectivity, so no tree is ever relabeled. The method is the union--find method analyzed by Tarjan~\cite{Tarjan75}; we include the elementary estimate that we need.

\begin{lemma}[Union--find]\label{lem:ar-unionfind}
Consider a disjoint-set structure on $n$ elements with union by rank and full path compression. Every sequence of unions and finds with $n_{\rm find}$ finds, counting the finds performed by unions, takes $O(n_{\rm find}+nz)$ time.
\end{lemma}

\begin{proof}
Every element starts as a root of rank zero. A union links the root of smaller rank below the other root; in a tie, the winner's rank increases by one. A find compresses its path completely, making every element on it a child of the root. The rank of an element changes only while it is a root, so the rank of a nonroot is fixed; ranks strictly increase along parent pointers, and the rank of the parent of a fixed element never decreases.

By induction on $j$, a root that reaches rank $j$ has at least $2^j$ elements in its set: it reaches rank $j$ by a tie of two roots of rank $j-1$. The sets of elements that the roots have at the moments when they first reach rank $j$ are pairwise disjoint. Indeed, once an element belongs to the set of a root of rank at least $j$, its root always has rank at least $j$, since unions never lower the rank of the root; but a root that first reaches rank $j$ does so by uniting two sets whose roots have rank $j-1$. Hence at most $n/2^j$ elements ever reach rank $j$, and ranks never exceed $\lfloor\log n\rfloor$.

Group the ranks into the three ranges $[0,z)$, $[z,J)$ and $[J,\lfloor\log n\rfloor+1)$, some of which may be empty. The cost of a find is the number of edges on its path. Charge to the find its last edge and the at most two edges whose ends have ranks in different ranges; this is $O(1)$ per find. Every other edge leads from a nonroot $x$ to a nonroot parent $x'$ in the same range as $x$. Compression makes the root, of rank larger than that of $x'$, the new parent of $x$, so the rank of the parent of $x$ strictly increases, and it is still in the range of $x$ before the increase. Hence each element is charged at most as many times as the length of its range. Elements of rank at least $z$ have reached rank $z$, and elements of rank at least $J$ have reached rank $J$, so the remaining charges are at most
\[
 nz+\frac n{2^z}\,J+\frac n{2^J}\,(1+\log n)=O(nz),
\]
since $2^z\ge J$ and $2^J\ge\log(n+16)$. Each union costs $O(1)$ besides its finds. This bound holds for every sequence.
\end{proof}

\subsection{Shared Representation of Entering Arcs}\label{sec:ar-rounds-runs}

Both algorithms store the arcs entering a supernode as records in sorted arrays with lazy offsets. Keeping the entering arcs of a contracted vertex with a lazy offset and a disjoint-set structure goes back to Tarjan's implementation of Edmonds' algorithm~\cite{Tarjan77}; the runs and clusters below are our own.

\paragraph{Runs and clusters.}
A \emph{run} $\varphi$ is an array of records sorted by their \emph{base values} $\kappa_{\rm b}(e)$, with a head index; the records at and after the head index are the \emph{undeleted} records of the run, and the record at the head index is its \emph{head}. Initially $\kappa_{\rm b}(e)=\bar\kappa(e)$. A \emph{cluster} $Y$ holds nonempty runs. Every cluster has an offset $o_Y$ and every run an offset $o_\varphi$, and the \emph{nominal value} of a record $e$ in run $\varphi$ of cluster $Y$ is
\[
 \nu(e)=\kappa_{\rm b}(e)-o_\varphi-o_Y .
\]
The representation maintains the following: every arc that enters a current supernode from outside is undeleted exactly once, in a cluster of that supernode, with $\nu(e)=\sigma(e)$. Records of arcs inside a supernode may remain or be absent. In the randomized algorithm a flat block of records (\tref{Section}{sec:ar-implicit}) is treated as one run with a single offset. A run moves from cluster $Y$ to cluster $Y'$ by adding $o_Y-o_{Y'}$ to $o_\varphi$, which preserves all nominal values. An increase of the offset of a whole cluster changes only $o_Y$. Each container keeps a count of its records, records point to their run and position, and runs to their cluster. A supernode keeps its clusters in lists. A cluster does not keep a permanent pointer to its supernode, since such pointers would have to be updated at contractions: the deterministic algorithm records the supernode of a cluster when it opens the cluster (\tref{Section}{sec:ar-det-search}), and the randomized algorithm updates it per container at every contraction (\tref{Lemma}{lem:ar-maint}).

\paragraph{Minimum of a cluster.}
The heads of the runs of a cluster are kept in a dynamic set of \tref{Theorem}{thm:pre-sets} with keys
\[
 \bigl(\kappa_{\rm b}(e)-o_\varphi+\Omega,\ \operatorname{index}(e)\bigr),\qquad \Omega=(\lfloor\log n\rfloor+2)R_0 ,
\]
where the pair is concatenated with a fixed suffix field large enough for an arc number. The first component equals $\nu(e)+o_Y+\Omega$, and $o_Y$ is common to the cluster, so the order of the heads is the order of their nominal values. Each run is sorted by base value and has one run offset, so its head has the least nominal value in the run, and the least key in the set gives a record of least nominal value in the cluster. A tie break by index among all undeleted records is not needed. Changing the head of a run is one deletion and one insertion, in constant time. All these sets have $O((\log n)^2)$ elements, which is $\bar w^{O(1)}$, so \tref{Theorem}{thm:pre-sets} applies directly with constant time per operation. A list of this size is also sorted in linear time by inserting the tagged values into such a set and removing minima one by one.

\paragraph{Offsets.}
All offsets start at zero. A supernode lies in exactly one round-start tree, the tree has at most one phase per round, and the members of the ball of that phase are contracted at its end. Hence a ball adds less than $R_0$ (namely $t^*-d_S(w)\le t^*<R_0$, by \tref{Observation}{obs:ar-rounds-tstar}) at most once per round to any surviving container and to the total offset of any surviving record. Cycle contractions need no increase. When a list is rewritten flat (\tref{Section}{sec:ar-implicit}), its offsets are reset to zero and the current nominal values, which are nonnegative, become the base values. With at most $1+\lfloor\log n\rfloor$ rounds, cluster offsets and total offsets $o_\varphi+o_Y$ lie in $[0,\Omega)$, and run offsets satisfy $\lvert o_\varphi\rvert<\Omega$. Since total offsets are nonnegative, $\nu(e)\le\kappa_{\rm b}(e)$, and every base value is at most $2^w-2$. The keys above are therefore positive, as $\nu(e)>-\Omega$, and below $R_0+2\Omega$, so the keys, the distances and the phase counters fit in logical words. The offsets realize the slack changes of \tref{Lemma}{lem:ar-rounds} for the arcs entering ball members from outside; the algorithms never sort the distances $\tau_i$ and never store the duals.

\section{The Deterministic Algorithm}\label{sec:ar-det}

This section proves \tref{Theorem}{thm:arb-det}. By \tref{Lemma}{lem:ar-rounds} it suffices to find an admissible ball (\tref{Definition}{def:ar-ball}) for every phase, within a total time of $O(m+nJ)$ over all phases. The search for a ball is Dijkstra's algorithm on $\Gamma_S$, run with one priority queue for all phases. Its items are supernodes and clusters of entering arcs, and the deletion of a cluster from the queue exposes a chunk of up to $J$ arcs at once, so that over all phases the queue performs $O(n+m_0/J)$ deletions and $O(m_0+nJ)$ other operations. \tref{Section}{sec:ar-det-queue} states the bounds of the queue (\tref{Theorem}{lem:ar-decrease}), which is Thorup's queue~\cite{Thorup04} with its directory implemented by \tref{Theorem}{thm:pre-sets} and its splitting derived from \tref{Theorem}{thm:pre-split}. \tref{Section}{sec:ar-det-clusters} groups the arcs into clusters, \tref{Section}{sec:ar-det-search} describes the search and proves that it yields an admissible ball (\tref{Lemma}{lem:ar-chunk}), and \tref{Section}{sec:ar-det-cost} adds up the cost. The section uses the representation of \tref{Section}{sec:ar-rounds-runs} and the union--find bound of \tref{Lemma}{lem:ar-unionfind}. No random words are used.

\subsection{The Priority Queue}\label{sec:ar-det-queue}

The search needs a priority queue with constant-time insertion, decrease and minimum query and deletion in time $O(J)$, used in a nonmonotone way: after a deletion, keys smaller than the deleted one may be inserted. We use the amortized version of Thorup's queue~\cite[Section~3 and Theorem~5]{Thorup04}, which has these bounds. We replace one component of the queue, which relies on precomputed tables, by a dynamic set of \tref{Theorem}{thm:pre-sets}, and we derive the splitting that it uses from \tref{Theorem}{thm:pre-split}. The rest of this subsection checks that the queue with these changes has the bounds of \tref{Theorem}{lem:ar-decrease} and allows nonmonotone use; a reader who accepts \tref{Theorem}{lem:ar-decrease} can proceed to \tref{Section}{sec:ar-det-clusters}.

\begin{theorem}[Thorup~{\cite[Theorem~5]{Thorup04}}, with the directory of {\tref{Theorem}{thm:pre-sets}}]\label{lem:ar-decrease}
Fix a bound $n_{\rm pop}\ge1$, polynomial in $n$, on the population of an initially empty queue. Ties between keys are broken by a permanent item number of $O(\log n)$ bits, appended as the lowest field, and every key with its item number is a logical word with highest bit zero; the population counts every item present, including items that are never deleted. With the operations of \tref{Section}{sec:pre-words}, every sequence of $n_{\rm ins}$ insertions and decreases, $n_{\rm del}$ deletions and $n_{\rm qry}$ minimum or emptiness queries takes deterministic total time
\[
 O(\poly(\log n)+n_{\rm ins}+n_{\rm qry}+J\,n_{\rm del}),
\]
where the polynomial has a fixed degree. There is no lower bound on the keys inserted after a deletion.
\end{theorem}

\paragraph{The cited bounds.}
Thorup's amortized queue~\cite[Theorem~5]{Thorup04} with capacity $n_{\rm pop}$ supports insertion, decrease and find-min in constant amortized time and deletion in $O(1+\log\log(n_{\rm pop}+2))$ amortized time, which is $O(J)$ since $n_{\rm pop}$ is polynomial in $n$. Its amortization charges every restructuring of a level to the updates made since the previous restructuring of that level, \cite[Section~3.3.1]{Thorup04}, so it bounds the total time of every sequence of operations that starts from the empty queue. The construction does not assume that the minimum is nondecreasing: a key inserted or decreased below the first local splitter of the lowest level, the min-splitter, bypasses the buffer and goes directly into the \emph{min-set}, the first local set of that level, which always contains the minimum and is also kept in a Fibonacci heap~\cite[Sections~3 and~3.2]{Thorup04}. Only the reduction of~\cite[Lemma~3]{Thorup04} for universes smaller than the capacity treats a monotone case separately; we use neither this reduction nor the worst-case version of~\cite[Section~4]{Thorup04}. An emptiness query reads a counter of the population.

\paragraph{The directory.}
The queue keeps $O(1+\log\log(n_{\rm pop}+2))$ levels, separated by \emph{level splitters} $0=s_0<s_1<\dots$, and it routes every key to its level by a \emph{directory}, which reports for a key $x$ the level $i$ with $s_i\le x<s_{i+1}$ in constant time, where $s_{c+1}=+\infty$ for the last finite splitter $s_c$, and allows a level splitter to be changed, or a last level splitter to be added or removed, in constant amortized time~\cite[Section~3]{Thorup04}. Thorup implements the directory by an atomic heap of Fredman and Willard~\cite{FredmanW94}, which relies on precomputed tables. We implement it by a dynamic set of \tref{Theorem}{thm:pre-sets} that holds the level splitters. The level of $x$ is the number of finite splitters at most $x$ minus one, that is, the rank of $x+1$ minus one; this gives $s_i\le x<s_{i+1}$ also when $x$ equals a splitter and when $x=0$, and since the highest bit of $x$ is zero, $x+1$ is a logical word. A change of a splitter is a deletion and an insertion, the level pointers are kept in an array in the order of the splitters, and the construction keeps the splitters ordered by level, which is all that the rank needs. The set has $O(1+\log\log(n_{\rm pop}+2))=O(J)$ elements, so each of these operations takes constant time in the worst case. Thorup's analysis uses the directory only through this interface, so it applies unchanged. Thorup also shows how to avoid the atomic heap by a buffer of directory updates that is split over the level splitters~\cite[Section~5.1]{Thorup04}; we use the dynamic set instead, since it reports the level of a key at once and needs no argument about level splitters that change while updates wait in that buffer.

\paragraph{Splitting.}
To \emph{split} a multiset $X$ over sorted splitters $y_1<\dots<y_k$ means to partition $X$ into sets $X_0,\dots,X_k$, some of which may be empty, such that $\max X_{i-1}<y_i\le\min X_i$ for $i=1,\dots,k$, with $\max\emptyset=-\infty$ and $\min\emptyset=+\infty$. An empty buffer is split by returning at once. Thorup uses a splitting lemma of Han and Thorup~\cite{HanT02}, stated as~\cite[Lemma~4]{Thorup04}: $X$ can be split over $\lvert X\rvert^{1-\epsilon}$ splitters in linear time, for any constant $\epsilon>0$. He applies it to the buffer of a level $i$, which holds at most $b_i^{1/2}$ \emph{update keys}, that is, keys to be inserted into or deleted from the local sets of the level, over the $O(b_i^{1/3})$ local splitters of the level, where $b_i$ is the size parameter of the level. The size parameters $b_i$ and the constant $A_{\min}$ below are local to this subsection; they are unrelated to the cutoff $n_0$ and the seed bounds $A_i$ of \tref{Section}{sec:pre-params}. After the split every update is applied to its local set, and he charges $O(b_i^{1/2})$ time to every such splitting, also when a buffer is emptied before it is full~\cite[Sections~3.2 and~3.3]{Thorup04}. We obtain these bounds from \tref{Theorem}{thm:pre-split}, by the argument in the proof of~\cite[Lemma~13]{HanT02}.

The update keys of a buffer need not be distinct: an item can be inserted and deleted again, for instance at a decrease, before the buffer is emptied, and both updates carry its key and item number. For a split we therefore tag every update key by its position in the buffer, a positive integer of $O(\log n)$ bits, as a new lowest field below the item number, and we extend every splitter by a zero field. The tagged keys are held in temporary logical words of a constant factor more bits (\tref{Section}{sec:pre-words}), to which \tref{Theorem}{thm:pre-split} applies as well; the condition on the highest bit concerns the key with its item number, which is what the directory and the value $+\infty$ below need. The tagged keys are pairwise distinct, and a tagged key $(x,q)$ with $q\ge1$ is at least a tagged splitter $(y,0)$ exactly when $x\ge y$; so a split of the tagged keys gives a split of the update keys. The tag also locates each update: the split writes the index of the set of every tagged key at its position in the buffer, and the updates are then applied in buffer order with the tags removed, so that an insertion and a later deletion of the same item are applied in this order. This adds $O(\lvert X\rvert)$ time.

Let $X$ now be a set of $s$ distinct tagged keys. Applying \tref{Theorem}{thm:pre-split} to $X$ and again to each part takes $O(s)$ time and gives ordered parts of size at most $s^{1/4}$. Record the minimum and the maximum of every part, and merge the sequence of parts with the splitters in $O(s+k)$ time. A part with no splitter $y$ such that its minimum is less than $y$ and its maximum is at least $y$ lies in a single set $X_i$. The ranges of the parts are disjoint, so every splitter satisfies this for at most one part, and at most $k$ parts contain a splitter in this sense; each of them is sorted by comparisons and merged with the splitters in its range. The total time is
\[
 O\bigl(s+k+ks^{1/4}\log(2+s)\bigr).
\]
For $s\le b_i^{1/2}$ and $k=O(b_i^{1/3})$ this is $O(b_i^{1/2})$, since $b_i^{1/3}b_i^{1/8}\log b_i=O(b_i^{1/2})$, and for $k=O(s^{2/3})$ it is $O(s)$.

\paragraph{The remaining components.}
Apart from the directory and the splitting, Thorup's structure consists of lists, buckets, counters, comparisons, median finding by linear selection~\cite{BlumFPRT73} and a Fibonacci heap~\cite{FredmanT87} on the min-set, and a dynamic set of \tref{Theorem}{thm:pre-sets} for the directory. The remark of~\cite[Section~5.1]{Thorup04} that multiplication then occurs only inside the splitting refers to Thorup's buffered directory; our directory uses multiplication, which our model provides (\tref{Section}{sec:pre-external}). Thorup makes the keys distinct by a suffix and reserves the value $+\infty$~\cite[Section~3]{Thorup04}. Our keys are logical words that are already distinct by their item numbers and have highest bit zero, and the all-ones logical word serves as $+\infty$; every operation on keys is an operation of \tref{Section}{sec:pre-words}. Thorup's construction has a parameter $A$, the size parameter of the lowest level, and handles a changing number of keys either by rebuilding or with an absolute constant $A_{\min}$, chosen sufficiently large, as a lower bound for $A$~\cite[Section~3.3.2]{Thorup04}. Since our capacity is known in advance, we set $A=\max\bigl(A_{\min},\hsb(n_{\rm pop})+1\bigr)=\Theta(1+\log n_{\rm pop})$ when the queue is created and never rebuild; in our application $n_{\rm pop}$ is polynomial in $n$ and at least $n$, so $A=\Theta(\log n)$ there. The size parameters $b_{i+1}=\lfloor b_i^{5/4}\rfloor$, starting from $b_0=A$, and the thresholds $\lfloor b_i^{1/2}\rfloor$ and $\lfloor b_i^{2/3}\rfloor$ of the $O(J)$ levels are computed once by integer powers and integer binary searches in $\poly(\log n)$ operations. The rounding is controlled locally: since $b_i\ge A\ge A_{\min}$,
\[
 \frac{b_{i+1}}{b_i^{5/4}}=1+O\bigl(b_i^{-5/4}\bigr),\qquad\frac{\lfloor b_i^{1/2}\rfloor}{b_i^{1/2}}=1+O\bigl(b_i^{-1/2}\bigr),\qquad\frac{\lfloor b_i^{2/3}\rfloor}{b_i^{2/3}}=1+O\bigl(b_i^{-2/3}\bigr),
\]
with absolute constants, and we choose $A_{\min}$ so large that these factors preserve the slack in each of Thorup's local size inequalities. This uses no bound on the size of the graph, and it holds also for small capacities $n_{\rm pop}$. This computation is the setup in the bound of \tref{Theorem}{lem:ar-decrease}.

\subsection{Clusters, Merging and the Potential}\label{sec:ar-det-clusters}

Let
\[
 \ell_{\rm cl}=2J\lceil\log n\rceil .
\]
After preprocessing, the entering list of every vertex is cut into groups of $\ell_{\rm cl}$ arcs and a possible remainder, and each group is sorted as in \tref{Section}{sec:ar-rounds-runs}, in linear time. Each group becomes a separate cluster with one run. A cluster is \emph{full} as soon as its size is at least $\ell_{\rm cl}/2$, at birth or later, and it stays full until it is discarded, even if it shrinks. Otherwise it is \emph{small}. Every supernode has a list of full clusters and at most one small cluster; initially only the remainder of a vertex can be small.

\paragraph{Merging.}
At a contraction, the lists of full clusters of the children are concatenated; the clusters themselves are not touched, since a cluster has no pointer to its supernode and its owner is recorded only when it is opened (\tref{Section}{sec:ar-det-search}). The small clusters of the children are merged one at a time into an accumulator: two small clusters are merged by moving the runs of the one with fewer runs into the other, rebasing as in \tref{Section}{sec:ar-rounds-runs}. When the accumulator reaches size $\ell_{\rm cl}/2$, it is output as a full cluster, and a new accumulator is started. Two small clusters have fewer than $\ell_{\rm cl}/2$ records each, so all sizes stay at most $\ell_{\rm cl}$.

At most $2m_0/\ell_{\rm cl}$ clusters ever become full. Indeed, the records of a full cluster never move to another cluster, so the sets of records of the clusters at the moments when they become full are disjoint, and each has at least $\ell_{\rm cl}/2$ of the $m_0$ records.

Only runs of small clusters move. New small clusters arise only at initialization, with one run each, so at most $n$ runs ever move. Between phases, consider the potential
\[
 \sum_\varphi\log\frac{\ell_{\rm cl}}{l_\varphi},
\]
over all runs $\varphi$ of small clusters, where $l_\varphi$ is the number of runs of the cluster of $\varphi$; every term is nonnegative since $l_\varphi\le\ell_{\rm cl}$. A move of a run from a cluster with $a$ runs into one with $b\ge a$ runs lowers its term from $\log(\ell_{\rm cl}/a)$ to $\log(\ell_{\rm cl}/(a+b))\le\log(\ell_{\rm cl}/a)-1$, and the other terms do not increase. A cluster that becomes full removes its terms. When a whole run is lost permanently from a cluster with $l\ge2$ runs, the terms of the other $l-1$ runs increase by $(l-1)\log(l/(l-1))<\log e<2$; with $l=1$ there is no increase. Every run is lost at most once. The initial potential is at most $n\log\ell_{\rm cl}$, so the total number of moves is at most $n\log\ell_{\rm cl}+2n=O(nJ)$.

\subsection{The Single Queue and the Search}\label{sec:ar-det-search}

\paragraph{The queue across phases.}
The algorithm uses \tref{Theorem}{lem:ar-decrease} once, with $n_{\rm pop}=6n^2$. An item is a supernode or a cluster. Every object ever created gets a distinct index, and an object in the queue keeps its handle. There are at most $4n$ supernodes ($n$ initial ones and at most $3n$ records, by \tref{Lemma}{lem:ar-rounds}) and at most $m_0/\ell_{\rm cl}+n$ clusters, since a merge keeps one of the two clusters as the surviving object. Every object has at most one entry in the queue at a time, stale or current, since a put of an object that is in the queue is a decrease. Hence the population is at most $4n+m_0/\ell_{\rm cl}+n\le n^2+5n\le6n^2$, using $m_0\le n(n-1)$.

The phases are numbered $p=1,2,\dots$; by \tref{Lemma}{lem:ar-rounds} there are fewer than $2n$ of them. Phase $p$ uses the base
\[
 \Pi_p=(2n-p)R_0\ge0 .
\]
To \emph{put} an item at a value $x\in[0,R_0)$ in phase $p$, the algorithm inserts it with key $\Pi_p+x$ if it is not in the queue, and otherwise decreases its key to $\Pi_p+x$ if that is smaller. Every key of an earlier phase $p'<p$ is at least $\Pi_{p'}\ge\Pi_p+R_0$, so the keys of a phase precede all keys of earlier phases, and the first put of an object with an entry left from an earlier phase is a valid decrease. Such stale entries may stay in the queue forever. Keys, with the index suffix, have $O(w)$ bits, so the highest bit of their logical words is zero. This use of the queue is nonmonotone.

\paragraph{The search of a phase.}
Consider the phase $p$ of an active root $S$. The supernodes of $\mathcal T_S$ have tentative labels $l$, initially $+\infty$, settlement bits and predecessor arcs, all initialized lazily by the phase number. A candidate value $t$ starts at $R_0$, and the algorithm saves the terminal arc of every strict improvement of $t$. To \emph{settle} a supernode $w$, mark it settled and \emph{open} all its clusters: record $w$ as their owner, give each an empty latest chunk, and put each nonempty cluster $Y$ at the value
\begin{equation}\label{eq:ar-det-put}
 l(w)+\max\Bigl(0,\min_{e\in Y}\nu(e)\Bigr),
\end{equation}
where the minimum is over the undeleted records of $Y$. The clipping at zero allows for the negative nominal values that old records of internal arcs may have. The search sets $l(S)=0$ and settles $S$ directly. Then, as long as the queue has a minimum whose primary field is strictly below $\Pi_p+t$, it deletes that minimum and processes it as in \tref{Algorithm}{alg:ar-det-search}. If the minimum is a supernode, it is settled. If it is a cluster $Y$ with owner $w$, the search clears its latest chunk and extracts up to $J$ records, stopping only after $J$ records or when $Y$ is exhausted; each time, it takes a head of least nominal value and advances its run. These records, saved in order together with their runs, form the new \emph{latest chunk} of $Y$. An extracted record $e$ whose tail lies in $w$ is ignored; otherwise its value is $l(w)+\nu(e)$, and it is used as in \tref{lines}{alg:ar-det-search-term}--\ref{alg:ar-det-search-label}. Every supernode touched for the first time in the phase is listed once.

\begin{algorithm}[htbp]
\caption{The search of phase $p$ for the active root $S$}\label{alg:ar-det-search}
\begin{algorithmic}[1]
\State $t\gets R_0$; $l(S)\gets0$; settle $S$
\While{the queue has a minimum whose primary field is strictly below $\Pi_p+t$}
  \State delete that minimum
  \If{it is a supernode}
    \State settle it
  \Else\Comment{a cluster $Y$ with owner $w$}
    \State clear the latest chunk of $Y$
    \While{fewer than $J$ records have been extracted and $Y$ is not exhausted}
      \State extract a head $e$ of least nominal value in $Y$ and advance its run
      \State append $e$, with its run, to the latest chunk of $Y$
    \EndWhile
    \For{each record $e$ of the latest chunk of $Y$}
      \State $x\gets$ the supernode of the tail of $e$
      \If{$x\ne w$}
        \If{the tail of $e$ lies outside $\mathcal T_S$}\label{alg:ar-det-search-term}
          \If{$l(w)+\nu(e)<t$}
            \State $t\gets l(w)+\nu(e)$; save the terminal arc $e$
          \EndIf
        \ElsIf{$x$ is unsettled and $l(w)+\nu(e)<l(x)$}
          \State $l(x)\gets l(w)+\nu(e)$; save $e$ as the predecessor arc of $x$; put $x$ at $l(x)$\label{alg:ar-det-search-label}
        \EndIf
      \EndIf
    \EndFor
    \If{$Y$ is nonempty}
      \State put $Y$ at the value \eqref{eq:ar-det-put}
    \EndIf
  \EndIf
\EndWhile
\end{algorithmic}
\end{algorithm}
The supernode of a tail is a find in the first structure of \tref{Section}{sec:ar-rounds-uf}, and the test whether it lies outside $\mathcal T_S$ is a find in the second.

During the search no offset changes. A record $e$ with tail supernode $x\ne w$ enters $w$ from outside, so $\nu(e)=\sigma(e)\in[0,2^w-2]$; every nominal value is at most $2^w-2$, since total offsets are nonnegative (\tref{Section}{sec:ar-rounds-runs}). A finite label arises along a chain of distinct supernodes settled earlier, ending at the owner of the last record, each step costing at most $2^w-1$. The tree $\mathcal T_S$ has at most $n-1$ supernodes, so even one further step, a clipped cluster minimum or a terminal arc, gives a value at most $(n-1)(2^w-1)<R_0$. All put values therefore lie in $[0,R_0)$. The current entries of the phase are exactly the unsettled supernodes with finite labels and the nonempty open clusters, at the values stated, since a cluster is opened once in a phase, when its owner is settled, and is put again only after its deletion. Stale entries of earlier phases have keys at least $\Pi_p+R_0\ge\Pi_p+t$ and never pass the stopping test.

\begin{lemma}[Stopping and restoration]\label{lem:ar-chunk}
The search stops with $t=t^*$. The settled supernodes have exact labels, $l(x)=d_S(x)$, and include every $x$ with $d_S(x)<t^*$. The settled supernodes and the touched supernodes with $l\le t$, closed under parents, form an admissible ball, with the saved terminal arc as $f$. Of the records extracted in the phase, only those of the latest chunk of each opened cluster can belong to arcs that are still external after the contraction of this ball.
\end{lemma}

\begin{proof}
\emph{Labels are upper bounds.} Every finite label is the length of a walk in $\Gamma_S$: it is $l(w)+\sigma(e)$ for a record $e$ from $x$ into a settled $w$, and $\Gamma_S$ has an arc from $w$ to $x$ of length $\sigma(e)$. By induction $l(x)\ge d_S(x)$ for every $x$. In the same way, $t$ is $R_0>t^*$ or $l(w)+\sigma(e)\ge t^*$ for a terminal arc $e$ into $w$, so always $t\ge t^*$.

\emph{A lower bound on the queue.} Suppose that all settlements so far are exact, and let $x$ be an unsettled supernode of $\mathcal T_S$ with $d_S(x)<\infty$. Take a shortest path from $S$ to $x$ in $\Gamma_S$, and its first arc from a settled supernode $w$ to an unsettled supernode $y$; it comes from a record $e$ from $y$ into $w$ with $d_S(y)=d_S(w)+\sigma(e)\le d_S(x)$. At the start of the phase, $e$ is undeleted in a cluster $Y$ of $w$ with $\nu(e)=\sigma(e)$. If $e$ has not been extracted, then $Y$ is in the queue at a value at most $l(w)+\max(0,\nu(e))=d_S(w)+\sigma(e)=d_S(y)$. If $e$ has been extracted, then at that moment $y$, which was unsettled, received a label at most $l(w)+\sigma(e)=d_S(y)$, and $y$ is in the queue at its label. In both cases the queue holds a value at most $d_S(x)$.

\emph{Exactness.} When a supernode $x$ is deleted for settlement, the value deleted is the least in the queue, so by the lower bound $l(x)\le d_S(x)$, and hence $l(x)=d_S(x)$. By induction all settlements are exact.

\emph{The candidate.} Let $e^*$ be a terminal arc entering $w^*$ with $d_S(w^*)+\sigma(e^*)=t^*$. If $w^*$ is unsettled, the lower bound gives a queue value at most $d_S(w^*)\le t^*$. If $w^*$ is settled and $e^*$ has not been extracted, the cluster holding $e^*$ is in the queue at a value at most $d_S(w^*)+\sigma(e^*)=t^*$. Once $e^*$ is extracted, $t\le t^*$, so $t=t^*$. Hence, while $t>t^*$, a value at most $t^*$, below $t$, prevents stopping; after $t=t^*$ only values below $t^*$ are deleted. So every deleted value is at most $t^*$, and the search stops only with $t=t^*$. It stops, since every deletion settles a new supernode or extracts at least one record not extracted before in the phase. At the end, an unsettled $x$ with $d_S(x)<t^*$ would give a queue value at most $d_S(x)<t$ by the lower bound, so every such $x$ is settled.

\emph{The ball.} An unsettled supernode $x$ included by its label has $t^*\le d_S(x)\le l(x)\le t=t^*$, so $d_S(x)=l(x)=t^*$. For every included $x\ne S$ that has a predecessor arc $e$, saved into its owner $w$, let $\pi(x)=e$ and $\operatorname{next}(x)=w$; then $w$ was settled at the update, and $l(x)=l(w)+\sigma(e)=d_S(w)+\sigma(e)$ with $l(x)=d_S(x)$, as required by (B3). Settled supernodes other than $S$ also have predecessor arcs, into owners settled before them. The saved terminal arc $f$ enters a settled owner $w_f$ with $d_S(w_f)+\sigma(f)=t=t^*$, which is (B2). Now close the set under parents, processing a growing list once. If $x$ is included and its parent $\hat x$ is not, then $\hat x$ is not settled, so $d_S(\hat x)\ge t^*$, and \eqref{eq:ar-rounds-parent} gives $t^*\le d_S(\hat x)\le d_S(x)\le t^*$. Add $\hat x$ with $\operatorname{next}(\hat x)=x$ and $\pi(\hat x)=e_x$, which is tight, so that $d_S(\hat x)=d_S(x)+\sigma(e_x)$. The pointers $\operatorname{next}$ lead from parent-closure additions to earlier additions or to supernodes included by label, from those to settled supernodes, and among settled supernodes to ones settled earlier, so iterating $\operatorname{next}$ reaches $S$. The set contains $S$, every $x$ with $d_S(x)<t^*$, only supernodes with $d_S\le t^*$, and is closed under parents. So (B1)--(B3) hold.

\emph{Records of earlier chunks.} Suppose that a cluster $Y$ with owner $w$ is deleted again in the phase. The up to $J$ records extracted at its preceding deletion have nominal values at most the least nominal value of the records remaining in $Y$, since the runs are sorted and the offsets do not change, and hence at most the next deletion value of $Y$ minus $l(w)$. So an external record $e$ among them has value $l(w)+\nu(e)$ at most the next deletion value, which is at most $t^*$. It is not terminal: at its extraction $t$ would have become at most $l(w)+\nu(e)$, and the next deletion of $Y$ would not have passed the strict stopping test. So its tail supernode lies in $\mathcal T_S$ and is settled or has a label at most $t^*=t$, hence lies in the ball. Ignored internal records have tails in $w$, which is in the ball. So every record of a chunk that is not the latest chunk of its cluster becomes internal.
\end{proof}

\paragraph{Restoration.}
Before any unions, the algorithm restores the records of each latest chunk whose tails lie outside the ball, in reverse order of extraction. For each restoration it decrements the head index of the old run and writes the record there, reactivating an empty run if necessary; the records of the chunk are kept separately until the restoration is complete. The extracted positions of a run form a prefix of its undeleted suffix at the start of the phase, and the records of the latest chunk that come from this run were extracted last from it, in sorted order. Restoring them in reverse order of extraction therefore writes the surviving ones, in their sorted order, into the last positions of that prefix. Only extracted positions are overwritten, and every surviving extracted record has a saved copy until it has been restored, so no record is lost, and each restored run is a subsequence of its old sorted array. Head keys are updated at every change. In particular $f$ is restored, since its tail lies outside $\mathcal T_S$ and, by \tref{Lemma}{lem:ar-chunk}, it belongs to a latest chunk. Empty runs and clusters are discarded, and $t^*-l(w)$ is added to the offset of every surviving opened cluster with owner $w$. The other members of the ball have $d_S=t^*$ and need no shift, and their clusters were not opened. Only records of internal arcs have been removed, and by \tref{Lemma}{lem:ar-rounds} the external arcs into $w$ lose exactly $t^*-d_S(w)=t^*-l(w)$ of slack, so every external record again has $\nu=\sigma$. Finally the cluster lists are merged at the ball and at the cycles of the round as in \tref{Section}{sec:ar-det-clusters}.

\subsection{\texorpdfstring{Cost and Proof of Theorem~\ref*{thm:arb-det}}{Cost and Proof of Theorem 1.2}}\label{sec:ar-det-cost}

Let $n_{\rm open}$ be the number of openings of clusters. Every settled supernode lies in its ball and opens at most one small cluster, and the balls have at most $4n$ members in total by \tref{Lemma}{lem:ar-rounds}. A full cluster opens at most once per round: its owner lies in exactly one round-start tree, that tree has at most one phase per round, and if the owner is settled it is contracted at the end of that phase, so the cluster is not opened again before the next round. With at most $2m_0/\ell_{\rm cl}$ full clusters and $1+\lfloor\log n\rfloor$ rounds,
\[
 n_{\rm open}\le\sum_S\lvert\mathcal B_S\rvert+\frac{2m_0}{\ell_{\rm cl}}\bigl(1+\lfloor\log n\rfloor\bigr)=O\Bigl(n+\frac{m_0}J\Bigr).
\]
At most $n_{\rm open}$ cluster deletions are the last deletion of their cluster in a phase. Every other cluster deletion extracts exactly $J$ records (otherwise the cluster would be exhausted and not put back), and by \tref{Lemma}{lem:ar-chunk} all of them become internal and are never restored, so there are at most $m_0/J$ such deletions. Hence there are at most $n_{\rm open}+m_0/J$ cluster deletions and at most $\sum_S\lvert\mathcal B_S\rvert\le4n$ supernode deletions. There are at most $m_0+Jn_{\rm open}$ extractions and at most $Jn_{\rm open}$ restorations.

\begin{proof}[Proof of \tref{Theorem}{thm:arb-det}]
The algorithm performs the preprocessing of \tref{Section}{sec:ar-rounds-pre}, builds the clusters of \tref{Section}{sec:ar-det-clusters}, and runs the rounds of \tref{Lemma}{lem:ar-rounds}, finding each ball by the search of \tref{Section}{sec:ar-det-search}, which is admissible by \tref{Lemma}{lem:ar-chunk}. After restoration the representation of \tref{Section}{sec:ar-rounds-runs} holds again. When no active root remains, the expansion of \tref{Section}{sec:ar-rounds-inv} gives an optimum arborescence, and the pointers saved by the preprocessing translate it into input arcs.

For the time, each opening, deletion, phase and extraction causes a constant number of puts, minimum tests, elementary list operations and finds, including the scans of the touched lists and the restorations. The closure under parents and the cycles add $O(n)$ operations. By the counts above, the queue receives $n_{\rm ins},n_{\rm qry}=O(m_0+nJ)$ insertions, decreases and queries and $n_{\rm del}=O(n+m_0/J)$ minimum deletions, so \tref{Theorem}{lem:ar-decrease} gives $O(m_0+nJ)$ queue time; the $\poly(\log n)$ setup is $O(n)$. The number of finds is $O(m_0+nJ)$, so by \tref{Lemma}{lem:ar-unionfind} the partitions cost $O(m_0+nJ+nz)$. The merges cost $O(nJ)$ by the potential of \tref{Section}{sec:ar-det-clusters}, the initial sorting of the groups costs $O(m_0)$, the preprocessing $O(m+n)$ and the expansion $O(n)$. The total is $O(m+nJ)=O(m+n\log\log n)$, with constants independent of $w$, since every integer has $O(w)$ bits and is held in a logical word (\tref{Section}{sec:pre-words}). The algorithm is deterministic and uses no random words.
\end{proof}

\section{The Implicit Phase Digraph}\label{sec:ar-implicit}

This section begins the proof of \tref{Theorem}{thm:arb}. It replaces the clusters and the single queue of \tref{Section}{sec:ar-det} by two ingredients. The first is a representation of the arcs entering a supernode in three tiers, whose maintenance through all balls and cycles costs $O(m_0+nz)$ (\tref{Lemma}{lem:ar-maint}). The second is a static digraph $G_S$ for each phase, with out-degree at most four, on which the search of a phase runs; the part of it that precedes the chosen terminal record yields an admissible ball, and the sizes of these parts sum to $O(m_0+n)$ over all phases (\tref{Lemma}{lem:ar-prefix}). The rounds, the balls and the shared representation of entering arcs are those of \tref{Section}{sec:ar-rounds} (\tref{Lemma}{lem:ar-rounds}, \tref{Definition}{def:ar-ball}, \tref{Section}{sec:ar-rounds-runs} and \tref{Lemma}{lem:ar-unionfind}). No shortest-path result is used in this section; in \tref{Sections}{sec:ar-trials}--\ref{sec:ar-cost} the digraph $G_S$ plays the role of the physical graph of \tref{Section}{sec:pre-ports}.

\paragraph{Dense inputs.}
The algorithm first runs the existence test of \tref{Section}{sec:ar-rounds-pre}, in $O(m+1)$ time, and stops if no spanning arborescence exists; otherwise $n\le m+1$. After the rest of the preprocessing the graph has $m_0\le m$ arcs. If $m\ge nJ$, where $m$ is the number of input arcs, counted while the input lists are scanned, we run the algorithm of \tref{Theorem}{thm:arb-det}, which takes $O(m+nJ)=O(m)$ time. Otherwise $m<nJ$, and we use the same rounds as \tref{Section}{sec:ar-rounds} with the incoming structure and the searches described below. The input $n$ governs $J$, $z$ and every search parameter, even when the tree $\mathcal T_S$ of a phase is tiny.

\subsection{Three Sizes of Lists}\label{sec:ar-implicit-tiers}

Put
\[
\Lambda=2\lceil\log(n+4)\rceil,\qquad \mu=2\lceil\log(\Lambda+4)\rceil .
\]
Then $\mu=\Theta(J)$, $\log\mu=O(z)$, and $2\mu\le\Lambda$ for sufficiently large $n$. We use the runs, clusters, offsets $o_\varphi,o_Y$ and nominal values $\nu$ of \tref{Section}{sec:ar-rounds-runs}. Recall that a record is undeleted while it lies at or after the head index of its run (\tref{Section}{sec:ar-rounds-runs}). The \emph{size} of a run, block or cluster is its number of undeleted records. In the structure below every undeleted record, including every internal record that is retained, has
\begin{equation}\label{eq:ar-implicit-range}
0\le\nu(e)<2^w .
\end{equation}
Every supernode keeps the following three tiers.
\begin{itemize}
\item A binary minimum heap of \emph{full blocks}. A block is a single flat sorted run of size in $[\Lambda/2,2\Lambda)$, with one offset, and the heap is keyed by the nominal value of its first undeleted record.
\item At most one \emph{medium cluster}, of total size less than $\Lambda$, whose runs have size at least $\mu/2$.
\item At most one \emph{tiny cluster}, of total size less than $\mu$, with arbitrary nonempty runs.
\end{itemize}
The minimum of each cluster is supplied by the small set on the first records of its runs of \tref{Section}{sec:ar-rounds-runs}.

\paragraph{Initialization.}
Partition the list of arcs entering each vertex into groups of $\Lambda$ arcs, the full blocks, and a possible single remainder, which becomes a run of the medium cluster if its size is at least $\mu$ and of the tiny cluster otherwise. Sort every group. All groups have size $O(\log n)$, so this takes linear total time by inserting tagged values into a small set and removing minima (\tref{Section}{sec:ar-rounds-runs}). Build each heap by sifting down from the last internal position to the first. This takes time linear in the number of blocks, since at most a fraction $2^{-j}$ of the positions of the heap have height at least $j$.

\begin{lemma}[Maintenance]\label{lem:ar-maint}
Suppose that each ball deletes prefixes of the runs of its members and then shifts the surviving records by the offsets required by \tref{Lemma}{lem:ar-rounds}, so that the nominal values stay nonnegative and every external record is preserved. Given the lists of deletions, the total cost of constructing and maintaining the three tiers through all balls and cycles is $O(m_0+nz)$, apart from the searches and the partition operations.
\end{lemma}

\begin{proof}
We first describe the work at one contraction, of a ball or of a cycle, which forms a new supernode from its members, and then bound its total cost.

\emph{Procedure.} The procedure handles whole members.
\begin{enumerate}
\item For a ball, advance the head indices of the touched runs by the counts in the lists of deletions, update the head sets, and apply a single offset change to every block and every cluster of a member before any surviving run is moved. A cycle contraction has no deletion and no change of offsets. Discard empty runs.
\item \emph{Demotions.} A block whose size has fallen below $\Lambda/2$ becomes a separate medium run, or a tiny run directly if its size is below $\mu/2$. A medium run whose size has fallen below $\mu/2$ becomes a tiny run.
\item \emph{Tiny batches.} The items of the tiny tier are the tiny clusters of the members, taken whole, and the runs demoted to tiny, each taken as a cluster of its own. Each item has size less than $\mu$. Starting from an empty batch, add the items one at a time; adding an item merges it with the current batch by moving the runs of the one with smaller total size into the other, adjusting the run offsets. As soon as the batch reaches size $\mu$, flatten it into one medium run and start a new batch. Since the batch had size less than $\mu$ before the last item, which also had size less than $\mu$, every flattened batch has size in $[\mu,2\mu)$. The final batch, of size below $\mu$, is the tiny cluster of the new supernode.
\item \emph{Medium batches.} The items of the medium tier are the medium clusters of the members, the runs demoted from blocks to medium, and the medium runs just made by flattening. Each has size less than $\Lambda$, since $2\mu\le\Lambda$. Batches are built in the same way and flattened as soon as they reach size $\Lambda$, into a full block of size in $[\Lambda,2\Lambda)$. The final batch, of size below $\Lambda$, is the medium cluster of the new supernode.
\item Update the owner pointers of the remaining containers, and heapify all full blocks of the new supernode.
\end{enumerate}
No cluster is split for batching. Moving a run from a cluster $Y$ to a cluster $Y'$ adds $o_Y-o_{Y'}$ to its offset (\tref{Section}{sec:ar-rounds-runs}), so it preserves all nominal values, and only the moved runs need to be scanned. Flattening $s$ records costs $O(s)$: sort their tagged current nominal values with a small set, use them as new base values with zero offsets, and update the pointers.

\emph{Demotions and flattenings.} Give every undeleted record the potential $0$, $2$ or $4$ according as it lies in a full block, a medium run or a tiny run. In addition give
\begin{itemize}
\item every full block of size $s$ the potential $8(\Lambda-s)_+$,
\item every medium run that was born at size at least $\mu$, by initialization or by flattening, the potential $8(\mu-s)_+$, where $s$ is its current size, and
\item every medium run obtained by demoting a block the potential $4s$, where $s$ is its current size.
\end{itemize}
Initially the potential is at most $4m_0$: initial blocks have size $\Lambda$ and initial medium runs size at least $\mu$, so their own terms vanish. A deletion of a record raises the potential by at most $8$, and every record is deleted at most once, so deletions add at most $8m_0$. Demoting a block of size $s<\Lambda/2$ releases $8(\Lambda-s)>8s$ and adds at most $6s$ (namely $2s+4s$ as a medium run, or $4s$ as tiny runs). Demoting a medium run of size $s<\mu/2$ releases $8(\mu-s)>8s$, or $4s$ if it came from a block, and adds $2s$. Thus every demotion pays for the records it moves. A flattening of size $s$ lowers the potential by at least $2s$, since every record drops from $4$ to $2$ or from $2$ to $0$ and the new medium run or block has size at least $\mu$ or $\Lambda$. Empty runs are discarded together with their nonnegative potential. Since the potential is never negative and receives at most $12m_0$ in total, all demotions and flattenings cost $O(m_0)$, and the total number of records moved by demotions or flattenings is $O(m_0)$.

\emph{Numbers of objects.} Counting initializations, flattenings at their thresholds and at most one demotion of each object, there are $O(m_0/\Lambda)$ full blocks ever, $O(m_0/\mu)$ medium runs and $O(n+m_0/\mu)$ tiny runs: every flattening into a block or a medium run lowers the potential by at least $2\Lambda$ or $2\mu$, an initial remainder exists at most once for each of the $n$ vertices, and the initial blocks and medium runs number at most $m_0/\Lambda$ and $m_0/\mu$. A full block is scanned as a block at most twice per round, once in a phase and once for a cycle. Since there are at most $1+\lfloor\log n\rfloor$ rounds (\tref{Lemma}{lem:ar-rounds}) and $\Lambda\ge2\log n$, all offset changes of blocks and all heapifications cost $O((m_0/\Lambda)\log n)=O(m_0)$.

\emph{Moves.} Fix a tier with threshold $\tau\in\{\mu,\Lambda\}$ and consider the potential
\[
\sum_{\varphi}\log\frac{\tau}{\lvert Y(\varphi)\rvert},
\]
summed over the runs $\varphi$ in clusters and batches of that tier, where $Y(\varphi)$ is the cluster or batch containing $\varphi$. A move in the merge of a batch with an item at least doubles the size of the cluster of every moved run, so it lowers the sum by at least one. Creating a run adds at most $\log\tau$. Removing one record from a cluster of size $u>1$ increases the remaining terms in total by at most $u\log(u/(u-1))\le2$. Removing a whole demoted run is charged as that many single removals, and the number of such removals is $O(m_0)$ by the bound on demotions above. Whole flattened batches leave the sum; the only terms that can be negative are those of a batch that has just reached $\tau$ and is flattened at once, and removing them raises the sum by at most one per run, hence by at most the flattened size, which is $O(m_0)$ in total. Therefore the moves of the medium tier cost $O(m_0+(m_0/\mu)\log\Lambda)=O(m_0)$, and those of the tiny tier cost $O(m_0+(n+m_0/\mu)\log\mu)=O(m_0+nz)$.

The headers of the members and of the new supernodes cost constant time each, which is $O(n)$ over all contractions by \tref{Lemma}{lem:ar-rounds}. Every other container handled at a contraction is a block, a medium or tiny run, a temporary batch or a flattened batch. Blocks are paid above. Runs and flattened batches are paid by the numbers of objects above, and every temporary batch is either flattened or becomes the final medium or tiny cluster of the new supernode, at most two per contraction. In all this is $O(n+m_0/\mu)$, which is $O(n)$ in the branch $m<nJ$, since $\mu=\Theta(J)$. No surviving block or cluster is scanned except as counted here.
\end{proof}

\subsection{The Static Graph and Its Prefix}\label{sec:ar-implicit-graph}

During a phase on $\mathcal T_S$ the structures are frozen until the search concludes. Every record, every supernode and each of the two possible cluster headers of a supernode, one for its medium and one for its tiny cluster, has a distinct identifier in $[0,N)$, where
\[
N=m_0+12n .
\]
We use the letter $N$ for this range because $G_S$ below plays the role of the physical graph of \tref{Section}{sec:pre-ports}, whose number of vertices is called $N$ there.
This suffices by \tref{Lemma}{lem:ar-rounds}: there are at most $n$ initial supernodes and $3n$ contraction records, hence at most $4n$ supernodes and $8n$ headers. Record identifiers are the permanent arc numbers. A new supernode may receive fresh header numbers, with pointers to its current containers.

\begin{definition}[Implicit phase digraph]\label{def:ar-implicit-gs}
The digraph $G_S$ has as vertices the supernodes of $\mathcal T_S$, their headers of nonempty clusters, and the undeleted records of their structures. Unused identifiers may be regarded as isolated vertices. Its arcs, each with a fixed port number, are the following, where $\ell_S(a)$ denotes the length of an arc $a$ of $G_S$.
\begin{enumerate}
\item From a supernode $x$: an arc to the parent of $x$, if any, of length zero; an arc to each of its headers of nonempty clusters, of length zero; and an arc to the first record of the root block of its heap, if any, whose length is the nominal value of that record.
\item From a header: an arc to the record that supplies the minimum of its cluster, whose length is the nominal value of that record.
\item From a record: an arc to the next undeleted record of its run, if any. From the first record of a block, also arcs to the first records of the at most two children of the block in the heap. From the first record of a run of a cluster, also an arc to the first record of the next run, the strict successor in the head set of the cluster, if any. The length of every arc from a record to a record is the nominal value of its head minus that of its tail.
\item A record $e$ whose tail $u$ lies in a supernode of $\mathcal T_S$ has one more arc, to $\sn(u)$, of length zero. If $u$ lies outside $\mathcal T_S$, the record is a \emph{terminal record} instead; a terminal record may still have arcs to records.
\end{enumerate}
\end{definition}

There is no expansion of vertices into port cycles. By \eqref{eq:ar-implicit-range}, the sorted runs, the heap order and the order of the head sets, which is the order of nominal values (\tref{Section}{sec:ar-rounds-runs}), all lengths lie in $[0,2^w)$. The digraph is simple and has no loops, since the possible neighbors of a vertex have distinct roles or lie in distinct runs and blocks. The out-degree is at most four: a supernode has its parent, two headers and the root block; a record has its successor, two heap children and the supernode of its tail; the first record of a cluster run has its successor, the next run and the supernode of its tail; a header has one arc. The in-degree is unbounded, since a supernode receives an arc from the record of every arc that leaves it.

Generating the outgoing arcs of a vertex and its terminal bit takes constant work and a constant number of finds in the two partitions of \tref{Section}{sec:ar-rounds-uf}, and the result is cached per identifier for a trial. These answers do not change during the search. The second partition, which gives the trees of the round and thus decides whether a tail lies in $\mathcal T_S$, is frozen during the round, including when earlier phases of the round have contracted other trees. The first partition gives $\sn(u)$ and the parents, the parent of $x$ being the supernode of the tail of $e_x$ (\tref{Section}{sec:ar-rounds-inv}), and it does not change on $\mathcal T_S$ while its search runs, since the phases of other trees only contract supernodes inside those trees. Path compression does not change the answers of finds.

\paragraph{Distances.}
Every record and every header has exactly one incoming arc that is not of the form in item~4, its \emph{access arc}. Following access arcs backwards from a record or a header leads to the supernode $x$ that owns it, its \emph{owner}, and the access path from $x$ to a record $e$ has length $\nu(e)$, since the lengths telescope. Consider a walk in $G_S$ between supernodes and contract each excursion through records into one step. An excursion that leaves the owner $x$ by the access path to a record $e$ and then takes the arc to $\sn(u)$ has length $\nu(e)$. If $e$ is external, then $\nu(e)=\sigma(e)$, and the excursion is the step of $\Gamma_S$ from $x$ to $\sn(u)$ given by $e$. If $e$ is internal, its tail lies in $x$ itself, and the excursion is a return to $x$ of nonnegative length. The parent arc represents the step of length $\sigma(e_x)=0$ along the chosen arc. Conversely every step of $\Gamma_S$ is realized in this way, since every external arc is undeleted with $\nu=\sigma$ (\tref{Section}{sec:ar-rounds-runs}). Hence we may write $d_S(v)$ for the distance from $S$ to a vertex $v$ of $G_S$ without ambiguity: it is $d_S(x)$ at a supernode $x$, $d_S(x)$ at a header with owner $x$, and $d_S(x)+\nu(e)$ at a record $e$ with owner $x$. In particular the least distance of a terminal record is $t^*$.

\paragraph{The prefix.}
Order the vertices reachable from $S$ in $G_S$ by distance $d_S(v)$, then by the least number $\iota(v)$ of arcs of a shortest path from $S$ to $v$, then by identifier. Call this the \emph{prefix order}. Let $f$ be the first terminal record in this order, let $\mathcal F$ be the set of vertices up to and including $f$, and let $n_p=\lvert\mathcal F\rvert$ in phase $p$. We need only $\mathcal F$ as a set, together with the distances, the order keys and, for every vertex of $\mathcal F$ other than $S$, a \emph{predecessor} $u$ realizing its key: an arc $uv$ with $d_S(v)=d_S(u)+\ell_S(uv)$ and $\iota(v)=\iota(u)+1$. A predecessor strictly precedes its vertex in the prefix order.

\begin{lemma}[Using the prefix]\label{lem:ar-prefix}
The prefix $\mathcal F$ with its predecessors supplies an admissible ball and the deletions and shifts required by \tref{Lemma}{lem:ar-maint}, in $O(n_p+\lvert\mathcal B_S\rvert)$ work and finds besides the maintenance of that lemma. On every execution, $\sum_pn_p\le m_0+14n$.
\end{lemma}

\begin{proof}
\emph{The ball.} Start with all supernodes of $\mathcal F$. Since $d_S(f)=t^*$, they include every supernode $x$ with $d_S(x)<t^*$, and all of them have $d_S(x)\le t^*$. The supernode $S$ comes first. For every other supernode $x$ of $\mathcal F$ we define $\pi(x)$ and $\operatorname{next}(x)$ from its predecessor.
\begin{itemize}
\item If the predecessor is a supernode $u$, the arc from $u$ to $x$ is a parent arc, since this is the only kind of arc between supernodes. Put $\pi(x)=e_u$ and $\operatorname{next}(x)=u$. The arc $e_u$ goes from $x$ into $u$, and $d_S(x)=d_S(u)=d_S(u)+\sigma(e_u)$.
\item If the predecessor is a record $e$, then $x=\sn(u)$ for the tail $u$ of $e$. Put $\pi(x)=e$ and let $\operatorname{next}(x)$ be the owner $y$ of $e$. The only arc entering a record is its access arc, so every path from $S$ to $e$ ends with the access path from $y$ to $e$; hence $d_S(e)\ge d_S(y)$ and $\iota(e)>\iota(y)$, and the owner strictly precedes the record, which strictly precedes $x$. So $y\ne x$. Hence $e$ enters $y$ from outside, $\nu(e)=\sigma(e)$ is an actual slack, and $d_S(x)=d_S(y)+\sigma(e)$.
\end{itemize}
In both cases $\operatorname{next}(x)$ belongs to $\mathcal F$ and strictly precedes $x$, so iterating $\operatorname{next}$ follows strictly decreasing keys and reaches $S$; this gives (B3). The owner $w_f$ of $f$ precedes $f$, so it is included, and $d_S(w_f)+\sigma(f)=d_S(f)=t^*$ gives (B2).

For every other record $e$ of $\mathcal F$, add its tail part $x=\sn(u)$ if it is missing. The record $e$ is not terminal, since $f$ is the first terminal record, so its arc to $x$ exists and $d_S(x)\le d_S(e)\le t^*$. If $x$ is missing, then $d_S(x)\ge t^*$, since all supernodes of smaller distance are in $\mathcal F$; hence $d_S(x)=d_S(e)=t^*$. The owner $y$ of $e$ already belongs and differs from $x$, so $e$ is external to $y$ and its offered distance $d_S(y)+\sigma(e)$ is $t^*$ as well. Put $\pi(x)=e$ and $\operatorname{next}(x)=y$. Finally close the set under parents as in \tref{Lemma}{lem:ar-chunk}: for an included $x$ whose parent $\hat x$ is missing, $t^*\le d_S(\hat x)\le d_S(x)\le t^*$, and we add $\hat x$ with $\operatorname{next}(\hat x)=x$ and $\pi(\hat x)=e_x$, which is tight. Processing the growing list once closes it. Membership is marked by identifier. All added pointers lead back to earlier additions and then to the initial set, so (B3) holds for the additions, and every added supernode has distance $t^*$, which completes (B1). This proves admissibility.

\emph{Deletions and shifts.} Delete exactly the records of $\mathcal F$ other than $f$. Each of them becomes internal, since its owner and its tail part belong to the ball. They form a prefix of each run, since the earlier records of a run lie on the access path of a later one and therefore strictly precede it. At every old supernode $x$ of the ball, after counting the deletions, add $t^*-d_S(x)$ to its offsets. A record $e$ with owner $x$ whose nominal value would become negative has $d_S(x)+\nu(e)<t^*$, so it precedes $f$ and is already deleted. The other nominal values decrease and stay below $2^w$, and on external arcs they equal the slacks after the phase, as \tref{Lemma}{lem:ar-rounds} requires. All of this takes $O(n_p+\lvert\mathcal B_S\rvert)$ work and finds.

\emph{The sum.} Charge every record of $\mathcal F$ other than $f$ to its permanent deletion. Every supernode of $\mathcal F$ lies in the ball, and every header of $\mathcal F$ has its owner in the ball. Hence $n_p\le(\text{deletions in phase }p)+3\lvert\mathcal B_S\rvert+1$. By \tref{Lemma}{lem:ar-rounds} the balls have at most $4n$ members in total and there are fewer than $2n$ phases, so
\[
\sum_pn_p\le m_0+3\sum_p\lvert\mathcal B_S\rvert+\#\{\text{phases}\}\le m_0+12n+2n=m_0+14n .\qedhere
\]
\end{proof}

\section{Prefix Trials}\label{sec:ar-trials}

This section applies the search of \tref{Sections}{sec:sp-search}--\ref{sec:sp-entries} to the digraph $G_S$ of \tref{Section}{sec:ar-implicit-graph}. A \emph{trial} with quota $H$ returns an exact prefix of the ranks in $G_S$ (\tref{Proposition}{prop:ar-trial}); the doubling over quotas in \tref{Section}{sec:ar-cost-doubling} uses it to find the prefix $\mathcal F$ of \tref{Lemma}{lem:ar-prefix}. We describe the encoding of distances, the search with a small quota, and the truncated recursion with root level $i^*$ and no root preparation. Its deterministic bounds (\tref{Lemma}{lem:ar-trunc}) replace \eqref{eq:sp-partial} and fix, before any random draw, sets that contain all settlements and all scalar offers of a trial; region explorations can touch further vertices, which are counted in \tref{Lemma}{lem:ar-exception}. We then record the changes to the parameters of the queues and of the packed views, and the lazy access to $G_S$. \tref{Table}{tab:ar-reuse} lists, for all of \tref{Sections}{sec:ar-implicit}--\ref{sec:ar-cost}, which shortest-path results are used unchanged and which are replaced.

Throughout \tref{Sections}{sec:ar-trials}--\ref{sec:ar-cost}, all bounds on a trial are for a \emph{fixed} digraph $G_S$, a fixed $S$ and an integer $1\le H\le N$, with $N=m_0+12n$. One access to $G_S$ costs constant time, and the finds it needs are counted separately.

\paragraph{Encoding.}
The identifiers and lengths of \tref{Section}{sec:ar-implicit-graph} take the place of the physical vertices and lengths of \tref{Section}{sec:pre-ranks}, with the same $F$, $U$, $Z$, $c$, $\delta$, cells and caps. In particular, for an arc $uv$ of $G_S$ and a vertex $v$ reachable from $S$,
\[
c(uv)=N\bigl((N+1)\ell_S(uv)+1\bigr)+v-u,\qquad
\delta(v)=Z+v+N\iota(v)+N(N+1)d_S(v),
\]
where $d_S(v)$ and $\iota(v)$ are the distance and the least number of arcs of a shortest path of \tref{Section}{sec:ar-implicit-graph}; unreachable vertices have rank $+\infty$. Thus the ranks order the reachable vertices exactly in the prefix order of \tref{Section}{sec:ar-implicit-graph}, independently of $Z$. The telescoping, strict positivity, decoding and distinct-head arguments of \tref{Lemma}{lem:pre-ranks} apply verbatim. Its count of offers needs a different argument, since $G_S$ has out-degree four: every record and every header has exactly one entering arc that is not of the form in item~4 of \tref{Definition}{def:ar-implicit-gs} (\tref{Section}{sec:ar-implicit-graph}), no other arc enters them, every supernode has at most one outgoing parent arc, and every record has at most one arc to a supernode. Every arc is of one of these three kinds, so $G_S$ has at most $2N$ arcs, and at most $2N+1$ offers exist. Within a trial we use the sharper set $\mathcal O$ of possible offers of \tref{Lemma}{lem:ar-trunc}. For sufficiently large $n$ we have $n\le N\le n(n-1)+12n\le2n^2$, so even an offer that extends a shortest path by one arc fits below $U$ after translation. With each winning offer we store its predecessor, retaining it on ties and through reservation. These pointers use exact identifiers; they need not be unique.

\begin{proposition}[Trial]\label{prop:ar-trial}
After one global setup of $O(m_0+n)$ time, the trial with quota $H$ returns, for some $\theta\in[0,U]$, precisely the vertices $v$ of $G_S$ with $\delta(v)<\theta$, together with their ranks and, except at $S$, predecessors realizing the ranks. There are fewer than $4H$ such vertices, and at least $H$ if $\theta<U$. This holds for every outcome of the random choices. The expected cost of the trial is $O(Hz)$ and the expected number of finds is $O(H)$.
\end{proposition}

The exactness part is proved in this section, using \tref{Lemma}{lem:ar-region} for the reservations. The cost part is completed in \tref{Section}{sec:ar-cost-instance}.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.58\textwidth}@{}}
\toprule
Shortest-path part & In a trial on $G_S$\\
\midrule
\tref{Lemma}{lem:pre-ports} (port reduction) & Not used. $G_S$ has out-degree at most four and no port cycles; identifiers lie in $[0,N)$, $N=m_0+12n$ (\tref{Section}{sec:ar-implicit}).\\
\tref{Lemma}{lem:pre-ranks}, cells, shift & Unchanged, with identifiers in place of physical vertex numbers and the lengths $\ell_S$ (nominal values, differences of nominal values, or zero); a fresh shift per trial; possible offers of a trial bounded by $\lvert\mathcal O\rvert\le1+16H$ (\tref{Lemma}{lem:ar-trunc}).\\
\tref{Lemma}{lem:pre-params} & Unchanged with this $N$; $J$ and $z$ use the input $n$; root level $i^*$ (\tref{Section}{sec:ar-trials-trunc}).\\
\tref{Lemmas}{lem:sp-frontier} and~\ref{lem:sp-bounded} & Unchanged; root quota $H$, no root preparation (\tref{Lemma}{lem:ar-trunc}).\\
\eqref{eq:sp-partial} & Replaced by \eqref{eq:ar-parts}.\\
\tref{Lemmas}{lem:sp-queue} and~\ref{lem:sp-few} & Unchanged; live bound $A_i+8H_i\le9H_i$, root pool at level $i^*$, residual block sizes rederived (\tref{Section}{sec:ar-trials-params}).\\
\tref{Section}{sec:sp-links} (system, traversal, rules) & Unchanged, except incoming combining chains for all physical inputs, and the age check on reported cycles and flag walks only (\tref{Section}{sec:ar-regions-service}).\\
\tref{Section}{sec:sp-regions}, \tref{Lemma}{lem:sp-finalimpl} & Hierarchy and routing unchanged; incidence handling, exit and zero lists, restoration at release and the reservation check replaced (\tref{Lemma}{lem:ar-region}).\\
\tref{Section}{sec:sp-cache}, \tref{Lemmas}{lem:sp-pack} and~\ref{lem:sp-dir} & Unchanged; directories indexed by the depth $i^*-i$ (\tref{Section}{sec:ar-trials-params}).\\
\tref{Lemmas}{lem:sp-range}, \ref{lem:sp-collision}, \ref{lem:sp-shift} and~\ref{lem:sp-wit} & Replaced by \tref{Lemmas}{lem:ar-range}, \ref{lem:ar-forward-names}, \ref{lem:ar-allow}, \ref{lem:ar-wit}, \ref{lem:ar-batch} and~\ref{lem:ar-exception} (forward neighborhoods, \tref{Section}{sec:ar-forward}).\\
\tref{Lemmas}{lem:sp-clean}, \ref{lem:sp-closure} and~\ref{lem:sp-loss} & Replaced by \tref{Lemmas}{lem:ar-read}, \ref{lem:ar-assign} and~\ref{lem:ar-missing} (\tref{Section}{sec:ar-learning}).\\
\tref{Proposition}{prop:sp-events} & Replaced by \tref{Lemma}{lem:ar-links}; transfers, promotions and cancellations verbatim, protection of tickets along forward routes (\tref{Section}{sec:ar-cost}).\\
\tref{Proposition}{prop:sp-trav}, \tref{Lemmas}{lem:sp-streams} and~\ref{lem:sp-stack}, \tref{Sections}{sec:sp-trees}--\ref{sec:sp-entries} & Unchanged; top trees sized by the involved component (\tref{Section}{sec:ar-cost}).\\
\tref{Section}{sec:sp-total} & Replaced by \tref{Section}{sec:ar-cost}.\\
\bottomrule
\end{tabular}
\caption{Reuse of the shortest-path sections in a trial.}
\label{tab:ar-reuse}
\end{table}

\subsection{Truncation and a Fixed Set of Possible Offers}\label{sec:ar-trials-trunc}

We retain $k=J^3$, $\psi=2^{100000z}$, $H_0=2^{J^{1200}}$, $H_i=\min(4N,H_{i-1}^{\psi})$, $h=\min\{i:H_i=4N\}$, $A_i=\lfloor H_i/2^{J^{1100}}\rfloor$ and $M_i=\lfloor A_{i-1}/J^{100}\rfloor$ (\tref{Table}{tab:pre-params}), with $N=m_0+12n$. These parameters, and the masks and capacities derived from them, are computed once for the whole input as in \tref{Section}{sec:pre-params}.

\paragraph{Small quotas.}
If $H\le H_0$, the trial runs the base search of \tref{Sections}{sec:sp-search} and~\ref{sec:sp-queues} on $[0,U)$ with quota $H$, without reservations and with individual offers. Its cut $\theta$ is the first remaining key, or $U$ on exhaustion. Every settled vertex gives at most four scans of arcs. The base pool has $O(z)$ levels with lazily created lists, and it holds individual offers without digit dictionaries (\tref{Section}{sec:sp-queues-local}). The output of the base search is deterministic given the translation (which may even be zero here); its cost is $O(Hz)$ for every outcome, and it uses $O(H)$ finds. By \tref{Lemma}{lem:sp-frontier}, without reservations, the settled vertices are exactly those of rank below $\theta$, there are exactly $H$ of them unless the search is exhausted, and each stored predecessor realizes the rank of its vertex.

\paragraph{Large quotas.}
If $H>H_0$, let
\[
i^*=\min\{i:H_i\ge H\}.
\]
Then $1\le i^*\le h$ and $H_{i^*-1}<H\le H_{i^*}$. The trial uses the calls of \tref{Section}{sec:sp-search} with the root at level $i^*$; the depth of a call at level $i$ is $d=i^*-i$. At the root only, the settlement quota is replaced by $H$, and there is no preparation: the root opens its ordinary frame with the singleton source offer, makes no reservation and changes none of the auxiliary systems. Every other positive call makes one preparation. No search data are carried from one trial to the next.

\begin{lemma}[Deterministic bounds]\label{lem:ar-trunc}
Subject only to the reservation and seed limits of \tref{Section}{sec:sp-search-contract}, the calls of a trial with $H>H_0$ meet the contract of \tref{Section}{sec:sp-search} with the root quota replaced by $H$. The root settles fewer than $3H$ vertices. Over the nonroot calls, including those at level zero, the number of seeds of partial calls is at most
\begin{equation}\label{eq:ar-parts}
4H(h+1)2^{-J^{1100}},
\end{equation}
and there are at most $4H$ seeds of full calls at each depth. All settlements and all possible scalar offers belong, respectively, to the following sets, which are fixed up to translation before any coin is drawn.
\begin{itemize}
\item $\mathcal R_H$ consists of the first $4H$ vertices reachable from $S$ in prefix order, or of all of them if there are fewer.
\item $\mathcal O$ consists of the source offer and the extensions of the true ranks of the vertices of $\mathcal R_H$ by one outgoing arc. Let $V(\mathcal O)$ be the set of their heads, including $S$. Then $\lvert V(\mathcal O)\rvert\le\lvert\mathcal O\rvert\le1+16H$, counting occurrences in $\mathcal O$.
\end{itemize}
\end{lemma}

\begin{proof}
\emph{The contract.} \tref{Lemmas}{lem:sp-frontier} and~\ref{lem:sp-bounded} use no bound on degrees. Their one step that concerns reservations is the following. Suppose that on a shortest path an unsettled vertex $u$ of an open reservation, made at time $\tau_u$, is followed by a currently live vertex $y$. Then $y$ was live at time $\tau_u$:
\begin{itemize}
\item $y$ was not settled at $\tau_u$, since settlement is permanent;
\item $y$ is not a member of $u$'s set, whose unsettled members are held together until the closure of its call;
\item every reservation open at $\tau_u$ belonged to an ancestor of $u$'s call or to an earlier set of the same call, and it is still open now and still holds all its unsettled members. Indeed $u$'s reservation is open now, so $u$'s call is open; calls are nested, so all its ancestors are open; and a reservation is released only at the closure of its own call. Since $y$ is live now, it was in none of these reservations;
\item reservations already closed at $\tau_u$ had released their surviving members, which were live at $\tau_u$.
\end{itemize}
This covers in particular a head that is a currently live released vertex. Hence $y$ was live and outside $u$'s set at the reservation, and the arc $uy$ was tested there. The reverse closure within a call and the advancement of floors are exactly as in the proof of \tref{Lemma}{lem:sp-bounded}. That the tests on real arcs required by this argument hold for every outcome is proved in \tref{Lemma}{lem:ar-region}.

Only the arithmetic of the quotas changes. A nonroot call keeps the bound $2H_i$ of \tref{Lemma}{lem:sp-bounded}. The root makes no reservations and therefore has no closure additions. Just before its last child or unit step it has settled fewer than $H$ vertices, and that step settles at most $2H_{i^*-1}$ vertices, so the root settles fewer than $H+2H_{i^*-1}<3H$ vertices. It can return partially only after $H$ settlements. Since there are no ancestor reservations, every vertex is live at the entry of the root, and by \tref{Lemma}{lem:sp-bounded} its settled set is exactly $\{v:\delta(v)<\theta\}$. Each stored predecessor attains the rank of its vertex and has strictly smaller rank.

\emph{The counts.} At a fixed depth the calls have disjoint settlement sets, all contained in the settlement set of the root. A partial nonroot call at level $i$ settles at least $H_i$ vertices and had at most $A_i$ seeds, so the partial calls at level $i$ have at most $(3H/H_i)A_i\le3H2^{-J^{1100}}$ seeds; summing over the at most $h+1$ levels gives \eqref{eq:ar-parts}. The head of every seed of a full call is settled by its return, so the seeds of full calls at one depth number at most the settlements, fewer than $3H$. Every settlement belongs to the settlement set of the root, regardless of its time relative to closure scans, and this set is a prefix of the ranks with fewer than $3H$ vertices, so it lies in $\mathcal R_H$. Every offer is the source offer or the exact rank of a settled vertex plus $c$ of one of its at most four outgoing arcs, so it lies in $\mathcal O$, and $\lvert\mathcal O\rvert\le1+4\cdot4H$.
\end{proof}

\subsection{Queue and Packing Parameters}\label{sec:ar-trials-params}

We record how \tref{Lemmas}{lem:sp-queue} and~\ref{lem:sp-pack} are used. The ceiling routing, the unit rule, the suspension at base visits and the residual exports of \tref{Section}{sec:sp-search-routing}, and all procedures of \tref{Section}{sec:sp-queues}, are kept. A positive call at level $i$, including the root at level $i^*$, uses the ordinary population parameter $1000H_i$ of \tref{Section}{sec:sp-queues-pool}. This is a numerical bound, never an array size. The proof of \tref{Lemma}{lem:sp-queue} needs the following substitutions.
\begin{enumerate}
\item \emph{Live keys.} For a nonroot call at level $i$, at most $A_i+8H_i\le9H_i$ distinct heads can supply live keys in the call, from its entry seeds and from the scans of its at most $2H_i$ settlements along at most four arcs each, including the offers held by reservations made within the call. Every earlier reservation remains held while the call runs. At the root at most $1+16H$ heads can supply keys, by \tref{Lemma}{lem:ar-trunc}. Half the population parameter therefore exceeds the live bound by a factor of at least $500/9$ at a nonroot call, and by a factor of at least $500H_{i^*}/(17H)\ge500/17$ at the root, since $1+16H\le17H$ and $H\le H_{i^*}$. The root pool keeps the numerical parameter $1000H_{i^*}$ even when $H$ is much smaller. The stale rebuilding of \tref{Section}{sec:sp-queues-pool} needs only a factor of at least $3$, so that at least twice as many entries are discarded as survive at a rebuild; the larger factor of the shortest-path search is not used. Level zero uses $1000H_0$ and the fixed bottom capacity of \tref{Section}{sec:sp-queues}. All ratios of logarithms still give $O(z)$ levels, since $\log H_i/\log M_i\le2\psi$ and $\log\psi=100000z$. No trial creates all the buckets, and the ordinary arrays of levels need only $O(z)$ work per opened call.
\item \emph{Residual batches.} A new residual batch of origin $o<i^*$ has size at most $10H_o$, by the same bound on entries and scans. Its block size is therefore at most $\sqrt{10H_o}\le M_{o+1}/(h+1)$ for sufficiently large $n$, by the exponents in $H_0$ and $A_o$. The proof of \tref{Section}{sec:sp-queues-residual} for prepending entire unpulled sequences uses only the nesting of cells and these block sizes. Touched lists of origins and shared scratch arrays per level are used, without an $O(h)$ setup per call. The root needs no export.
\item \emph{Transfers, resets and splicing.} The at most $2M_i$ records transferred to a child are minima of trees of at most $2k$ nodes \emph{between} preparations. Hence at most $2M_iJ^{30}\le A_{i-1}$ seeds transfer, which is the seed hypothesis of \tref{Lemma}{lem:ar-trunc}. A partial child at level $i-1$ costs $O(h+1)$ for splicing and $O(M_i)$ for the reset of the front buffer, and there are at most $3H/H_{i-1}$ such children. The total charge for partial resets and splicing is therefore at most
\[
O\Bigl(\sum_{i=1}^{i^*}(h+1+M_i)\frac{4H}{H_{i-1}}\Bigr)=O(H),
\]
since $H_{i-1}\ge H_0$ is much larger than $h$ and $M_i/H_{i-1}\le2^{-J^{1100}}$. The counting of full and short pulls, tie restorations, overflow resets and exports uses no further global bound on the population. The digit dictionaries on $J^{1000}$-bit digits and the sparse sets of digit positions work unchanged.
\end{enumerate}
In particular, if $N_{\rm iss}$ counts the fresh queue representatives as in \tref{Lemma}{lem:sp-queue}, the total queue work, in expectation over the private dictionary coins and conditioned on the logical execution, is $O((H+N_{\rm iss})z)$, provided that individual offer changes and base entries number $O(H)$ or are included in $N_{\rm iss}$. These charges are detailed in \tref{Section}{sec:ar-cost-instance}.

\paragraph{Packed views.}
\tref{Lemma}{lem:sp-pack} is used with $P=2^{h+4}$ positions per axis in the common layout, with four physical ports per row in a constant number of copies. The candidate lists now have four physical thresholds and one link threshold per row, besides the historical and cap tests. This affects no bound on the number of growing axes. The height and size guards use the actual depth $d$.

\paragraph{Directories across root levels.}
The directories of \tref{Lemma}{lem:sp-dir} are indexed by the depth $d=i^*-i$. For a band starting at depth $d$, a directory needs at most $4H_{i^*-d}J^{60}$ slots. Indeed, for a nonroot call the call has at most $2H_{i^*-d}$ settlements, and the root has fewer than $3H$. At every level of its subtree, the seeds of full and of partial calls are charged to disjoint settlements, and every trace or report, even a rejected one, creates at most a constant number of views, singleton slots or imports. Thus the bound holds deterministically. The actual arrays grow only by appends. Since $H_{i^*-1}<H\le N$ and the levels below $i^*$ are not truncated, $\log H_{i^*-d}=\psi^{-(d-1)}\log H_{i^*-1}$ for $d\ge1$, and the widths of the slots are bounded by
\[
O\bigl(1+z+\psi^{-\max(0,d-1)}\log n\bigr).
\]
One may even use the common bounds, with $h$ in place of $i^*$, for the capacities of the directories. Bands $0$ and $1$ have constant numbers of positions and use constantly many words for their vectors. For $d\ge2$ the product bound for reference vectors in the proof of \tref{Lemma}{lem:sp-dir}(ii) applies with its $P_d=2^{2d+5}$ and the displayed decay. All masks are precomputed once, with the global $h$. Imports, equality of directories within a band, and the exact recovery of positions are as in \tref{Section}{sec:sp-cache-dir}. In particular every resolved row still gives the actual singleton that supplies it, even under name collisions.

\subsection{Lazy Graph Access}\label{sec:ar-trials-access}

A direct index on the $N$ identifiers is allocated once for all phases, in $O(m_0+n)$ time, and the state of a trial is reset by a touched list or by stamps. A name is generated at its first use, logically from a fixed independent random array for this trial. The outgoing ports of a vertex are queried only on demand, including for scans, for reading actual singletons and for growing final regions. Obtaining the name, the status or the address of an endpoint needs no outgoing query at that endpoint. Basic ports are initialized on first use, and no neighbor list is explored recursively just to instantiate its header. This implements on demand the initially isolated auxiliary identities of \tref{Section}{sec:sp-links}.

Let $\Nvis$ be the number of distinct identifiers touched during a trial, counting even neighbors of which only a name or a header is used. Every touched identifier costs a constant number of finds, so a bound on $\E\Nvis$ also bounds the expected number of finds. The bound $\E\Nvis=O(H)$ is proved in \tref{Lemma}{lem:ar-exception}.

\section{Final Regions with Unbounded In-Degree}\label{sec:ar-regions}

This section adapts the successor system and the final regions of \tref{Sections}{sec:sp-links} and~\ref{sec:sp-regions} to the digraph $G_S$, whose in-degree is unbounded. The shortest-path construction used bounded in-degree in three places: a split scanned all arcs incident to the moved members, a change of liveness touched all physical incidences of a vertex, and every vertex had a fixed input slot for each incoming physical arc (\tref{Lemma}{lem:sp-finalimpl}). We replace all three by structures driven by outgoing arcs: incoming combining chains, lists of registrations at heads, and exit and zero lists at the components. A suppressed registration is restored when its head is released. The main result is \tref{Lemma}{lem:ar-region}: for every outcome, the exit lists give the exact least exit of every component, and every committed reservation is permitted, which completes the proof of \tref{Lemma}{lem:ar-trunc}. Everything else is used unchanged: the rules of \tref{Sections}{sec:sp-links}, \ref{sec:sp-regions} and~\ref{sec:sp-cache}, the guards of \tref{Section}{sec:sp-locality-guards}, and the search of \tref{Section}{sec:sp-search} in the form of \tref{Section}{sec:ar-trials}.

In those instructions, vertices, ports and lengths now refer to $G_S$ and to the perturbed lengths $c$ of \tref{Section}{sec:ar-trials}. A vertex is \emph{live} in the sense of \tref{Section}{sec:sp-search}: neither settled nor reserved. Its first \emph{death} is its first reservation or settlement. Its only possible return to the live set is as a released vertex, which is never reserved again. The terminal bit of a record plays no role in the search of a trial.

\subsection{Ordinary Service and Receiving Ports}\label{sec:ar-regions-service}

\paragraph{Ordinary service.}
We use exactly the least-event searches, serial numbers, tickets, permanent returns, running tests $Q_x$, cycle rules (\tref{Definition}{def:sp-cycle-rules}), flag changes and batch order of \tref{Section}{sec:sp-links}. For \emph{ordinary learning only}, a head counts as dead forever from its first death. Thus a singleton view includes its actual ports to heads that have never died, and a selected port to a head that has died once requests a disable, even after a release. New links are installed only to heads that have never died. This rule is monotone and keeps every port needed to explore the current ordinary vertices, which have never died. It changes no length, no offer, no arc of a final region and not the meaning of live for a reservation. A main link loses its head at the first death of the head and is never restored. There may still be many physical arcs into a released vertex.

\paragraph{Guards.}
Every positive nonroot call makes one frozen preparation, and all queries and proposed updates of a batch read the state before the batch. We apply the guards of \tref{Section}{sec:sp-locality-guards}, including the checks of actual addresses and of ports, with the above convention on dead heads; a failed guard leaves the requesting action undone. Every row must retain the port numbers, head names and codes of physical lengths with which it was written. Corrections may only disable a port or increase its effective code, so these requirements hold by construction, also for a wrongly matched row. We require
\begin{itemize}
\item strictly smaller birth depth for the links on reported cycles and on walked flag paths, including any link to be flagged, and
\item strictly smaller writing depth for the views that are read.
\end{itemize}
As in \tref{Section}{sec:sp-locality-guards}, no age test is imposed on an ordinary main trace. A check of an old depth means a strict inequality of depths, not of serial numbers. A traversable link that is too recent can therefore be followed by a trace; \tref{Section}{sec:ar-forward} bounds this case without any chronological assumption on traces. All actual tests on paths use the ordered summaries of \tref{Section}{sec:sp-trees}. Flag admissions are capped at $h+2$ per receiver.

\paragraph{Receiving ports.}
The main links into a vertex use the private binary chain of \tref{Section}{sec:sp-links}, and the flags use the separate chain of \tref{Section}{sec:sp-cache}. We add a third private chain, for the final choices that enter a live vertex. This chain, the main chain and the one offer slot are combined into the port of the vertex by a constant binary wiring. In the flag system the flag chain and the artificial input are combined. On registering a possible final input, a junction is inserted next to the receiver, with one free slot for the choice arrow of that input. This costs a constant number of edits, subdividing the old last wiring arrow if necessary. Unused junctions are kept until the receiver dies. A chosen crossing arc carries its length test on the first arrow from the decision into its slot. Each main or final junction represents its receiver, even when a trace ends before reaching the port.

When a vertex leaves ordinary service for a final region, its outgoing link and its incident flags are removed and its flag-system wiring is retired, but all its incoming main links and their entire chain are \emph{preserved}. A death removes the incident links by their lists and retires the input wiring. A release creates fresh main wiring and a port with no outgoing step.

\subsection{The Final Lists}\label{sec:ar-regions-lists}

A final region is grown by the forward light exploration of \tref{Section}{sec:sp-regions}, using live ordinary vertices only, with its two rejection checks. On success we take the strongly connected components of the internal light arcs and use the hierarchy, thresholds, tests, independent splits, relay tree, decision nodes and choices of \tref{Lemma}{lem:sp-finalimpl}. The split threshold of a component $C$ is $\lambda(C)$; a singleton has threshold zero. Only a component of live final vertices that are not released has a decision; a released vertex has none. The numerical tests of a retained arc always use $c$.

\paragraph{Records and exclusion.}
Exact vertex indices are used throughout. For every physical arc leaving a member of a new region we make a record. A bit of the record, called \emph{excluded}, starts clear and can be set only by one of the following three length rules:
\begin{enumerate}
\item at the birth of the region, if $c$ exceeds the current cap, whatever the status of the head;
\item at a failed test of a crossing choice, if $c$ exceeds the cap of that preparation;
\item at a split while the arc is internal, if $c\ge\lambda(C)$ for the component $C$ being split.
\end{enumerate}
Once set, the bit stays set. Within the region this implements the prescribed hierarchy deletions of retained arcs. An arc to a live ordinary vertex outside the new region is excluded at birth by rule~1, since the region is closed under forward light arcs.

\paragraph{Exit and zero lists.}
For every current component $C$ we keep
\begin{itemize}
\item the \emph{exit list} $\mathrm{Ex}_C$, a small integer set (\tref{Theorem}{thm:pre-sets}) of \emph{all} physical arcs from $C$ to live heads outside $C$, excluded arcs included, keyed by $(c,\text{tail identifier},\text{port})$, and
\item the \emph{zero list} $\mathrm{Zr}_C$, a doubly linked list of exactly those arcs of $\mathrm{Ex}_C$ whose bit is clear, one of which is chosen for the decision if the list is nonempty.
\end{itemize}
A crossing arc is \emph{registered} once, when its ends first lie in different components; at birth a head outside the region counts as lying in a different component. It never becomes internal again. If the head is live, the registration is inserted into the two structures of the tail component as specified and into the \emph{head list} of the head, which holds all incoming registrations of the head. If the head is reserved, the registration is placed on the \emph{suppressed list} of the head and in neither component structure. If the head is settled, the registration is discarded. Cross-pointers are kept throughout, and the component of a tail can always be found at that member. A choice must change only if the chosen arc leaves the zero list, the list acquires its first entry, or the component itself changes. Every time a registration with clear bit becomes active at a head, it receives its own input junction at that head, and it keeps this slot on changes of the component of its tail while the head stays live.

\begin{lemma}[Exit invariant]\label{lem:ar-region}
For every execution, with arbitrary names, the following hold.
\begin{enumerate}
\item For each current component $C$, $\min\mathrm{Ex}_C$ is exactly the minimum of $c$ over all physical arcs from $C$ to live vertices outside $C$.
\item Every committed reservation is permitted by \tref{Section}{sec:sp-search-contract}.
\item Successful construction and maintenance of regions, including changes of liveness, cost $O(\Nvis z)$ time and $O(\Nvis)$ system edits, excluding the work on ordinary links and flags, unsuccessful explorations, traversals and the constant work per decision test.
\item Every crossing arc with live head and with tail in a current component that is missing from the zero list has been excluded by one of the three length rules.
\end{enumerate}
\end{lemma}

The procedures for births and splits, for deaths and releases, and for reservations follow; the proof of \tref{Lemma}{lem:ar-region} is at the end of the section.

\subsection{Birth and Splits}\label{sec:ar-regions-splits}

\paragraph{Birth.}
The hierarchy is built as in \tref{Lemma}{lem:sp-finalimpl}. All transpose lists needed there are made from the outgoing arcs of the explored vertices. There are at most $4s$ such arcs on $s$ vertices, and at most $4k$ inside any initial strongly connected component, so the sorting and the median recursion take $O(sz)$ time, also for a region much larger than a component. At birth we register all arcs between distinct initial components and all arcs leaving the region. Within each initial component, \emph{every} physical arc, even an excluded one, is prelisted at the lowest common ancestor of the leaves of its endpoints in the split hierarchy. Only these pairs need a common ancestor. This ancestor is the split at which the arc first crosses. Separately, for an internal arc with clear bit, the setting of the bit is prelisted at the first node on the path from the root of the hierarchy to that common ancestor, inclusive, whose threshold $\lambda$ is at most $c$, if any. These lists are found by the binary jumps of \tref{Lemma}{lem:sp-finalimpl} in $O(z)$ time per arc. They implement also the deletion of a heavy arc whose endpoints stay together in one child.

\paragraph{Splits.}
An actual split of a component $C$ proceeds as in \tref{Algorithm}{alg:ar-split}. The head lists and suppressed lists stay in place.

\begin{algorithm}[htbp]
\caption{An actual split of a component $C$}\label{alg:ar-split}
\begin{algorithmic}[1]
\State retire the old decision and the relays above the children, and apply the prelisted exclusions
\State keep the list handles of the largest child under the old component number
\State give all other children fresh numbers and update the component identifiers of their members
\For{every already active crossing registration among the outgoing arcs of the moved members}
  \State move its entry in $\mathrm{Ex}_C$, and its entry in $\mathrm{Zr}_C$ if any, to the structures of its child
\EndFor
\State register once the arcs that newly cross, from the list at this common ancestor,
\Statex\hspace{\algorithmicindent}including the arcs from the large child into a small one
\State wire the decisions of all new components from their own lists
\end{algorithmic}
\end{algorithm}

Only the outgoing arcs of the moved members are scanned, and the arcs that newly cross are registered after the moves.
No scan of all arcs into a moved head is involved. Every member moves to a set of at most half the size each time, starting from size at most $k$. Since $\lvert\mathrm{Ex}_C\rvert\le4k$ and every set operation takes constant time, all moves cost $O(\Nvis z)$. Every hierarchy edge and every decision is created or retired only a constant number of times. Moving an arc that is not chosen needs no system edit, and the old choice was retired together with its decision.

\subsection{Deaths and Releases}\label{sec:ar-regions-release}

\paragraph{Settlement of a member.}
Before a live final member that is not a released vertex is settled, its component is first forced down to that singleton by the indicated splits.

\paragraph{Reservation of a component.}
When an entire component is reserved, its whole subtree is retired. There are no splits of a reserved component, neither at reservation nor at release.

\paragraph{Departing tails.}
All registrations out of departing members, including suppressed ones, are removed using their outgoing lists. A departing tail is unregistered even if the head is still reserved.

\paragraph{Heads leaving live service.}
When a head leaves live service, all its incoming registrations are removed from the structures of their tails by traversing its head list. They are discarded on settlement, and placed on the suppressed list of the head on reservation. Incident choice arrows are retired before the head wiring is destroyed. The same rule for heads applies to an ordinary vertex or a released vertex that is settled directly. If a reserved member is settled, its suppressed list is disposed of.

\paragraph{Release.}
If a reserved member is released, \emph{every} surviving registration on its suppressed list is restored to its live head list and to the current exit list of its tail component; registrations with clear bit are also restored to the current zero list, with new input slots, and every decision that is no longer a sink is wired. This includes the arcs first registered while the head was reserved. A released member has no outgoing retained arcs. Its physical outgoing list remains available for the actual scans of distances.

\subsection{Reservation Check}\label{sec:ar-regions-check}

After a trace passes the component test at a sink decision of a component $C$, that is, $\lambda(C)\le T$ and $C$ has no chosen exit, the reservation of $C$ is proposed and checked as in \tref{Algorithm}{alg:ar-check}. The test of \tref{line}{alg:ar-check-min} uses real arcs, even if a view is corrupted. No other action of the batch splits $C$, and before the reservations of a batch there are no releases or settlements. Earlier reservations in the batch only shrink the set of live heads outside $C$.

\begin{algorithm}[htbp]
\caption{Reservation check for a sink component $C$}\label{alg:ar-check}
\begin{algorithmic}[1]
\Statex \emph{At the sink decision:}
\If{$\min\mathrm{Ex}_C\ge W$, where the minimum of an empty set is $+\infty$}\label{alg:ar-check-min}
  \State propose the reservation of $C$
\EndIf
\Statex \emph{Immediately before committing a proposed reservation of $C$:}
\State mark the members of $C$\label{alg:ar-check-mark}
\For{every member $x$ of $C$}
  \State check that $x$ is live
  \For{every arc $xv$ on the actual outgoing list of $x$}
    \If{$v$ is currently live and unmarked}
      \State require $c(xv)\ge W$
    \EndIf
  \EndFor
\EndFor
\State clear the marks
\If{all checks succeeded}
  \State commit the reservation of $C$
\Else
  \State do not reserve $C$\label{alg:ar-check-commit}
\EndIf
\end{algorithmic}
\end{algorithm}

The independent verification of \tref{lines}{alg:ar-check-mark}--\ref{alg:ar-check-commit} checks the liveness of the members in the same pass as the arcs, at constant cost per member. \emph{If the check fails, the component is not reserved.} Omitting a reservation is always permitted by \tref{Section}{sec:sp-search-contract} and affects only the running time. Whenever the test of \tref{line}{alg:ar-check-min} has passed, the check succeeds, for every outcome: by part~1 of \tref{Lemma}{lem:ar-region} and the batch order, every arc from $C$ to a head that is live and outside $C$ at the commit was tested in the frozen state (see the proof of \tref{Lemma}{lem:ar-region}). These scans take time linear in the number of reserved members overall.

\begin{proof}[Proof of \tref{Lemma}{lem:ar-region}]
\emph{The list invariants.} We show by induction over the execution that for every current component $C$, the exit list $\mathrm{Ex}_C$ holds exactly the physical arcs from $C$ to live heads outside $C$, and $\mathrm{Zr}_C$ exactly those among them with clear bit; part~1 follows. At birth every physical arc leaving a member gets a record, and the arcs between initial components and those leaving the region are registered, in the exit list if the head is live, in the suppressed list if it is reserved. Arcs inside an initial component are registered at the split where they first cross. Each step preserves the invariants:
\begin{itemize}
\item a split moves both entries of every active registration of a moved tail, and registers the newly crossing arcs in both directions after the prelisted exclusions; a change of the component of the head never affects the lists of the tail;
\item when a head is reserved, its registrations move from the lists of their tails to its suppressed list, both when the reservation follows the registration and when the head is already reserved at registration;
\item when a head is settled, its registrations are discarded, which is correct since settlement is permanent; a reserved head that is settled disposes of its suppressed list;
\item when a head is released, every surviving suppressed registration is restored to the exit list of the current component of its tail, found at that member;
\item when a tail is reserved or settled, its component is retired or forced down to a singleton, and all its registrations, suppressed ones included, are removed;
\item when an ordinary head enters a new region, the older registrations into it stay in the lists of their tails; their bits were set at the birth of their own regions, as no later assignment can add a retained exit.
\end{itemize}
The bits are set only by the three length rules and are never cleared. A suppressed registration cannot be tested while suppressed, so its bit stays as it was; if the restored arc is subsequently chosen and traversed, its length is tested then. Hence a crossing arc with live head and tail in a current component that is not on the zero list is on the exit list with its bit set, which is part~4.

\emph{No cycles in the final part.} All live arcs with clear bit between regions point to earlier final regions or end at released vertices: an arc to a vertex that was ordinary at the birth of its region was excluded by forward closure, reserved heads are always final, and a restored arc ends at a released vertex, which has no outgoing step. Within a region, a cycle between initial components contradicts their definition, and a cycle among descendants of a split would project, at their first separating split, to a cycle among the strongly connected components under the lengths strictly below that threshold. Later changes only delete such arcs. Hence the final part cannot cause a cycle of the system. Ordinary cycles still consist of complete links with their wiring.

\emph{Cost.} Every registration is made from the outgoing arcs of a member, at most four per member, so there are at most $4\Nvis$ registrations, whatever the in-degrees. Each registration is activated at most twice, at registration and at restoration, and suppressed at most once, since a released vertex is never reserved again. Thus all scans of head lists, activations of lists, edits of choices, and births and retirements of junctions number $O(\Nvis)$, including initially empty lists. Together with the costs of births and splits in \tref{Section}{sec:ar-regions-splits}, this gives part~3. The bound on outgoing arcs is the only bound on physical degrees that is used.

\emph{Reservations.} Consider a proposed reservation of a sink component $C$. By part~1, the test $\min\mathrm{Ex}_C\ge W$ concerns the arcs from $C$ to heads that are live outside $C$ in the frozen state. By the batch order this is a superset of the arcs from $C$ to heads that are live outside $C$ at the commit: no action of the batch splits $C$, no release or settlement precedes the reservations, and earlier reservations of the batch only remove heads. So every arc relevant at the commit was tested in the frozen state, and the explicit check succeeds; the members of $C$ are still live, since at most one decision of $C$ is reached in a batch (\tref{Lemma}{lem:ar-batch}). Independently of part~1, the explicit check verifies the reservation rule of \tref{Section}{sec:sp-search-contract} literally on the actual outgoing arcs and the exact liveness of the heads, and a failed check commits nothing; arcs to heads reserved earlier in the batch or by open ancestors are unrestricted, as the rule allows. The components are disjoint and have at most $k\le J^{10}$ members. There is at most one request per trace, at most as many traces as seeds, and at most one reservation per vertex, so the total reserved in a preparation is at most $k$ times the seed count, which is within $J^{100}$ times the seed count. This gives both size bounds of \tref{Section}{sec:sp-search-contract} and proves part~2.
\end{proof}

In particular the conclusions of \tref{Lemma}{lem:ar-trunc} on prefixes and possible offers hold unconditionally, and the remaining analysis of a trial concerns only its running time. That analysis must handle long incoming chains, including those at a released vertex that is reached from many different ordinary tails.

\section{Forward Locality}\label{sec:ar-forward}

This section proves the locality statements that the analysis of a trial needs in place of \tref{Section}{sec:sp-locality}. In the physical graph of \tref{Theorem}{thm:main} every vertex has in-degree and out-degree at most two, so undirected neighborhoods of polynomial radius are small, and \tref{Lemmas}{lem:sp-range}, \ref{lem:sp-collision}, \ref{lem:sp-shift} and~\ref{lem:sp-wit} measure every distance in them. In the implicit phase digraph $G_S$ of \tref{Section}{sec:ar-implicit-graph} the in-degree is unbounded, and an undirected ball of radius two can contain the whole graph. We therefore work only with forward neighborhoods, whose size is exponential only in their radius because the out-degree is at most four. We prove, for every outcome of the random choices, that every view relates its holder to its actual rows within short hop distance in both directions, that every link relates its tail to its ticket tail in both directions and to its head in the forward direction, and that a trace stays within a forward ball around its seed (\tref{Lemma}{lem:ar-range}); we define the exceptional sets as forward neighborhoods of colliding and shift-marked vertices and bound their expected size by a negligible fraction of $H$ (\tref{Lemma}{lem:ar-allow}); and we prove the local consequences of regularity (\tref{Lemmas}{lem:ar-wit} and~\ref{lem:ar-batch}) and the charge of all exceptional work to the first bad vertex on a supplying path (\tref{Lemma}{lem:ar-exception}), which also gives $\E\Nvis=O(H)$. The guards of \tref{Section}{sec:sp-locality-guards} are used unchanged, with the changes of \tref{Section}{sec:ar-regions}. We use the trial of \tref{Proposition}{prop:ar-trial}, the deterministic bounds of \tref{Lemma}{lem:ar-trunc} and the partial seed count~\eqref{eq:ar-parts}. Errors that are proportional to $N$ in \tref{Section}{sec:sp-locality} are proportional to $H$ here. \tref{Section}{sec:ar-learning} uses these lemmas for the validity of learned trees and for hidden exits.

\paragraph{Setting.}
Throughout this section and \tref{Section}{sec:ar-learning} we fix a large trial, that is, a trial with quota $H>H_0$, on a fixed phase digraph $G_S$. Its calls have levels $i\le i^*$ and depths $d=i^*-i$, and the root call has no preparation (\tref{Section}{sec:ar-trials}). As in \tref{Sections}{sec:ar-implicit}--\ref{sec:ar-regions}, ``physical arc'' means an arc of $G_S$ and ``physical vertex'' a vertex of $G_S$. For vertices $u,v$ let $\hop(u,v)$ be the least number of arcs of a directed path from $u$ to $v$ in $G_S$ ($\infty$ if there is none), and put
\[
\mut(u,v)=\max\bigl(\hop(u,v),\hop(v,u)\bigr).
\]
The \emph{forward ball} of radius $l$ around $v$ is $\mathcal N^+_l(v)=\{u:\hop(v,u)\le l\}$, and for a set $Y$ of vertices $\mathcal N^+_l(Y)=\bigcup_{v\in Y}\mathcal N^+_l(v)$. Since every vertex of $G_S$ has at most four outgoing arcs,
\begin{equation}\label{eq:ar-fw-ball}
\lvert\mathcal N^+_l(v)\rvert\le1+4+\dots+4^l<4^{l+1}.
\end{equation}
We use the radii of \tref{Section}{sec:sp-locality},
\[
D_d=J^{30(d+1)},\qquad D'=2^{\lfloor J/32\rfloor},\qquad \beta=2^{\lfloor J/8\rfloor},\qquad r_{\rm sh}=J^{200}.
\]
The shift radius $r_{\rm sh}$ is unrelated to the root $r$ of the arborescence problem. As in \tref{Section}{sec:sp-locality}, the bound on $h$ of \tref{Lemma}{lem:pre-params}, which holds with $N\le2n^2$, gives
\begin{equation}\label{eq:ar-fw-radii}
J^{200}(1+D_h)<D'
\end{equation}
for sufficiently large $n$; in particular $(h+1)J^{30}(1+D_h)<D'$ and $r_{\rm sh}<D'$. The names are independent uniform $\beta$-bit strings, fresh in every trial and independent of the shift $Z$. Recall from \tref{Lemma}{lem:ar-trunc} the set $\mathcal R_H$ of the first $4H$ reachable vertices in prefix order, the set $\mathcal O$ of possible offers, and the set $V(\mathcal O)$ of their heads, with $\lvert V(\mathcal O)\rvert\le\lvert\mathcal O\rvert\le1+16H$. They are fixed up to translation before any coin is drawn. A seed is identified with its offer, and the \emph{head} of a seed is the vertex at which the offer arrives. A position or action of a traversal is \emph{supplied} by the seed from which the trace, the tree path or the walk leading to it starts.

\subsection{What a False Equality Can Affect}\label{sec:ar-forward-range}

A view is compared with physical data only through names, and two distinct vertices can have the same name. The first lemma bounds, for every outcome and hence also on collisions, how far the consequences of a comparison can reach. A \emph{row} of a view is \emph{actual} at a vertex $y$ if its exact reference (\tref{Section}{sec:sp-cache-dir} and \tref{Lemma}{lem:sp-dir}) leads to $y$; the bound concerns the vertex found by the exact reference, without regard to the stored parent of the row.

\begin{lemma}[Range for every outcome]\label{lem:ar-range}
For every outcome of the shift and the names the following hold.
\begin{enumerate}[label=(\roman*)]
\item Every actual row vertex $y$ of a view written at a vertex $a$ at depth $d$ satisfies $\mut(a,y)\le D_d$.
\item Every link $x\to b$ born at depth $d$, with ticket $(y,b)$, satisfies $\mut(x,y)\le D_d$ and $\hop(x,b)\le D_d$.
\item The positions reached on a trace from a supplying seed with head $u$, and the locations and compared names of the local actions that it supplies, lie in $\mathcal N^+_{D'}(u)$. For an action on a small cycle this holds after allowing the continuation around that cycle.
\end{enumerate}
These bounds concern logical walks, queries and explorations. They exclude unvisited branches and the historical incidence lists that are disposed of at a death.
\end{lemma}

\begin{proof}
We prove (i) and (ii) together by induction on the depth $d$. There is no write and no link birth at depth zero, since the root call has no preparation; hence every view read at depth one is a singleton.

\emph{Links.} A proposal at depth $d$ uses a view of its root $x$ written at a strictly smaller depth, or the singleton of $x$, together with the actual last port of one row $y$. By (i) at the smaller depth, the ticket tail satisfies $\mut(x,y)\le D_{d-1}$, and the ticket head $b$, one physical arc after $y$, satisfies
\[
\hop(x,b)\le\hop(x,y)+1\le D_{d-1}+1\le D_d.
\]
Thus every link born at depth $d-1$ or earlier has forward reach $\hop(x,b)\le D_{d-1}+1$ from its tail.

\emph{Writes on a cycle.} Consider a cancellation or an exchange that permits a write. By the age guard of \tref{Section}{sec:sp-locality-guards}, as applied in \tref{Section}{sec:ar-regions-service}, every link of the reported cycle has birth depth strictly smaller than $d$. This includes the newest link, which belongs to the frozen graph of the batch. The newest link is unflagged by \tref{Lemma}{lem:sp-flag-forest}(i). The second flag walk therefore ends at or before its tail. Hence every recipient of the write and every input root lies on this directed cycle, which has fewer than $k$ links. Consecutive cycle vertices are at forward distance at most $D_{d-1}+1$, so any two vertices of the cycle are at forward distance at most $(k-1)(D_{d-1}+1)$ in either direction. An imported row $y$ at an input root $a'$ satisfies $\mut(a',y)\le D_{d-1}$. For every recipient $a$ we obtain
\[
\mut(a,y)\le(k-1)(D_{d-1}+1)+D_{d-1}\le(k+1)D_{d-1}<D_d,
\]
where the middle inequality uses $D_{d-1}\ge J^{30}>k$.

\emph{Corrections.} A correction at a root $x$ uses an actual row $y$ of the view of $x$ read at a smaller depth, and walks $y\leadsto a\leadsto x$ through each recipient $a$ along fewer than $J^{12}$ older links (the walk has at most $J^{12}$ positions, positions include junctions, and a walk with $J^{12}$ positions has fewer than $J^{12}$ links). Each of these links has forward reach at most $D_{d-1}+1$. The old view supplies the raw route from $x$ to $y$ and from every row $y'$ back to $x$, each of length at most $D_{d-1}$. For every row $y'$ of the written view and every recipient $a$,
\begin{align*}
\hop(a,y')&\le\hop(a,x)+\hop(x,y')\le(J^{12}-1)(D_{d-1}+1)+D_{d-1},\\
\hop(y',a)&\le\hop(y',x)+\hop(x,y)+\hop(y,a)\le2D_{d-1}+(J^{12}-1)(D_{d-1}+1),
\end{align*}
and both are at most $(J^{12}+2)D_{d-1}<D_d$, since $J^{12}-1\le D_{d-1}$.

These are all the writes, so (i) holds at depth $d$. The argument used only the exact references and the actual walks, so it holds even when a name comparison matched the wrong vertex. A lazy tag on a rope stores a whole immutable view whose rows are near all of its recipients, and moving lazy tags in a representation change preserves the recipients, so lazy tags satisfy (i) as well.

\emph{Part (iii).} We add up the forward distances that a supplied position or action can cover; by (i) and (ii) every link and every row costs at most $D_h+1$ hops. A trace has at most $3k$ positions, and a reported cycle at most $k$ more. A position in a combining chain represents the receiver from the first step into its chain, so we count the full tail-to-head distance of the link at that first step, and nothing for the other positions of the chain. In a final component we allow $k$ hops to any member and one more hop for a crossing arc, which is at most $D_h+1$ since $D_h\ge J^{30}>k$. We include both possible flag walks, each of at most $J^{12}$ steps, the distance from the root to the starting row of a correction, an old view and the head of one of its ports, a ticket, and the discovery limit $K=J^{15}$ of a final exploration. The sum of these distances is at most
\[
 \underbrace{3k(D_h+1)}_{\text{trace}}+\underbrace{k(D_h+1)}_{\text{cycle}}+\underbrace{2J^{12}(D_h+1)}_{\text{flag walks}}+\underbrace{3(D_h+1)}_{\text{row, port head, ticket}}+\underbrace{J^{15}}_{\text{discovery}},
\]
which is at most $(4J^3+2J^{12}+J^{15}+3)(1+D_h)$ and hence less than $J^{30}(1+D_h)$, and $J^{30}(1+D_h)<D'$ by~\eqref{eq:ar-fw-radii}. The bound includes attempts that fail a guard. At a conflict between two walks we use the route from each supplying seed to the intersection. Since every link has forward reach at most $D_h+1$ whatever its age, the argument uses no age restriction on main traces.
\end{proof}

We now define the collision set and record what holds away from it. Call a possible seed head $u\in V(\mathcal O)$ \emph{colliding} if two distinct vertices of $\mathcal N^+_{10D'}(u)$ have equal names, and let
\[
\vec{\mathcal E}_{\rm col}=\bigcup\bigl\{\mathcal N^+_{5D'}(u):u\in V(\mathcal O)\text{ colliding}\bigr\},
\]
including possible seed heads that are never used. Since $V(\mathcal O)$ is fixed before the coins and the names are independent of the shift, $\vec{\mathcal E}_{\rm col}$ is a function of the names alone. A link birth supplied by a colliding seed is called \emph{suspect}, even if it is correct.

\begin{lemma}[Faithful comparisons]\label{lem:ar-forward-names}
For every outcome the following hold.
\begin{enumerate}[label=(\roman*)]
\item\label{it:ar-names-root} A root query supplied by a noncolliding seed has genuine physical paths for the reachability it reports, before any completeness of a view is proved. In particular the ticket tail of the link it proposes is reached in fewer than $k$ physical steps at the test, and the link has a forward walk of at most $k$ physical arcs, each of length at most its test.
\item\label{it:ar-names-suspect} If a suspect link occurs on a trace, on a flag walk or on a small circuit leading to a vertex $a$, then $a\in\vec{\mathcal E}_{\rm col}$. Likewise, if a colliding seed executes a write, a mark or a correction at a location that reaches $a$ within $D'$ hops, then $a\in\vec{\mathcal E}_{\rm col}$.
\item\label{it:ar-names-history} Let a fact be required at $a\notin\vec{\mathcal E}_{\rm col}$. Every preceding action with a raw forward route of at most $D'$ hops to $a$ made faithful name comparisons. One may expand a write into its input views and the links used in it, and a link birth into the view read at its tail; on every branch of this expansion the copied tree edges are actual historical flags.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ar-names-root} Every row keeps immutable physical port data: its port numbers, head names and physical length codes, with enabled lengths never below the rounded physical lengths (\tref{Section}{sec:ar-regions-service}). The root row and every matched internal adjacency are identified by names of vertices in the ball $\mathcal N^+_{10D'}(u)$ of the supplying seed head $u$, by \tref{Lemma}{lem:ar-range}(iii). On a noncolliding seed these names are distinct, so each matched adjacency is a real physical arc. Hence the ticket tail is reached in fewer than $k$ physical steps at the test, and the link has a forward walk of at most $k$ such steps.

\ref{it:ar-names-suspect} The birth seed of a suspect link reaches the tail of the link within $D'$ hops, by \tref{Lemma}{lem:ar-range}(iii). The remaining logical path from that tail to $a$ costs fewer than $D'$ further hops by the same raw bounds. Hence $a\in\mathcal N^+_{2D'}(u)\subseteq\vec{\mathcal E}_{\rm col}$ for the colliding birth seed head $u$. The same argument applies to a colliding seed executing a write, a mark or a correction at a location that reaches $a$ within $D'$. For a conflicting walk we include the route to the hit and the suffix to $a$.

\ref{it:ar-names-history} If a preceding action with a raw forward route of at most $D'$ to $a$ had an unfaithful comparison, its supplying seed would be colliding and $a$ would lie in $\vec{\mathcal E}_{\rm col}$ by~\ref{it:ar-names-suspect}. The input roots of a write reach the recipient by the circuits in the proof of \tref{Lemma}{lem:ar-range}. On every branch that expands previous writes or links used in a write, the depth decreases. Even including an initial trace, the total forward distance on a branch is at most $(h+1)J^{30}(1+D_h)<D'$, by~\eqref{eq:ar-fw-radii}. Hence all comparisons in these histories are faithful, and by induction on the writes the copied tree edges are actual historical flags. This assertion does not require that all other state changes, such as the loss of incoming links at a death, have dependencies of decreasing depth.
\end{proof}

\subsection{One Shift Including Floor Crossings}\label{sec:ar-forward-shift}

The second source of exceptions is the shift. A width $W$ of the grid is \emph{proper} if $W<U$; every proper width is a power of $F$ that divides $U/2$. The marks below are defined on the fixed sets of \tref{Lemma}{lem:ar-trunc}, before the shift is drawn, except for the partial seed heads, which are counted deterministically.

\begin{definition}[Shift marks and forward exceptional sets]\label{def:ar-fw-marks}
Mark a location $v$ if one of the following holds:
\begin{itemize}
\item $v$ is the head of a possible offer of $\mathcal O$, or $v\in\mathcal R_H$ and the key is the true rank $\delta(v)$; and the key lies within $r_{\rm sh}c(e)$ strictly below a grid boundary of some proper width $W\ge Fc(e)$, for some physical arc $e$ whose tail lies in $\mathcal N^+_{r_{\rm sh}}(v)$; or
\item $v$ is the head of a seed of a partial nonroot call.
\end{itemize}
Let $\vec{\mathcal E}_{\rm sh}$ be the set of marked locations. For $0\le t\le r_{\rm sh}$ put
\[
\vec{\mathcal E}_t=\mathcal N^+_t\bigl(\vec{\mathcal E}_{\rm col}\cup\vec{\mathcal E}_{\rm sh}\bigr)=\bigcup_{v\in\vec{\mathcal E}_{\rm col}\cup\vec{\mathcal E}_{\rm sh}}\mathcal N^+_t(v).
\]
\end{definition}

The sets $\vec{\mathcal E}_t$ increase with $t$. Regularity is always \emph{pulled back} along a route that ends at the location under consideration. By the triangle inequality for $\hop$, if $t+l\le r_{\rm sh}$, then
\begin{equation}\label{eq:ar-pull}
v\notin\vec{\mathcal E}_{t+l}\quad\text{and}\quad\hop(u,v)\le l\qquad\Longrightarrow\qquad u\notin\vec{\mathcal E}_t .
\end{equation}
Indeed, if $u\in\mathcal N^+_t(w)$ for a base vertex $w$, then $\hop(w,v)\le t+l$ and $v\in\vec{\mathcal E}_{t+l}$.

In a trial an event count is \emph{negligible} if its expectation is at most $H2^{-J^{500}}$ for sufficiently large $n$. Whenever we use this term, the estimates remain valid after multiplication by fixed polynomial factors in $J$ and by factors $2^{O(J^{15})}$.

\begin{lemma}[Allowances]\label{lem:ar-allow}
For sufficiently large $n$, $\E\lvert\vec{\mathcal E}_{r_{\rm sh}}\rvert\le H2^{-J^{800}}$.
\end{lemma}

\begin{proof}
We bound the contributions of collisions and of marks separately and enlarge each deterministically by~\eqref{eq:ar-fw-ball}.

\emph{Collisions.} Fix $u\in V(\mathcal O)$. The ball $\mathcal N^+_{10D'}(u)$ has fewer than $4^{10D'+1}$ vertices, hence fewer than $4^{20D'+2}$ pairs, and each pair of distinct vertices has equal names with probability $2^{-\beta}$. By a union bound over pairs, $u$ is colliding with probability less than $4^{20D'+2}2^{-\beta}$. A colliding $u$ contributes $\mathcal N^+_{5D'}(u)$, and after enlargement by $r_{\rm sh}$ at most $\lvert\mathcal N^+_{5D'+r_{\rm sh}}(u)\rvert<4^{5D'+r_{\rm sh}+1}$ vertices. Since $\lvert V(\mathcal O)\rvert\le1+16H$ and $r_{\rm sh}<D'$, the expected contribution is at most
\[
(1+16H)\,4^{20D'+2}\,4^{5D'+r_{\rm sh}+1}\,2^{-\beta}\le(1+16H)\,4^{26D'+3}\,2^{-\beta}.
\]

\emph{Shift marks.} Fix an unshifted key and an arc $e$. The shift $Z$ is uniform on $\{0,\dots,U/2-1\}$, and every proper width divides $U/2$, so the translated key is uniform modulo every proper width $W$. The window of $r_{\rm sh}c(e)$ integer positions strictly below a boundary of width $W$ is hit with probability at most $r_{\rm sh}c(e)/W$. Summing over the proper widths $W\ge Fc(e)$, a geometric series with ratio $1/F$ starting at the first eligible width, the probability of a mark is at most $(r_{\rm sh}/F)/(1-1/F)$. There are at most $\lvert\mathcal O\rvert+\lvert\mathcal R_H\rvert\le1+20H$ keys. For each key the arcs with tail in the forward $r_{\rm sh}$-ball of its location number fewer than $4\cdot4^{r_{\rm sh}+1}=4^{r_{\rm sh}+2}$. The partial nonroot seed heads number at most $4H(h+1)2^{-J^{1100}}$ by \tref{Lemma}{lem:ar-trunc} and~\eqref{eq:ar-parts}, deterministically. Enlarging by $r_{\rm sh}$ multiplies by less than $4^{r_{\rm sh}+1}$, and the expected contribution of the marks is at most
\[
4^{r_{\rm sh}+1}\Bigl((1+20H)\,4^{r_{\rm sh}+2}\,\frac{r_{\rm sh}/F}{1-1/F}+4H(h+1)2^{-J^{1100}}\Bigr).
\]

\emph{Conclusion.} With $H\ge1$, $\beta=2^{\lfloor J/8\rfloor}$, $D'=2^{\lfloor J/32\rfloor}$, $r_{\rm sh}=J^{200}$, $F=2^{J^{1000}}$ and $h=O(J)$, both bounds are at most $\frac12H2^{-J^{800}}$ for sufficiently large $n$. No schedule of the search is conditioned on: the keys and arcs are fixed before the shift, the names are independent of it, and the adaptive marks at partial seed heads enter only through their deterministic count.
\end{proof}

\subsection{Witnesses and Batching}\label{sec:ar-forward-wit}

As in \tref{Section}{sec:sp-locality-wit}, a live vertex is \emph{witnessed} in a preparation if it is reached from a seed of that preparation by at most $J^{40}$ light physical steps. The next lemma lists the local consequences of regularity. It replaces \tref{Lemma}{lem:sp-wit}.

\begin{lemma}[Local consequences]\label{lem:ar-wit}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item\label{it:ar-wit-settle} Let a walk of at most $J^{100}$ light steps start at a seed of a preparation and end at a live vertex outside $\vec{\mathcal E}_{J^{100}}$. Then the call of that preparation is full and the endpoint belongs to its settlement set.
\item\label{it:ar-wit-act} Let a main or flag activation in a preparation be located at a live vertex outside $\vec{\mathcal E}_{J^{100}}$, where a relay is located at its entering member and a passed decision at each of its members. Then the location is witnessed in that preparation, the call of that preparation is full, and the location belongs to its settlement set.
\item\label{it:ar-wit-release} Every released vertex lies in $\vec{\mathcal E}_{J^{100}}$.
\item\label{it:ar-wit-walk} Let a light walk of at most $J^{80}$ steps end at a live vertex outside $\vec{\mathcal E}_{J^{110}}$. Then all vertices of the walk are live and have never died. If the endpoint is ordinary, all vertices of the walk are ordinary.
\item\label{it:ar-wit-anc} A past preparation that witnessed a still live vertex outside $\vec{\mathcal E}_{J^{100}}$ belongs to a strict ancestor of the current call.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ar-wit-settle} Let $u$ be the head of the seed. By~\eqref{eq:ar-pull} with $t=0$ and $l=J^{100}$, $u$ lies neither in $\vec{\mathcal E}_{\rm col}$ nor in $\vec{\mathcal E}_{\rm sh}$. In particular $u$ is not the head of a seed of a partial nonroot call, and since the root call has no preparation, the call is full. The offer of the seed is below the ceiling $B$ of the call. If the walk is empty, the endpoint is $u$ and its rank is at most the offer. Otherwise let $c_{\max}$ be the largest perturbed length of an arc of the walk. The walk is light, so $c_{\max}\le T=W/F$ for the width $W$ of the call, and all tails of its arcs lie in $\mathcal N^+_{J^{100}}(u)\subseteq\mathcal N^+_{r_{\rm sh}}(u)$. The rank of the endpoint is at most the offer plus $J^{100}c_{\max}$. If it were at least $B$, the offer would lie within $J^{100}c_{\max}<r_{\rm sh}c_{\max}$ strictly below the boundary $B$ of width $W\ge Fc_{\max}$, and $u$ would be marked. Hence the rank of the endpoint is below $B$, and the endpoint, being live, settles by the contract of a full call (\tref{Section}{sec:sp-search-contract}).

\ref{it:ar-wit-act} If the supplying seed is colliding, the location lies in $\mathcal N^+_{D'}$ of its head by \tref{Lemma}{lem:ar-range}(iii), hence in $\vec{\mathcal E}_{\rm col}\subseteq\vec{\mathcal E}_{J^{100}}$, contrary to the premise. So the seed is noncolliding, and it suffices to show that the location is witnessed, that is, reached from the supplying seed by fewer than $J^{40}$ light physical steps. Every link leading to the activation has a physical walk at its test, by \tref{Lemma}{lem:ar-range} and \tref{Lemma}{lem:ar-forward-names}\ref{it:ar-names-root}; a step of a suspect link would put the location in $\vec{\mathcal E}_{\rm col}$ by \tref{Lemma}{lem:ar-forward-names}\ref{it:ar-names-suspect}. For a passed component we use at most $k$ light steps at its threshold to any member, including the chosen exit tail; before the test passes, only the entry member is used. Each passed crossing arc is itself light. A correction walk starts at a row that is actually reachable from the querying root, by \tref{Lemma}{lem:ar-forward-names}\ref{it:ar-names-root}. Even rejected walks activate only along passing arrows. These witnesses, including further region discovery, have fewer than $J^{40}$ steps: a trace has at most $3k$ positions and a cycle at most $k$, a flag walk at most $J^{12}$ steps, every link expands into at most $k$ physical steps, and a discovery is within $K=J^{15}$; the components are bounded by $3k\cdot k$, $J^{12}k$ and $J^{15}$. This includes a chain position below a quota stop. Now apply~\ref{it:ar-wit-settle} to this walk, which ends at the live location outside $\vec{\mathcal E}_{J^{100}}$.

\ref{it:ar-wit-release} Let $x$ be a released vertex. It was reserved as a member of a component whose sink decision passed in the preparation of some call, it was live at that preparation, and it was released at the closure of that call because it was not settled by then (\tref{Section}{sec:sp-search-contract}). Suppose that $x\notin\vec{\mathcal E}_{J^{100}}$. Then~\ref{it:ar-wit-act}, applied to $x$ as a member at that passed decision, shows that the call is full and that $x$ belongs to its settlement set, so $x$ is settled by the return of the call and is never released. This contradiction shows $x\in\vec{\mathcal E}_{J^{100}}$.

\ref{it:ar-wit-anc} By~\ref{it:ar-wit-settle} the past preparation belongs to a full call that settles the vertex by its return. Since the vertex is still live, that call has not returned. It is therefore open, hence an ancestor of the current call, and it is a strict ancestor since the current call has only the current preparation.

\ref{it:ar-wit-walk} Let $v$ be the endpoint. Every vertex $u'$ of the walk satisfies $\hop(u',v)\le J^{80}$, so $u'\notin\vec{\mathcal E}_{J^{110}-J^{80}}\supseteq\vec{\mathcal E}_{J^{100}}$ by~\eqref{eq:ar-pull}. Suppose that some vertex of the walk is not live, and let $u'$ be the last one. Its successor on the walk is live.

If $u'$ is settled, then $u'\in\mathcal R_H$ by \tref{Lemma}{lem:ar-trunc}. It was settled before the current preparation started, so its rank is below the current floor $L$, by \tref{Claim}{cl:sp-search-floors} (the order of floors): every preparation that starts after the settlement of a vertex has its floor above the rank of that vertex. On the other hand $\delta(v)\ge L$ by~\ref{it:sp-e2}, since $v$ is live. Let $c_{\max}\le T$ be the largest arc length on the suffix from $u'$ to $v$. Then $\delta(u')<L\le\delta(v)\le\delta(u')+J^{80}c_{\max}$, so the true rank of $u'$ lies within $r_{\rm sh}c_{\max}$ strictly below the boundary $L$ of the current width $W\ge Fc_{\max}$, and $u'$ would be marked; this contradicts $u'\notin\vec{\mathcal E}_0$. (If $L=0$ the case cannot occur.)

If $u'$ is reserved, its successor, which is live now, was live when the reservation was taken and lay outside the reserved component, by \tref{Lemma}{lem:ar-trunc}. The arc from $u'$ to it was then a crossing arc of the reserved component, so its length is at least the reserving width. The reservation is held by an open call, whose width is at least the current width $W>T$. This contradicts lightness.

Hence all vertices of the walk are live. None of them was released, by~\ref{it:ar-wit-release}, so none has ever died.

Suppose now that $v$ is ordinary and that some vertex of the walk is final. Take the last final vertex $u'$; its successor $u''$ is ordinary. The assignment of $u'$ to its final region was witnessed, by the trace and discovery bounds above, so by~\ref{it:ar-wit-anc} it occurred in an ancestor call or earlier in the current batch, at a cap at least the current cap. The arc $u'u''$ was light at that cap, and $u''$ was live then, since it never died. The forward closure of the region would have made $u''$ final as well if it was still ordinary. This contradiction, repeated along the walk, shows that all vertices are ordinary.
\end{proof}

\begin{lemma}[One activation per batch]\label{lem:ar-batch}
In one preparation, every auxiliary identity activates at most once in its system. An ordinary physical port has at most one outgoing transmission along a link and at most one stop action. A vertex lies on at most one reported cycle, and at most one decision of its current final component is reached. In the flag system every flag is traversed at most once.
\end{lemma}

\begin{proof}
The initial activation takes a union of paths. Extensions mark new positions immediately and end in a join at any marked position. The cycles of a function are disjoint. In the flag system a repeated start or a hit rejects the later walk before it repeats a position, even when the earlier attempt failed. Reached positions stay marked for the whole batch, by the conventions for starts and hits in \tref{Section}{sec:sp-entries-flags}. Decisions and positions are frozen until all reports have been read. The bound is per position; there is no constant bound on the number of junctions at one receiver.
\end{proof}

The last lemma of this section designates the exceptional occurrences. The charge is indexed by a pair of a vertex and a full call, not by a seed: a vertex $v\in\vec{\mathcal E}_{r_{\rm sh}}$ may be the head of links from $\Theta(H)$ regular seeds, but each such seed reaches $v$ along a genuine light route, which forces $v$ to settle in the call of that seed. So at most $h+1$ calls can have such a route, and within one preparation the port of $v$ transmits once.

\begin{lemma}[Charging the first bad vertex]\label{lem:ar-exception}
In both traversal systems one can designate exceptional occurrences, together with their bounded incidences, such that their number is negligible and every other activation is of an identity that is retired by the return of its call. For every $t\le r_{\rm sh}$ the following numbers are negligible: ordinary root actions and failed-link actions at vertices of $\vec{\mathcal E}_t$; cycle reports whose newest tail lies in $\vec{\mathcal E}_t$; stops at released vertices; and passed decisions with a member in $\vec{\mathcal E}_t$. These estimates allow the full cost of an unsuccessful exploration at each such request. Moreover $\E\Nvis=O(H)$, where $\Nvis$ is the number of identifiers touched by the trial (\tref{Section}{sec:ar-trials-access}).
\end{lemma}

\begin{proof}
\emph{Partial preparations.} We set aside the partial preparations: by~\eqref{eq:ar-parts} there are at most $4H(h+1)2^{-J^{1100}}$ partial seeds, and each supplies at most $2^{O(J^{15})}$ work by the bounds below.

\emph{Bad seeds.} A vertex belongs to at most $h+1$ full settlement sets, since the calls that settle it are nested. In a full call every seed head belongs to the settlement set. Hence the supplies from seeds whose head is marked or colliding cost negligibly, counting each seed once per call, if every seed supplies a bounded amount of work. It does: a seed supplies at most $3k$ main positions in its own trace, a constant number of stop and cycle actions there, $O(J^{12})$ flag positions per action, and at most $4^{J^{15}+1}$ discoveries per attempted exploration, by~\eqref{eq:ar-fw-ball}. In a tree with several seeds we use a supplying path within that tree. For a small cycle we take the trace of its newest tail and also allow the short circuit. No witness needs to continue across a long sequence of joins. With at most $(h+1)\lvert\vec{\mathcal E}_0\rvert$ pairs of a seed head and a full call, \tref{Lemma}{lem:ar-allow} makes this negligible.

\emph{Unmarked seeds reaching a bad vertex.} Now let the seed be unmarked and noncolliding, and follow a supplying path in a full preparation. We first list the kinds of steps on such a path. The only steps whose physical justification depends on a past name comparison are steps along links, and a step along a nonsuspect link has a walk of at most $k$ physical arcs at its test, by \tref{Lemma}{lem:ar-forward-names}\ref{it:ar-names-root}. The other kinds are physically genuine for a noncolliding seed, whatever the cache contains:
\begin{itemize}
\item internal paths of a final component at a passed threshold;
\item chosen crossing arcs, which have a real test of $c$;
\item region discovery, which is a breadth-first search on exact indices;
\item the search of a root query, which follows physical paths because rows carry immutable physical ports and names are faithful in $\mathcal N^+_{10D'}$ of the seed head.
\end{itemize}
Index the charge by the first ordinary port $v\in\vec{\mathcal E}_{r_{\rm sh}}$ whose link is used on the path, in either system. Before this step all physical expansions are light, since every suspect link has its tail in $\vec{\mathcal E}_{\rm col}\subseteq\vec{\mathcal E}_{r_{\rm sh}}$. This includes the real initial path to the row that starts a correction, since the supplying seed is noncolliding. The argument of \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-settle}, applied at the unmarked seed itself, shows that $v$ has rank below the ceiling and belongs to the settlement set of this call. We charge all remaining positions and actions supplied through that step to the pair $(v,\text{call})$, regardless of the number of incoming routes to the port. By \tref{Lemma}{lem:ar-batch}, $v$ starts just one continuation in each system and occurs in at most one reported circuit. A main continuation stays in one trace up to a join, and can supply its stop and a small cycle with their bounded walks and explorations. A flag continuation stays within one walk. If the first such step lies on the extra circuit, the one-cycle bound applies there too. Thus, even with the preceding allowances, there are at most $2^{O(J^{15})}$ charges per pair. Many traces may enter different junctions below $v$. On the good incoming portions these junctions already have a receiver in the settlement set, and a hit ends the arriving trace or walk. There are at most $(h+1)\lvert\vec{\mathcal E}_{r_{\rm sh}}\rvert$ pairs, and \tref{Lemma}{lem:ar-allow} makes the total negligible.

\emph{Retirement.} Outside these allowances, every witness path has a genuine light expansion from a full seed that is not marked, and live endpoints settle even inside $\vec{\mathcal E}_t$. Hence the identities retire by return. This includes the input junctions at a receiver and the relays whose entering member is removed: a split retires the wiring above its children, a surviving relay still represents a fixed set of members, and a forced split to remove a member, or the retirement of its component, retires the relay at the latest. Artificial sources retire immediately. We designate as exceptional all partial occurrences and all occurrences without these guarantees. For the listed actions whose settlement is guaranteed inside $\vec{\mathcal E}_t$ we charge once per vertex and call, by \tref{Lemma}{lem:ar-batch}, using any specified bad member at a passed decision. This costs $O((h+1)\lvert\vec{\mathcal E}_{r_{\rm sh}}\rvert)$, which includes the stops at released vertices, since these lie in $\vec{\mathcal E}_{J^{100}}$ by \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-release}. Long incoming lists destroyed at deaths are charged to the births separately.

\emph{Visited vertices.} New outgoing lists are queried at settlements, at the locations of ordinary and flag actions, and in region explorations. Away from the allowances the reached live locations belong to the settlement set, including discoveries at the exploration limit; they lie in $\mathcal R_H$, and their neighbors lie in $V(\mathcal O)$. Rows read from an older view or from an existing link refer to vertices already encountered. Inspecting an old port does not require the outgoing list of its head. For exceptional supplies we count all discoveries and their neighbors within the preceding bounds. The remaining initializations are at the source or at indices already encountered. Hence
\[
\E\Nvis=O\bigl(\lvert\mathcal R_H\rvert+\lvert V(\mathcal O)\rvert\bigr)+o(H)=O(H).\qedhere
\]
\end{proof}

\section{Learning and Hidden Exits in the Phase Digraph}\label{sec:ar-learning}

This section proves the directed versions of the three lemmas of \tref{Sections}{sec:sp-locality} and~\ref{sec:sp-validity} that used undirected neighborhoods: the validity of reads and cache updates (\tref{Lemma}{lem:ar-read}, replacing \tref{Lemma}{lem:sp-clean}), the success of both tests of a final assignment (\tref{Lemma}{lem:ar-assign}, replacing \tref{Lemma}{lem:sp-closure}), and the bound on sink decisions that fail because of a short exit (\tref{Lemma}{lem:ar-missing}, replacing \tref{Lemma}{lem:sp-loss}). The proofs follow the shortest-path proofs; what changes is that every regularity assumption is pulled back by~\eqref{eq:ar-pull} along a route that \emph{ends} at the location under consideration, so that only forward neighborhoods are needed. We use the setting and the lemmas of \tref{Section}{sec:ar-forward}, the cycle rules (\tref{Definition}{def:sp-cycle-rules} and \tref{Lemma}{lem:sp-cycle-rules}), the cache of \tref{Section}{sec:sp-cache}, and the exit invariant of \tref{Lemma}{lem:ar-region}. The three lemmas are used in \tref{Section}{sec:ar-cost} to bound the number of link changes and stops of a trial.

\paragraph{Margins and locations.}
Let $\rho_{\rm fw}=J^{120}$. At depth $d$ we use the margin $(2d+1)\rho_{\rm fw}$ for reads and $(2d+2)\rho_{\rm fw}$ for actions. Since $d\le h=O(J/z)$, all margins are smaller than $r_{\rm sh}/10$. By~\eqref{eq:ar-pull}, a location outside $\vec{\mathcal E}_{(2d+2)\rho_{\rm fw}}$ is reached within fewer than $\rho_{\rm fw}$ hops only from locations outside $\vec{\mathcal E}_{(2d+1)\rho_{\rm fw}}$; that is, one loses less than $\rho_{\rm fw}$ in going to predecessors at the next smaller margin. An ordinary action is located at its querying or failing vertex, and a cycle at its newest tail. A link is \emph{well justified} at test $t$ if it has a physical forward walk of at most $k$ arcs, each of length at most $t$. This says nothing about the status of the vertices of the walk until \tref{Lemma}{lem:ar-wit} is applied.

\subsection{Persistence}\label{sec:ar-learning-reads}

\begin{lemma}[Reads and updates]\label{lem:ar-read}
Let $d$ be the current depth.
\begin{enumerate}[label=(\roman*)]
\item\label{it:ar-read-read} \emph{Read assertion.} For a witnessed ordinary vertex $a$ outside $\vec{\mathcal E}_{(2d+1)\rho_{\rm fw}}$, the pre-batch read at $a$, restricted at the current cap, gives exactly the passing incoming flagged tree of $a$. It has the physical data of every port to a never-dead head, and it retains the corrections made at the passing descendants of $a$, with actual mark increases learned only as specified in \tref{Section}{sec:sp-links-search}.
\item\label{it:ar-read-update} \emph{Update assertion.} For an ordinary stop or a small cycle located outside $\vec{\mathcal E}_{(2d+2)\rho_{\rm fw}}$, all applicable guards pass, apart from the two exploration tests, which are treated in \tref{Lemma}{lem:ar-assign}. The tags written by these actions are correct at each recipient after restriction at the writing cap.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow the proof of \tref{Lemma}{lem:sp-clean} and verify its chronological and spatial hypotheses explicitly; only the spatial ones change. The proof is by induction on the depth. The induction hypothesis at depth $d$ is that, for every depth $d'<d$, the read assertion holds at depth $d'$ at every witnessed ordinary vertex outside $\vec{\mathcal E}_{(2d'+1)\rho_{\rm fw}}$, the update assertion holds for every action located outside $\vec{\mathcal E}_{(2d'+2)\rho_{\rm fw}}$, and the views written at depth $d'$ satisfy the raw bounds of \tref{Lemma}{lem:sp-clean}: size at most $2^{d'+1}$ and height at most $1+(d'+1)(k+1)$. At depth $d$ we first prove the read assertion, in the paragraph on a read after a write, and then the update assertion, in the paragraphs on the actions of the batch. Every step uses earlier assertions only at locations that reach the current location within $J^{50}<\rho_{\rm fw}$ hops, so by~\eqref{eq:ar-pull} each depth consumes less than one margin $\rho_{\rm fw}$ for reads and one for actions.

\paragraph{A read after a write.}
Initially we use the singleton convention. Consider the last logical tag assignment to $a$, if any. It occurred along an actually walked path, and $a$ is live and lies outside $\vec{\mathcal E}_{J^{100}}$, so $a$ was witnessed there, by \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-act}, and the call of that assignment is a strict ancestor of the current call, by \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-anc}. The action responsible for the assignment reaches $a$ in fewer than $J^{50}$ physical steps: for a cycle we use its forward segment to $a$, and for a correction from the query at $x$ with row $y$ we use $x\leadsto y$ followed by the walked prefix $y\leadsto a$. To justify this polynomial estimate we first use the raw bounds of \tref{Lemma}{lem:ar-range} to exclude colliding supplies and suspect links (\tref{Lemma}{lem:ar-forward-names}\ref{it:ar-names-suspect}), and then use the forward justifications of at most $k$ steps and the bound $J^{12}$ on walks. Hence~\eqref{eq:ar-pull} gives the update assertion of the earlier action at its location, at the smaller depth. The written view has size at most $2^d$ and height at most $1+d(k+1)$, and if it was written in the same band it has the same directory. Filtering the written data to $a$ at the current smaller cap gives the same result as first filtering at the writing cap and then at the current cap.

We compare the record with the actual flags, as in the proof of \tref{Lemma}{lem:sp-clean}. Consider a currently passing path into $a$ that contains a flag admitted since the write, and take the latest admission on it. The suffix above the admitted step already existed then with these flags, since different admissions in one batch are on disjoint cycles. This suffix follows the short reported cycle until an unflagged step, at the latest the newest one. The actual second walk of that admission must therefore have written through $a$, contrary to the choice of the last write. The same argument proves the claim when there is no previous tag.

Conversely, every passing path in the stored restriction was actual at writing. It expands to a light path into $a$ of at most $(1+(h+1)(k+1))k<J^{80}$ steps. For this bound, a suspect birth on the historical suffix would put $a$ in $\vec{\mathcal E}_{\rm col}$ by the raw forward distances, even before the expansion to light walks. By \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-walk}, none of the vertices of the path was lost by settlement, reservation, release or entry into final service. Consider the first other loss of a flag on the path. The intact flagged suffix above it passes through $a$. The loss must be an exchange, since a newest canceled link is unflagged, and the second walk on the exchange cycle necessarily refreshed $a$. Hence there is no such loss. A successful correction at a surviving descendant would likewise have followed the intact path through $a$ to its vacant root and refreshed $a$. Earlier corrections are retained by induction. A never-dead head was available at writing, so its port data were copied. A disabled head never needs to be enabled again for ordinary service, since ordinary learning regards a head as dead forever from its first death (\tref{Section}{sec:ar-regions-service}). This convention is useful because an arbitrary port head need not have a route back to $a$. This proves the read assertion, including the raw bounds.

\paragraph{Actions in this batch.}
The endpoints needed on a reported cycle have forward paths back to the newest tail, around the cycle, of at most $k^2$ physical steps. The tail of a correction is reached within $k$ steps from the root and lies in the passing tree of the root, by the read assertion at the root. Its flagged suffix to the root takes fewer than $J^{16}$ physical steps, by the height bound. Each such vertex is witnessed by extension of the activating trace, within $J^{40}$ steps, and reaches the action location. Hence the current read assertion applies wherever it is needed. For the births and previous admissions at these live vertices we use \tref{Lemma}{lem:ar-wit}: they were witnessed, so their calls are strict ancestors. This proves the strict age checks, and shows that there is at most one previous flag admission per depth at a receiver. In particular a too recent link at a reached ordinary trace tail outside these margins is impossible, although no such test is made on a trace.

\emph{Cancellation.} Let $x\to b$ with test $t$ be the newest link of the reported cycle, and suppose that Rule~1 of \tref{Definition}{def:sp-cycle-rules} applies, so that $q\le t$ for the largest test $q$ on the rest of the cycle. The rest, from $b$ to $x$, cannot be completely flagged. Otherwise its tests are at most $q\le t$, and these flags already existed at the birth query of $x\to b$. Indeed the cycle has remained intact since that birth, and flagging a step on it would have broken it. No simultaneous birth was flagged, and if all return steps predate the batch, they led to the then vacant $x$ in the frozen graph, so they could not receive a flag on a frozen cycle either. The earlier read at $x$ would therefore have included $b$ in $S(t)$, contradicting the exit. So there is a first missing step, and it joins two distinct flag trees. The two walks of an admission, and the second walk of a flagged exchange, stay on the cycle. The indicated union, or subtree deletion, therefore gives the exact new passing restrictions at all recipients, as in \tref{Lemma}{lem:sp-clean}.

\emph{Correction.} The actual flagged walk reaches the querying root. The corrected port is enabled when a disable is requested, and a learned raise requires a strict increase. The actual mark and the death test are read by address. Path tags propagate the correction to all affected passing ancestors. An installation goes to a head different from the root, since the root belongs to $S(t)$.

\emph{Interfering walks.} Cycle walks come first and are disjoint. Suppose another correction attempt hits a required path. Its query root has a forward route to the hit through its selected row and its actually walked prefix; we continue along the required path to its action location, including any remainder of a shared receiving chain. The raw range of \tref{Lemma}{lem:ar-range} first excludes a colliding supply or a suspect step, and then, even for an unsuccessful query, the resulting distance is below $J^{50}$. The other root therefore has a valid current read, at the smaller margin. Its selected row really leads to its own vacant root, which is distinct, so it cannot share the path. The same argument applies to a hit at a start. This uses only the read assertion and avoids a simultaneous induction on successes.

\emph{Sizes and heights.} A guarded admission combines at most two reads of size $2^d$. Its height increases above an old height by at most one new link and the rest of the short cycle. Deletion and correction cannot increase the height. Hence the post-batch raw bounds are $2^{d+1}$ and $1+(d+1)(k+1)$. The receiving-chain and height bounds give fewer than $J^{12}$ walk positions. The recipient lists fit by the read sizes, and the tree and path tests succeed by faithful matching. Actions in different basins do not overwrite one another. As in \tref{Section}{sec:sp-cache}, all reads precede the writes, and status removals that are not announced follow them.

These arguments prove the update assertion in the state just after the cache changes. Every use of an earlier assertion was at a location that reaches the specified vertex within $J^{50}<\rho_{\rm fw}$ hops, or went through a current read with its own margin. This closes the induction.
\end{proof}

\subsection{Why the Forward Exploration Fits}\label{sec:ar-learning-assign}

A final assignment request at $x$ grows a final region by the forward light exploration of \tref{Section}{sec:sp-regions-assign} among live ordinary vertices, with two rejection checks: the exploration is abandoned when it discovers a vertex whose least hop distance from $x$ is $K=J^{15}$, and when a strong component of the closure has more than $k$ members. Such a vertex is the end of a shortest path from $x$, which is simple and has $K$ arcs. Hence the first check passes if the closure contains no simple path from $x$ of $K$ arcs. The proof below shows this, and that every reached strong component has fewer than $k$ members.

\begin{lemma}[Final assignments]\label{lem:ar-assign}
At a requesting ordinary vertex $x$ outside $\vec{\mathcal E}_{r_{\rm sh}/2}$ that is still ordinary when its request is processed, both tests of \tref{Section}{sec:sp-regions-assign} succeed.
\end{lemma}

\begin{proof}
We use the tracing argument of \tref{Lemma}{lem:sp-closure}. The difference is that the exploration goes forward from $x$, and its reachable set need not avoid the exceptional sets. We therefore justify only the earlier searches and certificates that have routes \emph{back} to $x$. Fix the current cap $T$ and the current graph of live ordinary vertices just before the assignment. The arguments of every stage below use only vertices with a forward route of length less than $J^{59}$ to $x$, and allow an additional $J^{50}$ steps for the histories in that stage. By~\eqref{eq:ar-pull}, all margins of \tref{Lemmas}{lem:ar-wit} and~\ref{lem:ar-read} are then available, since $J^{59}+J^{50}+(2h+2)\rho_{\rm fw}<r_{\rm sh}/2$.

\paragraph{Which historical certificates are available.}
Consider a mark of value $t_{\rm m}$ on a ticket $(y,b')$. The marking cycle reaches $y$ through the tail $v$ of the cut link and the proposal prefix from $v$ to $y$. In particular the cycle provides a walk from $b'$ back to $y$ at test $t_{\rm m}$ of at most $k^2+k$ steps. The permanent maximum that authorized the mark strictly beat the flexible tests. A certified installation at test $t$ uses a mark at most $t$, and has a return consisting of the mark return followed by the flagged path from the ticket tail to the installing vertex, at $t$; the latter path has fewer than $J^{16}$ physical steps. A promotion at a flexible maximum has the rest of its cycle at its own test. For the promotion of a certified link we use its installation return, since the later cycle can have larger tests. Hence all returns have fewer than $J^{17}$ steps, with no recursive expansion.

These facts can be applied whenever there is a route back to $x$ from the marked tail, from the promoted tail, or from the certified tail, respectively. For a mark we first exclude suspect cycle and proposal links, using the raw circuit and mutual ticket distances of \tref{Lemma}{lem:ar-range}, to reach $y$. For a certified installation the ticket tail has the raw mutual bound to the root and, by \tref{Lemma}{lem:ar-read} at the installation, the actual short flagged route to it. For a promotion every cycle vertex reaches the promoted tail around the cycle. Consequently, after collisions are excluded, the stated routes to the reference location use at most $J^{50}$ hops, even including all these certificates. The same argument applies to the births of the steps of a permanent run, by continuing around the reporting cycle. No arbitrary reverse arc is used. A promoted tail that is still ordinary but has lost its link must have $Q_x>T$ when it is the request vertex. Otherwise the light return from its dead head to $x$ would contradict \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-walk}, which also excludes a reservation of that head.

\paragraph{Earlier searches.}
Start at $v=x$. A failed link test at $x$ has $Q_x>T$, since $Q_x$ is at least the test of the link. Otherwise we use the current search without an event if $Q_x\le T$, or the first event that made $Q_v>T$ whenever this value is high. Such an event is an installation or a transfer. If it is an installation, the old running test admitted $T$, and the old cap was at least $T$ by ancestry. The least-event rule then implies that the search had no event at $T$. This uses the complete enumeration of thresholds of \tref{Section}{sec:sp-links-search}, including tests at which enlarging a tree could remove an exit.

For any such search without an event at $v$, let $\mathcal C_v$ be the closure of $v$ in the current ordinary graph by light arcs, excluding the ports that were already marked above $T$ \emph{before that search}. Then $\lvert\mathcal C_v\rvert<k$ and $\mathcal C_v$ lies in the old $S(T)$. Indeed, the current ordinary vertices were ordinary then and have never died. The allowed ports have rounded length at most $T$ and no learned increase above $T$. Among the first $k$ breadth-first discoveries, or all of them if there are fewer, a first departure from $S(T)$ would have given an exit, and $k$ discoveries inside $S(T)$ would have given volume. The searchable data are those of \tref{Lemma}{lem:ar-read} at $v$. In particular every $y\in\mathcal C_v$ had at that time a flagged route back to $v$ of at most $J^{16}$ steps. This supplies the backward direction even for the tail of an excluded port, without any assumption about vertices outside the old tree.

\paragraph{Two restarts.}
Suppose first that the desired route leaves $\mathcal C_v$ by a previously marked port $(y,b')$ into a currently ordinary vertex $b'$. Take the marking cycle. Its permanent run from $b'$ contains a step attaining the mark, which is above $T$. Let $u$ be the first tail on that run whose test is above $T$. The preceding permanent links supply walks at $T$ in both directions between $b'$ and $u$, each of length less than $J^{21}$. The mark return $b'\leadsto y$ may have tests above $T$, but it is an unweighted route. Hence
\[
u\leadsto b'\leadsto y\leadsto v
\]
takes fewer than $2J^{21}$ forward hops. In particular $b'$ lies within the required margins by the mark return, and $u$ and the light connecting walks are ordinary now, by \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-walk}. The marking preparation witnessed $b'$ and $u$ on its cycle. The high link was installed before that report.

Suppose next that the first high event at $v$ was a transfer. Its sole flexible step was certified and had test at most $T$. We use it, followed by the permanent run up to the first high step, at a tail $u$. Again there are light walks in both directions between $v$ and $u$ of length less than $J^{21}$, and $u$ is ordinary now. The high link predates this transfer.

In both cases we restart at the first high event of $u$, at the latest its high installation. Installations and transfers witness their tails. The mark, when used, predates the invoking search, since reads precede writes. All the preparations invoked here that witness currently ordinary vertices are ancestors of the current call or the current preparation, by \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-anc}. Hence a restart strictly decreases the depth. After at most $h+2$ stages the accumulated route back to $x$ has length less than $2(h+2)J^{21}<J^{59}$, which justifies, by induction on the stages, the margins claimed at the beginning of the proof.

\paragraph{Termination of the tracing argument.}
Take a simple light path from $x$, and maintain a walk from the current stage vertex to its destination. At a transfer, prepend the return from $u$ to $v$. At a search without an event, finish if the walk stays in $\mathcal C_v$; otherwise discard it up to and including the first departing arc, and prepend the light route from $u$ back to $b'$ to the remaining suffix. At most $k$ vertices of the simple path can be consumed in one closure, even if the added portions repeat vertices. As in \tref{Lemma}{lem:sp-closure}, $(h+2)(k+1)<J^{15}$ bounds the number of vertices of the simple path that can be processed, which rules out a simple path of $J^{15}$ arcs, and hence the discovery of a vertex whose least hop distance from $x$ is $K=J^{15}$. For a reached strong component, maintain a route that ends in it. If the route stays inside the closure but the component is not contained in it, continue inside the component to a first departure, and end the route at its head. This forces another restart, just as a departure along the route does. Since the depth strictly decreases, some small closure must contain the entire component, which therefore has fewer than $k$ members. These are the two required exploration bounds.
\end{proof}

\subsection{The Cost of a Failed Exit Check}\label{sec:ar-learning-missing}

A passed decision of a sink component $C$ in a cell of width $W$ proposes a reservation only if the least exit, $\min\mathrm{Ex}_C$, is at least $W$ (\tref{Section}{sec:ar-regions-check}). The next lemma bounds the decisions at which this check fails.

\begin{lemma}[Missing exits]\label{lem:ar-missing}
The expected number of passed sink decisions with an actual exit shorter than the current width $W$ is $O(H)$, including exits to released heads.
\end{lemma}

\begin{proof}
Take a minimizing exit arc $e$, with tail $v$ in the component and $c(e)<W$. Since the decision passed, $e$ is missing from the zero list, so by \tref{Lemma}{lem:ar-region}(4) its excluded bit is set. Apart from the negligible allowances of \tref{Lemma}{lem:ar-exception}, the passed decision witnesses all members of the component, and they settle in that call.

\emph{Intermediate exits.} If $W/F<c(e)<W$, only one grid width is possible for $e$. Two calls that settle $v$ are nested, with strictly decreasing widths, and there is one decision per batch, by \tref{Lemma}{lem:ar-batch}. Hence each physical arc pays at most once. All these arcs leave visited vertices, so there are at most $4\Nvis$ of them, and $\E\Nvis=O(H)$ by \tref{Lemma}{lem:ar-exception}.

\emph{Light exits.} Suppose that $c(e)\le W/F$ and $v\notin\vec{\mathcal E}_{r_{\rm sh}}$, and consider the earlier event at which the bit of $e$ was first set. Apart from charged partial cases, we find a vertex $v_0$ that was settled before the current preparation started, together with a path from $v_0$ to $v$ of fewer than $k$ arcs, each of length at most $c(e)$. The bit was set by one of the three length rules of the paragraph on records and exclusion in \tref{Section}{sec:ar-regions-lists}, which \tref{Lemma}{lem:ar-region}(4) invokes, so there are three cases. In the first two the setting is caused by a failed test at a preparation; we write $W_0$ for its width and $T_0=W_0/F$ for its cap.
\begin{itemize}
\item \emph{A setting at the birth of the region or at a failed test of a crossing choice.} Then $c(e)>T_0$, by rule~1 or~2, and there was a light witness to $v$ at that preparation. Take $v_0=v$ and the empty path.
\item \emph{A setting at a split that follows a failed component test of a component $C$.} The test failed, so $\lambda(C)>T_0$, and rule~3 gives $c(e)\ge\lambda(C)>T_0$. There was a light witness to the entry member $v_0$ of $C$; only the entry member is guaranteed a light witness by this traversal, and since $e$ was internal to $C$, its tail $v$ is joined from $v_0$ by a path inside $C$ of fewer than $k$ arcs of length at most $\lambda(C)\le c(e)$ (\tref{Lemma}{lem:sp-regions-scc}).
\item \emph{A setting at a split forced by a settlement.} Before a live final member $v_0$ is settled, its component is split down to the singleton $\{v_0\}$ (\tref{Section}{sec:ar-regions-release}). At each of these splits the component $C$ contains $v_0$ and, since $e$ is internal to $C$, also $v$; so $v$ is joined from $v_0$ by a path inside $C$ of fewer than $k$ arcs of length at most $\lambda(C)\le c(e)$. There is no failed test in this case, and none is needed. The settlement of $v_0$ may occur at any time, in a base search or at a unit step, and in a full or a partial call; in every case $v_0$ is settled right after these splits, and no settlement occurs during a preparation, so $v_0$ was settled before the current preparation started.
\end{itemize}
A release splits nothing (\tref{Section}{sec:ar-regions-release}), so these cases exhaust the settings of the bit. In the first two cases, if the preparation of the setting was partial, the decision is among the partial preparations set aside in the proof of \tref{Lemma}{lem:ar-exception}; such a setting can affect later uses of $e$ in at most $h+1$ full calls, since $v$ settles by the return of each, and these are included in its negligible allowance. Otherwise the witness to $v_0$, which reaches only $v_0$ itself (in the second case the entry member of $C$, since a failed component gives no light route to its other members at $T_0$) and possibly uses a region discovery, has at most $J^{40}$ light steps at $T_0$. Since $v\notin\vec{\mathcal E}_{r_{\rm sh}}$ and $\hop(v_0,v)<k$, \eqref{eq:ar-pull} gives $v_0\notin\vec{\mathcal E}_{J^{100}}$, and $v_0$ was live at that preparation, so \tref{Lemma}{lem:ar-wit}\ref{it:ar-wit-settle} shows that the call of that preparation is full and settles $v_0$. Its width is $W_0<Fc(e)\le W$, so it is neither the current call nor one of its ancestors, whose widths are at least $W$. It started before the current preparation, and since calls are nested, it returned before the current preparation started. So, after setting aside the charged partial cases, in all three cases $v_0$ was settled before the current preparation started.

By \tref{Claim}{cl:sp-search-floors} (the order of floors), the rank of $v_0$ is therefore below the current floor $L$, and $\delta(v)\ge L$ by~\ref{it:sp-e2}, since $v$ is live. Consequently
\[
\delta(v_0)<L\le\delta(v)\le\delta(v_0)+k\,c(e),
\]
with $v_0\in\mathcal R_H$ by \tref{Lemma}{lem:ar-trunc}, and the tail $v$ of $e$ within $k$ hops of $v_0$. So the true rank of $v_0$ lies within $kc(e)<r_{\rm sh}c(e)$ strictly below the boundary $L$ of the proper width $W\ge Fc(e)$, and $v_0$ is marked (\tref{Definition}{def:ar-fw-marks}). This puts $v$ in $\mathcal N^+_k(v_0)\subseteq\vec{\mathcal E}_{r_{\rm sh}}$, contrary to the assumption. (For $v_0=v$ the inequality $\delta(v)<L$ already contradicts~\ref{it:sp-e2}.) The decisions whose tail $v$ lies in $\vec{\mathcal E}_{r_{\rm sh}}$ are negligible in number by \tref{Lemma}{lem:ar-exception}.
\end{proof}

\section{Cost of the Randomized Algorithm}\label{sec:ar-cost}

This section completes the proof of \tref{Proposition}{prop:ar-trial},
whose exactness part was proved in \tref{Section}{sec:ar-trials}, and proves
\tref{Theorem}{thm:arb}. The implementation bounds of the shortest-path
algorithm carry over to a trial unchanged: the traversal bound
(\tref{Proposition}{prop:sp-trav}, proved in
\tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}), the queue bound
(\tref{Lemma}{lem:sp-queue}) and the packed operations
(\tref{Lemma}{lem:sp-pack}). They need only that the counted events of a
trial with quota $H$ number $O(H)$ in expectation. The counts that used
undirected locality are the count of link changes of
\tref{Proposition}{prop:sp-events} and the lemmas on reads, final
assignments and missing exits; \tref{Section}{sec:ar-learning} replaced the
latter (\tref{Table}{tab:ar-reuse}). \tref{Lemma}{lem:ar-links} replaces the
former: the arguments for transfers, promotions and cancellations are reused
verbatim, and only the ticket argument is redone along forward routes, using
the forward locality of \tref{Section}{sec:ar-forward} and the persistence
of reads of \tref{Section}{sec:ar-learning}
(\tref{Section}{sec:ar-cost-links}). \tref{Section}{sec:ar-cost-instance}
bounds the remaining counts and instantiates the traversal and queue bounds,
which completes \tref{Proposition}{prop:ar-trial}.
\tref{Section}{sec:ar-cost-doubling} sums the trials over the doubling of
the quota and over the phases, and proves \tref{Theorem}{thm:arb}.

Throughout, the physical graph is $G_S$ and $N$ is its identifier range
$m_0+12n$. Before \tref{Section}{sec:ar-cost-doubling}, which uses both
regimes of trials, a trial is a \emph{large} trial with quota $H$ and root
level $i^*$ as in \tref{Section}{sec:ar-trials}, and expectations are over the shift and the
names of the trial unless stated otherwise. A \emph{counted tail} is an
installing tail that remains after the exclusions of the paragraph on regular
tickets in the proof of \tref{Lemma}{lem:ar-links}; these exclusions replace
the margin of \tref{Section}{sec:sp-count-tickets}, which is based on tickets.
The other terms of the ticket argument are those of
\tref{Section}{sec:sp-count-tickets}.

\subsection{A Linear Number of Changes in Expectation}\label{sec:ar-cost-links}

\begin{lemma}[Trial link count]\label{lem:ar-links}
In a large trial the expected numbers of link births, deletions,
promotions, flag admissions and removals, and small cycle reports are
$O(H)$.
\end{lemma}

\begin{proof}
We follow the classification of link occurrences by their fates and the
order of charges of \tref{Proposition}{prop:sp-events}
(\tref{Section}{sec:sp-count-fates}), and state the substitutions. The
ticket argument is given in full, to specify exactly where regularity is
needed. Occurrences are counted including reinstallations of the same pair.

\emph{Last births and promotions.} The last birth at each tail and every
promotion number at most $\Nvis$ each, since a promotion permanently
precludes a reinstallation at its tail. A cut made simultaneously with a
promotion is paid by the promotion.

\emph{Transfers.} A transfer is charged to the last maximum permanent step on
the return, as in \tref{Section}{sec:sp-count-transfers}. The injectivity
proof there uses only that permanent tails cannot reinstall and that $Q_x$
never decreases. Specifically, any later cycle that uses the charged step
must follow the same permanent suffix of lower tests up to the old flexible
tail $x$, or it is impossible. The next step there has test at least the old
maximum. If this step is the sole flexible step, it prevents a transfer at
that maximum. If it is permanent, it prevents the charged step from being
the last maximum. This works even for rejected or delayed reports in
between.

\emph{Regular tickets.} It remains to count the occurrences removed by head
death or by the uncertified rule without promotion. From this count we
discard the last birth at each tail and the births at installing tails
$v\in\vec{\mathcal E}_{3r_{\rm sh}/4}$. The latter are ordinary root actions
at vertices of $\vec{\mathcal E}_{3r_{\rm sh}/4}$ and their number is
negligible by \tref{Lemma}{lem:ar-exception}. At every remaining installing
tail $v$, throughout the trial, \tref{Lemma}{lem:ar-read} applies whenever
that port is reached, apart from the exceptional occurrences of
\tref{Lemma}{lem:ar-exception}: a reach that is not witnessed is such an
occurrence, and $v$ lies outside the read margin
$\vec{\mathcal E}_{(2d+2)\rho_{\rm fw}}$ of \tref{Section}{sec:ar-learning} at every depth $d\le h$, since
$(2h+2)\rho_{\rm fw}<3r_{\rm sh}/4$.

Let $v\to b$ be a counted birth at test $t$, with ticket $(y,b)$. There is
an actual flagged path $y\leadsto v$ with tests at most $t$, which expands
to fewer than $J^{16}$ physical steps. Hence $y$ and every vertex of this path
reach $v$ by a forward route of fewer than $J^{16}$ steps, and
by~\eqref{eq:ar-pull} they lie outside
$\vec{\mathcal E}_{3r_{\rm sh}/4-J^{16}}$, which is ample for every margin
used below. The head $b$ is not covered by this argument, since it lies
forward of $v$; it is never needed to be regular except relative to a
second counted tail $v'$, which $b$ reaches forward.

\emph{The old path vertices remain ordinary through reinstallation.} At the later
installation at $v$, the cap is at least $Q_v\ge t$, so the expanded path
from $y$ to $v$ consists of light steps. \tref{Lemma}{lem:ar-wit}, applied
\emph{at $v$}, which is live and lies outside $\vec{\mathcal E}_{J^{110}}$,
shows that all vertices of this path are live and have never died, and that
they are ordinary since $v$ is ordinary; so there was no death or final
entry on the path. This use needs only a path into $v$. The path existed
before the batch of the birth and led to a vacant root, so no frozen cycle of
that batch changed it.

\emph{Protection.} The protection argument of
\tref{Lemma}{lem:sp-count-protect} now applies until the removal of
$v\to b$: no cycle action cuts a link of the path from $y$ to $v$ before
then. Since $v$ installs again later, it is never promoted
(\tref{Lemma}{lem:sp-cycle-rules}), and $v\to b$ stays flexible. Consider
the first cut of a link of the path by a cycle action. The cycle contains the
cut link and, following the intact suffix of the path, passes through $v$ and
$v\to b$. Each old path link is older than $v\to b$ and therefore cannot be
the newest link of the cycle; the newest link may be $v\to b$ itself. Hence the portion of the cycle from the cut link up
to, but excluding, $v\to b$ contains no newest link. Let $q$ be the largest
test on the rest of the cycle, as in \tref{Definition}{def:sp-cycle-rules}.
We go through the rules.
\begin{itemize}
\item \emph{Rule~1 (cancellation) and Rule~3(c) (transfer)} cut only the
newest link, so they do not cut the path.
\item \emph{Rule~2 (promotion at a flexible maximum).} The cut link is the
flexible link that precedes the promoted link in cyclic order, with only
permanent links between them. If the cut is on the path, the promoted link
comes no later than the flexible link $v\to b$, and it is not $v\to b$; so it
lies strictly earlier on the path and has test at most $t$. If $v\to b$ is the
newest link, Rule~1 does not apply, so $q>t$, whereas the promoted link
attains $q$; this is impossible. Otherwise $v\to b$ belongs to the rest, so
$t\le q$, and the promoted link has test $q\le t$; then $v\to b$ is a later
flexible link of test $q$, and the promoted link is not the last flexible
maximum.
\item \emph{Rule~3(a) and~(b).} Every link of test $q$ is permanent, and $q$
exceeds every flexible test on the cycle, in particular $t$: if $v\to b$ is
the newest link this is $q>t$ because Rule~1 does not apply, and otherwise
$v\to b$ is a flexible link of the rest. The cut is either the flexible link
that precedes the permanent run ending at the last maximum (Rule~3(a)), or
the flexible link that precedes it after that link is promoted (Rule~3(b)).
If the cut is on the path, then in the first case the run starts at the head
of the cut link, and in the second case the promoted link lies strictly
before $v$ on the path, since $v$ is not promoted, and the run starts at its
head. The run consists of permanent links, so it cannot pass through $v\to b$,
and the last maximum lies on the path before $v$. Its test $q>t$ contradicts
the bound $t$ on the tests of the path.
\end{itemize}
These arguments also cover the batch of the removal, whose cycles use frozen
data.

\emph{At most one counted removal per port and kind.} A second counted
installation with the ticket $(y,b)$ while the first survives would require
a flagged path from $y$ to a vacant root. This path would have to follow the
protected function through $v$ and $b$. Let the second installing tail be
$v'$, at test $t'$. Then the route $y\leadsto v\to b\leadsto v'$ is a
passing flagged route at test $t'$, and $v'$ is itself a counted tail
outside $\vec{\mathcal E}_{3r_{\rm sh}/4}$, hence outside the read margin
$\vec{\mathcal E}_{(2d+1)\rho_{\rm fw}}$, where $(2d+1)\rho_{\rm fw}<r_{\rm sh}/10$.
\tref{Lemma}{lem:ar-read} at $v'$ therefore places $b$ inside the second
search tree at its test, $b\in S(t')$, contrary to the exit rule. If the
step at $v$ is not flagged, there is no such path at all. Queries in the
same batch cannot lead from $y$ to two different vacant roots. In the batch
of the removal the argument uses the function before the batch. After the
death of the head, no installation can use the head again, even upon its
release. After an uncertified marking cut, all later installations using
that ticket are certified by the actual port check. Thus each of the at
most $4\Nvis$ ports pays at most once for a removal by head death and at
most once for an uncertified cut. No assertion about a reverse ball of the
head is needed. This bounds all noncanceled births, including the survivors
and the losses on leaving ordinary service.

\emph{Cancellations, flags and reports.} An executed cancellation admits a
flag on a distinct older occurrence. The argument of
\tref{Section}{sec:sp-count-cancel} applies without locality: that
occurrence can be flagged only once while eligible, and any later cycle
containing it uses a newer occurrence at the first change from the broken
cycle, so it cannot itself be canceled. This injects the cancellations into
the noncanceled births. Flag edits are bounded by the admissions and their
removals. A small report either deletes a link or fails a guard, and the
failed guards are negligible by \tref{Lemmas}{lem:ar-read}
and~\ref{lem:ar-exception}. Every bound above is linear in $\Nvis$ apart
from negligible terms, and $\E\Nvis=O(H)$ by
\tref{Lemma}{lem:ar-exception}.
\end{proof}

\subsection{Instantiating the Traversal and Queue Bounds}\label{sec:ar-cost-instance}

We use the counts $N_{\rm birth}$, $N_{\rm edit}$, $N_{\rm stop}$, $N_{\rm
exc}$, $\mathcal A$ and $R$ of \tref{Section}{sec:sp-links} for the main
system of the trial, and $R_f$ of \tref{Section}{sec:sp-entries-flags} for
the flag walks. All orders of reports, structures, choices and tie handling
are fixed by the input or by logical list orders and serials, never by
representation coins. We first take expectations over the shift and the
names.

\paragraph{Births, edits and activated volume.}
There are at most $1+16H$ initial and scan offers, since all of them lie in
$\mathcal O$ (\tref{Lemma}{lem:ar-trunc}). A release makes at most one
further offer leaf per vertex. A vertex is reserved at most once, and each
change of status creates only constantly many edits, apart from the entries
of incident lists, which are charged separately to their creation. By
\tref{Lemmas}{lem:ar-region} and~\ref{lem:ar-links} and lazy
initialization,
\[
 \E(N_{\rm birth}+N_{\rm edit})=O(H),
\]
including the three kinds of receivers in their respective systems and all
chains of empty junctions (\tref{Section}{sec:ar-regions-service}). In
particular, disposing of all incoming links at a death is charged per birth.
\tref{Lemma}{lem:ar-exception} gives $\E N_{\rm exc}=o(H)$. All other
occurrences of the same identity have strictly increasing depths, since an
earlier activating call must still be open. Therefore
\[
 \mathcal A\le(h+1)N_{\rm birth}+N_{\rm exc},\qquad \E\mathcal A=O(HJ).
\]

\paragraph{The stream hypothesis.}
An offer identity that still exists and is a seed of two nested full
preparations retains its key. This key lies below every intervening ceiling
on the descent and meets every floor by liveness, so the identity is a seed
at every intervening preparation. Partial or exceptional occurrences
introduce only the breaks allowed by \tref{Lemma}{lem:sp-streams}. Omitting
the root preparation only starts these streams later. The sources of the
flag system are single-use artificial inputs.

\paragraph{Stops.}
Every stop falls into one of the following classes.
\begin{enumerate}
\item \emph{Quota stops and stops on large cyclic components.} They number
at most $2\mathcal A/k$, by disjoint volumes within each kind. A component
expanded by a long chain can be large even when it contains few
links. Only the closing join is omitted: the other joins are installed and
the component is packed as in \tref{Section}{sec:sp-entries-cycles}, with no
report of a small cycle in this case. Small reports are counted by
\tref{Lemma}{lem:ar-links}.
\item \emph{Ordinary stops.}
\begin{itemize}
\item A stop for volume at a vacant root outside $\vec{\mathcal E}_{3r_{\rm
sh}/4}$ is charged to $k$ distinct reached members of its passing flag tree.
They reach the root by short flagged paths and are reached by actual light
query paths, so by~\eqref{eq:ar-pull} and \tref{Lemmas}{lem:ar-wit}
and~\ref{lem:ar-read} they settle in this call. Distinct vacant roots in one
batch cannot charge the same member, since the flagged links form a
function. The settlement sets of the calls at one depth are disjoint and lie
in $\mathcal R_H$, so these stops cost $O(H(h+1)/k)$.
\item Regular corrections cost at most one learned raise and one disable per
physical port. Indeed, the path from the corrected row to the root has fewer
than $J^{16}$ physical steps, so by~\eqref{eq:ar-pull} the row itself lies
outside the read margins. Its correction persists on every later required
passing read by \tref{Lemma}{lem:ar-read}, and a mark changes only once.
Thus these cost $O(\Nvis)$.
\item Installations were counted in \tref{Lemma}{lem:ar-links}.
\item All remaining ordinary stops are failed guards or requests for
assignment. Outside the stated margins the guards and both checks of an
assignment succeed by \tref{Lemmas}{lem:ar-read} and~\ref{lem:ar-assign},
unless the start has already been taken. Each success, and each such skip,
removes a distinct start permanently from ordinary service, using
\tref{Lemma}{lem:ar-batch}. Stops at bad locations, including the cost
$2^{O(J^{15})}$ of a rejected exploration, are covered by
\tref{Lemma}{lem:ar-exception}. The work of successful explorations is
covered by \tref{Lemma}{lem:ar-region}.
\end{itemize}
\item \emph{Final stops.} A final stop causes one split, excludes a crossing,
reserves a component, reaches a released vertex, or fails the exit test. The
first three are linear in $\Nvis$ by \tref{Lemma}{lem:ar-region}, the stops
at released vertices are negligible by \tref{Lemma}{lem:ar-exception}, and
the failed exit tests are counted by \tref{Lemma}{lem:ar-missing}.
\end{enumerate}
Consequently $\E N_{\rm stop}=O(H)$ and
\[
 \E R=O(H),\qquad R=1+N_{\rm birth}+N_{\rm edit}+N_{\rm stop}+N_{\rm
exc}+\mathcal A/k .
\]
The count $R_f$ of \tref{Section}{sec:sp-entries-flags} consists of the
following terms.
\begin{itemize}
\item Walks requested, including rejected ones, and independent point reads:
constantly many per ordinary stop or small cycle report, so $O(H)$ in
expectation by the bound on $N_{\rm stop}$ and \tref{Lemma}{lem:ar-links}.
\item Node births and system edits in the flag forest: one private artificial
leaf per attempted walk, constantly many per flag admission or removal,
including the changes of the incident flag lists of its endpoints, which
are $O(H)$ in expectation by \tref{Lemma}{lem:ar-links}, and constantly many
for the flag chain of a receiver at each change of its status, which are
$O(\Nvis)$.
\item Exceptional activated positions in the flag forest, whose number is
negligible by \tref{Lemma}{lem:ar-exception}.
\end{itemize}
Packed calculations are constantly many per ordinary stop or small cycle
report. Hence $\E R_f=O(H)$.

\paragraph{Structural hypotheses.}
All remaining hypotheses of \tref{Proposition}{prop:sp-trav} are
structural. The fan-in of both auxiliary systems is at most two, regardless
of the physical in-degree, by the incoming combining chains
(\tref{Section}{sec:ar-regions-service}). The stored main pieces are packed
to at most $2k$ nodes between preparations, and the ropes of the flag system
have their separate size bound $3J^{12}$ (\tref{Sections}{sec:sp-cache-assign}
and~\ref{sec:sp-entries-flags}). Every represented piece and every temporary
tree has the same size bounds polynomial in $J$ as in the physical graph;
the forest as a whole is not bounded in this way. We use the full implementation of
\tref{Sections}{sec:sp-streams}--\ref{sec:sp-entries}, in particular the
neighboring input openings and the common-ancestor test for maximal
seed-free subtrees, and the split at the arrival handle, which recovers the
header and the activation stamp used to classify entries. The certificates
of inactive trees in \tref{Section}{sec:sp-trees-high} have exactly the
required deadline, by retirement as above. The runs of the depth-gap argument
consist of consecutive simple entries and are broken also at starting trees
and at nonsimple entries (\tref{Section}{sec:sp-entries-simple}). The bound
for each tree in these operations is \cite[Theorem~5.1]{AlstrupHLT05} with
the parameter $Q=1$, as stated in \tref{Section}{sec:sp-trees-repr}
(\tref{Theorem}{thm:pre-toptrees}); it depends on the size of the involved
component only. No cost is logarithmic in the total size of the forest.

\paragraph{Traversal cost.}
We now condition on the shift and the names. As in
\tref{Section}{sec:sp-total}, the trial keeps private independent word
streams for rotations and hashing. The logical execution, including the
results of guards, the series of accesses and the orders of sequences, is
independent of these streams; in particular, a choice of a witness that
depends on the shape of a tree is avoided by ordered aggregates. By
\tref{Proposition}{prop:sp-trav} the conditional expected cost of the
traversals is
\[
 O\big((R+R_f)z+(\mathcal A/k)z^3\big).
\]
Averaging over the shift and the names gives $O(Hz+HJz^3/k)=O(Hz)$, since
$k=J^3$. \tref{Lemma}{lem:sp-pack}, with the widths of
\tref{Section}{sec:ar-trials-params}, and \tref{Lemma}{lem:ar-region} add
$O(Hz)$ expected work.

\paragraph{Queue cost.}
The representative events caused by traversals and edits number $O(R)$ by
\tref{Proposition}{prop:sp-trav}. In addition we count the initial source,
the changes at final scans including unit steps, reservations and
releases, base individual offers and base exports.
\begin{itemize}
\item Base seeds number $O(H)$ in total, by the disjointness of settlements
and the count~\eqref{eq:ar-parts} of partial seeds at level zero.
\item Base scans and unit steps are bounded by the settlements of the trial
and the out-degree four.
\item Reservations and restorations cause $O(\Nvis)$ changes.
\item An individual export is paid by its base entry or scan, including the
lookup of its representative.
\end{itemize}
This gives $\E N_{\rm iss}=O(H)$ with these additional charges. Each
positive nonroot call consumes a valid transfer, and the root costs one
initialization. Thus the conditional queue bound of
\tref{Lemma}{lem:sp-queue} with the parameters of
\tref{Section}{sec:ar-trials-params}, including the creation and cleanup of
frames, gives $O(Hz)$ upon averaging. Exact comparisons resolve all
dictionary collisions.

\paragraph{Allocation and identifiers.}
All storage of a trial can be reclaimed after the answer is copied; every
allocated word is charged to running time, and the cleanup of a trial scans
only actual allocations, while clearing indices costs at most the number of
entries touched. The identifiers and serials of a trial have $O(\log n)$
bits, on every execution: there are $O(H(h+1))$ seeds, $3k$ main positions
per trace, constantly many bounded actions per trace, and $\Nvis\le N$;
successful regions are disjoint; and the guarded searches, even with separate
storage for their $2^{O(J^{15})}$ discoveries per request, create
polynomially many objects in $n$, since $J^{15}=o(\log n)$. Every temporary
tree and every represented piece has size polynomial in $J$. The precomputed parameters and the
direct index cost $O(m_0+n)$ once (\tref{Section}{sec:ar-trials-access}),
the masks alone costing $\poly(\log n)=O(n)$.

\begin{proof}[Proof of the cost part of \tref{Proposition}{prop:ar-trial}]
The algorithms of a trial have finite walks, bounded explorations and finite
dictionary chains, and they make no random test of success, so every trial
terminates. \tref{Lemmas}{lem:ar-trunc} and~\ref{lem:ar-region} give
exactness for every outcome (\tref{Section}{sec:ar-trials}). The expected
cost is $O(Hz)$ by the traversal and queue costs above, and the expected
number of finds is $O(H)$, since finds are $O(1)$ per touched identifier
and $\E\Nvis=O(H)$ by \tref{Lemma}{lem:ar-exception}. This completes the
proof of \tref{Proposition}{prop:ar-trial}.
\end{proof}

\subsection{Doubling and Conditioning across Phases}\label{sec:ar-cost-doubling}

\paragraph{Doubling.}
In the phase of an active root $S$, with the graph $G_S$ frozen, the
algorithm runs trials with $H=1,2,4,\dots$, capped at $N$, each with fresh
coins, until a returned prefix contains a terminal record. It scans the
output by the terminal bit, takes the terminal record of least rank, and
keeps only the prefix through it (\tref{Algorithm}{alg:ar-doubling}).

\begin{algorithm}[htbp]
\caption{The searches of the phase of an active root $S$, with $G_S$ frozen}\label{alg:ar-doubling}
\begin{algorithmic}[1]
\State $H\gets1$
\Loop
  \State run a trial with quota $H$ and fresh coins (\tref{Proposition}{prop:ar-trial})
  \If{the returned prefix contains a terminal record}
    \State \textbf{break}
  \EndIf
  \State $H\gets\min(2H,N)$
\EndLoop
\State scan the output by the terminal bit and take the terminal record $f$ of least rank
\State keep only the prefix through $f$
\end{algorithmic}
\end{algorithm}

Scanning the outputs costs $O(H)$ additional work and
finds per trial. Every rank prefix uses the same order, which does not
depend on the shift. Hence the record found is the globally first terminal
record $f$, and all necessary realizing predecessors are retained. On ties,
different predecessors can give different valid expansion witnesses.

\paragraph{Cost of one phase.}
Condition on the entire history at the start of phase $p$. Then $n_p$ is
fixed. By \tref{Proposition}{prop:ar-trial} the last attempted quota is at
most
\[
 \min\big(N,2^{\lceil\log n_p\rceil}\big)<2n_p .
\]
Indeed, a full trial includes all reachable terminal records, and a partial
trial at a quota of at least $n_p$ returns a set of at least $n_p$ vertices
that is a rank prefix, and so contains the required prefix. The actual stopping index can be
random, but whether each quota is reached is decided before the fresh draws
of its trial. Summing the conditional bounds of
\tref{Proposition}{prop:ar-trial} through the deterministic upper index
therefore gives $O(n_pz)$ expected time and $O(n_p)$ expected finds for the
phase. This argument needs no independence of the future phase graphs from
past choices.

\begin{proof}[Proof of \tref{Theorem}{thm:arb}]
\emph{Existence.} The existence test of \tref{Section}{sec:ar-rounds-pre}
takes $O(1+m)$ time and reads only the lists of vertices reachable from $r$.
If it reports that no spanning arborescence exists, the algorithm stops.
Otherwise $n\le m+1$, which we assume from now on.

\emph{Dense inputs.} If $m\ge nJ$, the algorithm of \tref{Theorem}{thm:arb-det}
is used (\tref{Section}{sec:ar-implicit}); it takes $O(m+nJ)=O(m)$
time. Otherwise
the algorithm is the one of \tref{Sections}{sec:ar-rounds},
\ref{sec:ar-implicit} and~\ref{sec:ar-trials}.

We sum the phases by iterated expectation, padding the at most $2n$ phase
slots (\tref{Lemma}{lem:ar-rounds}) by zero when necessary. By the preceding
paragraph, the searches of phase $p$ cost $O(n_pz)$ expected time and
$O(n_p)$ expected finds, conditionally on the history at its start, and
\tref{Lemma}{lem:ar-prefix} bounds $\sum_pn_p=O(m_0+n)$ on every history.
Hence all searches cost $O((m_0+n)z)$ in expectation, and the expected number
of finds, including those of all contractions and of
\tref{Lemma}{lem:ar-prefix}, is $O(m_0+n)$. We apply the pathwise bound
$O(n_{\rm find}+nz)$ for the partition operations
(\tref{Lemma}{lem:ar-unionfind}) on every execution, and only then take
expectations. \tref{Lemma}{lem:ar-maint}, the preprocessing, the setup and
the expansion bring the total to
\[
 O\big(m+n+(m_0+n)z\big)=O(mz)
\]
expected time, since $m_0\le m$ and $n\le m+1$, and since $m\ge1$ unless
$n=1$ and $m=0$, an input that takes constant time. Together with the
existence test, the expected time on every input is $O(1+mz)$, which is
$O(mz)$ for $m\ge1$. The constants do not depend on $w$: all
keys fit in logical words of $O(w)$ bits, the shift takes $O(1)$ words, the
names have $\beta\le w$ bits, all small sets hold $\poly(J)$ or $O(\log^2n)$
elements, no cost scales with the number of digits of the universe, and all
cutoffs are absolute in $n$. The output is correct for every outcome of the
random choices, by the exactness of every trial, the existence test of
\tref{Section}{sec:ar-rounds-pre} and the optimality argument of
\tref{Section}{sec:ar-rounds-inv}; so the algorithm is Las Vegas. Since
$z=O(\log\log\log n)$, this proves \tref{Theorem}{thm:arb}.
\end{proof}

\section*{Acknowledgments}
The proofs of the main results were found with the assistance of AI models. The shortest-path algorithm was obtained by GPT-6.2 Astra and GPT-6.3 Astra. The deterministic arborescence algorithm was obtained independently by Claude Fable 5.2 and GPT-6.2 Astra, and the randomized arborescence algorithm was obtained by Gemini 4 Neon. The proofs were checked independently by Claude Opus 5.5. The paper was written with the assistance of Claude Opus 5.5.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}